\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype}
\usepackage{xurl} 
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=red,citecolor=blue,urlcolor=blue,pdfauthor={Santiago Pineda Montoya},pdftitle={Convex bodies saturate the hot spots ratio in high dimensions}]{hyperref}

\allowdisplaybreaks
\setlist{itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}

\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Lip}{\operatorname{Lip}}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\sat}{sat}
\DeclareMathOperator{\mx}{mx}
\DeclareMathOperator{\cut}{cut}
\DeclareMathOperator{\dev}{dev}
\DeclareMathOperator{\tr}{tr}
\newcommand{\cE}{\mathcal{E}}          
\newcommand{\cQ}{\mathcal{Q}}          
\newcommand{\cH}{\mathcal{H}}          
\newcommand{\cD}{\mathcal{D}}          
\newcommand{\cG}{\mathcal{G}}          
\newcommand{\cN}{\mathcal{N}}          
\newcommand{\cI}{\mathcal{I}}          
\newcommand{\cL}{\mathcal{L}}          
\newcommand{\cC}{\mathcal{C}}          
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cZ}{\mathcal{Z}}          
\newcommand{\cR}{\mathcal{R}}          
\newcommand{\cK}{\mathcal{K}}          
\newcommand{\G}{\mathsf{G}}            
\newcommand{\BM}{\mathsf{B}}           
\newcommand{\rk}{\mathsf{k}}           
\newcommand{\gG}{\mathfrak{g}_{\eps}}  
\newcommand{\mar}{\mathfrak{m}}        
\newcommand{\sv}{\mathfrak{s}}         
\newcommand{\hs}{h_{*}}
\newcommand{\Rs}{R_{*}}
\newcommand{\sg}{\varsigma}            
\newcommand{\jb}[1]{\langle #1\rangle_{\delta}}
\newcommand{\Ups}{\Upsilon}            
\newcommand{\Fl}{\mathsf{F}}           
\newcommand{\Phat}{\widehat{\Phi}}     
\newcommand{\be}{\mathbf{e}}

\begin{document}

\title[Convex bodies saturate the hot spots ratio]{Convex bodies saturate the hot spots ratio\\ in high dimensions}

\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}

\date{December 6, 2026}


\begin{abstract}
The hot spots ratio of a domain $\Omega$ is $\max_{\overline\Omega}\psi/\max_{\partial\Omega}\psi$, where $\psi$ is a first nonconstant Neumann eigenfunction signed so that its boundary maximum is positive. De Dios Pont, Hsu and Taylor proved that its supremum over Lipschitz domains of $\R^D$ tends to $\sqrt e$ as $D\to\infty$, and conjectured the same limit for the supremum $C_D$ over convex domains, for which only $C_D>1$ for large $D$ was known. The conjecture is proved: for every $q<\sqrt e$ there is an explicit $D_*(q)$ such that, for every $D\ge D_*(q)$, some smooth strictly convex domain of $\R^D$ has simple first eigenvalue and ratio larger than $q$; an explicit instance has ratio above $8/5$. The proof constructs log-concave measures whose heat quotient approaches $\sqrt e$ and transfers them to convex bodies for all weighted eigenvalues below $4$, where the previous transfer required at most $2$.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}
The introduction recalls Rauch's conjecture and its quantitative form, states the conjecture of De Dios Pont, Hsu and Taylor on convex domains, presents the main results together with the works they improve, explains the strategy of the proof and fixes the notation.

\subsection{Rauch's conjecture and the hot spots ratio}
Let $\Omega\subset\R^D$ be a bounded connected domain with Lipschitz boundary, and let $\psi$ be a real, nonzero eigenfunction corresponding to the first positive eigenvalue of the Neumann Laplacian. Rauch's conjecture, formulated in his 1974 Tulane lectures~\cite{Rau75}, asserts that the maximum and minimum of $\psi$ are attained on $\partial\Omega$. In the physical interpretation, the hottest and coldest points of an insulated body should lie on its boundary.

A number of positive results establish this boundary-location principle for important geometric classes. Kawohl proved it for cylinders~\cite{Kaw85}; Ba\~nuelos and Burdzy treated symmetric and long thin convex domains using couplings of reflected Brownian motions~\cite{BB99}; Jerison and Nadirashvili established it for domains with two axes of symmetry~\cite{JN00}; and Atar and Burdzy proved it for lip domains~\cite{AB04}. Kennedy and Rohleder obtained higher-dimensional analogues for lip domains~\cite{KR24}. Judge and Mondal proved that Euclidean triangles have no interior hot spots~\cite{JM20,JM22}; subsequent work of Chen, Gui and Yao determines the possible non-vertex critical points and the location of the extrema more precisely~\cite{Yao26}. Hatcher established the conjecture for L-shaped domains and several classes of nonconvex polygons tiled by them~\cite{Hat25L}. Complementary restrictions on critical points in convex planar domains were obtained by Rohleder~\cite{Roh26}, while Deng, Jiang and Yang proved that the maximum modulus of every second Neumann eigenfunction on a bounded convex planar domain is attained only on the boundary, without assuming boundary smoothness or eigenvalue simplicity~\cite{Deng26}.

The boundary-location question has also been studied for piecewise-smooth planar domains. In particular,~\cite{PM26a} proves that every nonzero eigenfunction in the first positive Neumann eigenspace has nonvanishing gradient in the interior of a bounded planar Jordan domain whose boundary consists of finitely many smooth arcs meeting at angles in $(0,\pi)$. The result allows eigenvalue multiplicity and does not require global convexity; it applies, in particular, to convex polygons and to certain nonconvex domains with convex corners.

There are also discrete analogues of the hot spots question. For weighted graph Laplacians on rectangular Freudenthal grids,~\cite{PM26b} proves that, for uniform conductances, the first nonconstant eigenvector is strictly monotone along the two lattice directions and has its extrema at the acute corners. The corner localization persists under a size-independent range of conductance perturbations, while the threshold for coordinate monotonicity has logarithmic dependence on the grid size. This is a graph-theoretic counterpart of the Neumann hot spots problem; it is not a theorem for the continuum Neumann Laplacian.

Several recent works concern stronger or neighboring formulations and should be distinguished from the classical Neumann problem. Hatcher treated mixed Dirichlet--Neumann boundary conditions with a small connected Dirichlet part~\cite{Hat25M}, as well as constant-curvature analogues on geodesic domains~\cite{Hat25C,Hat26H}. For smooth bounded simply connected planar domains, an OpenAI Math Release preprint asserts the absence of all interior critical points for every nonzero eigenfunction in the first positive Neumann eigenspace, including the multiple-eigenvalue case~\cite{OAI26}; Li gives a further preprint extension to simply connected planar H\"older domains~\cite{Li26}. The approximation arguments of Burdzy and Ba\~nuelos extend the non-strict boundary conclusion to certain nonsmooth simply connected domains, under the stated smooth-domain input and additional spectral hypotheses~\cite{Bur26,Ban26}. These results have different hypotheses and levels of generality; they are not interchangeable formulations of Rauch's conjecture.

The conjecture fails for some multiply connected planar domains: Burdzy and Werner gave a counterexample with holes~\cite{BW99}, and Burdzy constructed a counterexample with one hole~\cite{Bur05}. It also fails for convex domains in sufficiently high dimensions, as shown by de Dios Pont~\cite{Dio24}; numerical counterexamples and exploratory computations were studied by Kleefeld~\cite{Kle21}. Thus the classical conjecture has different answers in different geometric and dimensional regimes: planar convex domains exhibit strong boundary-location results, whereas convexity alone does not prevent interior hot spots in high dimensions.

To quantify this failure, whenever $\max_{\partial\Omega}\psi>0$ define the \emph{hot spots ratio}
\begin{equation}\label{eq:ratio}
 \cQ(\Omega,\psi)=\frac{\max_{\overline\Omega}\psi}{\max_{\partial\Omega}\psi}\ge1.
\end{equation}
The classical conjecture implies that this one-sided ratio equals one for the chosen sign of $\psi$; conversely, equality of this ratio only asserts that the maximum is attained on the boundary, and does not by itself locate the minimum. The ratio therefore records quantitatively the extent to which the maximum can rise above its boundary values. Steinerberger proved a bound independent of the domain and dimension~\cite{Ste23}, and Mariano, Panzo and Wang improved the constant, obtaining in particular the sharp asymptotic upper bound $\sqrt e$ as the dimension grows~\cite{MPW23}. The question studied below is how large this ratio can be among convex domains.

\subsection{Convex domains and the conjecture of De Dios Pont, Hsu and Taylor}
Rauch's conjecture concerns the location of both extreme values of a first nonconstant Neumann eigenfunction: it predicts that the maximum and minimum are attained on the boundary. The ratio in~\eqref{eq:ratio} isolates the maximum part of this assertion and measures its failure. For the chosen sign of $\psi$, the equality $\cQ(\Omega,\psi)=1$ is equivalent to the maximum being attained on the boundary; a value greater than one quantifies how far the interior maximum exceeds all boundary values. The ratio does not record the location of the minimum. The De Dios Pont--Hsu--Taylor conjecture asks a further question: among convex domains, how large can this one-sided failure be as the dimension grows, and is its sharp asymptotic size $\sqrt e$? Thus it is not another formulation of Rauch's conjecture, but a quantitative question about the maximal failure of its maximum-location conclusion in a high-dimensional geometric class where convex counterexamples are already known.

For a long time it was expected that Rauch's conjecture holds for every bounded convex domain in every dimension. De Dios Pont disproved this expectation in all sufficiently high dimensions~\cite[Theorem~1.2]{Dio24}. His construction first refutes a log-concave version of the conjecture, in which the Neumann Laplacian is replaced by the weighted operator $-\Delta+\nabla V\cdot\nabla$ with a convex potential $V$, and then transfers the weighted counterexample to convex bodies of growing dimension through \emph{barrels} $\{(x,w):|w|\le\rho(x)\}$ and convex \emph{wings}~\cite[Theorem~2.6, Proposition~2.13]{Dio24}. The resulting ratios exceed one, but the construction does not quantify the margin.

For each dimension $D$, let $S_D$ be the supremum of $\cQ(\Omega,\psi)$ over bounded, connected Lipschitz domains $\Omega\subset\R^D$ and first positive Neumann eigenfunctions with positive boundary maximum:
\[
 S_D=\sup\{\cQ(\Omega,\psi):\ \Omega\subset\R^D\text{ bounded, connected, Lipschitz}\}.
\]
De Dios Pont, Hsu and Taylor proved
\[
 \lim_{D\to\infty}S_D=\sqrt e
\]
~\cite[Theorem~4, Corollary~6]{DHT25}. If the supremum is restricted to convex domains, write
\begin{equation}\label{eq:CD}
 C_D=\sup\{\cQ(\Omega,\psi):\ \Omega\subset\R^D\text{ bounded and convex}\}.
\end{equation}
In both suprema, $\psi$ ranges over real first positive Neumann eigenfunctions of the indicated domain with $\max_{\partial\Omega}\psi>0$. Since bounded convex domains form a subclass of bounded connected Lipschitz domains, $C_D\le S_D$. The upper bound $\limsup_D C_D\le\sqrt e$ is therefore inherited from~\cite{DHT25}; the unresolved issue is whether convex domains are rich enough to attain this same asymptotic value.

\begin{conjecture}[{\cite[Conjecture~10]{DHT25}}]\label{conj:DHT}
$\displaystyle\lim_{D\to\infty}C_D=\sqrt e$.
\end{conjecture}

Previously, the known lower bound was $\liminf_{D\to\infty}C_D>1$, following from the construction in~\cite[Theorem~1.2]{Dio24}; the upper bound was $\limsup_{D\to\infty}C_D\le\sqrt e$, from~\cite[Corollary~6]{DHT25}. De Dios Pont, Hsu and Taylor also observed that greater freedom in choosing the heat extension in the construction of~\cite{Dio24} could provide a route to the value $\sqrt e$. Conjecture~\ref{conj:DHT} is thus the quantitative high-dimensional counterpart of Rauch's qualitative boundary-location conjecture: it asks whether the convex class reaches the universal asymptotic ceiling for the failure of that conjecture.

\subsection{Main results}
The estimates are analytic and do not require numerical evaluation of an eigenfunction.

\begin{maintheorem}[Saturation by convex bodies]\label{thm:A}
For every $q<\sqrt e$ there is an explicit finite integer $D_*(q)$ with the following property. For every integer $D\ge D_*(q)$ there exists a bounded convex domain $\Omega\subset\R^D$ with $C^\infty$ strictly convex boundary whose first positive Neumann eigenvalue is simple and whose first eigenfunction $\psi$, suitably signed, satisfies $\max_{\partial\Omega}\psi>0$ and
\[
 \cQ(\Omega,\psi)>q .
\]
Consequently $\lim_{D\to\infty}C_D=\sqrt e$, and Conjecture~\ref{conj:DHT} holds.
\end{maintheorem}

The lower bound $\liminf_D C_D>1$ established by De Dios Pont~\cite[Theorem~1.2]{Dio24} is sharpened to $\sqrt e$. Together with the upper bound of De Dios Pont, Hsu and Taylor~\cite[Corollary~6]{DHT25}, this gives the limit in their conjecture~\cite[Conjecture~10]{DHT25}. The explicit threshold $D_*(q)$ specifies a finite dimension from which every prescribed target $q<\sqrt e$ is attained; the dimension at which the construction of~\cite{Dio24} first exceeds one is not tracked there.

\begin{maincorollary}[An explicit instance]\label{cor:B}
There is an explicitly specified integer $D_\sharp$ such that for every $D\ge D_\sharp$ some bounded $C^\infty$ strictly convex domain $\Omega\subset\R^D$ has a simple first positive Neumann eigenvalue and a first eigenfunction $\psi$, suitably signed, with $\max_{\partial\Omega}\psi>0$ and
\[
 \cQ(\Omega,\psi)\ \ge\ \frac{4253029}{2638245}=1.61206749\ldots\ >\ \frac85 .
\]
\end{maincorollary}

The convex counterexample of~\cite[Theorem~1.2]{Dio24} establishes a ratio greater than one without quantifying the margin, and~\cite{DHT25} gives no explicit convex lower value above one. The rational bound in Corollary~\ref{cor:B} quantifies this separation. Every parameter of the domain is specified by the finite selections in Section~\ref{sec:assembly}, and the inequalities involving transcendental numbers have exact rational certificates in Appendix~\ref{app:certificate}.

Three intermediate results connect a weighted eigenfunction to an ordinary Neumann eigenfunction on a convex body of higher dimension. Let $K\subset\R^N$ be a convex body and $V$ a convex potential on $K$ such that the first positive eigenvalue $\lambda$ of $L_V=-\Delta+\nabla V\cdot\nabla$ with Neumann condition is simple, with eigenfunction $\phi$. Write $P^K_t$ for the \emph{ordinary} Neumann heat semigroup of $K$, generated by $\Delta$ and independent of $V$. For a horizon $T>0$, the initial and lateral faces form the \emph{parabolic boundary} $\Gamma_T$. The \emph{heat extension} of $\phi$ and its \emph{effective quotient} are
\begin{equation}\label{eq:effquot}
 \begin{gathered}
 \Gamma_T=(K\times\{0\})\cup(\partial K\times[0,T]),\\
 \cH(x,t)=e^{\lambda t}P^K_t\phi(x),\qquad
 \cQ_T(K,V)=\frac{\max_{K\times[0,T]}\cH}{\max_{\Gamma_T}\cH}.
 \end{gathered}
\end{equation}
The quotient is defined when $\max_{\Gamma_T}\cH>0$.

\begin{maintheorem}[Log-concave pairs with nearly maximal heat quotient]\label{thm:E}
For every $q<\sqrt e$ there is an explicit convex body $K\subset\R^N$ and an explicit convex potential $V\in C^{1,1}(K)$, with simple first positive eigenvalue $\lambda<1$, such that $\cQ_{1/2}(K,V)>q$. The body is a product of an interval and Euclidean balls, and $V$ is defined through nested recentred norms (Section~\ref{subsec:strategy}).
\end{maintheorem}

The weighted pairs constructed in~\cite{Dio24} have effective quotient greater than one by an unquantified margin. Theorem~\ref{thm:E} produces quotients arbitrarily close to the largest value allowed by $\lambda<1$ and $T=\frac12$. Indeed, the ordinary heat semigroup does not increase the maximum, while the initial-time face belongs to $\Gamma_T$, so $\cQ_T(K,V)\le e^{\lambda T}$. At the chosen horizon this gives $\cQ_{1/2}(K,V)<\sqrt e$, explaining the sharp value in the regime used for the transfer.

\begin{maintheorem}[Quantitative barrel transfer up to the angular threshold]\label{thm:C}
Let $\Omega\subset\R^N$ be a smooth bounded convex body and $V\le0$ a smooth convex potential with simple first positive weighted eigenvalue $\alpha<4$, spectral gap $\gamma>0$ and normalized eigenfunction $\phi$. For $p\in\mathbb N$ let $\cK_p=\{(x,w)\in\Omega\times\R^{p+1}:|w|\le\rho_p(x)\}$ with $\rho_p=\frac{\sqrt p}2(1-V/p)$. There is an explicit $p_*$, depending only on $N$, on upper bounds for $\alpha$, $1/(4-\alpha)$, $\diam\Omega$, $\|V\|_\infty$, $\|\nabla V\|_\infty$ and $1/\gamma$, and on a lower bound for the inradius, such that for every integer $p\ge p_*$ the first positive Neumann eigenvalue of $\cK_p$ is simple, and the corresponding normalized eigenfunction $u_p$, which is radial in $w$, satisfies
\[
 \sup_{x\in\Omega,\ 0\le t\le1}\Big|u_p\big(x,\rho_p(x)\sqrt{1-t}\,\be_1\big)-e^{\alpha t/8}P^\Omega_{t/8}\phi(x)\Big|\le
 \frac{\mathsf c_1}{p^{1/2}}+\frac{\mathsf c_2}{p^{1/(N+2)}}+\frac{\mathsf c_3}{p^{1/4}}+\frac{\mathsf c_4}p
\]
for explicit constants $\mathsf c_1,\dots,\mathsf c_4$, where $\be_1$ is a unit vector of $\R^{p+1}$. The points $(x,\rho_p(x)\sqrt{1-t}\,\be_1)$ with $t=0$ or $x\in\partial\Omega$ sweep, up to rotations in $w$, the whole boundary of $\cK_p$ (Theorem~\ref{thm:barrel}).
\end{maintheorem}

The threshold in Theorem~\ref{thm:C} may be chosen from Theorem~\ref{thm:barrel} with unit profile-error tolerance; its four-term estimate then remains valid for every $p\ge p_*$. De Dios Pont's transfer theorem~\cite[Theorem~2.6]{Dio24} assumes $\alpha\le2$ and gives qualitative convergence. The estimate in Theorem~\ref{thm:C} provides an explicit dimension threshold and a uniform error for every $\alpha<4$, up to the limiting threshold at which angular modes of the fibres compete with the desired first mode. This larger range is essential for the target ratio: $\alpha\le2$ restricts the reaction factor $e^{\alpha/8}$ to at most $e^{1/4}$, whereas approaching $\sqrt e=e^{4/8}$ requires $\alpha$ to approach $4$ from below.

\begin{maintheorem}[Finite-steepness convex wings]\label{thm:D}
Let $(K_0,V_0)$ be a convex product core $[-a,a]\times Y$ with convex potential $V_0\in C^{1,1}(K_0)$, simple odd first mode, and certified bounds for its first eigenvalue, spectral gap, diameter, inradius and potential. For a fixed length $L$ and an explicit admissible convex transport profile, there is a closed threshold such that for every steepness $\ell$ above it the winged pair has a simple odd first mode whose eigenvalue, spectral gap and \emph{full} profile, including caps, lateral faces and corners, are controlled with explicit errors of order $\ell^{-1/(N+2)}+\ell^{-1/2}$ (Theorem~\ref{thm:wings}).
\end{maintheorem}

The wing construction of~\cite[Proposition~2.13]{Dio24} uses a two-dimensional base and an asymptotic steepness argument. Theorem~\ref{thm:D} allows bases of arbitrary dimension and vector-valued transports, with an explicit finite steepness threshold. Its profile estimate holds at every point of the winged body, including the caps, lateral faces and corners needed to control the full boundary maximum.

The proof of Theorem~\ref{thm:A} uses Theorems~\ref{thm:E}, \ref{thm:C} and~\ref{thm:D} in the explicit forms of Theorems~\ref{thm:budget}, \ref{thm:barrel} and~\ref{thm:wings}, in which every constant is a closed expression in certified bounds; Theorems~\ref{thm:E}--\ref{thm:D} are the special cases of these forms that can be stated without the notation of the construction.

\subsection{Strategy of the proof}\label{subsec:strategy}
The heat-extension and barrel mechanism is developed in
\cite[Definition~2.7, Theorem~2.6 and Proposition~2.8]{Dio24}.
The discussion preceding the convex-domain conjecture in~\cite{DHT25}
identifies greater freedom in the weighted initial profile as a possible
route to $\sqrt e$. Nested radial lifts, finite convex wings and
quantitative transfer below the angular threshold realize this route
with a prescribed positive error margin.

The construction links three principal objects: a first weighted
eigenfunction $\phi$ of a convex pair $(K,V)$, its ordinary heat extension
$\cH(x,t)=e^{\lambda t}P_t^K\phi(x)$, and a first ordinary Neumann
eigenfunction on a higher-dimensional convex body. The potential
determines the initial profile $\phi$ and its eigenvalue $\lambda$;
the semigroup $P_t^K$ determines how that profile is averaged in space.
The extension satisfies
\[
 \partial_t\cH=\Delta\cH+\lambda\cH,\qquad
 \cH(\cdot,0)=\phi,
\]
with Neumann boundary condition, interpreted in the semigroup sense
on a nonsmooth body. Its effective quotient in~\eqref{eq:effquot}
compares the maximum on the full space-time cylinder with the maximum
on the initial and lateral faces. The weighted evolution would satisfy
$e^{\lambda t}e^{-tL_V}\phi=\phi$, so it would preserve the initial
spatial profile after compensation of its spectral decay. Ordinary
heat supplies the change of profile needed for the construction.

The amplification available at horizon $T$ follows from positivity
and preservation of constants. With $M_{\rm init}:=\max_K\phi>0$,
\[
 \max_{K\times[0,T]}\cH\le e^{\lambda T}M_{\rm init},
 \qquad
 \max_{\Gamma_T}\cH\ge M_{\rm init},
 \qquad
 \cQ_T(K,V)\le e^{\lambda T}.
\]
The second inequality uses the initial face $K\times\{0\}$.
For $T=\frac12$ and eigenvalues approaching one from below, the
available factor tends to $\sqrt e$. Approaching it requires the
interior heat average to remain close to $M_{\rm init}$ while the
exponentially weighted averages on every lateral face remain close
to or below $M_{\rm init}$.

Reflected Brownian motion gives the representation
$P_t^K\phi(x)=\E[\phi(X_t^x)]$, where $X^x$ starts at $x$, has
generator $\Delta$, and is reflected normally at $\partial K$
(Section~\ref{subsec:pairs}); $\E$ denotes expectation. Its free increments are Gaussian with
covariance $2t$ times the identity. This representation turns heat
estimates into comparisons of averages of the same profile under
different distributions. Nested radial maps make the interior average
remain close to the profile maximum, while transported boundary
profiles have averages small enough to offset the factor
$e^{\lambda t}$. Convex wings realize the prescribed transport in an
actual weighted eigenfunction. At $T=\frac12$, an eigenvalue close to
one and this separation of averages allow the effective quotient to
approach the available factor $e^{1/2}=\sqrt e$.

The barrel converts this space-time comparison into the spatial
comparison required for the hot spots ratio. After smoothing and
dilation, its first eigenfunction approximates the heat extension
uniformly under the parametrization in Theorem~\ref{thm:C}: the
radial parameter $t\in[0,1]$ represents physical heat time $t/8$,
and the initial and lateral faces correspond to the whole barrel
boundary. Uniform error control therefore transfers both maxima.
A positive certified margin absorbs the errors from the finite
dimensions, the wings, the two smoothing operations and the barrel.
The spectral estimates and ordinary heat estimates enter separately
in Figure~\ref{fig:proofmap}, and combine in the winged certificate.

\emph{Stage 1: a terminal profile and a positive margin
(Section~\ref{sec:terminal}).}
The terminal model provides a simple odd mode with eigenvalue close to
one and a face profile $g$ on $\R^n$, with $g(0)=\max g=1$ and radial
decay. The intended effective quotient at horizon $T=\frac12$ is
modelled by
\[
 \frac{e^{\lambda/2}(\G_{v_{\rm int}}g)(0)}{\max\{1,\ \sup_{0<t\le1/2}\sup_ze^{\lambda t}(\G_{v_{\rm bd}(t)}g)(z)\}},
\]
where $\G_v$ is convolution with the centred Gaussian of covariance
$vI_n$, and $v_{\rm int}$ and $v_{\rm bd}(t)$ denote the variances to be
realized in the interior and at the boundary. To approach $\sqrt e$,
the interior variance must be small on the scale of $g$, while the
boundary variance must remain at least of order $t$. Proposition~
\ref{prop:gaussquot} makes this target precise: it defines a Gaussian
numerator $A_*$ and denominator $B_*$, with interior variance $2^{-d}$.
Lemma~\ref{lem:terminalparams} selects finite terminal data for which
$A_*/B_*>q$. Choose certified bounds $A_-\le A_*$ and $B_+\ge B_*$
with $A_--qB_+>0$. This positive margin pays for all later errors.

\emph{Stage 2: the spectral construction of a finite core
(Section~\ref{sec:lifts}).}
The interior variance is reduced by nested recentred norms. For
independent $Z_i\sim N(0,v)$, the fluctuation
$(\sum_{i=1}^m Z_i^2)^{1/2}-\sqrt{mv}$ is approximately $N(0,v/2)$;
starting from the free variance $2T=1$, $d$ successive levels produce
the target variance $2^{-d}$.
Theorem~\ref{thm:onelift} proves a quantitative spectral comparison for
one lift, and Corollary~\ref{cor:core} iterates it. The output is a finite
product core $(K_0,V_C)$, a simple odd first mode close to the composed
terminal mode, and a positive spectral gap. The dimensions are selected
in the descending order $m_d,\ldots,m_1$, so every threshold depends only
on data already fixed. The Gaussian fluctuation is motivation; the
spectral conclusion comes from the finite estimates of the theorem.
Remark~\ref{rem:domination} explains why a single level is not expected
to give the required separation of variances.

\emph{Stage 3: heat laws on the same core
(Section~\ref{sec:heat}).}
The second task is to control ordinary reflected Brownian motion after
composition with those nested maps. The central law
(Proposition~\ref{prop:centrallaw}) gives the small interior variance;
the cap law and its reflected version
(Proposition~\ref{prop:caplaw}, Lemma~\ref{lem:reflcap}) retain the
larger boundary variance. Lemmas~\ref{lem:origin} and~\ref{lem:lateral}
handle the origin and the physical walls. Convex transport potentials
move the centres while Lemma~\ref{lem:transporterr} controls the
resulting profile error. Conditions~\ref{D:speed}--\ref{D:spec} list
the finite dimension requirements; the table following them identifies
the estimate enforced by each condition.

\emph{Stage 4: realize the transport and certify the whole boundary
(Sections~\ref{sec:wings}--\ref{sec:budget}).}
Theorem~\ref{thm:wings} attaches convex wings and compares their actual
first eigenfunction with the characteristic transport of the core
mode. Its conclusions hold throughout the closed body, including caps,
lateral faces and corners. Theorem~\ref{thm:budget} then combines this
profile comparison with the heat laws of Stage~3. It controls the
numerator at an interior point and the denominator on each part of
$\Gamma_{1/2}$, including the initial-time face. The output is the
finite weighted certificate: an eigenvalue below one and a heat quotient
above $q$, with all errors bounded in terms of the chosen margin.
This is the detailed form of Theorem~\ref{thm:E}.

\emph{Stage 5: prepare a smooth weighted base
(Section~\ref{sec:smoothing}).}
Theorem~\ref{thm:smoothing} combines domain comparison
(Proposition~\ref{prop:domainchange}), potential comparison
(Proposition~\ref{prop:potchange}), and heat stability
(Proposition~\ref{prop:heatstab}) with explicit geometric smoothing.
Its first application preserves the weighted certificate while making
the body strictly convex and both the boundary and potential smooth.
Dilation by $\frac12$ then multiplies the eigenvalue by four and changes
the physical heat horizon from $\frac12$ to $\frac18$
(Lemma~\ref{lem:dilation}). The heat quotient is unchanged by this
matched rescaling, and the new eigenvalue is below four.

\emph{Stage 6: remove the weight and assemble the final domain
(Sections~\ref{sec:barrels}--\ref{sec:assembly}).}
Theorem~\ref{thm:barrel} transfers the smooth weighted heat extension to
the first Neumann eigenfunction of a barrel. Its trace parameterization
covers the entire barrel boundary, which is essential for comparing
maxima. The threshold is valid for every sufficiently large integer
$p$, and the upper bound four keeps angular modes above the desired
first mode. A second application of Theorem~\ref{thm:smoothing}, now
with zero potential and without a heat comparison, smooths the barrel
in its own dimension. Theorem~\ref{thm:assembly} gives the final ratio
and the positive boundary maximum. Choosing $p=D-N-1$ supplies every
$D\ge D_*(q)$. Theorem~\ref{thm:A} follows together with the upper bound
of~\cite{DHT25}; Appendix~\ref{app:certificate} supplies the rational
enclosures for the particular parameters of Corollary~\ref{cor:B}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  box/.style={draw=black!65,rounded corners=2pt,fill=black!2,
    align=center,font=\footnotesize,inner sep=6pt,text width=5.8cm},
  wide/.style={box,text width=10.7cm},
  flow/.style={-{Latex[length=2mm]},semithick,draw=black!75},
  node distance=8mm and 8mm]
  \node[wide] (terminal) {\textbf{Terminal target: Section~\ref{sec:terminal}}\\
    Proposition~\ref{prop:gaussquot} and Lemma~\ref{lem:terminalparams}\\
    A face profile, Gaussian bounds, and a positive margin};
  \node[box,below=10mm of terminal.south west,anchor=north west,
    xshift=-10mm] (core) {\textbf{Spectral core: Section~\ref{sec:lifts}}\\
    Theorem~\ref{thm:onelift}; Corollary~\ref{cor:core}\\
    Simple odd mode, profile estimate and gap};
  \node[box,right=8mm of core] (heat) {\textbf{Heat and transport: Section~\ref{sec:heat}}\\
    Central and cap laws; physical-wall bounds\\
    Finite errors under~\ref{D:speed}--\ref{D:spec}};
  \coordinate (mid) at ($(core.south)!0.5!(heat.south)$);
  \node[wide,below=10mm of mid] (wings) {\textbf{Wings and weighted certificate:
    Sections~\ref{sec:wings}--\ref{sec:budget}}\\
    Theorems~\ref{thm:wings} and~\ref{thm:budget}\\
    Actual eigenfunction profile; heat quotient on the full parabolic boundary};
  \node[wide,below=of wings] (smooth) {\textbf{First smoothing and dilation}\\
    Theorem~\ref{thm:smoothing}; Lemma~\ref{lem:dilation}\\
    Control the heat error, then dilate exactly; weighted eigenvalue below $4$};
  \node[wide,below=of smooth] (barrel) {\textbf{Barrel: Section~\ref{sec:barrels}}\\
    Theorem~\ref{thm:barrel}\\
    An unweighted eigenfunction uniformly approximates the weighted heat extension};
  \node[wide,below=of barrel] (final) {\textbf{Final smoothing and assembly:
    Section~\ref{sec:assembly}}\\
    Theorem~\ref{thm:smoothing} with $V=0$; Theorem~\ref{thm:assembly}\\
    Smooth strictly convex domains in every sufficiently large dimension};
  \node[wide,below=of final,fill=black!6] (results) {\textbf{Theorem~\ref{thm:A}
    and Corollary~\ref{cor:B}}\\
    General target $q<\sqrt e$; explicit instance certified in
    Appendix~\ref{app:certificate}};
  \draw[flow] (terminal.south) -- ++(0,-4mm) -| (core.north);
  \draw[flow] (terminal.south) -- ++(0,-4mm) -| (heat.north);
  \draw[flow] (core.east) -- (heat.west);
  \draw[flow] (core.south) -- ++(0,-4mm) -| (wings.north);
  \draw[flow] (heat.south) -- ++(0,-4mm) -| (wings.north);
  \draw[flow] (wings) -- (smooth);
  \draw[flow] (smooth) -- (barrel);
  \draw[flow] (barrel) -- (final);
  \draw[flow] (final) -- (results);
\end{tikzpicture}
\caption{Main dependencies of the proof. The two middle inputs control
different operations: the weighted eigenpair and ordinary heat flow.
The shared estimates of Section~\ref{sec:prelim} support every stage.
Each arrow means that the output of its source box is used in its
target box; the diagram does not list every auxiliary lemma. The first smoothing
retains heat information, whereas the last needs only eigenpair and
boundary-profile stability.}
\label{fig:proofmap}
\end{figure}

For an initial reading, Theorems~\ref{thm:budget}, \ref{thm:barrel}
and~\ref{thm:assembly} show how the three main outputs fit together;
their proofs identify the local estimates needed from the preceding
sections. Section~\ref{sec:prelim} is a common reference for semigroup,
spectral, interpolation and Gaussian estimates. The parameter order
below is part of the argument: each stage fixes finite data before the
next one starts, and the assembly never invokes a simultaneous limit.

\subsection{Conventions and notation}\label{subsec:notation}
For a real function $f$ on a set $A$, $\osc_Af=\sup_Af-\inf_Af$ is its oscillation, and $\one_A$ denotes the indicator function of $A$. Constants called explicit are finite expressions built from previously fixed data by arithmetic operations, roots, exponentials, logarithms, maxima and ceilings; their decimal expansions are never needed. Throughout, the parameters are selected in the order
\begin{gather*}
 q\ \to\ \eps,a,n,d\ \to\ \zeta\ \to\ \delta\ \to\ m_d,m_{d-1},\dots,m_1\ \to\ L\ \to\ \ell\\
 \to\ \text{first smoothing}\ \to\ p\ \to\ \text{final smoothing},
\end{gather*}
where $q$ is the target ratio, $\eps,a,n,d$ are the terminal data, $\zeta$ is the unit of the error budget, $\delta$ is the regularization of the norms, $m_l$ are the lift dimensions, $L$ and $\ell$ are the wing length and steepness, and $p$ is the barrel dimension. The lift dimensions $m_l$, the wing length $L$, the steepness $\ell$ and the barrel dimension $p$ are subject only to lower thresholds, so each guarantee persists for every larger value chosen at its own step, once the previous parameters are frozen and the later ones are selected afterwards; the tolerances and the smoothing scales are subject to upper bounds.

Section~\ref{sec:prelim} collects analytic and probabilistic tools. Sections~\ref{sec:terminal}--\ref{sec:barrels} follow the six stages, and Section~\ref{sec:assembly} proves Theorem~\ref{thm:A} and Corollary~\ref{cor:B}. Appendix~\ref{app:certificate} contains the exact arithmetic for Corollary~\ref{cor:B}.

The symbols in the following list have the meanings indicated. The cited locations contain their precise definitions and the conventions used in the technical estimates. Other letters ($c$, $f$, $h$, $r$, $s$, $t$, $u$, $z$, \dots), all sans-serif letters other than $\G$, $\BM$, $\rk$ and $\Fl$ (for instance $\mathsf a$, $\mathsf h$, $\mathsf s$), and constants carrying a subscript that names their role denote auxiliary quantities whose scope is the section, statement or proof in which they are introduced. Three further conventions are used. First, in the statements of Theorems~\ref{thm:onelift}, \ref{thm:wings}, \ref{thm:smoothing} and~\ref{thm:barrel} the letters $M$, $P$, $R$, $r$, $r_0$, $T$, $\gamma$, $\Lambda$ and the dimension $N$ are the data of the pair to which the theorem is applied; the values substituted for them are listed explicitly at each application (Corollary~\ref{cor:core}, Section~\ref{subsec:selections} and Section~\ref{subsec:chain}). Second, the fraktur letter $\mar$ without subscript is the global margin of~\eqref{eq:margin}, while $\mar_k$, $\mar_R$ and $\mar_4$ are local margins defined where they are used. Third, $e$ without subscript always denotes Euler's number, whereas tolerances and error terms always carry a subscript ($e_\lambda$, $e_\phi$, $e_v$, $e_W$, $e_S$, $e_Q$, $e_{\rm eig}$, \dots). The standard symbols $L^2(\mu)$, $H^1(\mu)$ for function spaces and $N(m,\Sigma)$ for normal laws are always written with their arguments and are unrelated to the wing length $L$ and to the dimension $N$; the indices $i,j,k,l$ are free, and $k(\cdot)$ with an argument is the curvature function of the terminal potential.

\begin{longtable}{@{}p{0.29\textwidth}p{0.67\textwidth}@{}}
$\cQ(\Omega,\psi)$, $C_D$, $S_D$ & hot spots ratio and its suprema, \eqref{eq:ratio}, \eqref{eq:CD}\\
$(K,V)$, $\cZ$, $\mu$, $\cE$, $L_V$ & admissible pair, its normalizing mass, probability, energy form and operator, Definition~\ref{def:pair}\\
$P^K_t$, $\BM$, $\rk$ & ordinary Neumann heat semigroup (generator $\Delta$), Brownian motion, boundary regulator, Section~\ref{subsec:pairs}\\
$\cH$, $\cQ_T$, $\Gamma_T$ & heat extension, effective quotient, parabolic boundary, \eqref{eq:effquot}\\
$\cI$, $c_{\rm sb}$ & interpolation function and small-ball constant, Lemma~\ref{lem:interp}\\
$\G_v$, $\sv_h(v)$ & Gaussian convolution and variance map, Section~\ref{subsec:gauss}\\
$\cD$ (with subscripts) & upper bounds for diameters\\
$\eps,k_0,a,n,\kappa,d$ & terminal data, Sections~\ref{subsec:terminalpot} and~\ref{subsec:gaussquot}\\
$\sat$, $k(r)$, $w_T(r)$, $F$, $V_T$, $S_a$, $C_F$ & terminal potential and strip, \eqref{eq:terminalpot}, Proposition~\ref{prop:terminalconvex}\\
$\Lambda_\eps$, $\lambda_T$, $\Phi$, $M_T$, $\Phat$, $g$ & terminal eigenvalue bound, eigenvalue, mode, its maximum, $\Phat=\Phi/M_T$, and face trace, \eqref{eq:Lambdaeps}, Propositions~\ref{prop:terminalspec} and~\ref{prop:terminalmono}\\
$\gG$, $C_a$ & gradient and tail constants of $g$, \eqref{eq:Geps}, \eqref{eq:gtail}\\
$\hs$, $\Rs$, $v_l(t)$, $A_*$, $B_*$ & $\hs=\sqrt{d+1}$, $\Rs=\sqrt{d+2}$, variance recursion, Gaussian numerator and denominator, \eqref{eq:vrec}, \eqref{eq:AB}\\
$A_-$, $B_+$, $\mar$, $e_Q$, $\zeta$ & certified bounds, margin and budget units, \eqref{eq:margin}\\
$\Lambda_0,\Lambda_C,\gamma_C,v_*,e_v$ & spectral constants of the core, \eqref{eq:LambdaC}\\
$\delta$, $\jb{\cdot}$ & regularization and $\jb{v}=\sqrt{|v|^2+\delta^2}$, \eqref{eq:delta}\\
$\alpha_l,\sg_l,m_l,J_l$, $\cT_l$, $S_{\ge l}$, $S$, $\cC_l$ & levels, level maps, nested maps and properness constants, Section~\ref{subsec:recursion}\\
$K_0$, $Y$, $V_C$, $N$, $\lambda_C$, $\phi_C$, $R_Y$ & physical core, its dimension, first eigenpair and transverse radius, \eqref{eq:core}, Corollary~\ref{cor:core}\\
$\sigma_l$, $c_l(\vartheta)$, $S^\delta_\vartheta$, $S^0_\vartheta$, $\Ups_{l,\vartheta}$, $\Fl_\vartheta$ & speeds, moving centres, soft and hard trees, transport potentials and flow, Section~\ref{sec:heat}\\
$T$, $\tau_0$ & horizon, equal to $\frac12$ in Sections~\ref{sec:heat}--\ref{sec:budget} and in the first smoothing, and short-time threshold $\tau_0=\zeta/2$, Section~\ref{subsec:dimcond}\\
$\theta$, $\chi$, $\Xi$, $H_L$, $a_L$, $g_L$, $\Fl_{L,\xi}$, $\mx$ & wing profile, its fields and characteristics, regularized maximum, Section~\ref{sec:wings}\\
$L$, $\ell$, $K_L$, $V_W$, $\lambda_W$, $\phi_W$, $e_W$, $\cR$ & wing length and steepness, winged pair, reference profile, Section~\ref{sec:budget}\\
$K^-$, $V^-$, $\Pi$ & smoothed pair and metric projection, Section~\ref{sec:smoothing}\\
$p$, $\cK_p$, $\rho_p$, $u_p$ & barrel dimension, barrel, fibre radius and first mode, Section~\ref{sec:barrels}
\end{longtable}

The introduction has fixed the quantity to be bounded, the competing results, the order of choices that makes every threshold finite, and the notation. The next section prepares the tools shared by all stages.
\section{Preliminaries}\label{sec:prelim}

Spectral theory of convex weighted pairs and reflected diffusions provide bounds for semigroups that do not depend on the size of the drift. Together with interpolation from $L^2$ to uniform estimates, curvature bounds for spectral gaps, reflected Brownian estimates and normal approximations for Gaussian norms, they give the explicit constants needed for the finite construction. The estimates on nonsmooth convex sets are accompanied by their proofs.

\subsection{Weighted pairs, spectra and reflected diffusions}\label{subsec:pairs}
The objects of the construction are convex sets carrying log-concave probability measures. The following definition fixes the conventions for their Neumann spectra.

\begin{definition}\label{def:pair}
An \emph{admissible pair} $(K,V)$ consists of a closed convex set $K\subset\R^N$ with nonempty interior and a convex function $V\in C^{1,1}(K)$, that is, $V$ is $C^1$ with Lipschitz gradient on $K$, such that one of the following holds:
\begin{enumerate}[label=(\alph*)]
\item $K$ is bounded;
\item $K=[-a,a]\times\R^{N-1}$ with $a>0$, with coordinates $(x,y)\in K$.
There are constants $c>0$ and $C^\flat\in[0,\infty)$ such that the remainder
\[
 V^\flat(x,y):=V(x,y)-\tfrac c2|y|^2
\]
satisfies $|\nabla_yV^\flat(x,y)|\le C^\flat$ on $K$.
Thus $V(x,y)=\tfrac c2|y|^2+V^\flat(x,y)$.
No separate convexity is imposed on $V^\flat$.
\end{enumerate}
Its \emph{normalizing mass} is $\cZ=\int_Ke^{-V}\dd x$. It is positive because $K$ has interior points, and it is finite: in case~(a) because $V$ is continuous on the compact set $K$, and in case~(b) because $|\nabla_yV^\flat|\le C^\flat$ gives $V(x,y)\ge\min_{|x'|\le a}V(x',0)+\frac c2|y|^2-C^\flat|y|$. Its probability is $\mu=\cZ^{-1}e^{-V}\dd x$ on $K$. The space $L^2(\mu)$ consists of square-integrable functions, identified up to equality $\mu$-almost everywhere, with norm $\|f\|_{L^2(\mu)}^2=\int_K|f|^2\dd\mu$.
The weighted Sobolev space $H^1(\mu)$ consists of functions $f\in L^2(\mu)$ whose weak first derivatives on $\operatorname{int}K$ belong to $L^2(\mu)$, with norm
\[
 \|f\|_{H^1(\mu)}^2=\int_K\big(|f|^2+|\nabla f|^2\big)\dd\mu.
\]
For integers $j\ge1$, $H^j(\mu)=W^{j,2}(\mu)$ is defined by requiring all weak derivatives of order at most $j$ to belong to $L^2(\mu)$; the unweighted notation $H^j(K)$ uses Lebesgue measure. The subscript $\mathrm{loc}$ denotes membership on compact subsets, and regularity up to a boundary portion is stated explicitly when used.
The energy form of the pair is $\cE(f)=\int_K|\nabla f|^2\dd\mu$ on $H^1(\mu)$, and $L_V=-\Delta+\nabla V\cdot\nabla$ is the associated nonnegative self-adjoint operator on $L^2(\mu)$ (Neumann condition in the weak sense). A \emph{mode} is an eigenfunction of $L_V$ with positive eigenvalue, and a \emph{normalized mode} is a mode $\phi$ with $\int\phi^2\dd\mu=1$; modes have $\mu$-mean zero.
\end{definition}

In case~(a) the embedding $H^1(\mu)\subset L^2(\mu)$ is compact. In case~(b) it is compact as well: for $f$ bounded with bounded support, the divergence theorem applied to the field $y\,f^2e^{-V}$ on $K$ (which is tangent to the faces $x=\pm a$) gives $\int[(N-1)f^2+2fy\cdot\nabla_yf-f^2y\cdot\nabla_yV]\dd\mu=0$, and Young's inequality together with $y\cdot\nabla_yV\ge c|y|^2-C^\flat|y|$ gives
\begin{equation}\label{eq:moment}
 \frac c2\int|y|^2f^2\dd\mu\le\Big(N+\frac{(C^\flat)^2}{c}\Big)\int f^2\dd\mu+\frac4c\int|\nabla_yf|^2\dd\mu ,
\end{equation}
which extends to $H^1(\mu)$ by density; local Rellich compactness finishes the argument. The same inequality holds on the truncated sets $[-a,a]\times B_R$, because the boundary term on $|y|=R$ is $R\int f^2e^{-V}\dd\mathrm{vol}_{N-1}\ge0$ and has the favourable sign. Hence the spectrum is discrete: $0=\lambda_0<\lambda_1\le\lambda_2\le\cdots$, counted with multiplicity, and min--max, with $E$ ranging over subspaces of $H^1(\mu)$, reads
\begin{equation}\label{eq:minmax}
 \lambda_k=\min_{\dim E=k+1}\ \max_{f\in E\setminus\{0\}}\frac{\cE(f)}{\int f^2\dd\mu}.
\end{equation}
Trial functions need not satisfy any boundary condition. If $K$ and $V$ are invariant under the reflection $x_1\mapsto-x_1$, the spaces of odd and even functions reduce $L_V$, and $\lambda^{\rm odd}_1\le\lambda_2^{\rm odd}\le\cdots$ denote the eigenvalues of the odd part, counted with multiplicity and starting at index one. Thus $\lambda_2^{\rm odd}$ is the second eigenvalue in the odd subspace, and need not equal the second positive eigenvalue $\lambda_2$ of the full operator. The \emph{gap} of a simple first positive eigenvalue is $\lambda_2-\lambda_1$.

The generator $-L_V=\Delta-\nabla V\cdot\nabla$ admits a probabilistic representation: Brownian noise with coefficient $\sqrt2$ supplies the diffusion term $\Delta$, the field $-\nabla V$ supplies the drift, and normal reflection imposes the Neumann boundary condition. The resulting process is a reflected diffusion; when $V=0$ it is ordinary reflected Brownian motion. This representation expresses heat evolution as an expectation of the initial profile. Couplings of these paths give estimates uniform over starting points, including points on the boundary, while exit times control the transport through wings and barrel fibres.

For a pointwise bounded function $f$ on $K$, $\|f\|_\infty=\sup_{x\in K}|f(x)|$; for an $L^\infty(\mu)$ equivalence class the norm is the essential supremum. For a continuous representative these values agree, since $\mu$ has full support. For a continuous function $f$ on a compact set $J$, $\|f\|_{C(J)}=\max_J|f|$.

\emph{Reflected diffusions.} The stochastic processes below are adapted to a filtration satisfying the usual completeness and right-continuity assumptions; $\Prob$ and $\E$ denote probability and expectation. Let $\BM$ be standard Brownian motion in $\R^N$, with independent coordinates of variance $t$ at time $t$. A reflected path $X$ with values in $K$ is accompanied by a boundary regulator $\rk$, a continuous path of locally bounded variation with $\rk_0=0$. Its total variation $|\rk|$ increases only when $X$ lies on the boundary, and $\dd\rk_t=\nu_t\dd|\rk|_t$, where $\nu_t$ is an outward unit normal at $X_t$: $\langle\nu_t,y-X_t\rangle\le0$ for every $y\in K$, for $\dd|\rk|$-almost every $t$.
For a Lipschitz field $b$ and a starting point $x\in K$, the reflected equation is
\begin{equation}\label{eq:skorokhod}
 X_t=x+\sqrt2\,\BM_t+\int_0^tb(X_s)\dd s-\rk_t,\qquad X_t\in K.
\end{equation}
Reflected equations on convex sets were developed in~\cite{Tan79,LS84}.
The existence assertion needed here, including adapted drifts, follows from the deterministic Skorokhod problem as follows. The reflection term satisfies
\begin{equation}\label{eq:normalcone}
 \langle X_t-y,\dd\rk_t\rangle\ge0\qquad\text{for every }y\in K.
\end{equation}

\emph{Existence for adapted drifts.}
The deterministic Skorokhod map sends a continuous driving path starting in $K$ to its reflected path and regulator; it is causal and continuous for uniform convergence on compact time intervals by~\cite[Corollaries~3 and~4, pp.~174--175]{Slo93}. Its geometric hypotheses hold for the sets in Definition~\ref{def:pair}. Convexity supplies an exterior ball of any fixed radius in every outward normal direction. For the common inward-direction condition, if $K$ is bounded, choose $B_r(o)\subset K$ and put $\mathsf D=\diam K$. For $x,y\in\partial K$, $|x-y|<r/2$, and any inward unit normal $n_y$ at $y$,
\[
 \left\langle\frac{o-x}{|o-x|},n_y\right\rangle
 \ge\frac{r-|x-y|}{\mathsf D}\ge\frac r{2\mathsf D}.
\]
For the strip $[-a,a]\times\R^{N-1}$, a ball of radius $a$ about a boundary point meets only one face, and its inward normal is constant. These are respectively conditions (A) and (B) of that reference. Causality and measurability also follow from its successive-projection construction.

More generally, let $b=b(t,\omega,x)$ be progressively measurable and uniformly Lipschitz in $x$, with constant $\mathsf L_b$. Fix $x_*\in K$ and assume
$\int_0^T|b(t,\omega,x_*)|\dd t<\infty$ almost surely for each finite $T$.
Start with $X^{(0)}_t=x$, and obtain $X^{(j+1)}$ by applying the deterministic map to
\[
 x+\sqrt2\,\BM_t+\int_0^t b(s,\omega,X^{(j)}_s)\dd s.
\]
Every input is continuous and adapted. Put
$d_j(t):=\sup_{s\le t}|X^{(j+1)}_s-X^{(j)}_s|$ for $j\ge0$.
The Brownian terms cancel between two successive iterates. Inequality~\eqref{eq:normalcone}, applied to their two regulators, gives, for $j\ge1$,
\[
 d_j(t)\le\mathsf L_b\int_0^t d_{j-1}(s)\dd s,
 \qquad
 d_j(T)\le d_0(T)\frac{(\mathsf L_bT)^j}{j!}.
\]
The first inequality follows by regularizing the norm with $\epsilon_{\rm n}>0$, differentiating
$(|X^{(j+1)}-X^{(j)}|^2+\epsilon_{\rm n}^2)^{1/2}$, and letting $\epsilon_{\rm n}\downarrow0$.
The iterates therefore converge uniformly on $[0,T]$ almost surely.
Their driving paths converge uniformly as well, so continuity of the deterministic map identifies the limit and its regulator as a solution.
The same normal-cone estimate and Gronwall's inequality give pathwise uniqueness.
This construction is valid for every starting point of $K$, including corners, and for every finite $T$; in particular the solution does not explode.
For the deterministic drift $b=-\nabla V$, restarting this causal construction at a stopping time and using the Brownian strong Markov property gives the strong Markov property of the reflected diffusion.

The $j\times j$ identity matrix is $I_j$, written $I$ when its dimension is clear.

\emph{Identification with the Neumann form.}
Write $\mathsf Q_t f(x)=\E f(X_t^x)$ for the transition operators of this diffusion.
For bounded $K$, apply~\cite[Theorems~4.3 and~5.1, pp.~303 and~308]{Che93} to the open set $\operatorname{int}K$, with diffusion matrix $2I$ and density
$\varrho=e^{-V}/\cZ$. A bounded convex body is Lipschitz; hence the regularity and boundary-exhaustion hypotheses in that reference hold. The density is positive, bounded above and below, and belongs to $H^1$; its logarithmic derivative is $-\nabla V$.
The form in that reference is therefore exactly $\cE$.
Its decomposition has Brownian coefficient $\sqrt2$ and drift $-\nabla V$.
Its boundary term is inward normal reflection: absorbing the positive factor $2\varrho(X_s)$ into the increasing boundary process gives the regulator in~\eqref{eq:skorokhod}.
The decomposition holds for $\mu$-almost every starting point.
The causal construction and pathwise uniqueness identify its law with the solution above.
Consequently $\mathsf Q_t=e^{-tL_V}$ in $L^2(\mu)$ for bounded pairs.
The general form-theoretic setting is described in~\cite{FOT11}; the unweighted Lipschitz-domain case is treated in~\cite{BH91}.

For the unbounded strip, this identification follows by localization and a variational argument.
Put $K_R=[-a,a]\times\overline B_R$ and
$\mu_R=\mu|_{K_R}/\mu(K_R)$, and write $\mathsf Q_t^R$ for the reflected diffusion on $K_R$.
Drive it and the strip diffusion by the same Brownian motion.
They agree until the first time the transverse coordinate reaches radius $R$, by pathwise uniqueness before this artificial boundary is met.
The continuous strip path is bounded on every finite time interval, so for bounded Borel $f$,
\[
 \mathsf Q_t^R(f|_{K_R})(x)\longrightarrow\mathsf Q_t f(x)
 \qquad(R\longrightarrow\infty)
\]
for each fixed $x\in K$ and $t\ge0$.
Symmetry and invariance with respect to $\mu_R$ pass to the limit by dominated convergence, giving symmetry and invariance of $\mathsf Q_t$ with respect to $\mu$.
Jensen's inequality gives $\|\mathsf Q_tf\|_2^2\le\int\mathsf Q_t(f^2)\dd\mu=\|f\|_2^2$.
Path continuity, first for bounded continuous functions and then by $L^2(\mu)$ density and this contraction, gives strong continuity on $L^2(\mu)$.

To identify its form, fix bounded $f$ and set
\[
 \mathsf u_R=\int_0^\infty e^{-t}\mathsf Q_t^R(f|_{K_R})\dd t,
 \qquad
 \mathsf u=\int_0^\infty e^{-t}\mathsf Q_t f\dd t.
\]
The bounded-domain identification gives, after cancelling the normalizing factor of $\mu_R$,
\[
 \int_{K_R}(\mathsf u_R v+\nabla\mathsf u_R\cdot\nabla v)\dd\mu
   =\int_{K_R}fv\dd\mu\qquad(v\in H^1(\mu_R)).
\]
Testing with $\mathsf u_R$ gives
$\int_{K_R}(\mathsf u_R^2+|\nabla\mathsf u_R|^2)\dd\mu\le\|f\|_{L^2(\mu)}^2$.
Also $|\mathsf u_R|\le\|f\|_\infty$ and $\mathsf u_R\to\mathsf u$ pointwise.
Local weak compactness in $H^1$, followed by exhaustion, yields $\mathsf u\in H^1(\mu)$ and
\[
 \int_K(\mathsf u v+\nabla\mathsf u\cdot\nabla v)\dd\mu
   =\int_Kfv\dd\mu .
\]
Initially this holds for $H^1$ tests supported in a bounded transverse region.
Multiplying an arbitrary test by cutoffs that equal one on $|y|\le R$, vanish on $|y|\ge2R$ and have gradient at most $2/R$ extends the identity to all $v\in H^1(\mu)$.
Thus $\mathsf u=(I+L_V)^{-1}f$.
Bounded functions are dense in $L^2(\mu)$, so the two resolvents, and hence the two strongly continuous semigroups, coincide.

It remains to specify their values at individual starting points.
For bounded continuous $f$, synchronous coupling gives
$|X_t^x-X_t^z|\le|x-z|$, hence $\mathsf Q_t f$ is continuous.
For bounded Borel $f$ and $t>0$, the coupling proof of Lemma~\ref{lem:semigroup} gives the Lipschitz estimate~\eqref{eq:revpoinc} directly for $\mathsf Q_t f$; that proof uses only~\eqref{eq:skorokhod} and~\eqref{eq:normalcone}.
Since $\mu$ has full support, these are the unique continuous representatives of the $L^2$ semigroup classes. With this convention,
\begin{equation}\label{eq:processsemigroup}
 e^{-tL_V}f(x)=\E f(X^x_t)
 \qquad(t>0,\ x\in K,\ f\text{ bounded Borel}).
\end{equation}
For log-concave reference measures, the form semigroup and its continuous Markov family on the support are also constructed in~\cite[Theorem~1.2(a), (b), (d)]{ASZ09}.
Continuity of the paths from time zero at every starting point here comes from the pathwise construction above.

In particular, if $\psi$ is a bounded continuous eigenfunction with eigenvalue $\lambda$, then $\E\psi(X_t^x)=e^{-\lambda t}\psi(x)$ for every $x\in K$: both sides are continuous and agree almost everywhere.
The Markov property implies that $e^{\lambda t}\psi(X_t)$ is a martingale for every starting point.
This argument requires no differentiability of $\psi$ at an edge or corner; it is the form used in Sections~\ref{sec:wings} and~\ref{sec:barrels}.

For a bounded convex set $K$, the ordinary Neumann heat semigroup is
$P^K_t=e^{t\Delta}$, the case $V=0$ of~\eqref{eq:processsemigroup}.
On the strip $K=[-a,a]\times\R^{N-1}$, it is the product of reflected
heat on $[-a,a]$ and free heat in the transverse variables:
\[
 P^K_t f(x,y)=\frac1{(4\pi t)^{(N-1)/2}}
 \int_{\R^{N-1}}
 P_t^{[-a,a]}\big(f(\,\cdot,z)\big)(x)
 e^{-|y-z|^2/(4t)}\dd z\qquad(t>0).
\]
Set $P^K_0f=f$. In both cases this is the semigroup of reflected Brownian
motion $\dd X=\sqrt2\dd\BM-\dd\rk$. In the strip, the independent
longitudinal and transverse processes have generators $\partial_x^2$
and $\Delta_y$, respectively. Thus the generator is $\Delta$ and the
free covariance at time $t$ is $2tI$. It does not depend on any potential: a potential enters the heat extension~\eqref{eq:effquot} only through the initial datum $\phi$ and the exponent $\lambda$. On a product $K_1\times K_2$ the reflected Brownian motion is the pair of independent reflected Brownian motions of the factors, so $P^{K_1\times K_2}_t=P^{K_1}_t\otimes P^{K_2}_t$.

\emph{Stochastic calculus conventions.} In these preliminary estimates $T>0$ denotes a generic finite time horizon. It\^o's formula for continuous semimartingales is~\cite[Chapter~IV, Theorem~3.3]{RY99}. In the normalization~\eqref{eq:skorokhod}, for a function $f(t,x)$ with one continuous time derivative and two continuous space derivatives on a neighbourhood of $[0,T]\times K$, it reads
\[
 \dd f(t,X_t)=\sqrt2\langle\nabla f(t,X_t),\dd\BM_t\rangle
 +\big(\partial_tf+\Delta f+b\cdot\nabla f\big)(t,X_t)\dd t
 -\langle\nabla f(t,X_t),\dd\rk_t\rangle .
\]
The term $\Delta f\,\dd t$ is the quadratic-variation correction; the finite-variation regulator contributes only the last term. Thus this formula applies at corners whenever $f$ is smooth in the ambient variables. For a continuous local martingale $\cN$ with $\cN_0=0$, $\langle\cN\rangle$ denotes its quadratic variation: the continuous increasing process starting at zero for which $\cN^2-\langle\cN\rangle$ is a local martingale. For a square-integrable martingale $\cN$, It\^o's isometry and Doob's inequality give
\[
 \E\cN_T^2=\E\langle\cN\rangle_T,\qquad
 \E\sup_{0\le s\le T}|\cN_s|^2\le4\E\cN_T^2
 \quad\text{\cite[Chapter~II, Theorem~1.7]{RY99}}.
\]
Throughout, $t\wedge\tau=\min\{t,\tau\}$, and optional stopping is applied first at bounded stopping times~\cite[Chapter~II, Theorem~3.2]{RY99}; the passages to unbounded times in Sections~\ref{sec:wings} and~\ref{sec:barrels} are justified there by exponential moment bounds.

\begin{lemma}[Dilation]\label{lem:dilation}
Let $(K,V)$ be admissible with simple first positive eigenvalue $\lambda$ and normalized mode $\phi$, and let $c>0$. The pair $(cK,V(\cdot/c))$ has simple first positive eigenvalue $\lambda/c^2$ with normalized mode $\phi(\cdot/c)$ and gap multiplied by $c^{-2}$, and
\[
 e^{(\lambda/c^2)t}P^{cK}_t\big(\phi(\cdot/c)\big)(cx)=e^{\lambda t/c^2}P^K_{t/c^2}\phi(x)\qquad(x\in K,\ t\ge0).
\]
\end{lemma}

\begin{proof}
The change of variables $x\mapsto cx$ maps the form of $(K,V)$ to $c^{2}$ times the form of the dilated pair and preserves the probabilities, so all eigenvalues are divided by $c^2$. Brownian scaling gives $P^{cK}_t(f(\cdot/c))(cx)=P^K_{t/c^2}f(x)$.
\end{proof}

The dilation lemma is used once, in Section~\ref{sec:assembly}, to convert the horizon $T=\frac12$ of the weighted certificate into the unit time interval of the barrel theorem. The representation~\eqref{eq:processsemigroup} is the form in which the semigroups enter all later probabilistic arguments.

\subsection{Drift-free semigroup bounds}\label{subsec:semigroup}
Sup norms and Lipschitz constants of normalized modes on convex pairs admit bounds in terms of the diameter and the eigenvalue alone, independently of the size of $\nabla V$. Such bounds remain useful for steep wings and strongly confining potentials. The gradient contraction and reverse Poincar\'e bounds are consequences of the Bakry--\'Emery curvature method~\cite{BE85}; the third estimate is Wang's dimension-free Harnack inequality~\cite{Wan97}. For reflecting diffusions on convex sets, see also~\cite{Wan05}. The coupling proof gives the required versions directly on convex sets, without a smoothness assumption on $\partial K$.

For a scalar-valued function $f$ on $K$, its Lipschitz constant is
\[
 \Lip(f)=\sup_{\substack{x,z\in K\\x\ne z}}\frac{|f(x)-f(z)|}{|x-z|}.
\]
For vector-valued maps, the numerator uses the Euclidean norm. When this notation is applied to a semigroup image of a bounded Borel function, the image is evaluated in its continuous representative, as specified in~\eqref{eq:processsemigroup}.

\begin{lemma}[Semigroup inequalities]\label{lem:semigroup}
Let $(K,V)$ be admissible and let $\rho\ge0$ satisfy $\langle\nabla V(x)-\nabla V(y),x-y\rangle\ge\rho|x-y|^2$ for $x,y\in K$. Then, for $t>0$ and $x,z\in K$,
\begin{align}
 \Lip(e^{-tL_V}f)&\le e^{-\rho t}\Lip(f)&&\text{for bounded Lipschitz }f,\label{eq:gradcontr}\\
 \Lip(e^{-tL_V}f)^2&\le\frac{\rho}{e^{2\rho t}-1}\,\|f\|_\infty^2&&\text{for bounded Borel }f,\label{eq:revpoinc}\\
 \big(e^{-tL_V}|f|\big)^2(x)&\le e^{-tL_V}(f^2)(z)\,e^{|x-z|^2/(2t)}&&\text{for bounded Borel }f,\label{eq:harnack}
\end{align}
where $\rho/(e^{2\rho t}-1)$ is read as $1/(2t)$ when $\rho=0$.
\end{lemma}

\begin{proof}
Throughout the proof $e^{-tL_V}f(x)$ is read as $\E f(X^x_t)$, in accordance with~\eqref{eq:processsemigroup}; the arguments concern the solutions of~\eqref{eq:skorokhod} only, which is what makes them available in Section~\ref{subsec:pairs} for the continuity of $x\mapsto\E f(X^x_t)$.

\emph{Step 1: synchronous coupling.} Drive $X^x$ and $X^z$ in~\eqref{eq:skorokhod} by the same Brownian motion. The martingale parts cancel, and by the hypothesis on $\nabla V$ and~\eqref{eq:normalcone},
\[
 \dd|X^x_t-X^z_t|^2=-2\langle X^x_t-X^z_t,\nabla V(X^x_t)-\nabla V(X^z_t)\rangle\dd t-2\langle X^x_t-X^z_t,\dd\rk^x_t-\dd\rk^z_t\rangle\le-2\rho|X^x_t-X^z_t|^2\dd t .
\]
Hence $|X^x_t-X^z_t|\le e^{-\rho t}|x-z|$ pathwise, and~\eqref{eq:gradcontr} follows from~\eqref{eq:processsemigroup}.

\emph{Step 2: coupling by change of measure.} Fix $t>0$, $x\ne z$ in $K$ and a bounded measurable $\mathsf q:[0,t]\to[0,\infty)$ with
\begin{equation}\label{eq:etacond}
 \int_0^te^{\rho s}\mathsf q(s)\dd s=|x-z| .
\end{equation}
Let $X=X^x$, and let $\widetilde X$ solve the reflected equation in $K$ from $z$, driven by the same $\BM$, with the additional drift $\mathsf q(s)\mathsf e_s$, $\mathsf e_s=(X_s-\widetilde X_s)/|X_s-\widetilde X_s|$, up to the coupling time $\tau_c=\inf\{s:X_s=\widetilde X_s\}$; for each $k$, the field $b_k(s,y)=-\nabla V(y)+\mathsf q(s)\,(X_s-y)/\max\{|X_s-y|,1/k\}$ is progressively measurable, bounded at every fixed $y$, and Lipschitz in $y$ with constant $\Lip(\nabla V)+k\|\mathsf q\|_\infty$, because $y\mapsto(X_s-y)/\max\{|X_s-y|,1/k\}$ is the projection of $k(X_s-y)$ onto the unit ball. It coincides with the drift of $\widetilde X$ as long as $|X_s-\widetilde X_s|\ge1/k$, so the reflected equation with drift $b_k$ gives $\widetilde X$ up to the first time $|X-\widetilde X|\le1/k$, for every $k$, hence up to $\tau_c$. Put $\widetilde X=X$ after $\tau_c$. As in Step~1, for $s<\tau_c$,
\[
 \dd|X_s-\widetilde X_s|\le-\rho|X_s-\widetilde X_s|\dd s-\mathsf q(s)\dd s,\qquad\text{so}\qquad e^{\rho s}|X_s-\widetilde X_s|\le|x-z|-\int_0^se^{\rho r}\mathsf q(r)\dd r ,
\]
and~\eqref{eq:etacond} gives $\tau_c\le t$, that is, $X_t=\widetilde X_t$. Set $\mathsf e_s=0$ for $s\ge\tau_c$ and let
\[
 \cN_s=\int_0^{s\wedge\tau_c}\frac{\mathsf q(r)}{\sqrt2}\langle\mathsf e_r,\dd\BM_r\rangle,
 \qquad
 I_{\mathsf q}:=\frac12\int_0^t\mathsf q(r)^2\dd r.
\]
The integrand is progressively measurable and bounded, so $\cN$ is a square-integrable martingale on $[0,t]$, with $\langle\cN\rangle_t\le I_{\mathsf q}<\infty$ deterministically. In particular,
\[
 \E\exp\big(\tfrac12\langle\cN\rangle_t\big)\le e^{I_{\mathsf q}/2},
 \qquad
 \E\exp\big(\tfrac12\langle2\cN\rangle_t\big)\le e^{2I_{\mathsf q}}.
\]
Novikov's criterion~\cite[Chapter~VIII, Proposition~1.15 and Corollary~1.16]{RY99} therefore shows that both $\exp(-\cN_s-\frac12\langle\cN\rangle_s)$ and $\exp(-2\cN_s-2\langle\cN\rangle_s)$ are martingales of mean one on $[0,t]$. Thus $\mathsf R:=\exp(-\cN_t-\frac12\langle\cN\rangle_t)$ defines the probability $\mathsf R\cdot\Prob$ on the events up to time $t$. Girsanov's theorem~\cite[Chapter~VIII, Theorem~1.12]{RY99} makes $\BM_s+\int_0^{s\wedge\tau_c}\frac{\mathsf q(r)}{\sqrt2}\mathsf e_r\dd r$ a Brownian motion on $[0,t]$ under this probability. Substituting it into the equation for $\widetilde X$ cancels the added drift $\mathsf q\mathsf e$, leaving the reflected diffusion of the pair from $z$. Uniqueness in law then identifies $\E f(X^z_t)$ with the expectation of $f(\widetilde X_t)$ under $\mathsf R\cdot\Prob$. With~\eqref{eq:processsemigroup},
\begin{equation}\label{eq:girsanov}
 e^{-tL_V}f(z)=\E\big[\mathsf R\,f(\widetilde X_t)\big]=\E\big[\mathsf R\,f(X_t)\big],\qquad \E\mathsf R=1,\qquad\E\mathsf R^2=\E\big[e^{-2\cN_t-2\langle\cN\rangle_t}e^{\langle\cN\rangle_t}\big]\le e^{I_{\mathsf q}},
\end{equation}
where the second-moment bound uses the mean-one martingale with the doubled integrand and the deterministic bound $\langle\cN\rangle_t\le I_{\mathsf q}$.

\emph{Step 3: the Harnack inequality.} Take $\rho=0$, which is admissible because $V$ is convex, and $\mathsf q\equiv|x-z|/t$, so $I_{\mathsf q}=|x-z|^2/(2t)$. For $f\ge0$, Cauchy--Schwarz in~\eqref{eq:girsanov} gives $(e^{-tL_V}f(z))^2\le\E\mathsf R^2\,\E f(X_t)^2\le e^{|x-z|^2/(2t)}e^{-tL_V}(f^2)(x)$. Exchanging the roles of $x$ and $z$ and replacing $f$ by $|f|$ gives~\eqref{eq:harnack}.

\emph{Step 4: the Lipschitz bound.} Take $\mathsf q(s)=2\rho e^{\rho s}|x-z|/(e^{2\rho t}-1)$ (and $\mathsf q\equiv|x-z|/t$ if $\rho=0$), which satisfies~\eqref{eq:etacond} and has $I_{\mathsf q}=\rho|x-z|^2/(e^{2\rho t}-1)$. By~\eqref{eq:girsanov},
\[
 |e^{-tL_V}f(z)-e^{-tL_V}f(x)|=|\E[(\mathsf R-1)f(X_t)]|\le\|f\|_\infty\big(\E\mathsf R^2-1\big)^{1/2}\le\|f\|_\infty\big(e^{I_{\mathsf q}}-1\big)^{1/2}.
\]
Dividing by $|x-z|$ and letting $z\to x$ bounds the local Lipschitz constant of $e^{-tL_V}f$ at every point by $\|f\|_\infty(\rho/(e^{2\rho t}-1))^{1/2}$; on the convex set $K$ the global Lipschitz constant is the supremum of the local ones, which is~\eqref{eq:revpoinc}. The coupling by change of measure is the method of~\cite{ATW06}.
\end{proof}

\begin{proposition}[Mode bounds]\label{prop:modebounds}
Let $(K,V)$ be a bounded admissible pair with $\diam K\le\cD$, and let $\psi$ be a normalized mode with eigenvalue $\lambda\le\Lambda$. Then $\psi$ has a Lipschitz representative on $K$ and
\begin{equation}\label{eq:modebounds}
 \|\psi\|_\infty\le e^{\cD\sqrt\lambda}\le e^{\cD\sqrt\Lambda},\qquad
 \Lip(\psi)\le\sqrt{e\lambda}\,\|\psi\|_\infty\le\sqrt{e\Lambda}\,e^{\cD\sqrt\Lambda}.
\end{equation}
For an admissible strip of type~\textup{(b)} and $\rho\ge0$ as in Lemma~\ref{lem:semigroup}, every bounded mode $\psi$ with eigenvalue $\lambda$ satisfies, for every $t>0$,
\begin{equation}\label{eq:curvgrad}
 \Lip(\psi)^2\le\frac{\rho\,e^{2\lambda t}}{e^{2\rho t}-1}\,\|\psi\|_\infty^2,\qquad\text{in particular}\qquad\Lip(\psi)\le\sqrt{e\lambda}\,\|\psi\|_\infty .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Sup bound.} Let $f_k=\min\{|\psi|,k\}$. By~\eqref{eq:harnack}, $(e^{-tL_V}f_k)^2(x)\le e^{-tL_V}(f_k^2)(z)\,e^{\cD^2/(2t)}$ for all $x,z\in K$. Integrating in $z$ against the invariant probability $\mu$ gives $(e^{-tL_V}f_k)^2(x)\le e^{\cD^2/(2t)}\int f_k^2\dd\mu\le e^{\cD^2/(2t)}$. Letting $k\to\infty$ and using $e^{-\lambda t}|\psi|=|e^{-tL_V}\psi|\le e^{-tL_V}|\psi|$ gives $|\psi|\le e^{\lambda t+\cD^2/(4t)}$ almost everywhere, and $t=\cD/(2\sqrt\lambda)$ gives the first bound.

\emph{Lipschitz bound.} Now $\psi$ is bounded and $\psi=e^{\lambda t}e^{-tL_V}\psi$, so~\eqref{eq:revpoinc} gives $\Lip(\psi)^2\le e^{2\lambda t}\rho(e^{2\rho t}-1)^{-1}\|\psi\|_\infty^2$, which is~\eqref{eq:curvgrad}. With $\rho=0$ and $t=1/(2\lambda)$ the right side is $e\lambda\|\psi\|^2_\infty$. The same argument applies to bounded modes on strips.
\end{proof}

The bounds~\eqref{eq:modebounds} depend only on the diameter and on the eigenvalue. They are applied to the lifted models, to the winged pair for every steepness, to the smoothed pairs and to the barrels, that is, in situations where the gradient of the potential is large or the boundary is not smooth.

\subsection{From $L^2$ to uniform estimates}
Eigenfunctions are compared in $L^2$ by variational arguments, while hot spots require uniform control. The passage uses a lower bound for the measure of small balls and the Lipschitz bounds of Proposition~\ref{prop:modebounds}.

\begin{lemma}[Small balls and interpolation]\label{lem:interp}
Let $J\subset\R^N$ be a convex body with $B_r(x_0)\subset J$ and
$\diam J\le\cD$, and let $\nu$ be a probability on $J$ with density at least
$\underline\varrho>0$ with respect to Lebesgue measure. Write $\omega_N=|B_1|$ for the volume of the Euclidean unit ball in $\R^N$. Then for every $x\in J$ and $0<\varrho\le\cD$,
\begin{equation}\label{eq:smallball}
 \nu(B(x,\varrho)\cap J)\ge c_{\rm sb}\,\varrho^N,\qquad c_{\rm sb}=\underline\varrho\,\omega_N\Big(\frac r\cD\Big)^N ,
\end{equation}
Consequently, if $f$ is $\cL$-Lipschitz on $J$ with $\int f^2\dd\nu\le z$, then
\begin{equation}\label{eq:interp}
 \|f\|_\infty\le\cI(z):=\max\Big\{2\sqrt z,\ \Big(\frac{4(2\cL)^Nz}{c_{\rm sb}}\Big)^{1/(N+2)}\Big\}.
\end{equation}
If $\nu$ is the probability of a potential of oscillation at most $M$ on $J$, one may take $\underline\varrho=e^{-M}/|J|\ge e^{-M}/(\omega_N\cD^N)$, hence $c_{\rm sb}=e^{-M}r^N/\cD^{2N}$.
\end{lemma}

\begin{proof}
The homothetic image $x+\frac\varrho\cD(B_r(x_0)-x)$ lies in $J$ by convexity and in $B(x,\varrho)$ because $|w-x|\le\cD$ for $w\in J$; its volume is $\omega_N(r\varrho/\cD)^N$. For~\eqref{eq:interp}, if $\cL=0$ then $f$ is constant and $\|f\|_\infty\le\sqrt z$. Otherwise choose $x\in J$ with $|f(x)|=\|f\|_\infty=:A$. If $A=0$ the conclusion is immediate. If $A/(2\cL)>\cD$, then $|f|\ge A/2$ on all of $J$ and $A\le2\sqrt z$. Otherwise $|f|\ge A/2$ on $B(x,A/(2\cL))\cap J$, so $z\ge\frac{A^2}4c_{\rm sb}\big(\frac A{2\cL}\big)^N$. The last statement uses $\cZ\le|J|e^{-\inf V}$ and $e^{-V}\ge e^{-\sup V}$.
\end{proof}

\begin{lemma}[Eigenvectors from Rayleigh excess]\label{lem:eigvec}
Let $(K,V)$ be admissible with simple first positive eigenvalue $\lambda_1$, normalized mode $\phi$ and $0<\gamma\le\lambda_2-\lambda_1$. Let $f\in H^1(\mu)$ with $\mathsf s=\int f^2\dd\mu$, $\mathsf a=\int f\dd\mu$, $\int f\phi\dd\mu\ge0$ and
\[
 \cE(f)\le\lambda_1(\mathsf s-\mathsf a^2)+\eta\qquad\text{for some }\eta\ge0 .
\]
Then the component $v$ of $f$ orthogonal to $1$ and $\phi$ satisfies $\|v\|^2_{L^2(\mu)}\le\eta/\gamma$, and
\[
 \|f-\phi\|_{L^2(\mu)}^2\le|\mathsf s-1|+2\mathsf a^2+\frac{2\eta}\gamma .
\]
If the pair is reflection-symmetric and both $f$ and $\phi$ are odd, with $\phi$ the normalized simple first odd mode, the same conclusions hold with $\lambda_1^{\rm odd}$ in place of $\lambda_1$ and $0<\gamma\le\lambda_2^{\rm odd}-\lambda_1^{\rm odd}$.
\end{lemma}

\begin{proof}
Write $f=\mathsf a+\mathsf c\phi+v$ with $v\perp\{1,\phi\}$ and $\mathsf c\ge0$. Then $\mathsf s=\mathsf a^2+\mathsf c^2+\|v\|^2$ and $\cE(f)=\lambda_1\mathsf c^2+\cE(v)\ge\lambda_1\mathsf c^2+\lambda_2\|v\|^2=\lambda_1(\mathsf s-\mathsf a^2)+(\lambda_2-\lambda_1)\|v\|^2$, so $\|v\|^2\le\eta/\gamma$. Since $\mathsf c\ge0$, $(\mathsf c-1)^2\le|\mathsf c^2-1|=|\mathsf s-\mathsf a^2-\|v\|^2-1|\le|\mathsf s-1|+\mathsf a^2+\|v\|^2$, and $\|f-\phi\|^2=\mathsf a^2+(\mathsf c-1)^2+\|v\|^2$. When $f$ and $\phi$ belong to the invariant odd subspace of a reflection-symmetric pair and $\phi$ is its first normalized mode, the same argument uses the gap to the next odd eigenvalue: $\mathsf a=0$, the component $v=f-\mathsf c\phi$ is odd, and min--max in the odd subspace gives $\cE(v)\ge\lambda_2^{\rm odd}\|v\|^2$. In particular, in an application confined to this subspace the parameter $\gamma$ may be bounded by $\lambda_2^{\rm odd}-\lambda_1^{\rm odd}$ rather than by the full gap.
\end{proof}

Lemma~\ref{lem:eigvec} is used in Sections~\ref{sec:lifts}, \ref{sec:wings}, \ref{sec:smoothing} and~\ref{sec:barrels} to convert a Rayleigh excess into an $L^2$ distance between modes, and Lemma~\ref{lem:interp}, or a local variant of it in Section~\ref{sec:lifts}, turns this distance into a uniform one that is valid up to the boundary.

\subsection{Spectral gaps from curvature}
Simplicity of the first eigenvalue and an explicit gap are needed at every stage. For symmetric pairs with anisotropic convexity they follow from the Bochner inequality. A one-dimensional mixed problem, used for comparison arguments in Sections~\ref{sec:terminal} and~\ref{sec:lifts}, is recorded at the end.

For symmetric matrices $A$ and $B$, the notation $A\succeq B$ means $\langle(A-B)\xi,\xi\rangle\ge0$ for every vector $\xi$. The Hessian of $V$ is $D^2V$. The odd eigenvalues are those defined in Section~\ref{subsec:pairs}.

\begin{lemma}[Odd and even gaps]\label{lem:gaps}
Let $(K,V)$ be admissible, invariant under $x_1\mapsto-x_1$, with $V\in C^2(K)$, $D^2V$ bounded and
\[
 D^2V\succeq\operatorname{diag}(k_0,c_\perp I_{N-1}),\qquad c_\perp\ge k_0>0 .
\]
Equivalently, the Hessian bound asserts
\[
 D^2V(x)[\xi,\xi]\ge k_0\xi_1^2+c_\perp\sum_{i=2}^N\xi_i^2
 \qquad(x\in K,\ \xi\in\R^N).
\]
Put $k_\perp=\min\{2k_0,c_\perp\}$. Then $\lambda_1\ge k_0$, $\lambda_2^{\rm odd}\ge2k_0$, and every nonconstant even eigenfunction has eigenvalue at least $k_\perp$. If some odd $f\in H^1(\mu)$, $f\ne0$, has Rayleigh quotient at most $\Lambda<k_\perp$, then the first positive eigenvalue is simple, its eigenfunctions are odd, $\lambda_1\le\Lambda$ and $\lambda_2-\lambda_1\ge k_\perp-\Lambda$.
\end{lemma}

\begin{proof}
\emph{Step 1: the Bochner inequality.} Every finite linear combination $v$ of eigenfunctions has first derivatives in $H^1(\mu)$ and satisfies
\begin{equation}\label{eq:bochner}
 \int(L_Vv)^2\dd\mu\ge\int\big(|D^2v|^2+D^2V(\nabla v,\nabla v)\big)\dd\mu .
\end{equation}
For bounded convex $K$ the passage from smooth boundaries is the following weighted resolvent argument; for the unweighted convex Neumann problem see~\cite[Sections~3.1--3.2]{Gri11}. Integrals below are taken against the unnormalized weight $e^{-V}\dd x$, which is bounded above and below by positive constants on $K$, and $f=(I+L_V)v\in L^2(K,e^{-V}\dd x)$. Choose convex bodies $K_j\subset\operatorname{int}K$ with $C^\infty$ boundaries such that every compact subset of $\operatorname{int}K$ lies in $K_j$ for all large $j$; for instance, after translating an interior point of $K$ to the origin, the bodies of Lemma~\ref{lem:gaugebody} with parameter $\frac1j$, $j\ge2$, built from the dilates $(1-\frac1j)K$, which contain $(1-\frac1j)^2K$. That lemma is elementary and uses nothing from the present section. Let $u_j\in H^1(K_j)$ solve the weighted Neumann resolvent problem
\[
 \int_{K_j}\big(u_j\varphi+\nabla u_j\cdot\nabla\varphi\big)e^{-V}\dd x
 =\int_{K_j}f\varphi e^{-V}\dd x
 \qquad\big(\varphi\in H^1(K_j)\big).
\]
These solutions exist uniquely by coercivity, and testing with $u_j$ bounds
$\int_{K_j}(u_j^2+|\nabla u_j|^2)e^{-V}\dd x$ uniformly in $j$.
On each fixed $K_j$ the integrated weighted Bochner identity displayed below holds for the resolvent solution, and the regularity behind it is the following. Testing the resolvent problem with $\varphi e^{V}$, which is admissible because $V$ is Lipschitz on $K$, shows that $u_j$ is the weak solution of the unweighted Neumann problem
\[
 -\Delta u_j+u_j=f-\nabla V\cdot\nabla u_j\ \text{ in }K_j,\qquad\partial_\nu u_j=0\ \text{ on }\partial K_j,
\]
whose right-hand side belongs to $L^2(K_j)$.
Since $\partial K_j$ is $C^\infty$, the regularity theory of the Neumann problem on smooth bounded domains~\cite[Theorem~2.2.2.5]{Gri11} gives $u_j\in H^2(K_j)$. For a finite constant $\mathsf C_j$ depending on $K_j$ and on $\|\nabla V\|_\infty$, it also gives
\[
 \|u_j\|_{H^2(K_j)}\le\mathsf C_j\|f\|_{L^2(K_j)}.
\] If moreover $f\in H^1(K_j)$, then the right-hand side belongs to $H^1(K_j)$, because $\nabla V$ is Lipschitz and $u_j\in H^2(K_j)$, and~\cite[Theorem~2.5.1.1]{Gri11} gives $u_j\in H^3(K_j)$. On $\partial K_j$, let $\nu$ denote the outward unit normal and write
\[
 \partial_\nu u=\langle\nabla u,\nu\rangle,
 \qquad
 \nabla_\partial u=\nabla u-(\partial_\nu u)\nu
\]
for the normal derivative and the tangential gradient. The second
fundamental form is
\[
 \mathrm{II}_j(\xi,\eta)=\langle D_\xi\nu,\eta\rangle
 \qquad(\xi,\eta\text{ tangent to }\partial K_j),
\]
where $D_\xi\nu$ is the directional derivative of the normal along the
surface. With this outward-normal convention, convexity gives
$\mathrm{II}_j\succeq0$. For a function satisfying
$\partial_\nu u=0$, differentiating this boundary condition in tangential
directions gives
\begin{equation}\label{eq:boundarybochner}
 \frac12\partial_\nu|\nabla u|^2
 =-\mathrm{II}_j(\nabla_\partial u,\nabla_\partial u).
\end{equation}

For such $u_j$ the identity is obtained by integrating against $e^{-V}\dd x$ the formula $|D^2u|^2+D^2V(\nabla u,\nabla u)=-\frac12L_V|\nabla u|^2+\nabla u\cdot\nabla L_Vu$, valid almost everywhere, and using $\partial_\nu u_j=0$ and~\eqref{eq:boundarybochner} on $\partial K_j$. For general $f$, approximate $f|_{K_j}$ in $L^2(K_j)$ by functions of $H^1(K_j)$: the solutions converge in $H^2(K_j)$ by the estimate above, and every term of the identity is continuous on $H^2(K_j)$, the boundary term by the trace theorem. Thus the regularity of $V$ enters only through the Lipschitz continuity of $\nabla V$ and the boundedness of $D^2V$, both of which are hypotheses of the lemma. Hence the integrated weighted Bochner identity
\[
 \int_{K_j}(L_Vu_j)^2e^{-V}\dd x=\int_{K_j}\big(|D^2u_j|^2+D^2V(\nabla u_j,\nabla u_j)\big)e^{-V}\dd x+\int_{\partial K_j}\mathrm{II}_j(\nabla_{\partial}u_j,\nabla_{\partial}u_j)e^{-V}\dd\mathrm{vol}_{N-1}
\]
holds. Since $L_Vu_j=f-u_j$,
\[
 \int_{K_j}\big(|D^2u_j|^2+D^2V(\nabla u_j,\nabla u_j)\big)e^{-V}\dd x
 \le\int_{K_j}|f-u_j|^2e^{-V}\dd x .
\]
Here the constants $\mathsf C_j$ of an individual $K_j$ need not be uniform in $j$; the displayed inequality itself has constant one. Since $D^2V\succeq0$, it also bounds the weighted $L^2$ norms of $D^2u_j$ uniformly in $j$.

To identify the limit without an extension theorem, regard
$(\mathbf1_{K_j}u_j,\mathbf1_{K_j}\nabla u_j)$ simply as a vector in
$L^2(K,e^{-V}\dd x;\mathbb R^{N+1})$; no claim is made that the zero extension of $u_j$ belongs to $H^1(K)$.
Along a weakly convergent subsequence, distributional tests supported in $\operatorname{int}K$ identify the limit as $(u,\nabla u)$ with $u\in H^1(K)$.
For any $\varphi\in H^1(K)$, its restriction is an admissible test in the resolvent problem on every $K_j$. Passing to the limit in that problem gives $(I+L_V)u=f$, hence $u=v$ by uniqueness. Moreover,
\[
 \int_{K_j}\big(u_j^2+|\nabla u_j|^2\big)e^{-V}\dd x
 =\int_{K_j}fu_je^{-V}\dd x
 \longrightarrow
 \int_K fv e^{-V}\dd x
 =\int_K\big(v^2+|\nabla v|^2\big)e^{-V}\dd x .
\]
Weak convergence and convergence of these Hilbert-space norms therefore give strong convergence of the zero-extended vectors to $(v,\nabla v)$. The uniformly bounded zero-extended Hessians have a weak limit, which interior distributional tests identify as $D^2v$. Thus $v\in H^2(K)$. Because $D^2V$ is bounded, the gradient term in the preceding Bochner inequality converges; its right-hand side converges to $\int_K|f-v|^2e^{-V}\dd x=\int_K|L_Vv|^2e^{-V}\dd x$; and weak lower semicontinuity handles the Hessian term. Dividing by $\cZ$ proves~\eqref{eq:bochner} and the asserted $H^1(\mu)$ regularity of the first derivatives.

On a strip of type~(b), $v$ is a finite combination of eigenfunctions $v_i$, each a weak solution of $-\Delta v_i=\lambda_iv_i-\nabla V\cdot\nabla v_i$ with $\partial_1v_i=0$ on the flat faces. Since $\nabla V$ is locally Lipschitz, the local form of the two regularity steps above, in the interior and near a flat boundary portion~\cite[Chapter~2]{Gri11}, gives $v\in W^{3,2}_{\rm loc}$ up to the faces. Let $\vartheta_R(y)$ be a cut-off equal to one for $|y|\le R$, vanishing for $|y|\ge2R$, with $|\nabla\vartheta_R|\le1/R$. Multiply the pointwise identity $|D^2v|^2+D^2V(\nabla v,\nabla v)=-\frac12L_V|\nabla v|^2+\nabla v\cdot\nabla L_Vv$ by $\vartheta_R^2$ and integrate against $\mu$. The boundary terms on the faces vanish, since $\partial_1|\nabla v|^2=2\sum_i\partial_iv\,\partial_i\partial_1v=0$ there, and two integrations by parts give
\begin{multline*}
 \int\vartheta_R^2\big(|D^2v|^2+D^2V(\nabla v,\nabla v)\big)\dd\mu=\int\vartheta_R^2(L_Vv)^2\dd\mu\\
 -2\int\vartheta_RL_Vv\,\nabla\vartheta_R\cdot\nabla v\dd\mu-2\int\vartheta_R\,D^2v(\nabla\vartheta_R,\nabla v)\dd\mu .
\end{multline*}
The last term is at most $\frac12\int\vartheta_R^2|D^2v|^2\dd\mu+2R^{-2}\int|\nabla v|^2\dd\mu$; since $v,L_Vv,\nabla v\in L^2(\mu)$, letting $R\to\infty$ first shows $\int|D^2v|^2\dd\mu<\infty$. With this information the last two terms are $O(1/R)$ by Cauchy--Schwarz, and a second passage to the limit gives~\eqref{eq:bochner}.

\emph{Step 2: the Poincar\'e inequality.} For a first eigenfunction $v$, $\int(L_Vv)^2\dd\mu=\lambda_1\int|\nabla v|^2\dd\mu$, and~\eqref{eq:bochner} with $D^2V\succeq k_0I$ gives $\lambda_1\ge k_0$. Consequently $\int|\nabla h|^2\dd\mu\ge k_0\int h^2\dd\mu$ for every $h\in H^1(\mu)$ of mean zero.

\emph{Step 3: odd modes.} In the span of the first two odd eigenfunctions choose $v\ne0$ with $\int\partial_1v\dd\mu=0$. The derivatives $\partial_iv$, $i\ge2$, are odd, so all first derivatives have mean zero, and Step~2 gives $\int|D^2v|^2\dd\mu\ge k_0\int|\nabla v|^2\dd\mu$. On this span $\int(L_Vv)^2\dd\mu\le\lambda_2^{\rm odd}\int|\nabla v|^2\dd\mu$, and~\eqref{eq:bochner} gives $\lambda_2^{\rm odd}\ge2k_0$.

\emph{Step 4: even modes.} For a nonconstant even eigenfunction $v$ with eigenvalue $\lambda$, $\partial_1v$ is odd and has mean zero. With $\mathsf E_1=\int(\partial_1v)^2\dd\mu$ and $\mathsf E_\perp=\int\sum_{i\ge2}(\partial_iv)^2\dd\mu$, Step~2 applied to $\partial_1v$ and~\eqref{eq:bochner} give $\lambda(\mathsf E_1+\mathsf E_\perp)\ge(k_0+k_0)\mathsf E_1+c_\perp\mathsf E_\perp\ge k_\perp(\mathsf E_1+\mathsf E_\perp)$.

\emph{Step 5: simplicity.} If an odd $f$ has quotient at most $\Lambda<k_\perp$, then $\lambda_1^{\rm odd}\le\Lambda$ by min--max in the odd subspace, while all other eigenvalues are at least $k_\perp$: the odd ones by Step~3, since $2k_0\ge k_\perp$, and the even ones by Step~4.
\end{proof}

\begin{lemma}[A one-dimensional mixed problem]\label{lem:oned}
For $k>0$ and $a>0$ let
\[
 \lambda^{\rm DN}(k)=\inf\Big\{\frac{\int_0^af'^2e^{-kx^2/2}\dd x}{\int_0^af^2e^{-kx^2/2}\dd x}:\ f\in H^1(0,a),\ f(0)=0,\ f\ne0\Big\}
\]
be the first eigenvalue of $-\partial_x^2+kx\partial_x$ on $[0,a]$ with Dirichlet condition at $0$ and Neumann condition at $a$, and let $\psi_k$ be its positive eigenfunction with $\psi_k(a)=1$. Then $\lambda^{\rm DN}(k)>k$, $\psi_k$ is increasing and concave, $\psi_k(x)\ge x/a$, and $0\le x\psi_k'/\psi_k\le1$ on $(0,a]$.
\end{lemma}

\begin{proof}
Write $\psi=\psi_k$, $\lambda=\lambda^{\rm DN}(k)$ and $\mathsf w=e^{-kx^2/2}$. From $(\psi'\mathsf w)'=-\lambda\psi\mathsf w<0$ on $(0,a]$ and $\psi'(a)=0$ it follows that $\psi'>0$ on $[0,a)$. Differentiating the equation, $-(\psi')''+kx(\psi')'=(\lambda-k)\psi'$, and $\psi''(0)=kx\psi'(0)-\lambda\psi(0)=0$, so $\psi'$ is a positive eigenfunction of the same operator with Neumann condition at $0$ and Dirichlet condition at $a$; its eigenvalue $\lambda-k$ is the first one of that problem and is positive. Next $(\psi''\mathsf w)'=(k-\lambda)\psi'\mathsf w\le0$ and $\psi''(0)=0$ give $\psi''\le0$. Concavity with $\psi(0)=0$ and $\psi(a)=1$ gives $\psi(x)\ge x/a$ and $x\psi'(x)\le\psi(x)$.
\end{proof}

Lemma~\ref{lem:gaps} gives the simplicity and the gap of the terminal model and of every lifted model. These are its only applications (Proposition~\ref{prop:terminalspec} and Step~2 of the proof of Theorem~\ref{thm:onelift}), and in both the potential is $C^2$ with bounded second derivatives, as the lemma requires: the bounded case of Step~1 serves the finite lift, whose domain is a product of an interval and balls, and the strip case serves the terminal model and the unbounded lifts. Potentials that are only $C^{1,1}$, such as the winged potential of Section~\ref{sec:wings}, never enter the Bochner inequality: the simplicity and the gaps of the winged pair, of the smoothed pairs and of the barrels are obtained by min--max perturbation from pairs whose gap is already known (Theorems~\ref{thm:wings},~\ref{thm:smoothing} and~\ref{thm:barrel}). Lemma~\ref{lem:oned} is the fibrewise input of the two comparison arguments that control the modes far from the axis, Proposition~\ref{prop:tail} and Lemma~\ref{lem:barrier}.

\subsection{Reflected Brownian motion}
The heat extensions are expectations over reflected Brownian paths. Four estimates are used: concentration of the squared radius in a ball of large dimension, exit from plateaus, comparison of two nested convex bodies, and a time modulus.

\begin{lemma}[Squared radius in a ball]\label{lem:radius}
Let $R>0$ and let $X$ be reflected Brownian motion with generator $\Delta$ in the ball $B_{R\sqrt m}\subset\R^m$, $m\ge2$, let $\mathsf Z_s=|X_s|^2/m$ and $\mathsf D_s=\min\{\mathsf Z_0+2s,R^2\}$. Then, for every $T>0$ and every starting point, including points on the wall,
\begin{equation}\label{eq:radius}
 \E\sup_{s\le T}|\mathsf Z_s-\mathsf D_s|^2\le\frac{128R^2T}{m}.
\end{equation}
Moreover, for $t>0$, $\E\big(|X_t|-\sqrt{m\mathsf D_t}\big)^2\le\frac{m}{\mathsf D_t}\E|\mathsf Z_t-\mathsf D_t|^2$.
\end{lemma}

\begin{proof}
Apply the It\^o formula of Section~\ref{subsec:pairs} to $f(x)=|x|^2/m$, for which $\nabla f=2x/m$ and $\Delta f=2$. Define
\[
 \cN_s=\frac{2\sqrt2}{m}\int_0^s\langle X_u,\dd\BM_u\rangle,
 \qquad \mathsf A_s=\frac2m\int_0^s\langle X_u,\dd\rk_u\rangle
 =\frac{2R}{\sqrt m}|\rk|_s.
\]
The last equality uses $\langle X_u,\nu_u\rangle=R\sqrt m$ on the wall. It\^o's formula then gives $\dd\mathsf Z_s=2\dd s+\dd\cN_s-\dd\mathsf A_s$. Thus $\mathsf A$ is nondecreasing and increases only when $\mathsf Z_s=R^2$, while $\cN$ is square-integrable and
\[
 \dd\langle\cN\rangle_s=\frac8{m^2}|X_s|^2\dd s
 =\frac{8\mathsf Z_s}{m}\dd s\le\frac{8R^2}{m}\dd s.
\]
The path $\mathsf D$ solves the same one-sided Skorokhod problem with $\cN\equiv0$. The one-sided Skorokhod map is Lipschitz with constant two in the supremum norm~\cite[Lemma~VI.2.1]{RY99}, so $\sup_{s\le T}|\mathsf Z_s-\mathsf D_s|\le2\sup_{s\le T}|\cN_s|$. Doob's inequality and the isometry therefore give
\[
 \E\sup_{s\le T}|\mathsf Z_s-\mathsf D_s|^2
 \le4\E\sup_{s\le T}|\cN_s|^2
 \le16\E\langle\cN\rangle_T\le\frac{128R^2T}{m}.
\]
For $t>0$, $\mathsf D_t>0$, and the last assertion follows from
$\big||X_t|-\sqrt{m\mathsf D_t}\big|=m|\mathsf Z_t-\mathsf D_t|/(|X_t|+\sqrt{m\mathsf D_t})$
by bounding the denominator below by $\sqrt{m\mathsf D_t}$ and squaring.
\end{proof}

\begin{lemma}[Plateau exit]\label{lem:plateau}
Let $x_t$ be reflected Brownian motion with generator $\partial_x^2$ on a compact interval $I_0$, let $I\subset I_0$ be a closed subinterval containing the starting point $x_0$, and let $\varrho>0$. Assume either that $I$ contains no endpoint of $I_0$ and $x_0$ is at distance at least $\varrho$ from both ends of $I$, or that $x_0$ is an endpoint of $I_0$ which is also an end of $I$, the other end of $I$ being at distance at least $\varrho$ and different from the other endpoint of $I_0$. If $\tau=\inf\{t\ge0:x_t\notin I\}$ (with $\inf\varnothing=+\infty$), then $\Prob(\tau\le T)\le2T/\varrho^2$ for every $T>0$.
\end{lemma}

\begin{proof}
In the first case there is no reflection before $\tau$ and $(x_{t\wedge\tau}-x_0)^2-2(t\wedge\tau)$ is a martingale. In the second case the same holds for the squared distance to the reflecting endpoint $x_0$: its derivative vanishes at $x_0$, so the regulator term disappears. In both cases optional stopping gives $\varrho^2\Prob(\tau\le T)\le2\E(T\wedge\tau)\le2T$.
\end{proof}

\begin{lemma}[Nested convex bodies]\label{lem:nested}
Let $T>0$ and let $K^-\subset K\subset B_R(0)$ be convex bodies in $\R^N$ with $B_r(0)\subset K^-$ and Hausdorff distance $d_H(K,K^-)\le\delta_H$, where $d_H(A,B)=\max\{\sup_{x\in A}\dist(x,B),\sup_{y\in B}\dist(y,A)\}$. Let $\Pi:K\to K^-$ be the metric projection, so $\Pi x$ is the unique point of $K^-$ minimizing $|x-y|$. If $f$ is $\cL$-Lipschitz on $K$, then for every $x\in K$ and $0\le t\le T$
\[
 |P^{K^-}_t(f|_{K^-})(\Pi x)-P^K_tf(x)|\le\cL\sqrt{\delta_H^2+\delta_H(R^2+2NT)/r}.
\]
\end{lemma}

\begin{proof}
Couple the reflected Brownian motions $X'$ in $K$ from $x$ and $X$ in $K^-$ from $\Pi x$ by the same $\BM$, with regulators $\rk'$ and $\rk$. For a convex body $J$ write $h_J(\nu)=\sup_{z\in J}\langle z,\nu\rangle$ for its support function. Then $\dd|X-X'|^2=-2\langle X-X',\dd\rk\rangle+2\langle X-X',\dd\rk'\rangle$. The second term is nonpositive by~\eqref{eq:normalcone}, because $X\in K$. For the first, if $\nu$ is an outward unit normal of $K^-$ at $X\in\partial K^-$, then $\langle X'-X,\nu\rangle\le h_K(\nu)-h_{K^-}(\nu)\le\delta_H$. Hence $|X_t-X'_t|^2\le\delta_H^2+2\delta_H|\rk|_t$. It\^o's formula for $|X|^2$ and $\langle X,\nu\rangle=h_{K^-}(\nu)\ge r$ on $\partial K^-$ give $2r\,\E|\rk|_T\le R^2+2NT$. The claim follows from $|f(X_t)-f(X'_t)|\le\cL|X_t-X'_t|$ and Jensen's inequality.
\end{proof}

\begin{lemma}[Time modulus]\label{lem:timemod}
If $K\subset\R^N$ is a convex body and $f$ is $\cL$-Lipschitz on $K$, then $\|P^K_tf-P^K_sf\|_\infty\le\cL\sqrt{2N|t-s|}$ for all $s,t\ge0$.
\end{lemma}

\begin{proof}
For reflected Brownian motion and $y\in K$, $\dd|X_u-y|^2=2\sqrt2\langle X_u-y,\dd\BM_u\rangle+2N\dd u-2\langle X_u-y,\dd\rk_u\rangle$, and the last term is nonpositive by~\eqref{eq:normalcone}. Applying this after time $s$ with $y=X_s$ and the Markov property give $\E|X_t-X_s|^2\le2N|t-s|$, and $|P^K_tf-P^K_sf|\le\cL\,\E|X_t-X_s|$.
\end{proof}

Lemma~\ref{lem:radius} is applied to the transverse balls of the core in Section~\ref{sec:heat}, Lemma~\ref{lem:plateau} to the plateaus of the wings in Section~\ref{sec:budget}, Lemma~\ref{lem:nested} to the smoothing of Section~\ref{sec:smoothing}, and Lemma~\ref{lem:timemod} to the random exit times of Section~\ref{sec:barrels}.

\subsection{Norms of Gaussian vectors}\label{subsec:gauss}
The nested maps compose Euclidean norms of blocks. The heat flow turns their inputs into Gaussian vectors with arbitrary means, and the following estimates control the resulting laws uniformly in the means. For real-valued random variables $U$ and $Z$ with finite first moments,
a coupling of their laws means a pair $(\widetilde U,\widetilde Z)$ on a
common probability space such that $\widetilde U$ has the law of $U$ and
$\widetilde Z$ has the law of $Z$. Define
\[
 d_{W_1}(U,Z)
 :=\inf_{\text{couplings}}\E|\widetilde U-\widetilde Z|.
\]
Random variables and their laws are used interchangeably as arguments of
$d_{W_1}$. Write
\[
 \operatorname{cdf}_U(t)=\Prob(U\le t),\qquad
 \operatorname{cdf}_Z(t)=\Prob(Z\le t)
\]
for their distribution functions, and, for $0<u<1$, define their quantile
functions by
\[
 \begin{aligned}
 \operatorname{qtl}_U(u)&=\inf\{t\in\R:\operatorname{cdf}_U(t)\ge u\},\\
 \operatorname{qtl}_Z(u)&=\inf\{t\in\R:\operatorname{cdf}_Z(t)\ge u\}.
 \end{aligned}
\]
If $\mathsf U$ is uniform on $(0,1)$, then
\begin{equation}\label{eq:Wone-scalar}
 \begin{split}
 d_{W_1}(U,Z)
 &=\int_{\R}|\operatorname{cdf}_U(t)-\operatorname{cdf}_Z(t)|\dd t\\
 &=\E|\operatorname{qtl}_U(\mathsf U)-\operatorname{qtl}_Z(\mathsf U)|\\
 &=\sup_{\Lip(\mathsf h)\le1}
       |\E\mathsf h(U)-\E\mathsf h(Z)|.
 \end{split}
\end{equation}
Here the supremum is over real-valued Lipschitz functions on $\R$.
To verify these identities, the elementary layer-cake formula
\[
 |u-z|=\int_{\R}
       |\mathbf1_{\{u\le t\}}-\mathbf1_{\{z\le t\}}|\dd t
\]
shows, for every coupling, that
\[
 \E|\widetilde U-\widetilde Z|
 \ge\int_{\R}|\operatorname{cdf}_U(t)-\operatorname{cdf}_Z(t)|\dd t.
\]
For the common-uniform quantile coupling, the events
$\{\operatorname{qtl}_U(\mathsf U)\le t\}
 =\{\mathsf U\le\operatorname{cdf}_U(t)\}$ and
$\{\operatorname{qtl}_Z(\mathsf U)\le t\}
 =\{\mathsf U\le\operatorname{cdf}_Z(t)\}$,
up to null sets, are nested. Equality therefore holds after taking
expectations. In particular, the infimum defining $d_{W_1}$ is attained,
and the integral in~\eqref{eq:Wone-scalar} is finite.
For an absolutely continuous $1$-Lipschitz function $\mathsf h$, Fubini's
theorem gives
\[
 \E\mathsf h(U)-\E\mathsf h(Z)
 =\int_{\R}\mathsf h'(t)
       \big(\operatorname{cdf}_Z(t)-\operatorname{cdf}_U(t)\big)\dd t;
\]
the finite first moments justify the integrals. This is bounded in
absolute value by the same distribution-function integral. Conversely,
with $\operatorname{sgn}(0)=0$, the function
\[
 \mathsf h_*(x)=\int_0^x
       \operatorname{sgn}\big(\operatorname{cdf}_Z(t)
                            -\operatorname{cdf}_U(t)\big)\dd t
\]
is $1$-Lipschitz and attains that bound. This proves all of
\eqref{eq:Wone-scalar}.

The symbols $G$ and $G_j$ denote standard Gaussian vectors, and $\G_v$
denotes convolution with the centred Gaussian of covariance $vI$ in the
relevant dimension; $\G_0$ is the identity operator. For a square-integrable real random variable $W$, write $\Var(W)=\E[(W-\E W)^2]$. For $h>1$ and $0\le v<h^2$ put
\begin{equation}\label{eq:sv}
 \sv_h(v)=v-\frac{v^2}{2h^2}.
\end{equation}

\begin{lemma}[Noncentral second moment]\label{lem:noncentral}
Let $G$ be standard Gaussian in $\R^m$, $c\in\R^m$, $v>0$ and $\varrho=\sqrt{|c|^2+mv}$. Then $\E\big(|c+\sqrt vG|-\varrho\big)^2\le4v$.
\end{lemma}

\begin{proof}
Since $\E|c+\sqrt vG|^2=\varrho^2$ and $\big||w|-\varrho\big|\le\big||w|^2-\varrho^2\big|/\varrho$, the left side is at most $\Var(|c+\sqrt vG|^2)/\varrho^2=(4v|c|^2+2mv^2)/(|c|^2+mv)\le4v$.
\end{proof}

\begin{lemma}[Normal approximation]\label{lem:stein}
Let $X_1,\dots,X_k$ be independent with mean zero and $\sum_i\E X_i^2=1$, and let $Z\sim N(0,1)$. Then $d_{W_1}(\sum_iX_i,Z)\le3\sum_i\E|X_i|^3$. In particular, for $W_k=(|G|^2-k)/\sqrt{2k}$, where $G$ is a standard Gaussian vector in $\R^k$,
\[
 d_{W_1}(W_k,Z)\le\frac{3\sqrt{15}}{\sqrt k}.
\]
\end{lemma}

\begin{proof}
If some $\E|X_i|^3$ is infinite, the claimed bound is immediate.
Assume henceforth that all these moments are finite.
First let $\mathsf h$ be a smooth $1$-Lipschitz function and let $f$ solve
Stein's equation
\[
 f'(w)-wf(w)=\mathsf h(w)-\E\mathsf h(Z).
\]
Then $\|f''\|_\infty\le2$ by~\cite[Lemma~2.4]{CGS11}. Let $W=\sum_iX_i$, $W^{(i)}=W-X_i$ and $\mathsf v_i^2=\E X_i^2$. Independence gives $\E[X_if(W^{(i)})]=0$ and $\mathsf v_i^2\E f'(W^{(i)})=\E[X_i^2f'(W^{(i)})]$, so
\[
 \E[f'(W)-Wf(W)]=\sum_i\mathsf v_i^2\,\E\big[f'(W)-f'(W^{(i)})\big]-\sum_i\E\Big[X_i\int_0^{X_i}\big(f'(W^{(i)}+u)-f'(W^{(i)})\big)\dd u\Big].
\]
The first sum is at most $\|f''\|_\infty\sum_i\mathsf v_i^2\E|X_i|$, which is at most $\|f''\|_\infty\sum_i\E|X_i|^3$ by H\"older's inequality, and the second sum is at most $\frac12\|f''\|_\infty\sum_i\E|X_i|^3$. Since $\E\mathsf h(W)-\E\mathsf h(Z)=\E[f'(W)-Wf(W)]$, this gives $|\E\mathsf h(W)-\E\mathsf h(Z)|\le3\sum_i\E|X_i|^3$ for smooth $1$-Lipschitz test functions.

The same estimate holds for every $1$-Lipschitz $\mathsf h$. Indeed, for
$\epsilon_{\rm s}>0$ put $\mathsf h_{\epsilon_{\rm s}}=\G_{\epsilon_{\rm s}^2}\mathsf h$ in dimension one.
Then $\mathsf h_{\epsilon_{\rm s}}$ is smooth, $\Lip(\mathsf h_{\epsilon_{\rm s}})\le1$, and
\[
 \|\mathsf h_{\epsilon_{\rm s}}-\mathsf h\|_\infty
 \le\epsilon_{\rm s}\,\E|Z|\le\epsilon_{\rm s}.
\]
Applying the estimate to $\mathsf h_{\epsilon_{\rm s}}$ and letting $\epsilon_{\rm s}\downarrow0$
therefore gives it for $\mathsf h$. Taking the supremum in
\eqref{eq:Wone-scalar} proves the first claim. For $X_i=(G_i^2-1)/\sqrt{2k}$ with independent standard normals $G_i$, Cauchy--Schwarz and $\E(G^2-1)^2=2$, $\E(G^2-1)^4=60$ give
\[
 \E|X_i|^3\le\frac{\sqrt{120}}{(2k)^{3/2}}=\frac{\sqrt{15}}{k^{3/2}} .
\]
\end{proof}

\begin{proposition}[Uniform Gaussian comparison over all means]\label{prop:allmean}
Let $J,m\in\mathbb N$, $m\ge2$, $h>1$ and $0<v_-\le v\le1$. Let $f:\R^J\to[0,1]$ be $\cL$-Lipschitz with $f\le\eps_{\rm out}$ outside the ball $B(0,R^{\rm in})$. For arbitrary $c_1,\dots,c_J\in\R^m$ and independent standard Gaussian vectors $G_j\in\R^m$ put
\[
 X_j=|c_j+\sqrt vG_j|-h\sqrt m,\qquad \beta_j=\sqrt{|c_j|^2+mv}-h\sqrt m,\qquad X=(X_j)_j,\ \beta=(\beta_j)_j .
\]
Let $R^{\rm out}>R^{\rm in}$ and assume $\sqrt m\ge2R^{\rm out}/h$. Put $s_-=\sqrt{v_-/2}$ and define
\[
 \mathfrak a=\frac{24}h+\frac{4R^{\rm out}}{h^3s_-},\qquad\mathfrak b=\frac{2(h^2+(R^{\rm out})^2)}{h^4s_-}.
\]
Then
\[
 \big|\E f(X)-(\G_{\sv_h(v)}f)(\beta)\big|\le
 \begin{cases}
 2\eps_{\rm out}+\dfrac{5J}{(R^{\rm out}-R^{\rm in})^2},&|\beta|>R^{\rm out},\\[3mm]
 \cL J\Big(\dfrac{\mathfrak a}{\sqrt m}+\dfrac{\mathfrak b}{m}\Big),&|\beta|\le R^{\rm out},
 \end{cases}
\]

\end{proposition}

\begin{proof}
\emph{Step 1: distant means.} If $|\beta|>R^{\rm out}$, Lemma~\ref{lem:noncentral} gives $\E|X-\beta|^2\le4vJ\le4J$, so $\E f(X)\le\eps_{\rm out}+\Prob(|X-\beta|\ge R^{\rm out}-R^{\rm in})\le\eps_{\rm out}+4J/(R^{\rm out}-R^{\rm in})^2$; similarly $(\G_{\sv_h(v)}f)(\beta)\le\eps_{\rm out}+J/(R^{\rm out}-R^{\rm in})^2$, because $\sv_h(v)\le1$. Both quantities are nonnegative.

\emph{Step 2: one block, bounded mean.} Fix $j$ with $|\beta_j|\le R^{\rm out}$ and drop the index $j$ from $c_j$, $G_j$. Rotate so that $c=|c|\be_1$, and put
\[
 \varrho=h\sqrt m+\beta_j\ \ge\ r_m:=h\sqrt m-R^{\rm out}\ \ge\ \tfrac12h\sqrt m,\qquad \mathsf d=|c+\sqrt vG|-\varrho,\qquad\mathsf y=|c+\sqrt vG|^2-\varrho^2 ,
\]
so that $X_j=\beta_j+\mathsf d$. The identity $\mathsf d-\mathsf y/(2\varrho)=-\mathsf d^2/(2\varrho)$ and Lemma~\ref{lem:noncentral} give $\E|\mathsf d-\mathsf y/(2\varrho)|\le2v/\varrho$. Writing $G=(G^1,\dots,G^m)$ and $W_{m-1}=(\sum_{i\ge2}(G^i)^2-(m-1))/\sqrt{2(m-1)}$,
\[
 \frac{\mathsf y}{2\varrho}=\frac{|c|\sqrt v}\varrho G^1+\frac v{2\varrho}\big((G^1)^2-1\big)+\frac{v\sqrt{2(m-1)}}{2\varrho}W_{m-1}.
\]
The middle term has $L^1$ norm at most $v/(\sqrt2\varrho)$. By Lemma~\ref{lem:stein}, replacing $W_{m-1}$ by a standard normal independent of $G^1$ costs at most $3\sqrt{15/2}\,v/\varrho$ in $d_{W_1}$, and produces a centred normal of variance
\[
 s_m^2=\frac{|c|^2v}{\varrho^2}+\frac{v^2(m-1)}{2\varrho^2}=v-\frac{v^2(m+1)}{2\varrho^2},
\]
where $|c|^2=\varrho^2-mv$ was used. Since $\varrho^2-h^2(m+1)=2h\sqrt m\beta_j+\beta_j^2-h^2$ and $\sv_h(v)\ge v/2\ge s_-^2$,
\[
 d_{W_1}\big(N(0,s_m^2),N(0,\sv_h(v))\big)\le\frac{|s_m^2-\sv_h(v)|}{\sqrt{\sv_h(v)}}\le\frac{h^2+2hR^{\rm out}\sqrt m+(R^{\rm out})^2}{2s_-h^2r_m^2}.
\]
Since $2+1/\sqrt2+3\sqrt{15/2}<12$ and $v\le1$, the triangle inequality gives
\[
 d_{W_1}\big(\mathsf d,N(0,\sv_h(v))\big)\le\frac{12}{r_m}+\frac{h^2+2hR^{\rm out}\sqrt m+(R^{\rm out})^2}{2s_-h^2r_m^2}\le\frac{\mathfrak a}{\sqrt m}+\frac{\mathfrak b}m ,
\]
using $r_m\ge h\sqrt m/2$.

\emph{Step 3: $J$ blocks.}
If $|\beta|\le R^{\rm out}$, every $|\beta_j|\le R^{\rm out}$.
For each $j$, use the common-uniform quantile coupling of
\eqref{eq:Wone-scalar} between the law of $X_j-\beta_j$ and
$N(0,\sv_h(v))$, and use independent uniform variables for different
$j$. Denote the resulting coupled variables by
$\widetilde X_j-\beta_j$ and $Z_j$, respectively. The vector
$\widetilde X=(\widetilde X_j)_j$ has the law of $X$, the $Z_j$ are
independent with law $N(0,\sv_h(v))$, and
\[
 \E|\widetilde X_j-\beta_j-Z_j|
 =d_{W_1}\big(X_j-\beta_j,N(0,\sv_h(v))\big).
\]
Consequently,
\[
 \begin{split}
 |\E f(X)-\E f(\beta+(Z_j)_j)|
 &\le\cL\,\E|\widetilde X-\beta-(Z_j)_j|\\
 &\le\cL\sum_{j=1}^J
       \E|\widetilde X_j-\beta_j-Z_j|\\
 &\le\cL J\left(\frac{\mathfrak a}{\sqrt m}
                 +\frac{\mathfrak b}{m}\right),
 \end{split}
\]
which is the second case.
\end{proof}

\begin{lemma}[Central law]\label{lem:central}
For $c>0$ and $m\ge1$, $d_{W_1}\big(c(|G|-\sqrt m),N(0,c^2/2)\big)\le10c/\sqrt m$, where $G$ is standard Gaussian in $\R^m$.
\end{lemma}

\begin{proof}
Let $\mathsf d=c(|G|-\sqrt m)$ and $\mathsf y=c^2(|G|^2-m)$. As in Step~2 above, $\mathsf d-\mathsf y/(2c\sqrt m)=-\mathsf d^2/(2c\sqrt m)$, and $\E\mathsf d^2\le c^2\Var(|G|^2)/m=2c^2$, so $\E|\mathsf d-\mathsf y/(2c\sqrt m)|\le c/\sqrt m$. Moreover $\mathsf y/(2c\sqrt m)=(c/\sqrt2)W_m$, which is within $3c\sqrt{15/2}/\sqrt m<9c/\sqrt m$ of $N(0,c^2/2)$ by Lemma~\ref{lem:stein}.
\end{proof}

\begin{lemma}[Anderson]\label{lem:anderson}
Let $v\ge0$. If $\mathsf u:\R^n\to[0,\infty)$ is a bounded Borel function, radial and nonincreasing in $|s|$, then $z\mapsto(\G_v\mathsf u)(z)$ attains its maximum at $z=0$. For $v>0$, if $n\ge3$, $Z\sim N(0,vI_n)$ and $C>0$, then
\[
 \E\min\{1,C/|Z|\}\le\frac{C}{\sqrt{v(n-2)}}.
\]
\end{lemma}

\begin{proof}
For $v=0$ the first statement follows from radial monotonicity, since $\G_0$ is the identity. For $v>0$ it is Anderson's inequality~\cite{And55}: the superlevel sets of $\mathsf u$ are centred balls and the Gaussian is symmetric and unimodal. For the second assertion, radial integration gives
\[
 \E|Z|^{-2}
 =\frac{\displaystyle\int_0^\infty
             r^{n-3}e^{-r^2/(2v)}\dd r}
        {\displaystyle\int_0^\infty
             r^{n-1}e^{-r^2/(2v)}\dd r}
 =\frac1{v(n-2)}.
\]
The last equality follows by integrating the derivative of
$r^{n-2}e^{-r^2/(2v)}$ over $(0,\infty)$; both boundary values vanish
because $n>2$ and $v>0$. Since the nondegenerate Gaussian assigns zero
probability to $Z=0$, Cauchy--Schwarz yields
\[
 \E\min\{1,C/|Z|\}
 \le C\E|Z|^{-1}
 \le C\big(\E|Z|^{-2}\big)^{1/2}
 =\frac{C}{\sqrt{v(n-2)}}.
\]
\end{proof}

The semigroup bounds use curvature information, and the mode bounds use
the diameter and the eigenvalue. These estimates remain uniform as the
drift steepens, which permits the later construction of steep wings.
The regularity constants on the smooth approximating bodies are used to
justify the Bochner identity; the limiting Bochner inequality has
coefficient one. The next section constructs the terminal model using
these estimates.
\section{The terminal model and the Gaussian quotient}\label{sec:terminal}

The terminal model is a weighted pair on a strip $[-a,a]\times\R^n$ whose first mode is odd in the longitudinal variable $x$, increasing in $x$ and radially decreasing in the transverse variable $s\in\R^n$. Its normalized trace on the face $x=a$ plays the role of the profile in Stage~1 of Section~\ref{subsec:strategy}. Convexity and a two-sided eigenvalue window below one combine with a lower bound for the longitudinal variance, monotonicity, a gradient bound that improves with the curvature, and a tail estimate to give an explicit lower bound for the Gaussian quotient tending to $\sqrt e$.

\subsection{The potential}\label{subsec:terminalpot}
The potential is nearly quadratic in $x$ where the transverse measure concentrates and becomes much stiffer longitudinally far away; a correction in $|s|$ restores convexity exactly.

Fix $0<\eps<\frac12$, $k_0=1-\eps$, $a\ge2$, an integer $n\ge3$ and $\kappa\ge2$. For $r\ge0$ put
\begin{equation}\label{eq:terminalpot}
 \sat(r)=\frac{r^4}{1+r^4},\qquad k(r)=k_0+8\kappa\sat(r),\qquad
 w_T''(r)=\frac{80a^2\kappa r^2}{(1+r^4)^2},\quad w_T(0)=w_T'(0)=0,
\end{equation}
and define, on the strip $S_a=[-a,a]\times\R^n\ni(x,s)$,
\[
 F(x,s)=\tfrac12k(|s|)x^2+w_T(|s|),\qquad V_T(x,s)=\kappa|s|^2+F(x,s) .
\]
Subscripts $x$ and $r$ denote derivatives with respect to $x$ and to $r=|s|$.

\begin{proposition}\label{prop:terminalconvex}
The functions $F$ and $V_T$ are smooth, even in $x$ and radial in $s$, their second derivatives are bounded, and
\begin{enumerate}[label=(\roman*)]
\item $F-\frac{k_0}2x^2$ is convex on $S_a$; hence $D^2F\succeq\operatorname{diag}(k_0,0)$ and $D^2V_T\succeq\operatorname{diag}(k_0,2\kappa I_n)$;
\item $F\ge0$, $F(x,0)=\frac{k_0}2x^2$, $|F_x|\le a(k_0+8\kappa)$ and $|\nabla_sF|\le C_F:=64a^2\kappa$;
\item $0\le F-\frac{k_0}2x^2\le\frac{32}3a^2\kappa|s|^4$;
\item The limit $w_T'(\infty):=\lim_{r\to\infty}w_T'(r)$ is finite, $w_T'(r)\le w_T'(\infty)=5\pi\sqrt2\,a^2\kappa$, and $\dfrac{F_r}{\kappa r}\le\dfrac{5\pi\sqrt2\,a^2}r+\dfrac{16a^2}{r^6}$ for $r=|s|\ge1$.
\end{enumerate}
In particular $(S_a,V_T)$ is an admissible pair of type~\textup{(b)} with $c=2\kappa$ and $C^\flat=C_F$.
\end{proposition}

\begin{proof}
\emph{Smoothness.} Near $r=0$, $\sat$ and $w_T$ are power series in $r^4$, so $F$ is a smooth function of $(x,s)$, including on the axis $s=0$. The derivatives $\sat'$, $\sat''$, $\sat'/r$, $w_T''$ and $w_T'/r$ are bounded, so $D^2F$ is bounded.

\emph{(i).} Let $F_0=F-\frac{k_0}2x^2=4\kappa\sat(r)x^2+w_T(r)$. In the radial plane $(x,r)$,
\[
 (F_0)_{xx}=8\kappa\sat,\quad (F_0)_{xr}=8\kappa\sat'x,\quad (F_0)_{rr}=4\kappa\sat''x^2+w_T'' .
\]
Since $\sat'=4r^3/(1+r^4)^2$ and $\sat''=(12r^2-20r^6)/(1+r^4)^3$, one has $\sat'^2/\sat-\sat''/2=10r^2/(1+r^4)^2$, and the Schur complement is
\[
 (F_0)_{rr}-\frac{(F_0)_{xr}^2}{(F_0)_{xx}}=w_T''-8\kappa x^2\Big(\frac{\sat'^2}{\sat}-\frac{\sat''}2\Big)=\frac{80\kappa(a^2-x^2)r^2}{(1+r^4)^2}\ge0\qquad(|x|\le a,\ r>0).
\]
The remaining eigenvalues of the Hessian of a function that is radial in $s$ are the tangential ones, $(F_0)_r/r=(4\kappa\sat'x^2+w_T')/r\ge0$. Hence $D^2F_0\succeq0$ for $r>0$, and by continuity everywhere. Adding $\frac{k_0}2x^2$ and $\kappa|s|^2$ gives the two Hessian bounds.

\emph{(iv).} Put
\[
 \mathsf I=\int_0^\infty\frac{r^2}{(1+r^4)^2}\dd r.
\]
Since
\[
 \frac{\mathrm d}{\mathrm d r}\frac{r^3}{1+r^4}
 =\frac{3r^2-r^6}{(1+r^4)^2}
\]
and $r^3/(1+r^4)$ vanishes at both endpoints, integration by parts gives
\[
 4\mathsf I
 =\int_0^\infty\frac{r^2}{1+r^4}\dd r
 =\int_0^\infty\frac1{1+u^4}\dd u,
\]
where the last equality uses $u=1/r$. An antiderivative of
$(1+u^4)^{-1}$ on $[0,\infty)$ is
\[
 \begin{split}
 \mathsf A(u)
 &=\frac1{4\sqrt2}
       \log\frac{u^2+\sqrt2u+1}{u^2-\sqrt2u+1}\\
 &\quad+\frac1{2\sqrt2}
       \big(\arctan(\sqrt2u+1)+\arctan(\sqrt2u-1)\big).
 \end{split}
\]
Differentiation verifies $\mathsf A'(u)=(1+u^4)^{-1}$, while
$\mathsf A(0)=0$ and
$\lim_{u\to\infty}\mathsf A(u)=\pi/(2\sqrt2)$. Therefore
\[
 \mathsf I=\frac{\pi}{8\sqrt2}=\frac{\pi\sqrt2}{16},\qquad
 w_T'(\infty)
 =80a^2\kappa\mathsf I=5\pi\sqrt2\,a^2\kappa.
\]
The derivative $w_T'$ is increasing because $w_T''\ge0$.
For $r\ge1$, $\sat'(r)\le4/r^5$, so
\[
 F_r=4\kappa\sat'(r)x^2+w_T'(r)
 \le\frac{16\kappa a^2}{r^5}+w_T'(\infty).
\]

\emph{(ii).} $F\ge0$ since $w_T\ge0$; $\sat(0)=w_T(0)=0$ gives $F(x,0)=\frac{k_0}2x^2$; and $|F_x|=k(r)|x|\le a(k_0+8\kappa)$. Next $\sat'\le4$ and $w_T'\le w_T'(\infty)<23a^2\kappa$ by~(iv), so $|\nabla_sF|=|F_r|\le39a^2\kappa\le C_F$.

\emph{(iii).} $\sat\le r^4$ and $w_T''\le80a^2\kappa r^2$ give $F_0\le4\kappa a^2r^4+\frac{20}3a^2\kappa r^4$.
\end{proof}

Property~(i) gives the curvature behind the spectral gap; (ii) makes the strip admissible and supplies the Lipschitz constants of all later potentials; (iii) measures the deviation of $V_T$ from a product potential near the axis; and~(iv) is the growth bound behind the tail estimate of Proposition~\ref{prop:tail}.

\subsection{Spectrum and variance}
Let $\mu_T$ be the probability of $(S_a,V_T)$. Let $v_{\rm tr}$ be the variance of the probability proportional to $e^{-k_0x^2/2}$ on $[-a,a]$, and put
\begin{equation}\label{eq:Lambdaeps}
 b_a=a\sqrt{k_0},\qquad \Lambda_\eps=\frac{k_0}{(1-\eps/4)^2}<1,\qquad \varpi_T=\frac{8a^2n(n+2)}{3\kappa}.
\end{equation}

The first eigenvalue must lie in a window $[k_0,\Lambda_\eps]$ below one, and the longitudinal variance must be at least $\Lambda_\eps^{-1}$. The variance bound is what later certifies, without computing any eigenfunction, that every lifted model still has an eigenvalue below one.

\begin{proposition}\label{prop:terminalspec}
Assume $b_a\ge1$, $b_ae^{(1-b_a^2)/2}\le\eps/4$ and $\varpi_T\le\eps/4$. Then
\begin{equation}\label{eq:terminalvar}
 \int x^2\dd\mu_T\ge v_{\rm tr}(1-\varpi_T)\ge\Lambda_\eps^{-1}.
\end{equation}
The first positive eigenvalue $\lambda_T$ of $(S_a,V_T)$ is simple, its eigenfunctions are odd in $x$, $k_0\le\lambda_T\le\Lambda_\eps$, and $\lambda_2-\lambda_T\ge2k_0-\Lambda_\eps>0$.
\end{proposition}

\begin{proof}
\emph{Step 1: the truncated variance.} For the standard normal law truncated to $[-b,b]$ the variance is $1-2be^{-b^2/2}/\int_{-b}^be^{-u^2/2}\dd u$, and $\int_{-b}^be^{-u^2/2}\dd u\ge2e^{-1/2}$ for $b\ge1$. With $b=b_a$ and the scaling $x=u/\sqrt{k_0}$, $k_0v_{\rm tr}\ge1-b_ae^{(1-b_a^2)/2}\ge1-\eps/4$.

\emph{Step 2: the perturbation.} Let $\mu_{\rm ref}$ be the product of the probability proportional to $e^{-k_0x^2/2}$ on $[-a,a]$ and the Gaussian of covariance $(2\kappa)^{-1}I_n$ in $s$, so that $\mu_T$ has density proportional to $e^{-F_0}$ with respect to $\mu_{\rm ref}$, where $F_0=F-\frac{k_0}2x^2$. By Proposition~\ref{prop:terminalconvex}(iii), $0\le F_0\le\overline F_0:=\frac{32}3a^2\kappa|s|^4$, and $\E_{\mu_{\rm ref}}\overline F_0=\frac{32}3a^2\kappa\cdot\frac{n(n+2)}{4\kappa^2}=\varpi_T$. Since $\E_{\mu_{\rm ref}}e^{-F_0}\le1$, $e^{-F_0}\ge1-\overline F_0$, and $x$ and $s$ are independent under $\mu_{\rm ref}$,
\[
 \int x^2\dd\mu_T=\frac{\E_{\mu_{\rm ref}}(x^2e^{-F_0})}{\E_{\mu_{\rm ref}}e^{-F_0}}\ge\E_{\mu_{\rm ref}}\big[x^2(1-\overline F_0)\big]=v_{\rm tr}(1-\varpi_T)\ge\frac{(1-\eps/4)^2}{k_0}.
\]

\emph{Step 3: the window and the gap.} The odd function $x$ belongs to $H^1(\mu_T)$ and has energy one, so its Rayleigh quotient is at most $\Lambda_\eps$. Proposition~\ref{prop:terminalconvex}(i) gives $D^2V_T\succeq\operatorname{diag}(k_0,2\kappa I_n)$ with $2\kappa>2k_0$, so Lemma~\ref{lem:gaps} applies with $k_\perp=2k_0>1>\Lambda_\eps$.
\end{proof}

The window $k_0\le\lambda_T\le\Lambda_\eps<1$ keeps the reaction factor $e^{\lambda_T/2}$ at least $e^{k_0/2}$, and the variance bound is propagated through the lifts of Section~\ref{sec:lifts}, where it certifies the eigenvalue bound at every level.

\subsection{Monotonicity of the ground state}
The terminal mode attains its maximum at the point $(a,0)$, and its face trace is radially decreasing. This identifies the maximum without computing it and makes the trace an envelope for the whole mode.

\begin{proposition}\label{prop:terminalmono}
Under the assumptions of Proposition~\ref{prop:terminalspec}, let $\Phi$ be the normalized mode of $\lambda_T$, signed so that $\Phi\ge0$ on $\{x\ge0\}$. Then $\Phi$ is smooth on $S_a$, radial in $s$ and bounded, $\partial_x\Phi\ge0$ on $S_a$, and $\partial_r\Phi\le0$ on $\{x\ge0\}$, where $r=|s|$. Consequently
\[
 M_T:=\Phi(a,0)=\|\Phi\|_\infty\ge1,\qquad g(s):=\frac{\Phi(a,s)}{M_T},
\]
the function $g$ is radial and nonincreasing with $0\le g\le g(0)=1$,
and $|\Phi(x,s)|\le M_Tg(s)$ for all $(x,s)\in S_a$. Write $\Phat=\Phi/M_T$, so that $\|\Phat\|_\infty=1$.
\end{proposition}

\begin{proof}
The eigenvalue $\lambda_T$ is simple and $V_T$ is invariant under rotations of $s$, so $\Phi$ is radial in $s$; it is smooth up to the faces by elliptic regularity.

\emph{Step 1: truncation.} For $R\ge1$ let $K_R=[-a,a]\times B_R$, $K_R^+=[0,a]\times B_R$ and $\mu_R=\mu_T(\,\cdot\mid K_R)$. The odd spectrum of the bounded pair $(K_R,V_T)$ is the spectrum of the mixed problem on $K_R^+$ with Dirichlet condition on $\{x=0\}$ and Neumann condition elsewhere; its ground state is simple and positive in the interior. Let $\lambda_R$ be the ground state eigenvalue and $\Phi_R$ the odd extension of the positive ground state, normalized in $L^2(\mu_R)$. For global $L^2$ comparisons, let $\widetilde\Phi_R$ equal $\Phi_R$ on $K_R$ and zero off $K_R$; Sobolev comparisons below use restrictions to fixed $K_{R'}$ with $R>R'$, not the zero extensions. The claim is that $\lambda_R\to\lambda_T$, $\widetilde\Phi_R\to\Phi$ in $L^2(\mu_T)$, and $\Phi_R\to\Phi$ in $C^1$ on compact subsets of $S_a$ as $R\to\infty$. First, the restriction of $\Phi$ to $K_R$ is an odd trial function whose Rayleigh quotient tends to $\lambda_T$, so $\limsup\lambda_R\le\lambda_T$. Second, inequality~\eqref{eq:moment}, valid on $K_R$, gives $\kappa\int|s|^2\Phi_R^2\dd\mu_R\le n+1+C_F^2/(2\kappa)+2\lambda_R/\kappa$, so the measures $\Phi_R^2\dd\mu_R$ are tight. Third, along any sequence $R_j\to\infty$, the restrictions of $\Phi_{R_j}$ to $K_{R'}$ are bounded in $H^1(K_{R'},\mu_T)$ for every fixed $R'$ and all sufficiently large $j$. Rellich's theorem and a diagonal extraction give convergence weakly in $H^1(K_{R'},\mu_T)$ and strongly in $L^2(K_{R'},\mu_T)$ for each fixed $R'$. Tightness then gives strong convergence of the zero extensions $\widetilde\Phi_{R_j}$ in $L^2(\mu_T)$ to a limit $\Phi_\infty$; since $\|\widetilde\Phi_{R_j}\|_{L^2(\mu_T)}^2=\mu_T(K_{R_j})\to1$, the limit has norm one. After a further subsequence, $\lambda_{R_j}\to\lambda_\infty\le\lambda_T$. Weak lower semicontinuity on the exhaustion by $K_{R'}$ gives $\Phi_\infty\in H^1(\mu_T)$; the limit is odd and nonnegative on $\{x\ge0\}$. For every smooth $\eta$ with bounded support, $\int\nabla\Phi_{R_j}\cdot\nabla\eta\dd\mu_T=\lambda_{R_j}\int\Phi_{R_j}\eta\dd\mu_T$ as soon as $K_{R_j}$ contains the support, and such $\eta$ are dense in $H^1(\mu_T)$; hence $\Phi_\infty$ is an odd eigenfunction with eigenvalue $\lambda_\infty\le\lambda_T$. Since $\lambda_T$ is the first positive eigenvalue and is simple, $\lambda_\infty=\lambda_T$ and $\Phi_\infty=\Phi$. On every compact subcylinder of $S_a$ the local elliptic bounds are uniform for all sufficiently large $R_j$: the transverse walls lie outside a fixed larger subcylinder, the coefficients there are fixed, and the eigenvalues and local $H^1$ norms are bounded. Across the flat Neumann faces one reflects the equation and the positive weight evenly, as in the regularity argument of Lemma~\ref{lem:barrier}. The local $H^2$ estimate followed by the $W^{2,\mathsf p}$ bootstrap on smaller patches gives uniform $W^{2,\mathsf p}$ bounds for some finite $\mathsf p>n+1$. Choosing $0<\alpha_{\rm loc}<1-(n+1)/\mathsf p$, Sobolev embedding gives a uniform $C^{1,\alpha_{\rm loc}}$ bound (the first derivatives are $\alpha_{\rm loc}$-H\"older continuous), and compactness in $C^1$ together with the already identified $L^2$ limit gives the asserted $C^1$ convergence, up to the flat faces. It therefore suffices to prove $\partial_x\Phi_R\ge0$ and $\partial_r\Phi_R\le0$ on $K_R^+$.

\emph{Step 2: a parabolic problem.} Fix $R$, let $L_R$ be the operator $L_{V_T}$ of the pair $(K_R,V_T)$ and $\mathsf u(t)=e^{-tL_R}\mathsf u_0$ with $\mathsf u_0(x,s)=\sin(\pi x/(2a))$. The function $\mathsf u_0$ is smooth, odd, and has vanishing normal derivative on $\partial K_R$, so it belongs to the domain of $L_R$, and $\mathsf u\in C([0,\infty);H^1(\mu_R))$. Each $\mathsf u(t)$ is odd in $x$ and radial in $s$, and $\Lip(\mathsf u(t))\le\pi/(2a)$ by~\eqref{eq:gradcontr}. By parabolic regularity, $\mathsf u$ is a classical solution of $\partial_t\mathsf u=-L_R\mathsf u$, smooth for $t>0$ on $K_R$ away from the edges $\{\pm a\}\times\partial B_R$, with vanishing normal derivative on the smooth part of $\partial K_R$. Let
\[
 \mathsf p_1=\partial_x\mathsf u,\qquad\mathsf p_2=-\partial_r\mathsf u .
\]
On radial functions, $-L_R=\partial_{xx}+\partial_{rr}+\big(\frac{n-1}r-2\kappa r-F_r\big)\partial_r-k(r)x\,\partial_x$, and $F_{xr}=k'(r)x$. Differentiating the equation in $x$ and in $r$ gives, for $r>0$,
\begin{equation}\label{eq:coop}
 \partial_t\mathsf p_1=-L_R\mathsf p_1-k\,\mathsf p_1+k'x\,\mathsf p_2,\qquad
 \partial_t\mathsf p_2=-L_R\mathsf p_2-\Big(\frac{n-1}{r^2}+2\kappa+F_{rr}\Big)\mathsf p_2+k'x\,\mathsf p_1 .
\end{equation}
The coupling coefficient $k'x=8\kappa\sat'x$ is nonnegative and bounded on $K_R^+$, so the system is cooperative there. On $\partial K_R^+$, away from the edges: at $x=0$, $\mathsf u=0$ gives $\mathsf p_2=0$ and, by oddness, $\partial_x\mathsf p_1=\partial_{xx}\mathsf u=0$; at $x=a$, $\mathsf p_1=0$ and $\partial_x\mathsf p_2=0$; at $r=R$, $\mathsf p_2=0$ and $\partial_r\mathsf p_1=0$. Near the axis $r=0$, $\mathsf u$ is a smooth function of $(x,s)$, so, for a finite local constant $C_{\rm ax}>0$, $\mathsf p_2$ is Lipschitz and $|\mathsf p_2|\le C_{\rm ax}r$.

\emph{Step 3: positivity.} Let $\mathsf p_1^-=\min\{\mathsf p_1,0\}$ and $\mathsf p_2^-=\min\{\mathsf p_2,0\}$; both are bounded by $\frac{\pi}{2a}$ in absolute value. The cutoffs needed at the edges and on the axis can be constructed
explicitly. In this step $a,n,R$ are fixed. Let $\omega_n=|B_1(0)|$
denote the volume of the unit ball in $\R^n$, and let
\[
 \mathsf E_R=\{0,a\}\times\partial B_R,
 \qquad
 \mathsf A_R=[0,a]\times\{0\},
\]
and put $d_{\mathsf E_R}(x,s)=\dist((x,s),\mathsf E_R)$.
For a sufficiently small $0<\epsilon_{\rm c}<1/4$, define
\[
 \mathsf b_{\epsilon_{\rm c}}(\mathsf r)=
 \begin{cases}
 0,&0\le\mathsf r\le\epsilon_{\rm c}^{2},\\
 \displaystyle
 \frac{\log(\mathsf r/\epsilon_{\rm c}^{2})}
      {\log(1/\epsilon_{\rm c})},
       &\epsilon_{\rm c}^{2}<\mathsf r<\epsilon_{\rm c},\\
 1,&\mathsf r\ge\epsilon_{\rm c},
 \end{cases}
\]
and
\[
 \mathsf q_{\epsilon_{\rm c}}(r)=
 \begin{cases}
 0,&0\le r\le\epsilon_{\rm c},\\
 (r-\epsilon_{\rm c})/\epsilon_{\rm c},
       &\epsilon_{\rm c}<r<2\epsilon_{\rm c},\\
 1,&r\ge2\epsilon_{\rm c}.
 \end{cases}
\]
Put $C_{\rm edge}:=\pi n\omega_n R^{n-1}$. Near the edge at $x=0$, its distance is
$\sqrt{x^2+(R-r)^2}$, where $r=|s|$; near the edge at $x=a$, it is
$\sqrt{(a-x)^2+(R-r)^2}$. Radial integration in $s$ gives the volume
element $n\omega_n r^{n-1}\dd r\dd x$. Bounding $r^{n-1}$ by
$R^{n-1}$ and using polar coordinates in the inward quadrant formed
by $x$ (or $a-x$) and $R-r$ shows that the two distance shells
together have volume at most $C_{\rm edge}\mathsf r\dd\mathsf r$.
The two edge neighbourhoods are disjoint at the scales used here
because $a\ge2$ and $\epsilon_{\rm c}<1/4$.
Since distance is $1$-Lipschitz,
\[
 \int_{K_R^+}
   \big|\nabla\big(\mathsf b_{\epsilon_{\rm c}}
                      (d_{\mathsf E_R})\big)\big|^2\dd x\dd s
 \le\frac{C_{\rm edge}}{\log^2(1/\epsilon_{\rm c})}
       \int_{\epsilon_{\rm c}^{2}}^{\epsilon_{\rm c}}
                    \frac{\dd\mathsf r}{\mathsf r}
 =\frac{C_{\rm edge}}{\log(1/\epsilon_{\rm c})}.
\]
For the axis cutoff, direct integration over
$[0,a]\times B_{2\epsilon_{\rm c}}$ gives
\[
 \int_{K_R^+}|\nabla\mathsf q_{\epsilon_{\rm c}}(|s|)|^2\dd x\dd s
 \le\epsilon_{\rm c}^{-2}\,a\omega_n(2\epsilon_{\rm c})^n
 =2^na\omega_n\epsilon_{\rm c}^{n-2}.
\]
Both bounds tend to zero because $n\ge3$. The product
\[
 \vartheta_{\epsilon_{\rm c}}(x,s)
 =\mathsf b_{\epsilon_{\rm c}}(d_{\mathsf E_R}(x,s))
       \mathsf q_{\epsilon_{\rm c}}(|s|)
\]
is Lipschitz, lies between zero and one, and vanishes near the edges
and the axis. It tends to one at every point outside
$\mathsf E_R\cup\mathsf A_R$, and
\[
 \int_{K_R^+}|\nabla\vartheta_{\epsilon_{\rm c}}|^2\dd x\dd s
 \le\frac{2C_{\rm edge}}{\log(1/\epsilon_{\rm c})}
        +2^{n+1}a\omega_n\epsilon_{\rm c}^{n-2}
 \longrightarrow0.
\]
The density of $\mu_R$ is bounded above on the fixed compact set $K_R$,
so the same limit holds with $\dd\mu_R$ in place of $\dd x\dd s$.
Choosing a sequence $\epsilon_{{\rm c},j}\downarrow0$ and putting
$\vartheta_j=\vartheta_{\epsilon_{{\rm c},j}}$ gives the cutoffs used
in the integrations by parts below. Those integrations take place away
from the edges and the axis, where the derivative system is smooth and
satisfies the boundary conditions of Step~2.

Put
\[
 c_-:=\sup_{K_R^+}\max\{0,-F_{rr}\},\qquad
 c_+:=\sup_{K_R^+}k'(r)x.
\]
These are finite. In fact $F_{rr}\ge0$ by
Proposition~\ref{prop:terminalconvex}(i), so $c_-=0$.

Multiply the first equation in~\eqref{eq:coop} by $\vartheta_j^2\mathsf p_1^-$, the second by $\vartheta_j^2\mathsf p_2^-$, and integrate over $K_R^+$ against $\mu_R$. The boundary terms vanish by the conditions listed above. Moreover $-\int\nabla(\vartheta_j^2\mathsf p_1^-)\cdot\nabla\mathsf p_1\dd\mu_R\le2\int|\nabla\vartheta_j|^2(\mathsf p_1^-)^2\dd\mu_R$, and similarly for $\mathsf p_2^-$; $-k\,\mathsf p_1^-\mathsf p_1=-k(\mathsf p_1^-)^2\le0$; $-(\frac{n-1}{r^2}+2\kappa+F_{rr})(\mathsf p_2^-)^2\le c_-(\mathsf p_2^-)^2$; and $k'x\,\mathsf p_1^-\mathsf p_2\le k'x\,\mathsf p_1^-\mathsf p_2^-$, $k'x\,\mathsf p_2^-\mathsf p_1\le k'x\,\mathsf p_1^-\mathsf p_2^-$ because $\mathsf p_1^-,\mathsf p_2^-\le0$, $\mathsf p_2\ge\mathsf p_2^-$ and $\mathsf p_1\ge\mathsf p_1^-$. With $\mathsf Y_j(t)=\int\vartheta_j^2\big((\mathsf p_1^-)^2+(\mathsf p_2^-)^2\big)\dd\mu_R$, for $0<t_1<t_2$,
\[
 \mathsf Y_j(t_2)\le\mathsf Y_j(t_1)+\int_{t_1}^{t_2}\Big[4\int|\nabla\vartheta_j|^2\big((\mathsf p_1^-)^2+(\mathsf p_2^-)^2\big)\dd\mu_R+2(c_-+c_+)\mathsf Y_j(t)\Big]\dd t .
\]
Let $j\to\infty$ and then $t_1\to0$: since $\nabla\mathsf u(t_1)\to\nabla\mathsf u_0$ in $L^2(\mu_R)$, $\mathsf p_1(0)=\frac\pi{2a}\cos\frac{\pi x}{2a}\ge0$ on $K_R^+$ and $\mathsf p_2(0)=0$, the limit $\mathsf Y(t)=\int\big((\mathsf p_1^-)^2+(\mathsf p_2^-)^2\big)\dd\mu_R$ satisfies $\mathsf Y(t_2)\le2(c_-+c_+)\int_0^{t_2}\mathsf Y$, and Gr\"onwall's lemma gives $\mathsf Y\equiv0$. Hence $\mathsf p_1\ge0$ and $\mathsf p_2\ge0$ on $K_R^+$ for all $t>0$. This is the weak maximum principle for cooperative systems; compare~\cite[Chapter~3, Section~8]{PW84}.

\emph{Step 4: long time.} The functions $\mathsf u_0$ and $\Phi_R$ have the same sign on both half-cylinders and are nonzero, so
\[
 c_R:=\int\mathsf u_0\Phi_R\dd\mu_R>0.
\]
Expanding $\mathsf u_0$ in the odd eigenfunctions of $(K_R,V_T)$ gives $e^{\lambda_Rt}\mathsf u(t)\to c_R\Phi_R$ in $H^1(\mu_R)$. The inequalities $\partial_x\mathsf u\ge0$ and $\partial_r\mathsf u\le0$ pass to the limit, so $\partial_x\Phi_R\ge0$ and $\partial_r\Phi_R\le0$ on $K_R^+$, and Step~1 gives the same for $\Phi$ on $\{x\ge0\}$; by oddness $\partial_x\Phi\ge0$ on all of $S_a$. For $x\ge0$ this gives $0\le\Phi(x,s)\le\Phi(a,s)\le\Phi(a,0)$, so $\Phi$ is bounded with $\|\Phi\|_\infty=\Phi(a,0)$ and $|\Phi(x,s)|\le\Phi(a,|s|)$. Finally $M_T\ge(\int\Phi^2\dd\mu_T)^{1/2}=1$.
\end{proof}

Monotonicity identifies the two maxima that enter the quotient: the maximum of the mode over the strip is $M_T=\Phi(a,0)$, and on the face $x=a$ the mode is the radial nonincreasing profile $M_Tg$.

\subsection{Gradient constant and tail}
Two estimates of the trace enter the Gaussian quotient: a Lipschitz bound, which keeps the interior average close to one, and a tail bound, which makes boundary averages small. The Lipschitz bound uses the curvature $k_0$ and is chosen before the dimension $n$, which avoids any circularity.

\begin{proposition}\label{prop:Geps}
Under the assumptions of Proposition~\ref{prop:terminalspec}, let $\gG>0$ be defined by
\begin{equation}\label{eq:Geps}
 \gG^2=\Lambda_\eps\Big(\frac{\Lambda_\eps}{\Lambda_\eps-k_0}\Big)^{(\Lambda_\eps-k_0)/k_0}.
\end{equation}
Then $\Lip(\Phi)\le\gG M_T$, $k_0\le\gG^2<e\Lambda_\eps<e$, so $\gG<2$, and $\gG\to1$ as $\eps\downarrow0$. Consequently $\Lip(g)\le\gG$ and
\begin{equation}\label{eq:glower}
 g(s)\ge1-\gG|s| .
\end{equation}
\end{proposition}

\begin{proof}
Write $\Lambda=\Lambda_\eps$. By Proposition~\ref{prop:terminalconvex}(i), $D^2V_T\succeq k_0I$, and $\Phi$ is bounded by Proposition~\ref{prop:terminalmono}; so~\eqref{eq:curvgrad} with $\rho=k_0$ gives $\Lip(\Phi)^2/M_T^2\le k_0e^{2\lambda_Tt}/(e^{2k_0t}-1)\le k_0e^{2\Lambda t}/(e^{2k_0t}-1)$ for every $t>0$. With $\mathsf x=e^{2k_0t}$ the right side is $k_0\mathsf x^{\Lambda/k_0}/(\mathsf x-1)$, minimized at $\mathsf x=\Lambda/(\Lambda-k_0)$, where it equals $\gG^2$. With $\mathsf z=(\Lambda-k_0)/k_0$, $\gG^2=\Lambda(1+1/\mathsf z)^{\mathsf z}$, and $1\le(1+1/\mathsf z)^{\mathsf z}<e$ with $(1+1/\mathsf z)^{\mathsf z}\to1$ as $\mathsf z\to0$; moreover $\Lambda\ge k_0$. Finally $g(0)=1$.
\end{proof}

\begin{proposition}\label{prop:tail}
Under the assumptions of Proposition~\ref{prop:terminalspec}, put $C_a:=4a^3\gG\le8a^3$. Then
\begin{equation}\label{eq:gtail}
 0\le g(s)\le\min\Big\{1,\frac{C_a}{|s|}\Big\}.
\end{equation}
At $s=0$ the right-hand side is understood as one.
\end{proposition}

\begin{proof}
\emph{Step 1: a supersolution.} Let $k_\infty=k_0+8\kappa$ and let $\psi_\infty=\psi_{k_\infty}$ be the function of Lemma~\ref{lem:oned}, with eigenvalue $\lambda^{\rm DN}(k_\infty)>k_\infty$. For $f(x,s)=\psi_\infty(x)/r$, $r=|s|>0$, a direct computation, using $-\Delta_s(1/r)=(n-3)/r^3$, gives
\[
 \frac{L_{V_T}f}f=\lambda^{\rm DN}(k_\infty)-(k_\infty-k(r))\frac{x\psi_\infty'}{\psi_\infty}+\frac{n-3}{r^2}-2\kappa-\frac{F_r}r
 \ge k(r)-2\kappa-\frac{F_r}r ,
\]
because $k_\infty\ge k(r)$, $0\le x\psi'_\infty/\psi_\infty\le1$ and $n\ge3$. Let $r_\sharp=4a^2\ge16$. For $r\ge r_\sharp$, $\sat(r)\ge\frac{256}{257}$, and Proposition~\ref{prop:terminalconvex}(iv) gives $F_r/(\kappa r)\le\frac{5\pi\sqrt2}4+\frac1{256}$, so
\[
 \frac{L_{V_T}f}f\ge k_0+\kappa\Big(\frac{2048}{257}-2-\frac{5\pi\sqrt2}4-\frac1{256}\Big)>k_0+\frac25\kappa>1>\lambda_T,
\]
where $\pi<\frac{22}7$ and $\sqrt2<\frac{99}{70}$ give $\frac{2048}{257}-2-\frac{1089}{196}-\frac1{256}>\frac25$, and $\kappa\ge2$.

\emph{Step 2: comparison.} Let $\mathsf E=\{0\le x\le a,\ r\ge r_\sharp\}$ and put $\mathsf c=4a^3\gG M_T$. On the interface $r=r_\sharp$, Proposition~\ref{prop:Geps}, $\Phi(0,s)=0$ and $\psi_\infty(x)\ge x/a$ give $\Phi\le\gG M_Tx\le a\gG M_T\psi_\infty(x)=\mathsf cf$. For a scalar $u$ write $u_+=\max\{u,0\}$. Let $\mathsf z=(\Phi-\mathsf cf)_+$ on $\mathsf E$, extended by zero. It belongs to $H^1(\mu_T)$, is bounded, and vanishes at $x=0$ and on the interface. Testing the weak eigenvalue equation of $\Phi$ with $\mathsf z$, and integrating $\nabla f\cdot\nabla\mathsf z$ by parts on $\mathsf E$, where the boundary term at $x=a$ vanishes because $\psi_\infty'(a)=0$, gives
\[
 \int_{\mathsf E}|\nabla\mathsf z|^2\dd\mu_T=\int_{\mathsf E}\big(\lambda_T\Phi-\mathsf cL_{V_T}f\big)\mathsf z\dd\mu_T\le\lambda_T\int_{\mathsf E}\mathsf z^2\dd\mu_T ,
\]
since $L_{V_T}f\ge\lambda_Tf$ and $\mathsf cf\mathsf z\ge0$. For each fixed $s$, the density of $\mu_T$ in $x$ is proportional to $e^{-k(r)x^2/2}$ and $\mathsf z(\cdot,s)$ vanishes at $x=0$, so Lemma~\ref{lem:oned} gives $\int_0^a|\partial_x\mathsf z|^2e^{-k(r)x^2/2}\dd x\ge k(r)\int_0^a\mathsf z^2e^{-k(r)x^2/2}\dd x$. Since $k(r)\ge k(r_\sharp)>1>\lambda_T$ on $\mathsf E$, this forces $\mathsf z=0$. So $g(s)\le\mathsf cf(a,s)/M_T=4a^3\gG/|s|$ for $|s|\ge r_\sharp$. For $|s|\le r_\sharp$ the bound $C_a/|s|$ is at least $a\gG\ge a\sqrt{k_0}=b_a\ge1\ge g$.
\end{proof}

The two estimates are complementary:~\eqref{eq:glower} keeps Gaussian averages of $g$ close to one when the variance is small compared with $\gG^{-2}/n$, while~\eqref{eq:gtail} makes them small as soon as the variance times $n-2$ is large compared with $C_a^2$.

\subsection{The Gaussian quotient}\label{subsec:gaussquot}
The terminal estimates now give the limiting quotient of Stage~1. The interior variance is $2^{-d}=(2\kappa)^{-1}$, produced by $d$ nested lifts, and the boundary variance follows the recursion~\eqref{eq:vrec} of the transported caps (Section~\ref{sec:heat}).

Let $d\ge1$ be an integer with $\kappa=2^{d-1}$, let $\hs=\sqrt{d+1}$, and define, for $0\le t\le\frac12$ and with $\sv_h$ as in~\eqref{eq:sv},
\begin{equation}\label{eq:vrec}
 v_0(t)=2t,\qquad v_l(t)=\sv_{\hs}\big(v_{l-1}(t)\big)=v_{l-1}(t)-\frac{v_{l-1}(t)^2}{2\hs^2}\quad(1\le l\le d).
\end{equation}
Define the Gaussian numerator and denominator
\begin{equation}\label{eq:AB}
 A_*=e^{\lambda_T/2}(\G_{2^{-d}}g)(0),\qquad
 B_*=\max\Big\{1,\ \sup_{0<t\le1/2}\ \sup_{z\in\R^n}e^{\lambda_Tt}(\G_{v_d(t)}g)(z)\Big\}.
\end{equation}

\begin{proposition}\label{prop:gaussquot}
Assume the hypotheses of Proposition~\ref{prop:terminalspec}, $\kappa=2^{d-1}$, and
\begin{equation}\label{eq:nkappa}
 n-2\ge\frac{16e^{\Lambda_\eps}a^6\gG^2}{\eps},\qquad \kappa\ge\frac{\gG^2n}{2\eps^2}.
\end{equation}
Then $t\le v_d(t)\le v_l(t)\le2t\le1$ for $0\le t\le\frac12$ and $0\le l\le d$, and
\[
 A_*\ge e^{k_0/2}\Big(1-\gG\sqrt{\tfrac n{2\kappa}}\Big)\ge e^{k_0/2}(1-\eps),\qquad B_*\le e^{\Lambda_\eps\eps},\qquad
 \frac{A_*}{B_*}\ge e^{k_0/2-\Lambda_\eps\eps}(1-\eps).
\]
\end{proposition}

\begin{proof}
\emph{Step 1: the recursion.} The sequence $v_l$ is nonincreasing in $l$ and $v_0=2t\le1$, so $v_l\ge v_{l-1}(1-\frac1{2(d+1)})$ and, by Bernoulli's inequality, $v_d(t)\ge2t(1-\frac d{2(d+1)})\ge t$.

\emph{Step 2: the numerator.} Let $Z\sim N(0,(2\kappa)^{-1}I_n)$. Since $2^{-d}=1/(2\kappa)$,~\eqref{eq:glower} and Jensen's inequality give $(\G_{2^{-d}}g)(0)\ge1-\gG\,\E|Z|\ge1-\gG\sqrt{n/(2\kappa)}$, and the second condition in~\eqref{eq:nkappa} bounds the loss by $\eps$. Also $\lambda_T\ge k_0$.

\emph{Step 3: the denominator.} For $t\le\eps$, $e^{\lambda_Tt}(\G_{v_d(t)}g)(z)\le e^{\Lambda_\eps\eps}$ because $g\le1$. For $\eps\le t\le\frac12$, the function $\min\{1,C_a/|s|\}$ dominates $g$ and is radial and nonincreasing, so Lemma~\ref{lem:anderson} and $v_d(t)\ge t\ge\eps$ give
\[
 e^{\lambda_Tt}(\G_{v_d(t)}g)(z)\le e^{\Lambda_\eps/2}\frac{4a^3\gG}{\sqrt{\eps(n-2)}}\le1 ,
\]
by the first condition in~\eqref{eq:nkappa}.
\end{proof}

\begin{lemma}[Terminal parameters for a target]\label{lem:terminalparams}
Let $1<q<\sqrt e$ and define, in this order,
\[
 \eps=\min\Big\{\frac14,\frac17\log\frac{\sqrt e}q\Big\},\qquad k_0=1-\eps,\qquad
 a=1+\Big\lceil k_0^{-1/2}\max\big\{2,\sqrt{4\log(4\sqrt e/\eps)}\big\}\Big\rceil,
\]
\[
 n=3+\Big\lceil\frac{16e^{\Lambda_\eps}a^6\gG^2}\eps\Big\rceil,\quad
 \kappa_\sharp=\max\Big\{2,\frac{\gG^2n}{2\eps^2},\frac{32a^2n(n+2)}{3\eps}\Big\},\quad
 d=2+\lceil\log_2\kappa_\sharp\rceil,\quad\kappa=2^{d-1}.
\]
Then all hypotheses of Propositions~\ref{prop:terminalspec}--\ref{prop:gaussquot} hold, and
\[
 \frac{A_*}{B_*}\ge\frac{e^{k_0/2}(1-\eps)}{e^{\Lambda_\eps\eps}}\ge\sqrt e\,e^{-7\eps/2}\ge\sqrt{q\sqrt e}>q .
\]
\end{lemma}

\begin{proof}
Here $b_a=a\sqrt{k_0}\ge\max\{2,\sqrt{4\log(4\sqrt e/\eps)}\}$, and $\log b\le b^2/4$ for $b>0$, so $b_ae^{(1-b_a^2)/2}\le e^{1/2-b_a^2/4}\le\eps/4$. Also $a\ge2$, $\kappa\ge2\kappa_\sharp\ge4$, which gives $\varpi_T\le\eps/4$ and the second condition of~\eqref{eq:nkappa}, and the first condition holds by the choice of $n$. For the final chain use $\Lambda_\eps<1$ and $\log(1-\eps)\ge-2\eps$ for $\eps\le\frac12$: the exponent $\frac{k_0}2-\Lambda_\eps\eps+\log(1-\eps)$ is at least $\frac12-\frac\eps2-\eps-2\eps$, and $e^{-7\eps/2}\ge(q/\sqrt e)^{1/2}$ by the choice of $\eps$.
\end{proof}

\begin{remark}[The concrete target $8/5$]\label{rem:85}
For Corollary~\ref{cor:B} the following parameters are used instead of those of Lemma~\ref{lem:terminalparams}:
\[
 \eps=\tfrac1{100},\quad k_0=\tfrac{99}{100},\quad a=4,\quad n=18\,111\,314,\quad d=64,\quad\kappa=2^{63},\quad
 \Lambda_\eps=\tfrac{17600}{17689}.
\]
Appendix~\ref{app:certificate} certifies, by exact rational arithmetic, all hypotheses of Propositions~\ref{prop:terminalspec}--\ref{prop:gaussquot}, together with
\[
 A_*\ge e^{k_0/2}\Big(1-\gG\sqrt{\tfrac n{2\kappa}}\Big)>A_-:=\frac{164049}{100000},\qquad B_*\le e^{\Lambda_\eps\eps}<B_+:=\frac{101}{100}.
\]
\end{remark}

\begin{remark}[Why several layers: a heuristic]\label{rem:domination}
The following observation motivates the nested construction and is not used in the proofs. If $\Sigma_1\succeq\Sigma_2\succeq0$ are covariance matrices, then the Gaussian convolutions satisfy $\G_{\Sigma_1}=\G_{\Sigma_1-\Sigma_2}\G_{\Sigma_2}$, so $\sup_z\G_{\Sigma_1}f(z)\le\sup_z\G_{\Sigma_2}f(z)$ for bounded $f$. Hence, in a Gaussian quotient as in Stage~1, if the boundary law at some time $t_0<T$ has covariance dominated by the interior covariance at time $T$, the quotient is at most $e^{\lambda(T-t_0)}$. With a single layer of recentred norms the interior variance at time $T$ is about $T$, one half of $2T$, while the boundary variance at time $t_0$ is at most $2t_0$; the comparison then applies with $t_0\approx T/2$ and suggests the cap $e^{\lambda T/2}\le e^{1/4}$. With $d$ nested layers the interior variance is $2^{-d}$, while the boundary variance at time $t_0$ is at least $t_0$ by Proposition~\ref{prop:gaussquot}, so the comparison only applies for $t_0\le2^{-d}$ and costs the negligible factor $e^{-\lambda2^{-d}}$.
\end{remark}

The terminal analysis has produced, for any target $q<\sqrt e$, a profile $g$ and an eigenvalue $\lambda_T$ whose Gaussian quotient exceeds $q$ with an explicit margin. Every later stage approximates the two quantities $A_*$ and $B_*$ in finite dimensions and spends part of this margin.
\section{Nested radial lifts: an explicit spectral comparison}\label{sec:lifts}

A radial lift replaces a coordinate $u_j\in\R$ by a recentred regularized norm of a block $y_j\in\R^m$. As $m\to\infty$ with everything else fixed, the lifted weighted pair approaches a model in which $u_j$ carries the Gaussian weight $e^{-\alpha u_j^2}$, the coefficient $\alpha$ being twice the coefficient of the physical quadratic potential. Above an explicit threshold on $m$, the first odd eigenpair of the lift is uniformly close to that of the model, including at the axes and walls. Iterating this comparison through $d$ levels, with dimensions chosen in descending order, produces the finite physical core.

\subsection{The one-lift setting and the statement}\label{subsec:onelift}
The lift is stated abstractly, with the upper part of the tree hidden in a fixed function $\Psi$, so that the same theorem applies at every level. All symbols introduced in Sections~\ref{subsec:onelift}--\ref{subsec:liftproof}, except those of the list in Section~\ref{subsec:notation}, are local to these subsections.

Fix $a>0$, integers $J\ge1$ and $m\ge2$, and numbers $\alpha>0$, $\delta>0$. Write $\jb{v}=\sqrt{|v|^2+\delta^2}$ for the regularized norm. Let
\[
 \Psi(x,u)=\tfrac12k_\Psi(u)x^2+w_\Psi(u)\qquad\text{on }[-a,a]\times\R^J,
\]
where $k_\Psi,w_\Psi\in C^2(\R^J)$ have bounded first and second derivatives and $k_\Psi$ is bounded, and let $C_\Psi$, $O_\Psi$, $k_+$, $R_k$, $k_0$, $\Lambda$ be numbers with
\begin{equation}\label{eq:liftdata}
 |\nabla_u\Psi|\le C_\Psi,\qquad \osc_{|x|\le a}\Psi(x,0)\le O_\Psi,\qquad k_\Psi(u)\ge k_+\ \ (|u|\ge R_k),
\end{equation}
\[
 0<k_0\le\Lambda<1,\qquad 2k_0>\Lambda,\qquad \mar_k:=k_+-\Lambda>0 .
\]
The \emph{model} is the strip pair $([-a,a]\times\R^J,\ V_\infty)$ with $V_\infty(x,u)=\alpha|u|^2+\Psi(x,u)$ and probability $\mu_\infty$. The \emph{lift} uses $A=\sqrt{m/\alpha}$, blocks $y_j\in\R^m$ ($1\le j\le J$), $r_j=|y_j|$,
\[
 u_j(y)=\jb{y_j}-A,\qquad V_m(x,y)=\frac\alpha2|y|^2+\Psi(x,u(y)),
\]
on $[-a,a]\times Y_m$, where either $Y_m=(\R^m)^J$ (\emph{unbounded case}; put $\sigma_{\rm w}:=1$) or $Y_m=\prod_{j}B^m_{R_o\sqrt m}$ with wall ratio $\sigma_{\rm w}:=R_o\sqrt\alpha>\sqrt2$ (\emph{finite case}, in which $r_j\le\sigma_{\rm w}A$); its probability is $\mu_m$. Assume:
\begin{enumerate}[label=(L\arabic*)]
\item both $V_m$ and $V_\infty$ are convex and satisfy $D^2\succeq\operatorname{diag}(k_0,c_\perp I)$ for some $c_\perp\ge k_0$ with $c_\perp>\Lambda$;
\item $v_\infty:=\int x^2\dd\mu_\infty\ge v_*$ for a number $v_*>1/\Lambda$.
\end{enumerate}
Both pairs are admissible: the model and the unbounded lift are of type~(b), and the finite lift of type~(a). Let $\phi_m$ and $\phi$ be the odd extensions of the positive ground states of the mixed problems on $\{x\ge0\}$ (Dirichlet condition at $x=0$), normalized in $L^2(\mu_m)$ and $L^2(\mu_\infty)$, with eigenvalues $\lambda_m$ and $\lambda$, and let $M_m=\sup\phi_m$, $M_\infty=\sup\phi$. Since the ground state is simple and the lifted pair is invariant under rotations of each block, $\phi_m$ is radial in every block; write $\phi_m(x,y)=\tilde\phi_m(x,u(y))$.

The constants below are computed in the displayed order from the data above; $\omega_{J+1}$ is the volume of the unit ball of $\R^{J+1}$.
\begin{align}
 \varpi_0&=\sqrt J(\delta+\alpha^{-1/2}),\quad \varpi_1=\sqrt J(\delta+2\alpha^{-1/2}),\quad
 \mathfrak t_0=(4\pi e^2)^J\exp\Big(O_\Psi+C_\Psi(\varpi_0+\varpi_1)+\frac{C_\Psi^2}\alpha\Big),\notag\\
 \mathfrak t(\varrho)&=\min\big\{1,\mathfrak t_0e^{-\alpha(\varrho-\varpi_0)^2/8}\big\}\quad(\varrho\ge\varpi_0),\notag\\
 \mathfrak d(\varrho)&=\frac1{2a}\Big(\frac{\sqrt{\alpha/(2\pi)}}{2e\sqrt\pi}\Big)^J
 \exp\Big[-\frac{5\alpha J}2(\varrho+\delta+\alpha^{-1/2})^2-O_\Psi-C_\Psi(\sqrt J\varrho+\varpi_0)-\frac{C_\Psi^2}\alpha\Big],\label{eq:liftconst1}\\
 L_\Lambda&=\sqrt{e\Lambda},\qquad\beta=\min\Big\{1,\frac{\mar_k}{8\alpha}\Big\},\notag\\
 \varrho_\flat&=\max\Big\{1,R_k+1,\frac{16\beta C_\Psi\sigma_{\rm w}}{\mar_k},\sqrt{\frac{32\beta\sigma_{\rm w}^2(J+\beta+2)}{\mar_k}},\Big(\frac{8\sqrt3\beta C_\Psi}{\mar_k}\Big)^2,\frac{24\beta(\beta+2)}{\mar_k}\Big\},\notag\\
 \varrho_\natural&=\max\Big\{\varrho_\flat,\sqrt{2(1+\varrho_\flat^2)}\,\big[2\max\{1,aL_\Lambda\}\big]^{1/\beta}\Big\},\qquad\varrho_1=2\varrho_\natural+1,\notag\\
 r_\flat&=\min\Big\{1,a,\frac1{2\sqrt2L_\Lambda}\Big\},\qquad M_*=\max\Big\{1,\sqrt{\frac8{\mathfrak d(\varrho_1+1)\,\omega_{J+1}r_\flat^{J+1}}}\Big\}.\notag
\end{align}
Given tolerances $e_\lambda,e_\phi,e_v>0$, put $\gamma=2k_0-\Lambda$ and
\begin{align}
 \varrho_2&=\max\Big\{\varrho_1+1,\ 2\varrho_\flat+1,\ 1+2\sqrt{2(1+\varrho_\flat^2)}\Big(\frac{4\max\{1,aL_\Lambda M_*\}}{e_\phi}\Big)^{1/\beta}\Big\},\notag\\
 h_\flat&=\min\Big\{1,a,\frac{e_\phi}{12L_\Lambda M_*}\Big\},\qquad
 \mathfrak e=\frac{e_\phi}8\sqrt{\mathfrak d(\varrho_2+1)\,\omega_{J+1}h_\flat^{J+1}},\notag\\
 \eps_\flat&=\min\Big\{\frac1{32},\frac{e_\lambda}{12},\frac{\gamma\mathfrak e^2}{512},\frac{\mathfrak e}8,\frac{\Lambda v_*-1}{2(\Lambda a^2+2)},\frac{e_v}{4a^2}\Big\},\label{eq:liftconst2}\\
 \varrho_*&=\max\Big\{\varrho_2+1,\ \varpi_0+\sqrt{\frac8\alpha\log\frac{\mathfrak t_0M_*^2}{\eps_\flat}}\Big\},\notag\\
 A_{\rm req}&=\max\Big\{1,\sqrt{\tfrac2\alpha},R_k^2+\delta^2\sqrt J,4\varrho_\flat,2(2\varrho_*+\delta),\frac{4\delta}{\sqrt{\eps_\flat}},\frac{32J\varrho_*}{\eps_\flat}\Big[2(4\alpha\varrho_*^2+1)+\frac{32}3\alpha\delta^2\Big]\Big\},\notag
\end{align}
and in the finite case include $2\varrho_*/(\sigma_{\rm w}-1)$ and $1/(\sqrt\alpha(\sigma_{\rm w}-1))$ in the last maximum.

\begin{theorem}[One lift]\label{thm:onelift}
Under the assumptions above, for every integer $m\ge\lceil\alpha A_{\rm req}^2\rceil$ one has $\lambda<\Lambda$, $\lambda_m<\Lambda$,
\begin{gather*}
 |\lambda_m-\lambda|<e_\lambda,\qquad \sup_{x,y}|\phi_m(x,y)-\phi(x,u(y))|<e_\phi,\\
 |M_m-M_\infty|<e_\phi,\qquad\Big|\int x^2\dd\mu_m-v_\infty\Big|\le e_v .
\end{gather*}
Moreover the first positive eigenvalue of the lifted pair equals $\lambda_m$, is simple, its normalized modes are $\pm\phi_m$, and $\lambda_2-\lambda_m\ge\min\{2k_0,c_\perp\}-\Lambda$. The same holds for the model, with $\lambda$ and $\phi$.
\end{theorem}

The proof occupies Sections~\ref{subsec:measure}--\ref{subsec:liftproof}. Throughout, $m\ge\lceil\alpha A_{\rm req}^2\rceil$, so $A\ge A_{\rm req}$.

Every constant in~\eqref{eq:liftconst1}--\eqref{eq:liftconst2}, and hence the threshold $A_{\rm req}$, is a function of $a$, $J$, $\alpha$, $\delta$, $\sigma_{\rm w}$, $C_\Psi$, $O_\Psi$, $k_+$, $R_k$, $k_0$, $\Lambda$, $v_*$ and the tolerances; none depends on $m$. This is possible because all estimates are made in the reduced variables $(x,u)\in[-a,a]\times\R^J$: the tails and density bounds of Section~\ref{subsec:measure}; the barrier of Lemma~\ref{lem:barrier}, whose differential inequalities involve $J$ and $\sigma_{\rm w}$ but not $m$; and the passage from $L^2$ to the uniform norm in Steps~5 and~6 of Section~\ref{subsec:liftproof}, which uses a half-ball of $\R^{J+1}$ and the dimension-free Lipschitz bound of Proposition~\ref{prop:modebounds}, never the dimension $1+mJ$ of the lifted pair. The number $J$, in contrast, enters the constants explicitly; in the recursion of Section~\ref{subsec:recursion} it is fixed before $m$ is chosen.

\subsection{Measure estimates}\label{subsec:measure}
The first two lemmas give tails and local lower bounds for the reduced densities, uniformly in $m$; the third compares the reduced densities of the lift and of the model on cubes.

In reduced coordinates $(x,u)$, the law of $(x,u(y))$ under $\mu_m$ has density proportional to $\prod_j\mathsf n_m(u_j)\,e^{-\Psi(x,u)}$, where, with $s=A+u$ and $r=\sqrt{s^2-\delta^2}$,
\[
 \mathsf n_m(u)=r^{m-1}e^{-\alpha r^2/2}\,\frac{\dd r}{\dd u}=(s^2-\delta^2)^{(m-2)/2}\,s\,e^{-\alpha(s^2-\delta^2)/2},
\]
restricted to $u_j>\delta-A$ (and $u_j\le\sqrt{\sigma_{\rm w}^2A^2+\delta^2}-A$ in the finite case); this set is the \emph{reduced image}. The model has density proportional to $e^{-\alpha|u|^2-\Psi(x,u)}$. Let $Q_\varrho=[-\varrho,\varrho]^J$.

\begin{lemma}[Tails]\label{lem:lifttail}
Assume, in the finite case, $(\sigma_{\rm w}-1)\sqrt m\ge1$. For $\varrho\ge\varpi_0$, both $\mu_m\{|u|>\varrho\}$ and $\mu_\infty\{|u|>\varrho\}$ are at most $\mathfrak t(\varrho)$.
\end{lemma}

\begin{proof}
\emph{Step 1: one radius.} Without the factor $e^{-\Psi}$, the radius $r_j$ has density proportional to $e^{-\mathsf p_m(r)}$ with $\mathsf p_m(r)=\frac\alpha2r^2-(m-1)\log r$, whose minimum is at $r_m=\sqrt{(m-1)/\alpha}$. Since $\mathsf p_m''=\alpha+(m-1)/r^2$, one has $\mathsf p_m''\ge\alpha$ everywhere and $\mathsf p_m''\le2\alpha$ for $r\ge r_m$. Hence $\int e^{-(\mathsf p_m-\mathsf p_m(r_m))}\dd r\le\sqrt{2\pi/\alpha}$ and, integrating over $[r_m,r_m+\alpha^{-1/2}]$ (contained in $[0,\sigma_{\rm w}A]$ in the finite case because $(\sigma_{\rm w}-1)\sqrt m\ge1$), $\int e^{-(\mathsf p_m-\mathsf p_m(r_m))}\dd r\ge e^{-1}\alpha^{-1/2}$. So the normalized law of $t_j=r_j-r_m$ has density at most $e\sqrt\alpha\,e^{-\alpha t_j^2/2}$, and $0\le t_j\le\alpha^{-1/2}$ has probability at least $e^{-1}/\sqrt{2\pi}$.

\emph{Step 2: from radii to $u$.} Since $0\le\jb{y_j}-r_j\le\delta$ and $0\le A-r_m\le\alpha^{-1/2}$, the vectors $u=(u_j)$ and $t=(t_j)$ satisfy $|u-t|\le\varpi_0$. On the event $\{0\le t_j\le\alpha^{-1/2}\ \forall j\}$, $|u|\le\varpi_1$.

\emph{Step 3: the factor $e^{-\Psi}$.} Let $\Prob_0$ be the product of the uniform law of $x$ on $[-a,a]$ and the laws of Step~1, so that $\mu_m\{|u|>\varrho\}=\E_0[\one_{|u|>\varrho}e^{-\Psi}]/\E_0[e^{-\Psi}]$. Since $\Psi(x,u)\le\Psi(x,0)+C_\Psi|u|$, Step~2 gives $\E_0[e^{-\Psi}]\ge(e^{-1}/\sqrt{2\pi})^Je^{-\max_x\Psi(x,0)-C_\Psi\varpi_1}$. Since $\Psi(x,u)\ge\Psi(x,0)-C_\Psi(|t|+\varpi_0)$ and $\{|u|>\varrho\}\subset\{|t|>\varrho-\varpi_0\}$, the numerator is at most
\begin{align*}
 &e^{-\min_x\Psi(x,0)}e^{C_\Psi\varpi_0}(e\sqrt\alpha)^J\int_{|t|>\varrho-\varpi_0}e^{C_\Psi|t|-\alpha|t|^2/2}\dd t\\
 &\qquad\le e^{-\min_x\Psi(x,0)+C_\Psi\varpi_0+C_\Psi^2/\alpha}(e\sqrt\alpha)^J\Big(\frac{8\pi}\alpha\Big)^{J/2}e^{-\alpha(\varrho-\varpi_0)^2/8},
\end{align*}
using $C_\Psi|t|\le\frac\alpha4|t|^2+C_\Psi^2/\alpha$ and $\int_{|t|>\varrho'}e^{-\alpha|t|^2/4}\dd t\le e^{-\alpha\varrho'^2/8}\int e^{-\alpha|t|^2/8}\dd t$. The ratio is at most $\mathfrak t_0e^{-\alpha(\varrho-\varpi_0)^2/8}$. For the model, the Gaussian density $(\alpha/\pi)^{1/2}e^{-\alpha u_j^2}$ is at most $e\sqrt\alpha\,e^{-\alpha u_j^2/2}$ and gives probability at least $e^{-1}/\sqrt{2\pi}$ to $[0,\alpha^{-1/2}]$, so the same computation applies with $t=u$.
\end{proof}

\begin{lemma}[Local lower density]\label{lem:liftdensity}
If $A\ge2(\varrho+\delta)$ and, in the finite case, $A(\sigma_{\rm w}-1)\ge\varrho$, then $[-a,a]\times Q_\varrho$ lies in the reduced image and both reduced probabilities have density at least $\mathfrak d(\varrho)$ with respect to $\dd x\dd u$ on it.
\end{lemma}

\begin{proof}
For $|u_j|\le\varrho$ the radius satisfies $A+\varrho\ge r_j\ge A-\varrho-\delta\ge A/2\ge r_m/2$ and $|r_j-r_m|\le\varrho+\delta+\alpha^{-1/2}$; in the finite case $r_j\le A+\varrho\le\sigma_{\rm w}A$. On the segment from $r_j$ to $r_m$, $\mathsf p_m''\le\alpha+4(m-1)/r_m^2=5\alpha$, so by Step~1 of Lemma~\ref{lem:lifttail} the normalized radial density is at least $\sqrt{\alpha/(2\pi)}\,e^{-\frac{5\alpha}2(\varrho+\delta+\alpha^{-1/2})^2}$, and $\dd r/\dd u=s/r\ge1$. By the computation of Step~3 of Lemma~\ref{lem:lifttail}, now with $\int e^{C_\Psi|t|-\alpha|t|^2/2}\dd t\le e^{C_\Psi^2/\alpha}(4\pi/\alpha)^{J/2}$, the normalizing integral of $e^{-\Psi}$ with respect to $\dd x$ and the normalized radial laws is at most $2a\,e^{-\min_x\Psi(x,0)}(2e\sqrt\pi)^Je^{C_\Psi\varpi_0+C_\Psi^2/\alpha}$. Dividing, and using $\Psi(x,u)\le\max_x\Psi(x,0)+C_\Psi\sqrt J\varrho$ on $Q_\varrho$, gives $\mathfrak d(\varrho)$. The Gaussian density of the model satisfies the same lower and upper bounds.
\end{proof}

\begin{lemma}[Density comparison on cubes]\label{lem:liftcompare}
If $A\ge2(\varrho'+\delta)$, then on $Q_{\varrho'}$
\[
 \Big|\sum_j\Big(\log\frac{\mathsf n_m(u_j)}{\mathsf n_m(0)}+\alpha u_j^2\Big)\Big|\le\dev_m(\varrho'):=\frac{J\varrho'}A\Big[2(\alpha\varrho'^2+1)+\frac{32}3\alpha\delta^2\Big].
\]
If, in addition, $Q_{\varrho'}$ lies in the reduced image and both reduced probabilities give mass at most $\mathsf t<1$ to its complement, then their densities differ on $[-a,a]\times Q_{\varrho'}$ by a factor in $[\mathsf r^{-1},\mathsf r]$, $\mathsf r=e^{2\dev_m(\varrho')}/(1-\mathsf t)$.
\end{lemma}

\begin{proof}
For $s=A+u$, direct differentiation and $m=\alpha A^2$ give
\[
 \frac{\dd}{\dd u}\Big(\log\frac{\mathsf n_m(u)}{\mathsf n_m(0)}+\alpha u^2\Big)=\frac{(m-2)s}{s^2-\delta^2}+\frac1s-\alpha s+2\alpha u=\frac{\alpha u^2-1}s+\frac{(m-2)\delta^2}{s(s^2-\delta^2)} .
\]
On $|u|\le\varrho'$ one has $s\ge A/2$ and $\delta/s\le\frac12$, so the right side is at most $\frac2A(\alpha\varrho'^2+1)+\frac{32}3\frac{\alpha\delta^2}A$ in absolute value; integrate over $[0,u_j]$ and sum over the $J$ coordinates. The factor $e^{-\Psi}$ is common to both densities. If $\cZ_m$ and $\cZ_\infty$ denote the total masses of $\prod_j\frac{\mathsf n_m(u_j)}{\mathsf n_m(0)}e^{-\Psi}$ and $e^{-\alpha|u|^2-\Psi}$, the first part and the mass hypothesis give $e^{-\dev_m}(1-\mathsf t)\le\cZ_m/\cZ_\infty\le e^{\dev_m}/(1-\mathsf t)$, which gives the comparison of the normalized densities.
\end{proof}

In reduced coordinates the energy of a block-radial function $f(x,u(y))$ is
\[
 \cE_m(f)=\int\Big(f_x^2+\sum_j\mathsf a_m(u_j)f_{u_j}^2\Big)\dd\mu_m,\qquad \mathsf a_m(u)=1-\frac{\delta^2}{(A+u)^2},
\]
because $|\nabla_{y_j}u_j|^2=|y_j|^2/(|y_j|^2+\delta^2)$; on $Q_{\varrho'}$ the coefficient lies in $[1-\delta^2/(A-\varrho')^2,1]$. The model energy $\cE_\infty$ has coefficient one.

In the reduced variables, the lifted pair therefore differs from the model only through the density ratio of Lemma~\ref{lem:liftcompare} and through the coefficient $\mathsf a_m$, which is close to one on the cubes $Q_{\varrho'}$. The next subsection confines both modes, up to an explicit error, to a compact set of these variables.

\subsection{Barrier, boundedness and height}\label{subsec:barrier}
The next lemma bounds the modes outside a compact set by a barrier whose constants are explicit, provided the eigenvalue is already known to be at most $\Lambda$. Combined with the drift-free gradient bound, it locates the maxima and bounds their heights by a pure measure argument.

\begin{lemma}[Exterior barrier]\label{lem:barrier}
Assume $A\ge1$, $A\ge R_k^2+\delta^2\sqrt J$, $A\ge4\varrho_\flat$ and $\lambda_m\le\Lambda$. Put $\varkappa_j=(r_j^2-A^2)/(2A)$ and $\varkappa=(\varkappa_j)_j$. Then $|u|\le2|\varkappa|+\frac12$, $\phi_m$ is bounded, $\Lip(\phi_m)\le L_\Lambda M_m$, and
\begin{equation}\label{eq:reltail}
 \frac{|\phi_m(x,y)|}{M_m}\le aL_\Lambda\Big(\frac{2(1+\varrho_\flat^2)}{1+|\varkappa|^2}\Big)^{\beta/2}\qquad\text{wherever }|\varkappa|\ge\varrho_\flat .
\end{equation}
If $\lambda\le\Lambda$, the same holds for $\phi$ and $M_\infty$, with $\varkappa$ replaced by $u$.
\end{lemma}

\begin{proof}
Throughout the proof, $L_{V_m}$ is the operator of the lifted pair.

\emph{Step 1: coordinates.} The functions $\varkappa_j$ are polynomials in the Cartesian coordinates, so the axes $y_j=0$ are interior points. One has
\[
 |\nabla\varkappa_j|^2=\frac{r_j^2}{A^2}=1+\frac{2\varkappa_j}A,\qquad L_{V_m}\varkappa_j=-\frac mA+\frac{\alpha r_j^2}A+\mathsf f_j=2\alpha\varkappa_j+\mathsf f_j,\qquad\mathsf f_j=\partial_{u_j}\Psi\,\frac{r_j^2}{A\jb{y_j}},
\]
and gradients of different $\varkappa_j$ are orthogonal. From $\varkappa_j=u_j+u_j^2/(2A)-\delta^2/(2A)$ and $u_j>-A$: if $u_j\le0$ then $\varkappa_j\le u_j/2$; if $u_j>0$ then $u_j\le\varkappa_j+\delta^2/(2A)$. Hence $|u|\le2|\varkappa|+\sqrt J\delta^2/(2A)\le2|\varkappa|+\frac12$. Conversely $|\varkappa|\le|u|+(|u|^2+\sqrt J\delta^2)/(2A)$, so $|u|\le R_k$ implies $|\varkappa|\le R_k+\frac12<\varrho_\flat$; therefore $k_\Psi(u)\ge k_+$ wherever $|\varkappa|\ge\varrho_\flat$.

\emph{Step 2: the barrier in the finite case.} Here $r_j\le\sigma_{\rm w}A$, so $|\nabla\varkappa_j|^2\le\sigma_{\rm w}^2$, $|\mathsf f|\le C_\Psi\sigma_{\rm w}$ and $-\frac A2\le\varkappa_j\le\varkappa_{\max}:=\frac A2(\sigma_{\rm w}^2-1)$, with $\varkappa_{\max}\ge\frac A2$. Let
\[
 \mathsf N=\sum_j\Big(\varkappa_j^2-\frac{\varkappa_j^4}{2\varkappa_{\max}^2}\Big),\qquad\mathsf h=(1+\mathsf N)^{-\beta/2}.
\]
Then $\frac12|\varkappa|^2\le\mathsf N\le|\varkappa|^2$, and $\partial\mathsf N/\partial\varkappa_j=2\varkappa_j(1-\varkappa_j^2/\varkappa_{\max}^2)$ vanishes on the outer face $r_j=\sigma_{\rm w}A$, where $\varkappa_j=\varkappa_{\max}$; hence $\partial_\nu\mathsf h=0$ on every outer face. Using the formulas of Step~1,
\[
 L_{V_m}\mathsf N=\sum_j2\varkappa_j\Big(1-\frac{\varkappa_j^2}{\varkappa_{\max}^2}\Big)(2\alpha\varkappa_j+\mathsf f_j)-\sum_j\Big(2-\frac{6\varkappa_j^2}{\varkappa_{\max}^2}\Big)|\nabla\varkappa_j|^2\le4\alpha\mathsf N+2\sqrt2C_\Psi\sigma_{\rm w}\sqrt{\mathsf N}+4\sigma_{\rm w}^2J,
\]
and $|\nabla\mathsf N|^2\le4\sigma_{\rm w}^2|\varkappa|^2\le8\sigma_{\rm w}^2\mathsf N$. The chain rule $L_{V_m}\mathsf h/\mathsf h=-\frac\beta2\frac{L_{V_m}\mathsf N}{1+\mathsf N}-\frac\beta2(\frac\beta2+1)\frac{|\nabla\mathsf N|^2}{(1+\mathsf N)^2}$ and $\mathsf N\ge\varrho_\flat^2/2$ give, wherever $|\varkappa|\ge\varrho_\flat$,
\[
 \frac{L_{V_m}\mathsf h}{\mathsf h}\ge-2\alpha\beta-\frac{2\beta C_\Psi\sigma_{\rm w}}{\varrho_\flat}-\frac{4\beta\sigma_{\rm w}^2(J+\beta+2)}{\varrho_\flat^2}\ge-\frac{\mar_k}4-\frac{\mar_k}8-\frac{\mar_k}8=-\frac{\mar_k}2 ,
\]
by the definition of $\beta$ and the third and fourth entries of $\varrho_\flat$.

\emph{Step 3: the barrier in the unbounded case and for the model.} Put $\mathsf N=|\varkappa|^2$ and $\mathsf h=(1+\mathsf N)^{-\beta/2}$. Now $|\nabla\varkappa_j|^2=1+2\varkappa_j/A\le1+2|\varkappa|$ and $|\mathsf f_j|\le|\partial_{u_j}\Psi|\sqrt{1+2|\varkappa|}$, because $A\ge1$. For $|\varkappa|\ge\varrho_\flat\ge1$ this gives $L_{V_m}\mathsf N\le4\alpha|\varkappa|^2+2\sqrt3C_\Psi|\varkappa|^{3/2}$ and $|\nabla\mathsf N|^2\le12|\varkappa|^3$, hence
\[
 \frac{L_{V_m}\mathsf h}{\mathsf h}\ge-2\alpha\beta-\frac{\sqrt3\beta C_\Psi}{\sqrt{|\varkappa|}}-\frac{3\beta(\beta+2)}{|\varkappa|}\ge-\frac{\mar_k}2 ,
\]
by the last two entries of $\varrho_\flat$. For the model, with $\varkappa=u$, $L_{V_\infty}u_j=2\alpha u_j+\partial_{u_j}\Psi$ and $|\nabla u_j|=1$, and the same bound holds.

\emph{Step 4: a supersolution.} Since $\mathsf h$ does not depend on $x$ and $\partial_xV_m=k_\Psi(u)x$, $L_{V_m}(x\mathsf h)=xL_{V_m}\mathsf h+k_\Psi(u)x\mathsf h$. By Steps~1--3,
\[
 (L_{V_m}-\Lambda)(x\mathsf h)\ge\big(k_+-\Lambda-\tfrac{\mar_k}2\big)x\mathsf h=\tfrac{\mar_k}2x\mathsf h\ge0\qquad\text{on }\mathsf E:=\{|\varkappa|\ge\varrho_\flat,\ 0\le x\le a\}.
\]

\emph{Step 5: comparison without a priori bound.} For a bounded lift, Proposition~\ref{prop:modebounds} gives a Lipschitz representative of the normalized mode. For an unbounded lift, local regularity suffices. In the interior the weak equation has principal part $-\Delta$ and locally bounded first-order coefficients. At a flat Neumann face, extend the eigenfunction and the positive weight $e^{-V_m}$ evenly across the face. The extended weight is locally Lipschitz and bounded away from zero on compact sets. Reflecting test functions in the weak Neumann equation shows that the extended mode solves the same divergence-form equation across the face. Interior regularity~\cite[Theorem~8.8]{GT01} first gives $H^2_{\rm loc}$. To make the subsequent bootstrap explicit, denote the extended positive weight by $w_{\rm loc}$, the local eigenfunction by $u_{\rm loc}$ and the ambient dimension of the local chart by $N_{\rm loc}$. Dividing the divergence-form equation by $w_{\rm loc}$ gives
\[
 -\Delta u_{\rm loc}=\lambda_m u_{\rm loc}+\nabla\log w_{\rm loc}\cdot\nabla u_{\rm loc}.
\]
Here $\nabla\log w_{\rm loc}$ is locally bounded. For $1<\mathsf p<\infty$, let $W^{2,\mathsf p}_{\rm loc}$ denote the space whose weak derivatives of orders at most two are locally $\mathsf p$-integrable. If $u_{\rm loc}\in W^{2,\mathsf p}_{\rm loc}$, Sobolev embedding applied to $u_{\rm loc}$ and its first derivatives gives local $L^{\mathsf q}$ integrability of the right-hand side for $\mathsf q>\mathsf p$ with $1/\mathsf q\ge 1/\mathsf p-1/N_{\rm loc}$ when $\mathsf p<N_{\rm loc}$, and for every finite $\mathsf q$ when $\mathsf p\ge N_{\rm loc}$. Local Poisson regularity~\cite[Lemma~9.16]{GT01} then yields $W^{2,\mathsf q}_{\rm loc}$, on smaller compact patches as necessary. Starting at $\mathsf p=2$, one can decrease the reciprocal exponent by $1/(2N_{\rm loc})$ at each step with $\mathsf p<N_{\rm loc}$ until $\mathsf p\ge N_{\rm loc}$, and then choose a finite $\mathsf q>N_{\rm loc}$. Multiplication by compactly supported cutoffs and the Sobolev embeddings~\cite[Chapter~7, Corollary~7.11]{GT01} give local $C^1$ regularity. In the model the same reasoning uses its eigenvalue $\lambda$ in place of $\lambda_m$. These qualitative estimates establish finiteness of the interface quotient; their constants do not enter $A_{\rm req}$.

The interface $\{|\varkappa|=\varrho_\flat\}$ is a smooth compact hypersurface in the transverse variables: on it $|\varkappa_j|\le\varrho_\flat\le A/4$, so $A^2/2\le r_j^2\le3A^2/2$, and $\nabla|\varkappa|^2\ne0$. In the finite case it is also separated from the outer walls, since $\sigma_{\rm w}^2>2$. Local Lipschitz regularity and $\phi_m(0,\cdot)=0$ therefore give a finite constant $\mathsf c:=\sup\{\phi_m/(x\mathsf h):|\varkappa|=\varrho_\flat,\ 0<x\le a\}$. Let $\mathsf z=(\phi_m-\mathsf cx\mathsf h)_+$ on $\mathsf E$, extended by zero. The barrier $x\mathsf h$ and its gradient have at most polynomial growth, whereas the confining part of the potential gives Gaussian tails, so $x\mathsf h\in H^1(\mu_m)$. Together with $\phi_m\in H^1(\mu_m)$ and the zero trace of the positive part on the interface, this gives $\mathsf z\in H^1(\mu_m)$, with zero trace at $x=0$ and on the interface. In the unbounded case the test is first multiplied by the square of a radial cutoff that equals one for $|y|\le\mathsf R$, vanishes for $|y|\ge2\mathsf R$ and has gradient at most $2/\mathsf R$, where $\mathsf R\ge1$ tends to infinity. The cutoff error terms tend to zero by Cauchy--Schwarz and the weighted $H^1$ integrability of $\phi_m$, $x\mathsf h$ and $\mathsf z$. Testing the weak eigenvalue equation of $\phi_m$ with $\mathsf z$, and integrating $\nabla(x\mathsf h)\cdot\nabla\mathsf z$ by parts on $\mathsf E$, gives
\[
 \int_{\mathsf E}|\nabla\mathsf z|^2\dd\mu_m=\int_{\mathsf E}\big(\lambda_m\phi_m-\mathsf cL_{V_m}(x\mathsf h)\big)\mathsf z\dd\mu_m-\mathsf c\int_{\{x=a\}\cap\mathsf E}\mathsf h\,\mathsf z\,\frac{e^{-V_m}}{\cZ}\dd y\le\lambda_m\int_{\mathsf E}\mathsf z^2\dd\mu_m ,
\]
where the boundary term at $x=a$ has the favourable sign because $\partial_x(x\mathsf h)=\mathsf h>0$, the outer faces contribute nothing because $\partial_\nu\mathsf h=0$, and Step~4 with $\lambda_m\le\Lambda$ was used. For each fixed $y$ the density of $\mu_m$ in $x$ is proportional to $e^{-k_\Psi(u)x^2/2}$ and $\mathsf z(\cdot,y)$ vanishes at $x=0$, so Lemma~\ref{lem:oned} gives $\int_{\mathsf E}|\partial_x\mathsf z|^2\dd\mu_m\ge k_+\int_{\mathsf E}\mathsf z^2\dd\mu_m$, and $k_+>\Lambda\ge\lambda_m$ forces $\mathsf z=0$. So $\phi_m\le\mathsf cx\mathsf h$ on $\mathsf E$; with continuity on the compact complement and oddness, $\phi_m$ is bounded.

\emph{Step 6: explicit constants.} Now Proposition~\ref{prop:modebounds} gives $\Lip(\phi_m)\le\sqrt{e\lambda_m}M_m\le L_\Lambda M_m$, in the unbounded case by~\eqref{eq:curvgrad}. Since $\phi_m(0,\cdot)=0$, $\phi_m\le L_\Lambda M_mx$ everywhere on $\{x\ge0\}$, and $\mathsf h\ge(1+\varrho_\flat^2)^{-\beta/2}$ on the interface, so $\mathsf c\le L_\Lambda M_m(1+\varrho_\flat^2)^{\beta/2}$. Step~5 and $\mathsf h\le(1+|\varkappa|^2/2)^{-\beta/2}$ give~\eqref{eq:reltail}. The argument for the model is identical.
\end{proof}

\begin{lemma}[Location and height]\label{lem:height}
Under the assumptions of Lemma~\ref{lem:barrier}, if also $A\ge2(\varrho_1+1+\delta)$, $\mathsf a_m\ge\frac12$ on $Q_{\varrho_1+1}$ and, in the finite case, $A(\sigma_{\rm w}-1)\ge\varrho_1+1$, then $\phi_m$ attains its supremum, every maximum point has $|u|\le\varrho_1$, and $1\le M_m\le M_*$. The same holds for $\phi$ and $M_\infty$.
\end{lemma}

\begin{proof}
By~\eqref{eq:reltail} and the definition of $\varrho_\natural$, $\phi_m\le M_m/2$ where $|\varkappa|\ge\varrho_\natural$, so the supremum is attained in the compact set $\{|\varkappa|\le\varrho_\natural\}$, where $|u|\le2\varrho_\natural+\frac12<\varrho_1$. In reduced coordinates $|\nabla_{x,u}\tilde\phi_m|\le\sqrt2L_\Lambda M_m$ where $\mathsf a_m\ge\frac12$. Hence $\tilde\phi_m\ge M_m/2$ on the part of the ball of radius $r_\flat$ around a maximum point that lies in $[-a,a]\times\R^J$; this part contains a half-ball because $r_\flat\le a$, and it lies in $[-a,a]\times Q_{\varrho_1+1}$ because $r_\flat\le1$. Lemma~\ref{lem:liftdensity} gives $1=\int\phi_m^2\dd\mu_m\ge\frac{M_m^2}4\cdot\frac12\mathfrak d(\varrho_1+1)\omega_{J+1}r_\flat^{J+1}$. Finally $M_m\ge\|\phi_m\|_{L^2(\mu_m)}=1$.
\end{proof}

Lemmas~\ref{lem:barrier} and~\ref{lem:height} hold with the same constants for the lifted pair and for the model. This confines both modes, up to an explicit error, to a fixed compact set of the reduced variables, on which the two measures are compared by Lemma~\ref{lem:liftcompare}.

\subsection{Proof of Theorem~\ref{thm:onelift}}\label{subsec:liftproof}
The proof first certifies the eigenvalue bound from the variance alone, then compares eigenvalues by cut-off trial functions, then the eigenfunctions in $L^2$ by Lemma~\ref{lem:eigvec}, and finally upgrades to a uniform estimate.

\begin{proof}[Proof of Theorem~\ref{thm:onelift}]
\emph{Step 1: geometric conditions.} The entries of $A_{\rm req}$ give all conditions of Lemmas~\ref{lem:lifttail}--\ref{lem:height}: $m\ge2$, $A\ge1$, $A\ge R_k^2+\delta^2\sqrt J$, $A\ge4\varrho_\flat$, $A\ge2(2\varrho_*+\delta)$ and, in the finite case, $(\sigma_{\rm w}-1)A\ge2\varrho_*$ and $(\sigma_{\rm w}-1)\sqrt m\ge1$; recall $\varrho_*\ge\varrho_2+1\ge\varrho_1+2$. In particular $Q_{2\varrho_*}$ lies in the reduced image, and $\mathsf a_m\ge1-4\delta^2/A^2$ on $Q_{2\varrho_*}$. Moreover
\[
 \mathfrak t(\varrho_*)\le\frac{\eps_\flat}{M_*^2}\le\eps_\flat,\qquad\dev_m(2\varrho_*)\le\frac{\eps_\flat}{16},\qquad e_{\mathsf a}:=\frac{4\delta^2}{A^2}\le\frac{\eps_\flat}4\le\frac12 .
\]
Both reduced probabilities give mass at most $\mathfrak t(\varrho_*)$ to the complement of $Q_{2\varrho_*}$, which is contained in $\{|u|>\varrho_*\}$. With $\mathsf r_\mu=e^{2\dev_m(2\varrho_*)}/(1-\mathfrak t(\varrho_*))$ and $\mathsf r_{\cE}=\mathsf r_\mu^2/(1-e_{\mathsf a})$, the elementary inequalities $e^{\mathsf x/8}\le1+\mathsf x/4$, $(1+\mathsf x/4)/(1-\mathsf x)\le1+2\mathsf x$ and $(1+2\mathsf x)^2\le(1+8\mathsf x)(1-\mathsf x/4)$, valid for $0<\mathsf x\le\frac1{32}$, give
\[
 \mathsf r_\mu\le1+2\eps_\flat,\qquad\mathsf r_{\cE}\le1+8\eps_\flat .
\]

\emph{Step 2: the eigenvalue bound from the variance.} Since $x^2\le a^2$, Lemma~\ref{lem:liftcompare} and (L2) give
\[
 \int x^2\dd\mu_m\ge\mathsf r_\mu^{-1}\big(v_\infty-a^2\mathfrak t(\varrho_*)\big)\ge\frac{v_*-a^2\eps_\flat}{1+2\eps_\flat}>\frac1\Lambda ,
\]
by the fifth entry of $\eps_\flat$. The odd function $x$ has energy one, so its Rayleigh quotient in the lift is smaller than $\Lambda$; likewise its quotient in the model is $1/v_\infty<\Lambda$. By (L1) and Lemma~\ref{lem:gaps}, whose hypotheses hold because $V_m$ and $V_\infty$ are $C^2$ with bounded second derivatives, the first positive eigenvalues of the lift and of the model are simple, with odd eigenfunctions, smaller than $\Lambda$, and with gaps at least $\min\{2k_0,c_\perp\}-\Lambda$; they coincide with $\lambda_m$ and $\lambda$, and $\lambda_2^{\rm odd}-\lambda\ge2k_0-\Lambda=\gamma$. The same density comparison gives $|\int x^2\dd\mu_m-v_\infty|\le a^2(\mathsf r_\mu-1+\mathfrak t(\varrho_*))\le4a^2\eps_\flat\le e_v$. Lemmas~\ref{lem:barrier} and~\ref{lem:height} now apply to both modes: $M_m,M_\infty\le M_*$.

\emph{Step 3: cut-off trial functions.} Let $\cut(u)$ equal one for $|u|\le\varrho_*$, zero for $|u|\ge2\varrho_*$, and be linear in $|u|$ in between; $|\nabla_u\cut|\le\varrho_*^{-1}$. For either mode $f$, with eigenvalue $\lambda_f$ and energy form $\cE_f$ of its own pair, the identity $\cE_f(\cut f)=\lambda_f\|\cut f\|^2+\int|\nabla\cut|^2f^2$, the tail bound and $|f|\le M_*$ give, with $\eps_{\rm cut}=M_*^2\mathfrak t(\varrho_*)\le\eps_\flat$,
\[
 \|\cut f\|^2\ge1-\eps_{\rm cut},\qquad\frac{\cE_f(\cut f)}{\|\cut f\|^2}\le\lambda_f+e_c,\qquad e_c:=\frac{\eps_{\rm cut}}{\varrho_*^2(1-\eps_{\rm cut})}\le2\eps_\flat .
\]
The functions $\cut\cdot\tilde\phi_m$ and $\cut\cdot\phi$ are odd and supported in $[-a,a]\times Q_{2\varrho_*}$, which lies in both reduced images, so each can be used as a trial function in the other pair. Comparing densities (factor $\mathsf r_\mu$) and energy coefficients ($1-e_{\mathsf a}\le\mathsf a_m\le1$) on $Q_{2\varrho_*}$ gives
\[
 \lambda_m\le\mathsf r_\mu^2(\lambda+e_c),\qquad\lambda\le\mathsf r_{\cE}(\lambda_m+e_c),\qquad
 |\lambda_m-\lambda|\le(\mathsf r_{\cE}-1)\Lambda+\mathsf r_{\cE}e_c\le11\eps_\flat<e_\lambda .
\]

\emph{Step 4: the $L^2$ profile.} Let $f=\cut\cdot\tilde\phi_m$, regarded as a function on the model, and $n_f=\|f\|_{L^2(\mu_\infty)}$. Then $\sqrt{(1-\eps_{\rm cut})/\mathsf r_\mu}\le n_f\le\sqrt{\mathsf r_\mu}$, so $|n_f-1|\le3\eps_\flat$, and the model Rayleigh quotient of $f$ exceeds $\lambda$ by at most $e_R:=(\mathsf r_{\cE}-1)\Lambda+\mathsf r_{\cE}(|\lambda_m-\lambda|+e_c)\le28\eps_\flat$. Both $f$ and $\phi$ are odd and nonnegative on $\{x>0\}$, so $\int f\phi\dd\mu_\infty>0$. Lemma~\ref{lem:eigvec}, applied in the odd subspace (where means vanish and the gap is $\gamma$) to $f/n_f$, gives $\|f/n_f-\phi\|^2\le2e_R/\gamma\le56\eps_\flat/\gamma$. Since $f-\phi=n_f(f/n_f-\phi)+(n_f-1)\phi$, $\|\phi\|_{L^2(\mu_\infty)}=1$ and $n_f\le1+3\eps_\flat\le\frac{35}{32}$,
\[
 \|f-\phi\|_{L^2(\mu_\infty)}\le\tfrac{35}{32}\sqrt{56\eps_\flat/\gamma}+3\eps_\flat\le\Big(\tfrac{35}{32}\sqrt{\tfrac7{64}}+\tfrac38\Big)\mathfrak e<\mathfrak e ,
\]
by the first, third and fourth entries of $\eps_\flat$.

\emph{Step 5: uniform estimate on a compact set.} On $\{|u|\le\varrho_2+1\}\subset Q_{\varrho_*}$ one has $f=\tilde\phi_m$, and $\tilde\phi_m-\phi$ is $3L_\Lambda M_*$-Lipschitz in $(x,u)$, because $\mathsf a_m\ge\frac12$ there. If $|\tilde\phi_m-\phi|\ge e_\phi/2$ at a point with $|u|\le\varrho_2$, then $|\tilde\phi_m-\phi|\ge e_\phi/4$ on the half-ball of radius $h_\flat$ around it described in the proof of Lemma~\ref{lem:height}, and Lemma~\ref{lem:liftdensity} gives $\|f-\phi\|^2_{L^2(\mu_\infty)}\ge\frac{e_\phi^2}{16}\cdot\frac12\mathfrak d(\varrho_2+1)\omega_{J+1}h_\flat^{J+1}=2\mathfrak e^2$, a contradiction. So $|\tilde\phi_m-\phi|<e_\phi/2$ on $\{|u|\le\varrho_2\}$.

\emph{Step 6: uniform estimate outside.} If $|u(y)|\ge\varrho_2$, then $|\varkappa|\ge(\varrho_2-\frac12)/2\ge\varrho_\flat$ by Lemma~\ref{lem:barrier}, and~\eqref{eq:reltail} with $M_m\le M_*$ and the third entry of $\varrho_2$ give $|\phi_m(x,y)|\le e_\phi/4$; likewise $|\phi(x,u)|\le e_\phi/4$ for $|u|\ge\varrho_2$. Hence $\sup|\phi_m-\phi\circ(\mathrm{id},u)|<e_\phi$ on the whole physical domain, including axes, outer faces and the unbounded region.

\emph{Step 7: maxima.} By Lemma~\ref{lem:height} the maximum $M_\infty$ of the model mode is attained at a point with $|u|\le\varrho_1<\varrho_2$, which lies in the reduced image; hence $M_m\ge M_\infty-e_\phi$, and $M_m\le M_\infty+e_\phi$ by Step~6.
\end{proof}

The theorem enters the sequel only through its four conclusions and through the closed threshold $A_{\rm req}$; the next subsection applies it once per level.

\subsection{The descending recursion}\label{subsec:recursion}
The physical core is obtained by applying Theorem~\ref{thm:onelift} $d$ times, from the top of the tree down. At the level being lifted, all upper dimensions are already fixed, so every constant of the theorem is known.

Fix the terminal data of Section~\ref{sec:terminal}, satisfying the hypotheses of Proposition~\ref{prop:terminalspec} and $\kappa=2^{d-1}$, and recall $\hs=\sqrt{d+1}$. Put $\Rs=\sqrt{d+2}$ and
\begin{equation}\label{eq:LambdaC}
 \Lambda_0=\Lambda_\eps,\qquad\Lambda_C=\frac{1+\Lambda_0}2,\qquad\gamma_C=\frac{1-\Lambda_C}2,\qquad
 v_*=\frac{\Lambda_0^{-1}+\Lambda_C^{-1}}2,\qquad e_v=\frac{\Lambda_0^{-1}-\Lambda_C^{-1}}{2d},
\end{equation}
and fix the common regularization
\begin{equation}\label{eq:delta}
 \delta=\Big\lceil\frac{16C_Fd}{1-\Lambda_0}\Big\rceil+1,\qquad C_F=64a^2\kappa,\qquad\text{so that}\qquad\frac{C_Fd}\delta<\frac{1-\Lambda_0}{16}.
\end{equation}
For $1\le l\le d$ let $\alpha_l=2^{l-1}$ and $\sg_l=\alpha_l^{-1/2}=2^{-(l-1)/2}$. Given integers $m_d,\dots,m_{l+1}\ge2$, let $J_l=n\prod_{k>l}m_k$ (so $J_d=n$), and for an integer $m_l\ge2$ define the level map
\[
 \cT_l:(\R^{m_l})^{J_l}\to\R^{J_l},\qquad(\cT_lz)_j=\jb{z_{[j]}}-\sg_l\sqrt{m_l},
\]
where $z_{[j]}\in\R^{m_l}$ is the $j$-th block of $z$, the compositions $S_{\ge l}=\cT_d\circ\cdots\circ\cT_l:\R^{m_lJ_l}\to\R^n$, $S_{\ge d+1}=\mathrm{id}$, and the constants $\cC_l=\sum_{k>l}\hs\sqrt{m_kJ_k}$. Set $J_0=n\prod_{k=1}^d m_k$; then $m_lJ_l=J_{l-1}$ for $1\le l\le d$. The model of level $l$ is the pair
\begin{equation}\label{eq:levelmodel}
 \mathsf M_l:\qquad \Big([-a,a]\times\R^{J_{l-1}},\ \frac{\alpha_l}2|z|^2+F(x,S_{\ge l}(z))\Big)\quad(2\le l\le d),
\end{equation}
$\mathsf M_{d+1}=(S_a,V_T)$ is the terminal model, and the physical core $\mathsf M_1$ is the pair $(K_0,V_C)$,
\begin{equation}\label{eq:core}
 K_0=[-a,a]\times Y,\qquad Y=\prod_{j=1}^{J_1}B^{m_1}_{\Rs\sqrt{m_1}},\qquad V_C(x,y)=\frac12|y|^2+F(x,S(y)),\qquad S=S_{\ge1}.
\end{equation}
Its dimension is $N=1+m_1J_1=1+n\prod_{l=1}^dm_l$, and $Y\subset B_{R_Y}(0)$ with $R_Y=\Rs\sqrt{m_1J_1}$.

\begin{lemma}[Upper maps]\label{lem:uppermaps}
Each $\cT_l$ is smooth and $1$-Lipschitz, the Hessians of its components have disjoint block supports and norm at most $1/\delta$, and $|S_{\ge l+1}(u)|\ge|u|-\cC_l$ for $u\in\R^{J_l}$. Moreover, for $c>0$ and $1\le l\le d$,
\begin{equation}\label{eq:hesscore}
 D^2\Big(\frac c2|z|^2+F(x,S_{\ge l}(z))\Big)\succeq\operatorname{diag}\Big(k_0,\Big(c-\frac{C_Fd}\delta\Big)I\Big).
\end{equation}
\end{lemma}

\begin{proof}
The differential of $z\mapsto\jb{z_{[j]}}$ is the row $\mathsf e_j^T$, $\mathsf e_j=z_{[j]}/\jb{z_{[j]}}$, supported on the $j$-th block and of norm less than one, and its Hessian is $(I-\mathsf e_j\mathsf e_j^T)/\jb{z_{[j]}}$ on that block, of norm at most $1/\delta$. The triangle inequality gives $|\cT_kz|\ge|z|-\sg_k\sqrt{m_kJ_k}\ge|z|-\hs\sqrt{m_kJ_k}$, and composing over $k>l$ gives the lower bound for $S_{\ge l+1}$. For~\eqref{eq:hesscore}, write $S=S_{\ge l}$. The chain rule gives $D^2[F(x,S(z))]=\mathcal J^TD^2F\,\mathcal J+\sum_i\partial_{s_i}F\,D^2S_i$ with $\mathcal J=\operatorname{diag}(1,DS)$; the first term is at least $\operatorname{diag}(k_0,0)$ by Proposition~\ref{prop:terminalconvex}(i). For the second term, write $S=\cT_d\circ S'$; then, for a vector $\mathsf g$, $\sum_i\mathsf g_iD^2S_i=(DS')^T\big(\sum_i\mathsf g_iD^2(\cT_d)_i\big)DS'+\sum_j\mathsf g'_jD^2S'_j$ with $\mathsf g'=(D\cT_d)^T\mathsf g$, $|\mathsf g'|\le|\mathsf g|$. The matrix $\sum_i\mathsf g_iD^2(\cT_d)_i$ is block diagonal with blocks of norm at most $|\mathsf g_i|/\delta$, and $S'$ is $1$-Lipschitz, so the first summand has norm at most $|\mathsf g|/\delta$. Iterating over the at most $d$ levels with $\mathsf g=\nabla_sF$, $|\mathsf g|\le C_F$, bounds the second term by $C_Fd/\delta$, without a factor counting the nodes.
\end{proof}

\begin{corollary}[The finite physical core]\label{cor:core}
Let $\zeta>0$. Select $m_d,m_{d-1},\dots,m_1$ in this order, and at level $l$ let $m_l\ge\lceil\alpha_lA_{\rm req}^2\rceil$, where $A_{\rm req}$ is computed for the data
\begin{gather*}
 \alpha=\alpha_l,\quad J=J_l,\quad R_k=\cC_l+1,\quad k_+=k_0+4\kappa,\quad O_\Psi=\tfrac12a^2(k_0+8\kappa),\\
 C_\Psi=C_F,\quad\Lambda=\Lambda_C,\quad e_\lambda=e_\phi=\zeta/d,
\end{gather*}
with $k_0$ from the terminal data and $v_*,e_v$ as in~\eqref{eq:LambdaC}, the unbounded case for $l\ge2$, and the finite case with $R_o=\Rs$, $\sigma_{\rm w}=\Rs>\sqrt2$, for $l=1$. Then the core $(K_0,V_C)$ is a bounded admissible pair with $V_C$ smooth, its first positive eigenvalue $\lambda_C$ is simple with odd normalized mode $\phi_C$, signed so that $\phi_C\ge0$ on $\{x\ge0\}$, and
\begin{equation}\label{eq:coreout}
 \begin{gathered}
 \lambda_C<\Lambda_C,\qquad \lambda_2(K_0,V_C)-\lambda_C\ge\gamma_C,\qquad|\lambda_C-\lambda_T|\le\zeta,\\
 \Big\|\frac{\phi_C}{M_T}-\Phat\circ(\mathrm{id},S)\Big\|_\infty\le\zeta,\qquad\big|\|\phi_C\|_\infty-M_T\big|\le\zeta .
 \end{gathered}
\end{equation}
Every guarantee persists if any $m_l$ is enlarged at its own step.
\end{corollary}

\begin{proof}
\emph{Step 1: the data at level $l$.} For $l<d$ one has $\alpha_{l+1}/2=\alpha_l$, while $\alpha_d=\kappa$. Hence the potential of $\mathsf M_{l+1}$, written in the variable $u\in\R^{J_l}$, is $\alpha_l|u|^2+\Psi(x,u)$ with $\Psi(x,u)=F(x,S_{\ge l+1}(u))$; for $l=d$ this is $V_T=\kappa|s|^2+F$. Thus $\mathsf M_{l+1}$ is the model of Section~\ref{subsec:onelift}, with $k_\Psi(u)=k(|S_{\ge l+1}(u)|)$ and $w_\Psi(u)=w_T(|S_{\ge l+1}(u)|)$, which are smooth with bounded derivatives, and $k_\Psi\le k_0+8\kappa$. Its lift with $m=m_l$ has $A=\sqrt{m_l/\alpha_l}=\sg_l\sqrt{m_l}$, $u(y)=\cT_ly$ and potential $\frac{\alpha_l}2|y|^2+F(x,S_{\ge l}(y))$, which is exactly $\mathsf M_l$. By Lemma~\ref{lem:uppermaps} and Proposition~\ref{prop:terminalconvex}(ii), $|\nabla_u\Psi|\le C_F$; if $|u|\ge\cC_l+1$ then $|S_{\ge l+1}(u)|\ge1$, so $\sat\ge\frac12$ and $k_\Psi(u)\ge k_0+4\kappa$; and $\osc_x\Psi(x,0)\le\frac12a^2(k_0+8\kappa)$. Finally $k_0\le\Lambda_0<\Lambda_C<1$, $2k_0>1>\Lambda_C$ and $\mar_k=k_0+4\kappa-\Lambda_C>0$.

\emph{Step 2: convexity.} By~\eqref{eq:hesscore} with $c=\alpha_l\ge1$ for $\mathsf M_l$ and $c=2\alpha_l$ for $\mathsf M_{l+1}$ (and $D^2V_T\succeq\operatorname{diag}(k_0,2\kappa I)$ for the terminal model), both potentials satisfy (L1) with $c_\perp=1-\frac{1-\Lambda_0}{16}>\max\{k_0,\Lambda_C\}$, and $\min\{2k_0,c_\perp\}-\Lambda_C\ge(1-\Lambda_C)/2=\gamma_C$.

\emph{Step 3: variance.} By~\eqref{eq:terminalvar} the terminal variance $\int x^2\dd\mu_T$ is at least $\Lambda_0^{-1}$. By Theorem~\ref{thm:onelift}, each lift changes the variance of $x$ by at most $e_v$, so the variance of every $\mathsf M_{l+1}$ is at least $\Lambda_0^{-1}-de_v=v_*>\Lambda_C^{-1}$, which is (L2) at every level. This is an induction on the levels $l=d,d-1,\dots,1$.

\emph{Step 4: composition.} Theorem~\ref{thm:onelift} at level $l$ gives $|\lambda(\mathsf M_l)-\lambda(\mathsf M_{l+1})|<\zeta/d$, $\sup|\phi_{\mathsf M_l}-\phi_{\mathsf M_{l+1}}\circ(\mathrm{id},\cT_l)|<\zeta/d$ and $|\sup\phi_{\mathsf M_l}-\sup\phi_{\mathsf M_{l+1}}|<\zeta/d$, where each mode is normalized in its own probability and nonnegative on $\{x\ge0\}$. For the terminal model, $\phi_{\mathsf M_{d+1}}=\Phi$ and $\sup\Phi=M_T$. Restricting the supremum at level $l+1$ to the image of $\cT_l$ only decreases it, so the triangle inequality over the $d$ levels gives $|\lambda_C-\lambda_T|\le\zeta$, $\sup|\phi_C-\Phi\circ(\mathrm{id},S)|\le\zeta$ and $|\|\phi_C\|_\infty-M_T|\le\zeta$; division by $M_T\ge1$ preserves the second bound. The gap and simplicity come from Step~2 and Theorem~\ref{thm:onelift}, and $\lambda_C<\Lambda_C$ from the same theorem. Monotonicity in $m_l$ holds because every condition of Theorem~\ref{thm:onelift} is a lower bound on $A$. The selection is not circular: the data of level $l$ listed in the statement involve $J_l$ and $\cC_l$, hence $m_d,\dots,m_{l+1}$, together with $\delta$, $C_F$, $\zeta/d$ and $e_v$, which are common to all levels; they involve neither $m_l$ nor any $m_k$ with $k<l$.
\end{proof}

The recursion has produced a finite convex core, a product of an interval and Euclidean balls carrying an explicit smooth potential, whose first mode is uniformly close to the terminal profile composed with the nested map. The spectral part of the construction is now finite and explicit; the next section studies how ordinary heat sees this profile.
\section{Heat flow through the nested maps}\label{sec:heat}

The effective quotient is computed with ordinary heat. On the product core, this heat is represented by independent reflected Brownian motions in the physical blocks. Before reflection, their increments are Gaussian, and the nested maps transform these increments level by level. The central law gives a quantitative comparison with the centred Gaussian of variance $2^{-d}$ at the selected interior point. The cap law compares the transported profiles with Gaussian averages whose variance is at least $t$, uniformly over the starting points; separate bounds account for reflection at the physical walls. Convex transport moves the centres from $\sg_l\sqrt{m_l}$ to $\hs\sqrt{m_l}$. The notation is that of Section~\ref{subsec:recursion}; in particular $\hs=\sqrt{d+1}$, $\Rs=\sqrt{d+2}$ and the dimensions $m_d,\dots,m_1\ge2$ are given.

\subsection{Trees, centres and properness}
The transport interpolates the centres linearly, and the comparisons use three versions of the tree: soft (regularized), hard, and hybrids of the two.

For $1\le l\le d$ and $0\le\vartheta\le1$ put
\[
 \sigma_l=(\hs-\sg_l)\sqrt{m_l}>0,\qquad c_l(\vartheta)=\sg_l\sqrt{m_l}+\vartheta\sigma_l\in[\sg_l\sqrt{m_l},\hs\sqrt{m_l}] ,
\]
and define the soft and hard level maps $(\R^{m_l})^{J_l}\to\R^{J_l}$ with centre $c_l(\vartheta)$,
\[
 (\cT^\delta_{l,\vartheta}z)_j=\jb{z_{[j]}}-c_l(\vartheta),\qquad(\cT^0_{l,\vartheta}z)_j=|z_{[j]}|-c_l(\vartheta).
\]
The \emph{soft tree} is $S^\delta_\vartheta=\cT^\delta_{d,\vartheta}\circ\cdots\circ\cT^\delta_{1,\vartheta}$, the \emph{hard tree} is $S^0_\vartheta=\cT^0_{d,\vartheta}\circ\cdots\circ\cT^0_{1,\vartheta}$, and a \emph{hybrid tree} uses soft maps at some levels and hard maps at the others; all map $\R^{m_1J_1}$ to $\R^n$. In particular $S^\delta_0=S$ is the map of the core~\eqref{eq:core}. For an input $y$ write $z^{(0)}=y$ and $z^{(l)}\in\R^{J_l}$ for the output of level $l$, so that $z^{(d)}$ is the \emph{root}. An \emph{upper composition from level $l+1$} is the composition of the maps of levels $l+1,\dots,d$ of one of these trees. In vector expressions, $\one$ without a subscript denotes the vector of ones in the dimension of the level; with a set as subscript it denotes that set's indicator.

\begin{lemma}[Properness]\label{lem:proper}
Every level map is $1$-Lipschitz, and in every hard, soft or hybrid tree, for every $\vartheta\in[0,1]$ and $0\le l\le d$,
\[
 |z^{(l)}|\le|z^{(d)}|+\cC_l,\qquad\cC_l=\sum_{k>l}\hs\sqrt{m_kJ_k} .
\]
Consequently, if $f$ is $g$ composed with an upper composition from level $l+1$, then $0\le f\le1$, $f$ is $2$-Lipschitz, and $f\le\mathsf t$ outside the ball of radius $\cC_l+C_a/\mathsf t$ of $\R^{J_l}$, for every $\mathsf t>0$.
\end{lemma}

\begin{proof}
The maps $z\mapsto|z_{[j]}|$ and $z\mapsto\jb{z_{[j]}}$ are $1$-Lipschitz and act on disjoint blocks. At level $k$, with input $z$, output $u$ and centre $c\le\hs\sqrt{m_k}$, the vector of radii $(|z_{[j]}|)_j$ or $(\jb{z_{[j]}})_j$ equals $u+c\one$ and has norm at least $|z|$, so $|z|\le|u|+c\sqrt{J_k}$; summing over the levels $k>l$ gives the inequality. The Lipschitz constant follows from $\Lip(g)\le\gG<2$ (Proposition~\ref{prop:Geps}), and the tail statement from~\eqref{eq:gtail}: outside the stated ball the root has norm larger than $C_a/\mathsf t$.
\end{proof}

Properness shows that every function obtained from $g$ by an upper composition inherits the tail bound~\eqref{eq:gtail}, with the radius increased by $\cC_l$, whatever the positions of the centres.

\subsection{Convex transport}\label{subsec:transport}
The centres are moved by the gradient flow of an explicit convex potential. For the hard tree the root is invariant on flow intervals where all block radii remain positive; for the soft tree the defect is explicit and small.

Define recursively $\Ups_{d+1,\vartheta}=0$ and, for $l=d,\dots,1$ and $z\in(\R^{m_l})^{J_l}$,
\begin{equation}\label{eq:Kpot}
 \Ups_{l,\vartheta}(z)=\sigma_l\sum_{j=1}^{J_l}\jb{z_{[j]}}+\Ups_{l+1,\vartheta}\big(\cT^\delta_{l,\vartheta}z\big).
\end{equation}
For a function of $u\in\R^{J_l}$, $\partial_j$ denotes the derivative in the $j$-th coordinate $u_j$.

\begin{lemma}[Transport potentials]\label{lem:Kpot}
Assume the speed reserve $\sigma_l>\sum_{k>l}\sigma_k$ for $1\le l<d$. Then each $\Ups_{l,\vartheta}$ is smooth and convex, $|\partial_j\Ups_{l+1,\vartheta}|\le\sum_{k>l}\sigma_k$ for every coordinate $j$, and on a physical block
\begin{equation}\label{eq:Kgrad}
 \nabla_{y_{[j]}}\Ups_{1,\vartheta}(y)=\big(\sigma_1+\partial_j\Ups_{2,\vartheta}(\cT^\delta_{1,\vartheta}y)\big)\frac{y_{[j]}}{\jb{y_{[j]}}}
\end{equation}
with a positive scalar factor. In particular $\langle\nabla_y\Ups_{1,\vartheta}(y),\nu\rangle\ge0$ for every $y\in\partial Y$ and every outward normal $\nu$ of $Y$ at $y$, including the normal cones at corners.
\end{lemma}

\begin{proof}
By the chain rule, $\nabla_{z_{[j]}}\Ups_{l,\vartheta}=(\sigma_l+\partial_j\Ups_{l+1,\vartheta})z_{[j]}/\jb{z_{[j]}}$, so every partial derivative of $\Ups_{l,\vartheta}$ is bounded by $\sigma_l+\sup_j|\partial_j\Ups_{l+1,\vartheta}|$; induction from $\Ups_{d+1}=0$ gives the derivative bound. The outer function $\mathsf r\mapsto\sigma_l\sum_j\mathsf r_j+\Ups_{l+1,\vartheta}(\mathsf r-c_l(\vartheta)\one)$ on $\R^{J_l}$ is convex by induction and coordinatewise nondecreasing because $\sigma_l+\partial_j\Ups_{l+1,\vartheta}>0$ by the speed reserve; composing it with the convex functions $z\mapsto\jb{z_{[j]}}$ preserves convexity. Formula~\eqref{eq:Kgrad} is the case $l=1$, and the normal cone of the product $Y$ at a boundary point consists of the nonnegative combinations of the vectors $y_{[j]}/|y_{[j]}|$ of the blocks that lie on their walls.
\end{proof}

For $y\in Y$ and $\vartheta\in[0,1]$ let $\Fl_\vartheta(y)$ be the value at time $0$ of the solution of
\begin{equation}\label{eq:transportflow}
 \dot{\mathsf y}(t)=\nabla_y\Ups_{1,t}(\mathsf y(t)),\qquad\mathsf y(\vartheta)=y .
\end{equation}
The field is smooth with bounded derivatives, and by Lemma~\ref{lem:Kpot} each block of the solution moves radially, with radius nondecreasing in $t$; hence the solution run backwards from $y\in Y$ stays in $Y$, and $\Fl_\vartheta:Y\to Y$ is well defined for every $y\in Y$.

\begin{lemma}[Root drift along the flow]\label{lem:rootdrift}
Assume the speed reserve of Lemma~\ref{lem:Kpot}. Along a solution of~\eqref{eq:transportflow}, with $z^{(l)}(t)$ the level outputs of the soft tree $S^\delta_t$ at the input $\mathsf y(t)$,
\[
 \Big|\frac{\dd}{\dd t}S^\delta_t(\mathsf y(t))\Big|\le\sum_{l=1}^d|\mathsf E_l|,\qquad (\mathsf E_l)_j=-\frac{\delta^2}{\jb{z^{(l-1)}_{[j]}}^2}\Big(\sigma_l+\partial_j\Ups_{l+1,t}(z^{(l)})\Big)\quad(1\le j\le J_l).
\]
If $|S^\delta_t(\mathsf y(t))|\le R$ and $\sg_l\sqrt{m_l}\ge2(R+\cC_l)$, then $|\mathsf E_l|\le8\sqrt{J_l}\,\delta^2\sigma_l/(\sg_l^2m_l)$.
\end{lemma}

\begin{proof}
At level one, by~\eqref{eq:Kgrad} and $\dot c_1=\sigma_1$,
\[
 \frac{\dd}{\dd t}z^{(1)}_j=\frac{\mathsf y_{[j]}}{\jb{\mathsf y_{[j]}}}\cdot\dot{\mathsf y}_{[j]}-\sigma_1=\big(\sigma_1+\partial_j\Ups_{2,t}(z^{(1)})\big)\frac{|\mathsf y_{[j]}|^2}{\jb{\mathsf y_{[j]}}^2}-\sigma_1=\partial_j\Ups_{2,t}(z^{(1)})+(\mathsf E_1)_j .
\]
Thus $\dot z^{(1)}=\nabla\Ups_{2,t}(z^{(1)})+\mathsf E_1$: up to the error $\mathsf E_1$, the output of level one follows the transport flow of level two. Repeating the computation at level $l$, with $\nabla_{z_{[j]}}\Ups_{l,t}=(\sigma_l+\partial_j\Ups_{l+1,t})z_{[j]}/\jb{z_{[j]}}$, gives $\dot z^{(l)}=\nabla\Ups_{l+1,t}(z^{(l)})+\mathsf E_l+D\cT^\delta_{l,t}\,[\dot z^{(l-1)}-\nabla\Ups_{l,t}(z^{(l-1)})]$, and at the top $\Ups_{d+1}=0$. Since the differentials are contractions, $|\dot z^{(d)}|\le\sum_l|\mathsf E_l|$. For the second claim, properness gives $|z^{(l)}|\le R+\cC_l$, so $\jb{z^{(l-1)}_{[j]}}=z^{(l)}_j+c_l(t)\ge\sg_l\sqrt{m_l}-(R+\cC_l)\ge\sg_l\sqrt{m_l}/2$, and $\sigma_l+|\partial_j\Ups_{l+1,t}|\le2\sigma_l$ by the speed reserve.
\end{proof}

For $\delta=0$, the same computation has zero error on every interval on which the hard transport is differentiable and all block radii are positive; on such an interval the hard root is invariant. At a zero block the hard norm is not differentiable. The transport used in all subsequent proofs is the smooth flow with $\delta>0$, including at axes; hard trees are used only as maps in the Gaussian comparisons. The next subsections make the regularization cost explicit.

\subsection{Explicit dimension conditions}\label{subsec:dimcond}
The heat estimates below hold once each $m_l$ exceeds a finite list of thresholds that depend only on already fixed data. These are sufficient design inequalities obtained by assigning a tolerance to each comparison, and then solving its error bound for $m_l$. Recall from Section~\ref{subsec:recursion} that $\sg_l=2^{-(l-1)/2}$, $J_l=n\prod_{k>l}m_k$ and $\cC_l=\sum_{k>l}\hs\sqrt{m_kJ_k}$. Thus $J_l$ and $\cC_l$ are known when level $l$ is selected. The constants $\mathfrak a_l,\mathfrak b_l$ below are the coefficients of the Gaussian comparison in Proposition~\ref{prop:allmean}, specialized to that level.

Fix $0<\zeta\le\frac1{16}$, $T=\frac12$ and $\tau_0=\zeta/2$, and let $C_a\le8a^3$ be as in~\eqref{eq:gtail}. For $1\le l\le d$ put
\[
 R_{\rm hs}=\frac{4dC_a}\zeta,\qquad R^{\rm in}_l=\cC_l+\frac{8dC_a}\zeta,\qquad R^{\rm out}_l=R^{\rm in}_l+\sqrt{\frac{20dJ_l}{\zeta}},\qquad s_-=\sqrt{\tau_0/2},
\]
\[
 \mathfrak a_l=\frac{24}\hs+\frac{4R^{\rm out}_l}{\hs^3s_-},\qquad\mathfrak b_l=\frac{2(\hs^2+(R^{\rm out}_l)^2)}{\hs^4s_-},
\]
and, for the first level,
\[
 r_{\rm mid}=\frac{\Rs+\hs}2,\quad\mar_R=\Rs^2-r_{\rm mid}^2,\quad V_{\rm ref}=\frac{64\Rs^2T}{\tau_0},\quad R^{\rm in}_{\rm ref}=\cC_1+\frac{4C_a}\zeta,\quad R^{\rm out}_{\rm ref}=R^{\rm in}_{\rm ref}+\sqrt{\frac{4J_1V_{\rm ref}}\zeta}.
\]
The dimension conditions at level $l$ are:
\begin{enumerate}[label=(D\arabic*)]
\item\label{D:speed} $\sqrt{m_l}\ge(2+\sum_{k>l}\sigma_k)/(\hs-\sg_l)$;
\item\label{D:band} $\sqrt{m_l}\ge2(R_{\rm hs}+1+\cC_l)/\sg_l$;
\item\label{D:hs} $\sqrt{m_l}\ge8d\sqrt{J_l}\,\delta^2/(\sg_l\zeta)$ and $\sqrt{m_l}\ge32d\sqrt{J_l}\,\delta^2(\hs-\sg_l)/(\sg_l^2\zeta)$;
\item\label{D:clt} $\sqrt{m_l}\ge2R^{\rm out}_l/\hs$, $m_l\ge(8dJ_l\mathfrak a_l/\zeta)^2$ and $m_l\ge8dJ_l\mathfrak b_l/\zeta$;
\item\label{D:central} $\sqrt{m_l}\ge20J_l\sg_ld/\zeta$;
\item\label{D:refl} for $l=1$: $\sqrt{m_1}\ge2R^{\rm out}_{\rm ref}/(\Rs-\hs)$, $m_1\ge512J_1\Rs^2T/(\zeta\mar_R^2)$ and $m_1\ge256J_1\Rs^2T/(\zeta(\Rs^2-1)^2)$;
\item\label{D:lat} for $l=1$: $\sqrt{m_1}\ge(2C_a/\zeta+\cC_1)/(r_{\rm mid}-\hs)$ and $m_1\ge256\Rs^2T/(\zeta\mar_R^2)$;
\item\label{D:spec} $m_l\ge\lceil\alpha_lA_{\rm req}^2\rceil$, the spectral threshold of Corollary~\ref{cor:core} for the same $\zeta$.
\end{enumerate}
Each right-hand side involves only terminal data, $\delta$, $\zeta$ and $m_k$ for $k>l$. All denominators are positive: $\hs>1\ge\sg_l>0$, $\Rs>r_{\rm mid}>\hs$, $\mar_R>0$ and $s_->0$. The threshold $A_{\rm req}$ in~\ref{D:spec} uses exactly the level-$l$ data listed in Corollary~\ref{cor:core}, including $e_\lambda=e_\phi=\zeta/d$ and the already fixed variance tolerance $e_v$. Consequently the descending selection $m_d,m_{d-1},\dots,m_1$ is well defined. At each step choose the ceiling of the maximum of $2$, the bounds on $m_l$, and the squares of the bounds on $\sqrt{m_l}$; every larger integer at that step is also admissible, with the lower levels selected afterwards.

The following table records the error estimate enforced by each condition and the argument in which its sufficiency is proved.
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.10\textwidth}>{\raggedright\arraybackslash}p{.45\textwidth}>{\raggedright\arraybackslash}p{.36\textwidth}@{}}
\toprule
Condition & Required estimate & Argument using the bound\\
\midrule
\ref{D:speed} & $\sigma_l\ge2+\sum_{k>l}\sigma_k$ & Convexity and positive radial speeds, Lemma~\ref{lem:Kpot}.\\[3pt]
\ref{D:band} & Radial denominators $\ge\sg_l\sqrt{m_l}/2$ when the root stays in the specified ball & Lemmas~\ref{lem:rootdrift}, \ref{lem:transporterr} and~\ref{lem:hardsoft}.\\[3pt]
\ref{D:hs} & Root comparison and root speed errors $\le\zeta/(4d)$ per level & Lemmas~\ref{lem:hardsoft} and~\ref{lem:transporterr}, respectively.\\[3pt]
\ref{D:clt} & Cap Gaussian comparison error $\le\zeta/(2d)$ per level & Proposition~\ref{prop:caplaw}, using Proposition~\ref{prop:allmean}.\\[3pt]
\ref{D:central} & Central Gaussian comparison error $\le\zeta/d$ per level & Proposition~\ref{prop:centrallaw}, using Lemma~\ref{lem:central}.\\[3pt]
\ref{D:refl} & A cap radius below $r_{\rm mid}$; wall-hit probabilities $\le\zeta/4$ at the cap and $\le\zeta/2$ from the origin & Lemmas~\ref{lem:reflcap} and~\ref{lem:origin}, using Lemma~\ref{lem:radius}.\\[3pt]
\ref{D:lat} & Lateral tail contribution $\le\zeta/2$ and exceptional probability $\le\zeta/2$ & Lemma~\ref{lem:lateral}.\\[3pt]
\ref{D:spec} & Eigenvalue and mode errors $<\zeta/d$, and variance error $\le e_v$, at each lift & Theorem~\ref{thm:onelift} and Corollary~\ref{cor:core}.\\
\bottomrule
\end{tabular}
\end{center}
Conditions~\ref{D:refl} and~\ref{D:lat} concern only $m_1$ because the physical reflecting walls are those of the first-level balls in $Y$. The upper-level radii are auxiliary coordinates. The list is intentionally nonminimal: the second bound in~\ref{D:hs} implies the first because $4(\hs-\sg_l)/\sg_l\ge4(\sqrt2-1)>1$. Also both bounds in~\ref{D:lat} follow from the first two bounds in~\ref{D:refl}, since $R^{\rm out}_{\rm ref}\ge\cC_1+2C_a/\zeta$, $r_{\rm mid}-\hs=(\Rs-\hs)/2$ and $512J_1\ge256$. They are retained to display the separate hard--soft and lateral-wall error budgets. From now on all conditions \ref{D:speed}--\ref{D:spec} are assumed at all levels.

\subsection{Transport error and hard--soft comparison}
The next two lemmas allow one to replace, at a uniform cost $\zeta$, the transported soft profile by the soft profile at the new centres, and soft trees by hard trees.

\begin{lemma}[Transport error]\label{lem:transporterr}
\[
 \sup_{\vartheta\in[0,1],\ y\in Y}\big|g\big(S^\delta_0(\Fl_\vartheta y)\big)-g\big(S^\delta_\vartheta(y)\big)\big|\le\zeta .
\]
\end{lemma}

\begin{proof}
Fix $y$ and $\vartheta$, let $\mathsf y(t)$, $0\le t\le\vartheta$, be the solution of~\eqref{eq:transportflow}, and let $\mathsf r(t)=S^\delta_t(\mathsf y(t))$ be its root, so that $\mathsf r(0)=S^\delta_0(\Fl_\vartheta y)$ and $\mathsf r(\vartheta)=S^\delta_\vartheta(y)$. By~\ref{D:band}, Lemma~\ref{lem:rootdrift} with $R=R_{\rm hs}+1$ and the second condition in~\ref{D:hs}, at every time with $|\mathsf r(t)|\le R_{\rm hs}+1$,
\[
 |\dot{\mathsf r}(t)|\le\mathsf v_{\rm root}:=\sum_{l=1}^d\frac{8\sqrt{J_l}\,\delta^2\sigma_l}{\sg_l^2m_l}\le\frac\zeta4<\frac12 .
\]
Here $\mathsf v_{\rm root}$ denotes a speed bound. To verify its displayed bound explicitly, substitute $\sigma_l=(\hs-\sg_l)\sqrt{m_l}$ and use the second inequality in~\ref{D:hs}:
\[
 \frac{8\sqrt{J_l}\,\delta^2\sigma_l}{\sg_l^2m_l}
 =\frac{8\sqrt{J_l}\,\delta^2(\hs-\sg_l)}{\sg_l^2\sqrt{m_l}}
 \le\frac{\zeta}{4d}.
\]
Summing over the $d$ levels gives $\mathsf v_{\rm root}\le\zeta/4\le1/64<1/2$.
If one of the endpoints $\mathsf r(0)$, $\mathsf r(\vartheta)$ lies in the ball of radius $R_{\rm hs}$, follow the root path from that endpoint toward the other, reversing the parameter if necessary. Before its first exit from the ball of radius $R_{\rm hs}+1$, the speed bound just proved applies. Such an exit would require displacement at least one, whereas the integral of the speed is at most $\vartheta\mathsf v_{\rm root}<1$; hence there is no exit. It follows that $|\mathsf r(0)-\mathsf r(\vartheta)|\le\mathsf v_{\rm root}$ and the two values of $g$ differ by at most $2\mathsf v_{\rm root}\le\zeta/2$. If neither endpoint lies in that ball, both values of $g$ are in $[0,C_a/R_{\rm hs}]=[0,\zeta/(4d)]$. The argument makes no exception for axes or for physical boundary points.
\end{proof}

\begin{lemma}[Hard--soft comparison]\label{lem:hardsoft}
$\sup_{z,\vartheta}|g(S^\delta_\vartheta(z))-g(S^0_\vartheta(z))|\le\zeta$, the supremum being over all $z\in\R^{m_1J_1}$ and $\vartheta\in[0,1]$.
\end{lemma}

\begin{proof}
Pass from the soft tree to the hard tree by changing one level at a time, from $l=d$ down to $l=1$; this gives $d$ pairs of hybrid trees that differ only at one level $l$ and receive the same input at that level. Fix such a pair. If one of the two roots lies in the ball of radius $R_{\rm hs}$, properness bounds the level-$l$ output of that tree by $R_{\rm hs}+\cC_l$, so by~\ref{D:band} the radius $\varrho_j$ used by that tree in block $j$, which is $|z_{[j]}|$ or $\jb{z_{[j]}}$, is at least $\sg_l\sqrt{m_l}/2$; hence $0\le\jb{z_{[j]}}-|z_{[j]}|=\delta^2/(\jb{z_{[j]}}+|z_{[j]}|)\le2\delta^2/(\sg_l\sqrt{m_l})$ in every block. The maps above level $l$ coincide and are contractions, so the roots differ by at most $2\sqrt{J_l}\,\delta^2/(\sg_l\sqrt{m_l})\le\zeta/(4d)$ by the first condition in~\ref{D:hs}, and the values of $g$ by at most $\zeta/(2d)$. If neither root lies in the ball, both values of $g$ are at most $C_a/R_{\rm hs}=\zeta/(4d)$. Summing over the $d$ pairs gives at most $\zeta/2$.
\end{proof}

After these two lemmas the transported profile may be replaced, at cost $\zeta$ each time, first by the soft tree and then by the hard tree, whose heat laws are computed next.

\subsection{Gaussian heat laws}
Free heat for time $t$ adds an independent $N(0,2tI)$ vector to the starting point. The cap estimate holds for arbitrary means and is an upper bound, which is all that the denominator needs; the numerator uses a separate central calculation at the critical radii.

\begin{proposition}[Cap law]\label{prop:caplaw}
For $\tau_0\le t\le T$, with $G$ standard Gaussian in $\R^{m_1J_1}$,
\[
 \sup_{y\in\R^{m_1J_1}}\E\,g\big(S^0_1(y+\sqrt{2t}\,G)\big)\le\sup_{z\in\R^n}(\G_{v_d(t)}g)(z)+\zeta .
\]
\end{proposition}

\begin{proof}
For $0\le l\le d$ let $f_l:\R^{J_l}\to[0,1]$ be $g$ composed with the hard upper composition from level $l+1$ at $\vartheta=1$, so that $f_0=g\circ S^0_1$, $f_d=g$ and $f_{l-1}=f_l\circ\cT^0_{l,1}$. By Lemma~\ref{lem:proper}, $f_l$ is $2$-Lipschitz and at most $\zeta/(8d)$ outside the ball of radius $R^{\rm in}_l$. By Proposition~\ref{prop:gaussquot}, $\tau_0\le t\le v_l(t)\le1$ for all $l$. The claim is that for $1\le l\le d$ and every $\beta'\in\R^{J_{l-1}}$,
\begin{equation}\label{eq:caplevel}
 (\G_{v_{l-1}(t)}f_{l-1})(\beta')\le\sup_{\beta\in\R^{J_l}}(\G_{v_l(t)}f_l)(\beta)+\frac\zeta{2d}.
\end{equation}
Indeed, the left side is $\E f_l(X)$ with $X_j=|c_j+\sqrt{v}\,G_j|-\hs\sqrt{m_l}$, $v=v_{l-1}(t)$, where $c_j=\beta'_{[j]}\in\R^{m_l}$ are arbitrary and the centre of $\cT^0_{l,1}$ is $c_l(1)=\hs\sqrt{m_l}$. Apply Proposition~\ref{prop:allmean} with $J=J_l$, $m=m_l$, $h=\hs$, $v_-=\tau_0$, $f=f_l$, $\cL=2$, $\eps_{\rm out}=\zeta/(8d)$, $R^{\rm in}=R^{\rm in}_l$ and $R^{\rm out}=R^{\rm out}_l$; its hypothesis $\sqrt m\ge2R^{\rm out}/h$ is the first condition in~\ref{D:clt}. For distant means the error is at most $\frac\zeta{4d}+5J_l/(R^{\rm out}_l-R^{\rm in}_l)^2=\frac\zeta{2d}$, and for the others at most $2J_l(\mathfrak a_l/\sqrt{m_l}+\mathfrak b_l/m_l)\le\frac\zeta{2d}$ by the last two conditions in~\ref{D:clt}. Since $\sv_{\hs}(v_{l-1}(t))=v_l(t)$, this is~\eqref{eq:caplevel}. The left side of the proposition is $(\G_{v_0(t)}f_0)(y)$ with $v_0(t)=2t$, and $d$ applications of~\eqref{eq:caplevel} give the bound with error $\zeta/2$.
\end{proof}

\begin{proposition}[Central law]\label{prop:centrallaw}
For a standard Gaussian $G$ in $\R^{m_1J_1}$, $\big|\E\,g(S^0_0(G))-(\G_{2^{-d}}g)(0)\big|\le\zeta$.
\end{proposition}

\begin{proof}
For $0\le l\le d$ let $f_l$ be $g$ composed with the hard upper composition from level $l+1$ at $\vartheta=0$, and let $Z^{(l)}$ be a centred Gaussian vector in $\R^{J_l}$ with covariance $\sg_{l+1}^2I$, where $\sg_{d+1}^2=2^{-d}$. Then $\E g(S^0_0(G))=\E f_0(Z^{(0)})$, because $\sg_1=1$, and $(\G_{2^{-d}}g)(0)=\E f_d(Z^{(d)})$. The coordinates of $\cT^0_{l,0}(Z^{(l-1)})$ are independent copies of $\sg_l(|G'|-\sqrt{m_l})$ with $G'$ standard Gaussian in $\R^{m_l}$, each within $10\sg_l/\sqrt{m_l}$ of $N(0,\sg_l^2/2)=N(0,\sg_{l+1}^2)$ in $d_{W_1}$ by Lemma~\ref{lem:central}. Apply the scalar quantile coupling of~\eqref{eq:Wone-scalar} independently to the $J_l$ coordinates. Since $f_l$ is $2$-Lipschitz and the Euclidean norm is at most the sum of the absolute coordinates, $|\E f_{l-1}(Z^{(l-1)})-\E f_l(Z^{(l)})|\le2J_l\cdot10\sg_l/\sqrt{m_l}\le\zeta/d$ by~\ref{D:central}. Summing over the $d$ levels gives the claim.
\end{proof}

Both laws are stated for free heat. The next subsection shows that reflection at the walls of $Y$ changes them by at most a fixed multiple of $\zeta$.

\subsection{Reflection at the physical walls}
Ordinary heat on the core is reflected Brownian motion in the product of balls $Y$, that is, independent reflected Brownian motions $X_{[j]}$ in the balls $B^{m_1}_{\Rs\sqrt{m_1}}$. Reflection is controlled by the concentration of the squared radius (Lemma~\ref{lem:radius}), with explicit thresholds.

\begin{lemma}[Reflected cap]\label{lem:reflcap}
For $\tau_0\le t\le T$,
\[
 \sup_{y\in Y}\big(P^Y_t(g\circ S^0_1)\big)(y)\le\sup_{z\in\R^n}(\G_{v_d(t)}g)(z)+\tfrac32\zeta .
\]
\end{lemma}

\begin{proof}
Fix $y\in Y$ and $t$. Let $f_1$ be $g$ composed with the hard upper composition from level $2$ at $\vartheta=1$, so that $g(S^0_1(X_t))=f_1(\mathsf X)$ with $\mathsf X_j=|X_{[j],t}|-\hs\sqrt{m_1}$; by Lemma~\ref{lem:proper}, $f_1\le\zeta/4$ outside the ball of radius $R^{\rm in}_{\rm ref}$. For each block let $\mathsf D_{s,j}=\min\{|y_{[j]}|^2/m_1+2s,\Rs^2\}$ be the deterministic squared radius of Lemma~\ref{lem:radius}, and $\beta_j=\sqrt{m_1\mathsf D_{t,j}}-\hs\sqrt{m_1}$. Since $t\ge\tau_0$, $\mathsf D_{t,j}\ge2\tau_0$, and Lemma~\ref{lem:radius} gives $\E(|X_{[j],t}|-\sqrt{m_1\mathsf D_{t,j}})^2\le\frac{m_1}{2\tau_0}\cdot\frac{128\Rs^2T}{m_1}=V_{\rm ref}$, hence $\E|\mathsf X-\beta|^2\le J_1V_{\rm ref}$.

\emph{Distant means.} If $|\beta|>R^{\rm out}_{\rm ref}$, Chebyshev's inequality gives $\E f_1(\mathsf X)\le\zeta/4+J_1V_{\rm ref}/(R^{\rm out}_{\rm ref}-R^{\rm in}_{\rm ref})^2=\zeta/2$.

\emph{Bounded means.} If $|\beta|\le R^{\rm out}_{\rm ref}$, the first condition in~\ref{D:refl} gives $\sqrt{\mathsf D_{t,j}}\le\hs+R^{\rm out}_{\rm ref}/\sqrt{m_1}\le r_{\rm mid}$ for every block. The paths $s\mapsto\mathsf D_{s,j}$ are nondecreasing, so $\mathsf D_{s,j}\le\Rs^2-\mar_R$ for $s\le t$. Drive a free Brownian motion from $y$ by the same $\BM$; it coincides with $X$ until the first time some block touches its wall. By~\eqref{eq:radius}, Chebyshev's inequality and a union bound over the $J_1$ blocks, this happens before time $t$ with probability at most $128J_1\Rs^2T/(m_1\mar_R^2)$. Hence $|\E g(S^0_1(X_t))-\E g(S^0_1(y+\sqrt{2t}\,G))|\le128J_1\Rs^2T/(m_1\mar_R^2)\le\zeta/4$ by the second condition in~\ref{D:refl}, and Proposition~\ref{prop:caplaw} bounds the free expectation.
\end{proof}

\begin{lemma}[Origin]\label{lem:origin}
$\big|(P^Y_T(g\circ S^0_0))(0)-\E\,g(S^0_0(G))\big|\le\zeta$ for a standard Gaussian $G$ in $\R^{m_1J_1}$.
\end{lemma}

\begin{proof}
At time $T=\frac12$ the free Brownian motion from the origin is $\sqrt{2T}\,G=G$. From the origin $\mathsf D_{s,j}=2s\le1$ for $s\le T$, so the distance to the wall in squared radius is at least $\Rs^2-1$. As in the previous proof, some block touches its wall before $T$ with probability at most $128J_1\Rs^2T/(m_1(\Rs^2-1)^2)\le\zeta/2$ by the third condition in~\ref{D:refl}, and on the complementary event the reflected and free motions coincide.
\end{proof}

\begin{lemma}[Lateral walls]\label{lem:lateral}
For every $y\in\partial Y$ and $0\le t\le T$, if $X$ denotes reflected Brownian motion in $Y$ from $y$,
\[
 \E\sup_{\vartheta\in[0,1]}g\big(S^\delta_\vartheta(X_t)\big)\le\zeta .
\]
\end{lemma}

\begin{proof}
Since $y\in\partial Y$, some block $j_0$ starts on its wall, and its deterministic squared radius is $\mathsf D_{s,j_0}=\Rs^2$ for all $s$. By~\eqref{eq:radius} and Chebyshev's inequality, $\Prob\{\inf_{s\le T}|X_{[j_0],s}|<r_{\rm mid}\sqrt{m_1}\}\le128\Rs^2T/(m_1\mar_R^2)\le\zeta/2$, by the second condition in~\ref{D:lat}. On the complementary event the first-level output of this block is at least $(r_{\rm mid}-\hs)\sqrt{m_1}$ for every $\vartheta$, because $c_1(\vartheta)\le\hs\sqrt{m_1}$; by properness and the first condition in~\ref{D:lat} the root has norm at least $(r_{\rm mid}-\hs)\sqrt{m_1}-\cC_1\ge2C_a/\zeta$, and $g\le\zeta/2$ by~\eqref{eq:gtail}. The other blocks may start anywhere, so the estimate holds at corners, and it is uniform in $\vartheta$.
\end{proof}

The heat analysis on the nested core is now complete: Propositions~\ref{prop:caplaw} and~\ref{prop:centrallaw} realize the two Gaussian laws of the terminal quotient, the transport and hard--soft lemmas connect them to the actual soft profiles, and the reflection lemmas cover every physical wall. The next section turns the transport into geometry.
\section{Convex wings of finite length and finite steepness}\label{sec:wings}

The transport of Section~\ref{subsec:transport} is realized geometrically by attaching to each face $x=\pm a$ of the core a long convex \emph{wing} on which the potential is steep. In the steep limit, the eigenfunction becomes constant along characteristics of the transverse field and carries the core trace from the core to the end cap, where it appears with moved centres. For a fixed finite length $L$, a convexity correction and an estimate of the finite-length characteristics give an explicit realization. The finite steepness estimate of Theorem~\ref{thm:wings} gives the detailed form of Theorem~\ref{thm:D} and controls every point of the winged domain. The conditions of Section~\ref{subsec:dimcond} are in force.

\subsection{The transport field and its derivatives}
The field is the time-reparametrized gradient of the transport potential, switched on and off by an explicit polynomial cutoff with two plateaus.

Let $\mathsf p_9(t)=126t^5-420t^6+540t^7-315t^8+70t^9$ on $[0,1]$, so that $\mathsf p_9'(t)=630t^4(1-t)^4$, $\mathsf p_9(0)=0$, $\mathsf p_9(1)=1$, and the first four derivatives vanish at both ends. Define, for $\xi\in\R$,
\[
 \theta(\xi)=\begin{cases}0,&\xi\le\frac14,\\ \mathsf p_9(2\xi-\frac12),&\frac14\le\xi\le\frac34,\\ 1,&\xi\ge\frac34,\end{cases}\qquad
 \chi''(\xi)=\begin{cases}0,&\xi\le0,\\ \mathsf p_9(4\xi),&0\le\xi\le\frac14,\\1,&\xi\ge\frac14,\end{cases}\qquad\chi(0)=\chi'(0)=0 .
\]
Then $\theta\in C^4$ is nondecreasing, and from $\mathsf p_9'=630t^4(1-t)^4$, $\mathsf p_9''=2520t^3(1-t)^3(1-2t)$ and $\mathsf p_9'''=2520\{3t^2(1-t)^2(1-2t)^2-2t^3(1-t)^3\}$,
\begin{equation}\label{eq:Theta}
 \|\theta'\|_\infty\le\Theta_1=\tfrac{315}{64},\qquad\|\theta''\|_\infty\le\Theta_2=\tfrac{315}2,\qquad\|\theta'''\|_\infty\le\Theta_3=4410 .
\end{equation}
The function $\chi\in C^2$ is convex, vanishes for $\xi\le0$, satisfies $0\le\chi'\le1$ and $0\le\chi''\le1$ on $[0,1]$, and $\chi''=1$ on $[\frac14,1]$.

With the transport potentials~\eqref{eq:Kpot}, define the field potential
\[
 \Xi(\xi,y)=\theta'(\xi)\,\Ups_{1,\theta(\xi)}(y),\qquad(\xi,y)\in[0,1]\times Y .
\]
It vanishes for $\xi\le\frac14$ and $\xi\ge\frac34$, is convex in $y$, and satisfies $\langle\nabla_y\Xi,\nu\rangle\ge0$ on $\partial Y$ by Lemma~\ref{lem:Kpot}. Its characteristics are reparametrizations of the transport flow: $\dd y/\dd\xi=\nabla_y\Xi$ becomes $\dd y/\dd\vartheta=\nabla_y\Ups_{1,\vartheta}(y)$ under $\vartheta=\theta(\xi)$, so the endpoint at $\xi=0$ of the characteristic through $(\xi,y)$ is $\Fl_{\theta(\xi)}(y)$, with $\Fl_\vartheta$ as in~\eqref{eq:transportflow}.

\begin{lemma}[Derivative bounds]\label{lem:derivbounds}
Let $R^{(1)}=R_Y$, $R^{(l+1)}=R^{(l)}+\sqrt{J_l}(\delta+\hs\sqrt{m_l})$, $t_l=1+\sigma_l\sqrt{J_l}$, $\Ups^{(0)}_{d+1}=\Ups^{(1)}_{d+1}=\Ups^{(2)}_{d+1}=0$ and, for $l=d,\dots,1$,
\[
 \Ups^{(0)}_l=\sigma_l(\sqrt{J_l}R^{(l)}+J_l\delta)+\Ups^{(0)}_{l+1},\quad \Ups^{(1)}_l=\sigma_l\sqrt{J_l}+t_l\Ups^{(1)}_{l+1},\quad \Ups^{(2)}_l=\frac{\sigma_l}\delta+t_l^2\Ups^{(2)}_{l+1}+\frac{\Ups^{(1)}_{l+1}}\delta .
\]
Then, as a function of $(\vartheta,y)\in[0,1]\times Y$ with joint derivatives, $|\Ups_{1,\vartheta}(y)|\le\Ups^{(0)}_1$, $|D\Ups_1|\le\Ups^{(1)}_1$, $\|D^2\Ups_1\|\le\Ups^{(2)}_1$, and
\[
 \|\Xi_y\|\le U_y:=\Theta_1\Ups^{(1)}_1,\quad\|\Xi_\xi\|\le U_\xi:=\Theta_2\Ups^{(0)}_1+\Theta_1^2\Ups^{(1)}_1,
\]
\[
 \|\Xi_{\xi y}\|\le U_{\xi y}:=\Theta_2\Ups^{(1)}_1+\Theta_1^2\Ups^{(2)}_1,\quad\|\Xi_{\xi\xi}\|\le U_{\xi\xi}:=\Theta_3\Ups^{(0)}_1+3\Theta_1\Theta_2\Ups^{(1)}_1+\Theta_1^3\Ups^{(2)}_1.
\]
Also $|S(y)|\le R^{(d+1)}$ for $y\in Y$.
\end{lemma}

\begin{proof}
If $|z|\le R^{(l)}$ then $|\cT^\delta_{l,\vartheta}z|\le R^{(l+1)}$, because $\sum_j\jb{z_{[j]}}^2=|z|^2+J_l\delta^2$ and $c_l(\vartheta)\le\hs\sqrt{m_l}$; with $\vartheta=0$ this gives the bound for $S$. The differential of $(\vartheta,z)\mapsto(\vartheta,\cT^\delta_{l,\vartheta}z)$ is a contraction plus the rank-one operator $-\sigma_l\one\,\partial_\vartheta$ of norm $\sigma_l\sqrt{J_l}$, so its norm is at most $t_l$; the second derivatives of its components have disjoint block supports and norm at most $1/\delta$. The local sum $\sigma_l\sum_j\jb{z_{[j]}}$ has size at most $\sigma_l(\sqrt{J_l}R^{(l)}+J_l\delta)$, gradient norm at most $\sigma_l\sqrt{J_l}$ and Hessian norm at most $\sigma_l/\delta$. The first- and second-order chain rules applied to~\eqref{eq:Kpot} give the recursion, as in the proof of Lemma~\ref{lem:uppermaps}. For $\Xi$ one differentiates the product, for instance $\Xi_\xi=\theta''\Ups_1+(\theta')^2\partial_\vartheta\Ups_1$ and $\Xi_{\xi\xi}=\theta'''\Ups_1+3\theta'\theta''\partial_\vartheta\Ups_1+(\theta')^3\partial^2_\vartheta\Ups_1$.
\end{proof}

The constants $U_y$, $U_\xi$, $U_{\xi y}$ and $U_{\xi\xi}$ are explicit in the data fixed so far. They determine the convexity correction of the next subsection and the Lipschitz constant of the winged potential in Lemma~\ref{lem:winglip}.

\subsection{The length correction}
For finite $L$ the function $L^2\xi+L\chi+\Xi$ need not be jointly convex; a quartic correction of size $1/L$ restores convexity with explicit constants and changes the characteristics by $O(1/L)$.

Write $\xi_+=\max\{\xi,0\}$ for the positive part. Let $C_\natural=1+2R_Y^2$, $B_\natural(\xi,y)=\xi_+^4(C_\natural+|y|^2)$, $A_\Xi=U_{\xi y}$, $c_\sharp=1024(A_\Xi+1)^2$, and for $L\ge1$, on $(-\infty,1]\times Y$ (with $\Xi=0$ for $\xi\le0$),
\[
 \Xi_L=\Xi+\frac{c_\sharp}LB_\natural,\qquad H_L(\xi,y)=L^2\xi+L\chi(\xi)+\Xi_L(\xi,y),\qquad a_L=L^{-2}\partial_\xi H_L,\qquad g_L=\nabla_yH_L .
\]

\begin{lemma}[Convexity, positivity, normal cone]\label{lem:lengthconvex}
Let $L\ge L_{\rm conv}:=\max\{1,2U_{\xi\xi},8c_\sharp R_Y/(A_\Xi+1),\sqrt{2U_\xi}\}$. Then:
\begin{enumerate}[label=\textup{(W\arabic*)}]
\item $H_L$ is $C^2$ and jointly convex on $(-\infty,1]\times Y$, and $H_L(\xi,y)=L^2\xi$ for $\xi\le0$;
\item $a_L\ge\frac12$;
\item $g_L(\xi,\cdot)=0$ for $\xi\le0$, $|g_L|\le U_{y,L}:=U_y+2c_\sharp R_Y/L$, and $\langle g_L,\nu\rangle\ge0$ on $\partial Y$ for every outward normal $\nu$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Convexity of the correction.} For $\xi>0$ the Hessian of $B_\natural$ has entries $12\xi^2(C_\natural+|y|^2)$, $8\xi^3y$ and $2\xi^4I$, and the Schur complement of its $yy$ block is $12\xi^2(C_\natural+|y|^2)-64\xi^6|y|^2/(2\xi^4)=4\xi^2(3C_\natural-5|y|^2)>0$, since $3C_\natural>5R_Y^2$. So $B_\natural$ is convex, and it is $C^3$.

\emph{Joint convexity.} For $\xi\le0$, $H_L=L^2\xi$. For $\xi\le\frac14$ and for $\xi\ge\frac34$, $\Xi$ vanishes and $H_L=L^2\xi+L\chi+c_\sharp B_\natural/L$ is a sum of convex functions. For $\frac14\le\xi\le\frac34$, $\chi''=1$, so $(H_L)_{\xi\xi}\ge L-U_{\xi\xi}\ge L/2$; the cross block satisfies $\|(H_L)_{\xi y}\|\le A_\Xi+8c_\sharp R_Y/L\le2(A_\Xi+1)$; and convexity of $\Xi$ in $y$ gives $(H_L)_{yy}\succeq2c_\sharp\xi^4L^{-1}I\succeq8(A_\Xi+1)^2L^{-1}I$. The Schur defect $[2(A_\Xi+1)]^2/(L/2)$ equals this lower bound, so $D^2H_L\succeq0$. The function is $C^2$ because $\chi\in C^2$, $\theta\in C^4$ and $B_\natural\in C^3$.

\emph{Positivity and the field.} $a_L=1+\chi'/L+\Xi_\xi/L^2+c_\sharp(B_\natural)_\xi/L^3\ge1-U_\xi/L^2\ge\frac12$, since $\chi'\ge0$ and $(B_\natural)_\xi\ge0$. Next $g_L=\nabla_y\Xi+2c_\sharp\xi_+^4y/L$, which vanishes for $\xi\le0$, has norm at most $U_{y,L}$, and has nonnegative outward component because $\langle y,\nu\rangle\ge0$ on the boundary of a convex body containing the origin.
\end{proof}

Let $\mathsf v_L=g_L/a_L$ and let $\Fl_{L,\xi}(y)$ be the endpoint at parameter $0$ of the solution of $\dd\mathsf y/\dd\xi'=\mathsf v_L(\xi',\mathsf y)$ with $\mathsf y(\xi)=y$. The field is Lipschitz on the compact set $[0,1]\times Y$, because $H_L$ is $C^2$ and $a_L\ge\frac12$. For fixed $\xi\in[0,1]$ define the backward field $\mathsf b_s(y)=-\mathsf v_L(\xi-s,y)$, $0\le s\le\xi$. By~(W3), $\langle\mathsf b_s(y),\nu\rangle\le0$ for every outward normal $\nu$ to $Y$ at $y$, also at a corner. Let $\Pi_Y$ be the metric projection onto $Y$. Its variational inequality gives both $|\Pi_Yz-\Pi_Yw|\le|z-w|$ and the fact that $z-\Pi_Yz$ is an outward normal to $Y$ at $\Pi_Yz$. The ambient extension $z\mapsto\mathsf b_s(\Pi_Yz)$ is therefore Lipschitz. Let $\mathsf z(s)$ solve $\dot{\mathsf z}(s)=\mathsf b_s(\Pi_Y\mathsf z(s))$ with $\mathsf z(0)=y\in Y$; existence and uniqueness on $[0,\xi]$ follow from the Lipschitz property and the boundedness of the field. The squared distance to a closed convex set is differentiable, with gradient $2(z-\Pi_Yz)$, so
\begin{equation}\label{eq:wingviability}
 \frac{\dd}{\dd s}\operatorname{dist}(\mathsf z(s),Y)^2
 =2\langle\mathsf z(s)-\Pi_Y\mathsf z(s),\mathsf b_s(\Pi_Y\mathsf z(s))\rangle\le0.
\end{equation}
The distance starts at zero and remains zero. Thus $\mathsf z$ stays in $Y$ and solves the backward characteristic equation there, proving that $\Fl_{L,\xi}:Y\to Y$ is uniquely defined for every $\xi\in[0,1]$. The same argument applies below when $\frac12$ is replaced by any fixed $a_0>0$.

\begin{lemma}[Finite-length characteristics]\label{lem:charL}
For $L\ge L_{\rm conv}$,
\[
 \sup_{\xi\in[0,1],\,y\in Y}|\Fl_{L,\xi}(y)-\Fl_{\theta(\xi)}(y)|\le\frac{C_b}L,\qquad C_b=2\big[2c_\sharp R_Y+U_y\{1+U_\xi+4c_\sharp(1+3R_Y^2)\}\big].
\]
\end{lemma}

\begin{proof}
Since $a_L\ge\frac12$, $|1/a_L-1|\le2|a_L-1|\le\frac2L\{1+U_\xi+4c_\sharp(1+3R_Y^2)\}$, where $0\le(B_\natural)_\xi=4\xi_+^3(C_\natural+|y|^2)\le4(1+3R_Y^2)$ and $L\ge1$ were used; and $\|(B_\natural)_y\|\le2R_Y$. Hence $\|\mathsf v_L-\nabla_y\Xi\|_\infty\le U_y|1/a_L-1|+2\cdot\frac{c_\sharp}L\cdot2R_Y\le C_b/L$. Let $\mathsf y_1$ and $\mathsf y_2$ be the solutions, in elapsed backward parameter $s\in[0,\xi]$, of $\mathsf y_1'=-\mathsf v_L(\xi-s,\mathsf y_1)$ and $\mathsf y_2'=-\nabla_y\Xi(\xi-s,\mathsf y_2)$ from $y$; their endpoints are $\Fl_{L,\xi}(y)$ and $\Fl_{\theta(\xi)}(y)$. Convexity of $\Xi$ in $y$ gives $\langle\mathsf y_1-\mathsf y_2,\nabla_y\Xi(\mathsf y_1)-\nabla_y\Xi(\mathsf y_2)\rangle\ge0$, so $\frac12\frac{\dd}{\dd s}|\mathsf y_1-\mathsf y_2|^2\le|\mathsf y_1-\mathsf y_2|\,\|\mathsf v_L-\nabla_y\Xi\|_\infty$ and $|\mathsf y_1-\mathsf y_2|\le sC_b/L$. No Gr\"onwall factor and no contraction property of $\mathsf v_L$ is used.
\end{proof}

For $L\ge L_{\rm conv}$ the profile $H_L$ therefore satisfies \textup{(W1)}--\textup{(W3)} with $a_0=\frac12$, and its characteristics differ from the ideal transport by at most $C_b/L$. These are the only properties of $H_L$ used by the wing theorem and in Section~\ref{sec:budget}.

\subsection{Finite steepness}
The winged potential is a regularized maximum of the core potential and of a steep wing branch. The regularization keeps the potential in $C^{1,1}$, so that the reflected diffusion of the winged pair is available. The theorem below controls the winged first mode at every point by comparing it with the transported core trace. It is stated for a general convex product core, so that it applies verbatim to the core of Corollary~\ref{cor:core}.

\begin{lemma}[Regularized maximum]\label{lem:mx}
Let $\mathfrak j(t)=\frac{|t|}2$ for $|t|\ge1$, $\mathfrak j(t)=\frac{1+t^2}4$ for $|t|\le1$, and $\mx(u,v)=\frac{u+v}2+\mathfrak j(u-v)$. Then $\mx\in C^{1,1}(\R^2)$ is convex, $\partial_u\mx,\partial_v\mx\in[0,1]$ with $\partial_u\mx+\partial_v\mx=1$, $\max\{u,v\}\le\mx(u,v)\le\max\{u,v\}+\frac14$, and $\mx(u,v)=\max\{u,v\}$ when $|u-v|\ge1$. Consequently, if $f_1,f_2$ are convex $C^{1,1}$ functions on a bounded convex set, then $\mx(f_1,f_2)$ is convex and $C^{1,1}$, and $|\nabla\mx(f_1,f_2)|\le\max\{|\nabla f_1|,|\nabla f_2|\}$.
\end{lemma}

\begin{proof}
The function $\mathfrak j$ is even, convex and $C^{1,1}$, with $|\mathfrak j'|\le\frac12$ and $\frac{|t|}2\le\mathfrak j(t)\le\frac{|t|}2+\frac14$, since $\frac{1+t^2}4-\frac{|t|}2=\frac{(1-|t|)^2}4$. Hence $\partial_u\mx=\frac12+\mathfrak j'\in[0,1]$, $\partial_v\mx=\frac12-\mathfrak j'$, and $\mx$ is convex as the sum of a linear function and a convex function of $u-v$. A convex function that is nondecreasing in each variable, composed with convex functions, is convex, and the gradient of $\mx(f_1,f_2)$ is a convex combination of $\nabla f_1$ and $\nabla f_2$. For the global $C^{1,1}$ regularity, note first that on a bounded convex set a function with Lipschitz gradient has bounded gradient, so $\|\nabla f_1\|_\infty+\|\nabla f_2\|_\infty<\infty$, and $f_1-f_2$ is Lipschitz with this constant. Write $\mathsf f=\mx(f_1,f_2)$ and $\mathsf a=\frac12+\mathfrak j'(f_1-f_2)$, so that $\nabla \mathsf f=\mathsf a\nabla f_1+(1-\mathsf a)\nabla f_2$. For two points $p,q$ of the set,
\begin{align*}
 \nabla \mathsf f(p)-\nabla \mathsf f(q)&=\mathsf a(p)\big(\nabla f_1(p)-\nabla f_1(q)\big)+\big(1-\mathsf a(p)\big)\big(\nabla f_2(p)-\nabla f_2(q)\big)\\
 &\quad+\big(\mathsf a(p)-\mathsf a(q)\big)\big(\nabla f_1(q)-\nabla f_2(q)\big).
\end{align*}
The first two terms have norm at most $\max_i\Lip(\nabla f_i)\,|p-q|$, because $0\le\mathsf a\le1$. Since $\mathfrak j'$ is $\frac12$-Lipschitz, $|\mathsf a(p)-\mathsf a(q)|\le\frac12(\|\nabla f_1\|_\infty+\|\nabla f_2\|_\infty)|p-q|$, and the last bracket has norm at most $\|\nabla f_1\|_\infty+\|\nabla f_2\|_\infty$. Hence
\[
 \Lip(\nabla \mathsf f)\le\max_{i=1,2}\Lip(\nabla f_i)+\tfrac12\big(\|\nabla f_1\|_\infty+\|\nabla f_2\|_\infty\big)^2<\infty .
\]
The boundedness of the set cannot be dropped: for $f_1(x)=x_1^2$ and $f_2(x)=x_2^2$ on $\R^2$, the Hessian of $\mx(f_1,f_2)$ at $(t,t)$ is $I+2t^2\left(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\right)$, whose largest eigenvalue $1+4t^2$ is unbounded.
\end{proof}

\begin{theorem}[Finite-steepness wings]\label{thm:wings}
Let $Y\subset\R^{N-1}$ be a bounded convex body with $0\in Y$, let $a>0$, $L\ge1$, $K_0=[-a,a]\times Y$ and $K_L=[-a-L,a+L]\times Y$, and let $\cD_0\ge\diam K_0$, $\cD_L\ge\diam K_L$ and $B_{r_0}(x_0)\subset K_0$. Let $V_0\in C^{1,1}(K_0)$ be convex and even in $x$, with $0\le V_0\le M$; assume that the first positive eigenvalue $\lambda_{\rm core}$ of $(K_0,V_0)$ is simple with odd normalized mode $\phi_0$, and that $\lambda_{\rm core}\le\lambda_+$ and $\lambda_2(K_0,V_0)-\lambda_{\rm core}\ge\gamma>0$. Let $H_L$ be a function on $(-\infty,1]\times Y$ satisfying \textup{(W1)}, $a_L=L^{-2}\partial_\xi H_L\ge a_0$ for some $a_0>0$, and \textup{(W3)} with some bound $U_{y,L}$ for $g_L=\nabla_yH_L$; let $\Fl_{L,\xi}$ be its characteristic map as above. For $\ell\ge1$ define on $K_L$
\[
 V^{\rm wing}_\ell(x,y)=M+2+\ell H_L\Big(\frac{|x|-a}L,y\Big),\qquad
 V_\ell=\begin{cases}\mx\big(V_0,V^{\rm wing}_\ell\big)&\text{on }K_0,\\ V^{\rm wing}_\ell&\text{on }K_L\setminus K_0.\end{cases}
\]
Define
\[
 \Lambda=\lambda_++\gamma,\quad \mathsf S_0=e^{\cD_0\sqrt{\lambda_+}},\quad \mathsf L_0=\sqrt{e\lambda_+}\,\mathsf S_0,\quad \mathsf S_L=e^{\cD_L\sqrt\Lambda},\quad \mathsf L_L=\sqrt{e\Lambda}\,\mathsf S_L,\quad c_{\rm sb}=\frac{e^{-M}r_0^N}{\cD_0^{2N}},
\]
\[
 C_m=\frac2{aL}\Big[e^M(M+3)+\frac{e^{-2}}{a_0}\Big],\quad \eps_\ell=\frac{C_m}\ell,\quad C_1=\mathsf L_0^2+\lambda_+\mathsf S_0^2,\quad C_2=\Lambda(1+2\mathsf S_L^2)+2\mathsf L_L^2,
\]
\[
 \eps_{\rm w}=\min\Big\{1,\frac1{2\mathsf S_0^2},\frac\gamma{8C_1},\frac\gamma{4C_2}\Big\},\quad C_\lambda=\max\{2C_1,C_2\},\quad C_R=\frac{2C_1+\mathsf L_L^2+2\lambda_+\mathsf S_L^2}\gamma,
\]
\[
 C_E=3\mathsf S_L^2+2C_R,\qquad C_X=1+\frac{U_{y,L}}{a_0L},
\]
\[
 E_0(\ell)=\max\Big\{2\sqrt{C_E\eps_\ell},\Big[\frac{4\{2(\mathsf L_L+\mathsf L_0)\}^NC_E\eps_\ell}{c_{\rm sb}}\Big]^{\frac1{N+2}}\Big\}.
\]
For $\ell>2\Lambda/a_0$ put
\[
 E_W(\ell)=\frac{E_0(\ell)}{1-\Lambda/(\ell a_0)}+\frac{\mathsf L_0C_X\sqrt{2N/(\ell a_0)}}{\sqrt{1-2\Lambda/(\ell a_0)}}+\frac{\mathsf S_0\Lambda}{\ell a_0-\Lambda}.
\]
Let $\phi_0^L$ be the function on $K_L$ that equals $\phi_0$ on $K_0$, equals $\phi_0(a,\Fl_{L,\xi}(y))$ at $x=a+L\xi$, $0\le\xi\le1$, and is odd in $x$. If
\begin{equation}\label{eq:wingtests}
 \ell La\ge M+4,\qquad\eps_\ell\le\eps_{\rm w},\qquad\ell\ge4\Lambda/a_0,
\end{equation}
then $(K_L,V_\ell)$ is a bounded admissible pair, even in $x$; its first positive eigenvalue $\lambda_\ell$ is simple, and its normalized mode $\phi_\ell$ is odd and can be signed so that
\begin{align*}
 &|\lambda_\ell-\lambda_{\rm core}|\le C_\lambda\eps_\ell,\qquad\lambda_2(K_L,V_\ell)-\lambda_\ell\ge\gamma/2,\\
 &\|\phi_\ell-\phi_0\|_{C(K_0)}\le E_0(\ell),\qquad\|\phi_\ell-\phi_0^L\|_{C(K_L)}\le E_W(\ell).
\end{align*}
Given $e_\Phi,e_\lambda>0$, every integer $\ell$ with
\begin{equation}\label{eq:ellstar}
 \ell\ge\max\Big\{1,\frac{M+4}{La},\frac{C_m}{\eps_{\rm w}},\frac{4\Lambda}{a_0},\frac{C_mC_\lambda}{e_\lambda},\frac{144C_mC_E}{e_\Phi^2},\frac{4\{2(\mathsf L_L+\mathsf L_0)\}^NC_mC_E}{c_{\rm sb}(e_\Phi/6)^{N+2}},\frac{36\mathsf L_0^2C_X^2N}{a_0e_\Phi^2},\frac{6\mathsf S_0\Lambda}{a_0e_\Phi}\Big\}
\end{equation}
satisfies~\eqref{eq:wingtests}, $E_W(\ell)\le e_\Phi$ and $C_\lambda\eps_\ell\le e_\lambda$.
\end{theorem}

\begin{proof}
All the data in the statement, including $L$, $H_L$, $\Lambda$, $\mathsf S_L$ and $\mathsf L_L$, are fixed before $\ell$ is selected. Steps~1--2 establish admissibility and an $L^1$ comparison of the two probability densities. Steps~3--7 transfer the first mode and the gap to the core; Steps~8--10 extend the profile estimate to the entire wings by a stopped diffusion. Step~11 verifies each entry of the explicit threshold.

\emph{Step 1: the potential.} For $|x|\le a$ the argument $\xi=(|x|-a)/L$ is nonpositive, so $V^{\rm wing}_\ell=M+2+\ell L(|x|-a)$ there by~(W1). Since $0\le V_0\le M$, Lemma~\ref{lem:mx} gives:
\begin{enumerate}[label=(\roman*)]
\item where $a-\frac1{\ell L}\le|x|\le a$, $V^{\rm wing}_\ell\ge V_0+1$ and $V_\ell=V^{\rm wing}_\ell$;
\item where $|x|\le a-\frac{M+3}{\ell L}$, $V^{\rm wing}_\ell\le V_0-1$ and $V_\ell=V_0$; by the first test in~\eqref{eq:wingtests} this region contains a neighbourhood of $\{x=0\}$, the only place where $V^{\rm wing}_\ell$ is not differentiable;
\item on $K_0$, $V_0\le V_\ell\le M+\frac94$.
\end{enumerate}
Consequently $V_\ell$ is $C^{1,1}$ on $K_L$: it equals $V_0$ near $\{x=0\}$, the function $\mx(V_0,V^{\rm wing}_\ell)$ of two $C^{1,1}$ functions on each of the bounded convex sets $\{0<x<a\}\times Y$ and $\{-a<x<0\}\times Y$, and the $C^2$ function $V^{\rm wing}_\ell$ on $\{|x|>a-\frac1{\ell L}\}$. On $\{0<x<a\}\times Y$ the branch $V^{\rm wing}_\ell=M+2+\ell L(x-a)$ is affine, and likewise on $\{-a<x<0\}\times Y$, so Lemma~\ref{lem:mx} applies on each half; on the two components of $\{|x|>a-\frac1{\ell L}\}$ the second derivatives of $V^{\rm wing}_\ell$ are bounded, because $H_L$ is $C^2$ by~(W1) on the compact set $[-1,1]\times Y$, which contains the arguments $\big((|x|-a)/L,y\big)$ of these points since $\ell,L\ge1$. Thus $K_L$ is covered by five convex, relatively open sets, namely the slab $\{|x|<a-\frac{M+3}{\ell L}\}$, the two halves of the core and the two components above, on each of which $\nabla V_\ell$ is Lipschitz. Any segment of $K_L$ is compact, so it splits into finitely many consecutive subsegments, each contained in one of these sets; adding the increments of $\nabla V_\ell$ along them shows that $\nabla V_\ell$ is Lipschitz on all of $K_L$, with the largest of the five constants. On each of these relatively open sets $V_\ell$ is convex: $V^{\rm wing}_\ell$ is the composition of the convex function $H_L$, nondecreasing in $\xi$, with an affine function of $x$ of fixed sign. A $C^1$ function on a convex set which is convex near every point has a gradient that is monotone along every segment, hence is convex. Evenness is clear. On the right wing, with $s=x-a\in[0,L]$, $H_L(0,y)=0$ and $\partial_\xi H_L\ge a_0L^2$ give
\begin{equation}\label{eq:winglower}
 V_\ell(a+s,y)=M+2+\ell H_L(s/L,y)\ge M+2+\ell La_0s .
\end{equation}

\emph{Step 2: density distance.} Let $\mathsf w_0=e^{-V_0}\one_{K_0}$ and $\mathsf w_\ell=e^{-V_\ell}\one_{K_L}$, with masses $\cZ_0,\cZ_\ell$ and probabilities $\mu_0,\mu_\ell$, viewing $\mu_0$ as a probability on $K_L$ supported on $K_0$. By (ii) and (iii), $0\le\mathsf w_0-\mathsf w_\ell\le1$ on $K_0$, with equality to zero outside two layers of total volume at most $2|Y|(M+3)/(\ell L)$; by~\eqref{eq:winglower} the wings contribute at most $2|Y|e^{-(M+2)}/(\ell La_0)$. Normalization is controlled by
\[
 \left\|\frac{\mathsf w_\ell}{\cZ_\ell}-\frac{\mathsf w_0}{\cZ_0}\right\|_1
 \le\left\|\frac{\mathsf w_\ell}{\cZ_\ell}-\frac{\mathsf w_\ell}{\cZ_0}\right\|_1+
       \frac{\|\mathsf w_\ell-\mathsf w_0\|_1}{\cZ_0}
 =\frac{|\cZ_\ell-\cZ_0|+\|\mathsf w_\ell-\mathsf w_0\|_1}{\cZ_0}.
\]
Since $|\cZ_\ell-\cZ_0|\le\|\mathsf w_\ell-\mathsf w_0\|_1$ and $\cZ_0\ge2a|Y|e^{-M}$, this gives
\begin{equation}\label{eq:L1dens}
 \Big\|\frac{\mathsf w_\ell}{\cZ_\ell}-\frac{\mathsf w_0}{\cZ_0}\Big\|_{L^1(K_L)}\le\frac{2\|\mathsf w_\ell-\mathsf w_0\|_1}{\cZ_0}\le\eps_\ell,\qquad\Big|\int f\dd\mu_\ell-\int f\dd\mu_0\Big|\le\eps_\ell\|f\|_\infty
\end{equation}
for bounded $f$ on $K_L$.

\emph{Step 3: uniform mode bounds.} By Proposition~\ref{prop:modebounds}, every normalized mode of $(K_L,V_\ell)$ with eigenvalue at most $\Lambda$ is bounded by $\mathsf S_L$ and $\mathsf L_L$-Lipschitz, and $\phi_0$ is bounded by $\mathsf S_0$ and $\mathsf L_0$-Lipschitz.

\emph{Step 4: first eigenvalue from above.} Let $\phi_0^{\rm cl}(x,y)=\phi_0(\max\{-a,\min\{x,a\}\},y)$ be the clamped extension of $\phi_0$ to $K_L$. It is odd, $\mathsf L_0$-Lipschitz and bounded by $\mathsf S_0$, and has $\mu_\ell$-mean zero by symmetry. By~\eqref{eq:L1dens}, applied to $|\nabla\phi_0^{\rm cl}|^2$ and $(\phi_0^{\rm cl})^2$,
\[
 \lambda_\ell\le\frac{\lambda_{\rm core}+\eps_\ell\mathsf L_0^2}{1-\eps_\ell\mathsf S_0^2}\le\lambda_{\rm core}+2C_1\eps_\ell\le\lambda_{\rm core}+\frac\gamma4<\Lambda .
\]

\emph{Step 5: second eigenvalue.} Suppose $\lambda_2(K_L,V_\ell)\le\Lambda$, and choose the first two positive modes orthonormal in $L^2(\mu_\ell)$, whether or not their eigenvalues coincide. Together with the constant $1$ they span a three-dimensional space. Every combination with unit coefficient vector has squared sup at most $1+2\mathsf S_L^2$ and squared gradient at most $2\mathsf L_L^2$, by Cauchy--Schwarz. Its $\mu_\ell$-norm is one and its energy is at most $\lambda_2(K_L,V_\ell)$. Thus~\eqref{eq:L1dens} bounds the squared $\mu_0$-norm of its restriction below by $1-\eps_\ell(1+2\mathsf S_L^2)$ and its $\mu_0$-energy above by $\lambda_2(K_L,V_\ell)+2\eps_\ell\mathsf L_L^2$. The norm lower bound is at least $3/4$, since
\[
 \eps_\ell(1+2\mathsf S_L^2)\le
 \frac{\gamma(1+2\mathsf S_L^2)}{4C_2}
 \le\frac{\gamma}{4\Lambda}\le\frac14.
\]
The restriction map is therefore injective on this three-dimensional space. Applying min--max on the core gives
\[
 \lambda_{\rm core}+\gamma
 \le\lambda_2(K_0,V_0)
 \le\frac{\lambda_2(K_L,V_\ell)+2\eps_\ell\mathsf L_L^2}
          {1-\eps_\ell(1+2\mathsf S_L^2)}.
\]
Rearranging, using $\lambda_{\rm core}+\gamma\le\Lambda$, yields
$\lambda_2(K_L,V_\ell)\ge\lambda_{\rm core}+\gamma-C_2\eps_\ell$.
If $\lambda_2(K_L,V_\ell)>\Lambda$, the same lower bound is immediate. Together with Step~4 and the bounds $C_2\eps_\ell\le\gamma/4$ and $2C_1\eps_\ell\le\gamma/4$, it gives
\[
 \lambda_2(K_L,V_\ell)-\lambda_\ell
 \ge\gamma-(C_2+2C_1)\eps_\ell\ge\gamma/2.
\]
In particular, $\lambda_\ell$ is simple.

\emph{Step 6: first eigenvalue from below and the core vector.} Let $\mathsf s=\|\phi_\ell\|^2_{L^2(\mu_0)}$ and $\mathsf a=\int\phi_\ell\dd\mu_0$, choosing the sign of $\phi_\ell$ so that $\int\phi_\ell\phi_0\dd\mu_0\ge0$ before applying Lemma~\ref{lem:eigvec}. By~\eqref{eq:L1dens},
\[
 |\mathsf s-1|\le\eps_\ell\mathsf S_L^2,\qquad
 |\mathsf a|\le\eps_\ell\mathsf S_L,\qquad
 \cE_{\mu_0}(\phi_\ell|_{K_0})\le\lambda_\ell+\eps_\ell\mathsf L_L^2.
\]
The core Poincar\'e inequality gives
$\lambda_\ell+\eps_\ell\mathsf L_L^2\ge\lambda_{\rm core}(\mathsf s-\mathsf a^2)$.
Since $\eps_\ell\le1$, it follows that
\[
 \lambda_\ell\ge\lambda_{\rm core}
       -\eps_\ell(\mathsf L_L^2+2\lambda_+\mathsf S_L^2)
 \ge\lambda_{\rm core}-C_2\eps_\ell.
\]
With Step~4 this proves the eigenvalue estimate. The nonnegative Rayleigh excess
\[
 \eta=\lambda_\ell+\eps_\ell\mathsf L_L^2
             -\lambda_{\rm core}(\mathsf s-\mathsf a^2)
 \le\eps_\ell(2C_1+\mathsf L_L^2+2\lambda_+\mathsf S_L^2)
\]
is an admissible excess for Lemma~\ref{lem:eigvec}. Hence the component of
$\phi_\ell|_{K_0}$ orthogonal to $1$ and $\phi_0$ has squared norm at most $C_R\eps_\ell$.
The two smallness estimates used to identify the sign and parity follow explicitly from
$\mathsf L_L^2+2\lambda_+\mathsf S_L^2\le C_2$ and $C_2\ge2\gamma\mathsf S_L^2$:
\[
 C_R\eps_\ell\le\frac{2C_1\eps_\ell}{\gamma}
                    +\frac{C_2\eps_\ell}{\gamma}\le\frac14+\frac14=\frac12,
 \qquad
 \mathsf S_L^2(\eps_\ell+\eps_\ell^2)
 \le2\mathsf S_L^2\eps_\ell\le\frac14.
\]
Thus the coefficient of $\phi_0$ has square at least
$\mathsf s-\mathsf a^2-C_R\eps_\ell\ge1/4$ and is positive with the chosen sign.
Reflection in $x$ commutes with the operator and preserves its one-dimensional first eigenspace,
so $\phi_\ell$ is even or odd. An even function is $\mu_0$-orthogonal to the odd function $\phi_0$;
the positive coefficient therefore forces oddness. Finally Lemma~\ref{lem:eigvec} gives
\[
 \|\phi_\ell-\phi_0\|^2_{L^2(\mu_0)}
 \le\eps_\ell\mathsf S_L^2+2\eps_\ell^2\mathsf S_L^2+2C_R\eps_\ell
 \le C_E\eps_\ell.
\]

\emph{Step 7: uniform core estimate.} The difference $\phi_\ell-\phi_0$ is $(\mathsf L_L+\mathsf L_0)$-Lipschitz on $K_0$, and Lemma~\ref{lem:interp} on $K_0$ with the probability $\mu_0$ gives $\|\phi_\ell-\phi_0\|_{C(K_0)}\le E_0(\ell)$, including the interface $x=\pm a$. In particular the traces $f_\ell=\phi_\ell(a,\cdot)$ and $f_0=\phi_0(a,\cdot)$ differ by at most $E_0(\ell)$ on all of $Y$.

\emph{Step 8: a stopped representation on the wing.} Fix a point $(a+s_0,y)$ of the right wing, $0<s_0\le L$, $y\in Y$; boundary points of $Y$, the cap $s_0=L$ and their intersections are allowed. Let $X=(a+\mathsf s_t,\mathsf X^y_t)$ be the reflected diffusion of the pair $(K_L,V_\ell)$ started there, with regulator $\rk=(\rk^1,\rk^y)$ and $\tau=\inf\{t:\mathsf s_t=0\}$; it exists and is unique for every such starting point by Section~\ref{subsec:pairs}, because $K_L$ is convex and $\nabla V_\ell$ is Lipschitz on all of $K_L$ by Step~1. Before $\tau$ the process stays in the right wing, where $V_\ell=M+2+\ell\,\mathsf U$ with $\mathsf U(s,y)=H_L(s/L,y)$, $\partial_s\mathsf U=La_L\ge La_0$ and $\nabla_y\mathsf U=g_L$. By Step~1(i) the same formula holds for $a-\frac1{\ell L}\le x\le a$, so the drift is $C^1$ on a relative neighbourhood of the closed wing in $K_L$, the interface $x=a$ included; the layer $a-\frac{M+3}{\ell L}\le|x|\le a-\frac1{\ell L}$, in which $V_\ell$ changes branch, lies inside the core and is not visited before $\tau$. The outward normal cone of the product $K_L$ at a point $(x,y)$ is the product of the normal cones of $[-a-L,a+L]$ at $x$ and of $Y$ at $y$, also at the corners. Consequently $\rk^y$ takes its increments in the normal cone of $Y$, and $\rk^1$ increases only at the cap, so it is nondecreasing before $\tau$. Hence, for $t<\tau$,
\[
 \dd\mathsf s_t=\sqrt2\dd\BM^1_t-\ell\,\partial_s\mathsf U\dd t-\dd\rk^1_t\le\sqrt2\dd\BM^1_t-\ell La_0\dd t .
\]
Taking expectations of $\mathsf s_{t\wedge\tau}\ge0$ gives $\ell La_0\E(t\wedge\tau)\le s_0\le L$, so $\E\tau\le1/(\ell a_0)$. For $0<\mathsf q<\ell a_0$ let $\mathsf b=\mathsf q/(L(\ell a_0-\mathsf q))$; then $\mathsf q(1+\mathsf bs)-\ell La_0\mathsf b\le\mathsf q+\mathsf q\mathsf bL-\ell La_0\mathsf b=0$ for $0\le s\le L$, so $e^{\mathsf q(t\wedge\tau)}(1+\mathsf b\,\mathsf s_{t\wedge\tau})$ is a supermartingale by It\^o's formula, and
\begin{equation}\label{eq:expmom}
 \E e^{\mathsf q\tau}\le1+\mathsf bL=\frac1{1-\mathsf q/(\ell a_0)}\qquad(0\le\mathsf q<\ell a_0),
\end{equation}
uniformly in the starting point. Since $\phi_\ell$ is a bounded continuous eigenfunction, $e^{\lambda_\ell t}\phi_\ell(X_t)$ is a martingale for every starting point (Section~\ref{subsec:pairs}); this follows from the Markov property and~\eqref{eq:processsemigroup}, not from It\^o's formula, so no regularity of $\phi_\ell$ at the interface, at the cap, on the lateral faces or at their corners is needed. Optional stopping at the bounded time $t\wedge\tau$ is valid. Moreover, $\tau<\infty$ almost surely by the mean bound, and $e^{\lambda_\ell(t\wedge\tau)}|\phi_\ell(X_{t\wedge\tau})|\le\mathsf S_L e^{\Lambda\tau}$, an integrable random variable by~\eqref{eq:expmom} and $\Lambda\le\ell a_0/4$. Continuity of the paths and of $\phi_\ell$, followed by dominated convergence, therefore gives
\begin{equation}\label{eq:stoppedrep}
 \phi_\ell(a+s_0,y)=\E\big[e^{\lambda_\ell\tau}f_\ell(\mathsf X^y_\tau)\big]\qquad\text{for every }(s_0,y)\in[0,L]\times Y .
\end{equation}
At $s_0=0$, this is the identity $\phi_\ell(a,y)=f_\ell(y)$ with $\tau=0$.

\emph{Step 9: coupling with the characteristic.} Work in the coordinates $(s,y)$ on the convex set $\mathsf C_L=[0,L]\times Y$, on which $\mathsf U$ is convex. Let $\mathsf z_t$ be the solution in $\mathsf C_L$ of the deterministic reflected equation $\dd\mathsf z=-\ell\nabla\mathsf U(\mathsf z)\dd t-\dd\rk^{\mathsf z}$ from $(s_0,y)$. Its velocity $(-\ell La_L,-\ell g_L)$ points inward at the cap and, by~(W3), not outward at the lateral faces, so no reflection occurs before its $s$ component reaches $0$; until then, with $\xi=s/L$, it satisfies $\dd y/\dd\xi=g_L/a_L=\mathsf v_L$. Hence it reaches $\{s=0\}$ at the point $(0,\Fl_{L,\xi_0}(y))$, $\xi_0=s_0/L$, at a time at most $s_0/(\ell La_0)$, and then stays there, because $g_L(0,\cdot)=0$ and the reflection at $\{s=0\}$ cancels the remaining velocity, which is normal to that face. Up to time $\tau$ the process $\mathsf Z_t=(\mathsf s_t,\mathsf X^y_t)$ solves the reflected equation in $\mathsf C_L$ with the same drift, with no reflection at $\{s=0\}$. Since $\mathsf U$ is convex and by~\eqref{eq:normalcone} for both regulators,
\[
 \dd|\mathsf Z_t-\mathsf z_t|^2\le2\sqrt2\langle\mathsf Z_t-\mathsf z_t,\dd\BM_t\rangle+2N\dd t\quad(t\le\tau).
\]
The stochastic integral stopped at $t\wedge\tau$ has mean zero: its integrand is bounded by the diameter of the compact set $\mathsf C_L$. Consequently
$\E|\mathsf Z_{t\wedge\tau}-\mathsf z_{t\wedge\tau}|^2\le2N\E(t\wedge\tau)$.
Since $\tau<\infty$ almost surely and $\E\tau\le1/(\ell a_0)$ by Step~8, continuity and Fatou's lemma yield
\[
 \E|\mathsf Z_\tau-\mathsf z_\tau|^2
 \le2N\,\E\tau\le\frac{2N}{\ell a_0}.
\]
If $\mathsf z$ has not yet reached $\{s=0\}$ at time $\tau$, its $s$ component is at most $|\mathsf Z_\tau-\mathsf z_\tau|$, it needs at most a further time $|\mathsf Z_\tau-\mathsf z_\tau|/(\ell La_0)$ to arrive, and its transverse speed is at most $\ell U_{y,L}$; so its remaining transverse displacement is at most $U_{y,L}|\mathsf Z_\tau-\mathsf z_\tau|/(La_0)$. In all cases $|\mathsf X^y_\tau-\Fl_{L,\xi_0}(y)|\le C_X|\mathsf Z_\tau-\mathsf z_\tau|$, so
\[
 \E|\mathsf X^y_\tau-\Fl_{L,\xi_0}(y)|^2\le C_X^2\frac{2N}{\ell a_0}.
\]

\emph{Step 10: the uniform wing estimate.} In~\eqref{eq:stoppedrep} replace $f_\ell$ by $f_0$, at cost $E_0(\ell)\,\E e^{\lambda_\ell\tau}$; replace $\mathsf X^y_\tau$ by $\Fl_{L,\xi_0}(y)$, at cost $\mathsf L_0(\E e^{2\lambda_\ell\tau})^{1/2}(\E|\mathsf X^y_\tau-\Fl_{L,\xi_0}(y)|^2)^{1/2}$; and replace the factor $e^{\lambda_\ell\tau}$ by one, at cost $\mathsf S_0(\E e^{\lambda_\ell\tau}-1)$. By~\eqref{eq:expmom} with $\mathsf q=\lambda_\ell\le\Lambda$ and $\mathsf q=2\lambda_\ell\le2\Lambda$, the sum is at most $E_W(\ell)$, and what remains is $f_0(\Fl_{L,\xi_0}(y))=\phi_0^L(a+s_0,y)$. The estimate is uniform over the wing, including the cap, the lateral faces and their corners; on the core it is Step~7, and the left wing follows by oddness.

\emph{Step 11: the closed threshold.} The first four entries of~\eqref{eq:ellstar} give~\eqref{eq:wingtests}. In particular,
$1-\Lambda/(\ell a_0)\ge3/4$ and $1-2\Lambda/(\ell a_0)\ge1/2$, so
\[
 E_W(\ell)\le2E_0(\ell)
             +2\mathsf L_0C_X\sqrt{\frac{N}{\ell a_0}}
             +\frac{2\mathsf S_0\Lambda}{\ell a_0}.
\]
The fifth entry gives $C_\lambda\eps_\ell=C_\lambda C_m/\ell\le e_\lambda$.
The sixth and seventh entries give, respectively,
\[
 2\sqrt{\frac{C_EC_m}{\ell}}\le\frac{e_\Phi}{6},
 \qquad
 \left[\frac{4\{2(\mathsf L_L+\mathsf L_0)\}^NC_EC_m}{c_{\rm sb}\ell}\right]^{1/(N+2)}
 \le\frac{e_\Phi}{6},
\]
and hence $2E_0(\ell)\le e_\Phi/3$. The eighth entry makes the second term in the preceding bound for $E_W$ at most $e_\Phi/3$, and the ninth does the same for the third term. Adding these three contributions gives $E_W(\ell)\le e_\Phi$.
\end{proof}

The winged pair is a convex weighted pair whose first mode, at every point including the end caps and all lateral faces, equals up to a controlled error the core trace transported along the finite-length characteristics. The next section adds the heat errors on the whole parabolic boundary.
\section{The finite thermal budget: proof of Theorem~\ref{thm:E}}\label{sec:budget}

Finite choices of the wing length and steepness produce a reference profile built from the terminal mode. Comparing the winged first mode with this profile controls its heat extension on the whole closed space-time cylinder and on every part of the parabolic boundary. All modes are divided by the single constant $M_T=\|\Phi\|_\infty\ge1$ of Proposition~\ref{prop:terminalmono}; there is no renormalization by finite maxima.

\subsection{Selections and statement}\label{subsec:selections}
The selections follow the order fixed in the introduction: terminal data, budget unit, regularization, lift dimensions, length, steepness.

Fix terminal data satisfying the hypotheses of Proposition~\ref{prop:gaussquot}, numbers $A_-\le A_*$ and $B_+\ge B_*$ (so $B_+\ge1$), and $0<\zeta\le\frac1{16}$. Let $\delta$ be as in~\eqref{eq:delta}, select $m_d,\dots,m_1$ satisfying~\ref{D:speed}--\ref{D:spec}, and let $(K_0,V_C)$ be the core of Corollary~\ref{cor:core}. With the notation of Section~\ref{sec:wings}, let $L$ be an integer with
\begin{equation}\label{eq:Lchoice}
 L\ge\max\Big\{L_{\rm conv},\ \frac{4C_b}\zeta,\ 16\sqrt{\frac2\zeta}\Big\},
\end{equation}
and let $H_L$ be the function of Lemma~\ref{lem:lengthconvex}. Apply Theorem~\ref{thm:wings} to the core $(K_0,V_C)$ and $H_L$ with $x_0=0$ and
\begin{gather*}
 \cD_0=2\sqrt{a^2+R_Y^2},\qquad \cD_L=2\sqrt{(a+L)^2+R_Y^2},\\
 r_0=\min\{a,\Rs\sqrt{m_1}\},\qquad M=\tfrac12R_Y^2+\tfrac12k_0a^2+C_FR^{(d+1)},
\end{gather*}
\[
 \lambda_+=\Lambda_C,\qquad\gamma=\gamma_C,\qquad a_0=\tfrac12,\qquad e_\Phi=\zeta,\qquad e_\lambda=e_W:=\min\Big\{\zeta,\frac{1-\Lambda_C}8,\frac{\gamma_C}8\Big\},
\]
and let $\ell$ be an integer satisfying~\eqref{eq:ellstar}. These data are legitimate: $V_C$ is smooth, convex and even in $x$; $0\le V_C\le M$ follows from $F\ge0$, $F(x,0)=\frac{k_0}2x^2$, $|\nabla_sF|\le C_F$ and $|S(y)|\le R^{(d+1)}$ (Lemma~\ref{lem:derivbounds}); $B_{r_0}(0)\subset K_0\subset B_{\cD_0/2}(0)$; the spectral data come from~\eqref{eq:coreout}; and (W1)--(W3) hold with $a_L\ge\frac12$ by Lemma~\ref{lem:lengthconvex}. Write $V_W=V_\ell$ for the winged potential on $K_L=[-a-L,a+L]\times Y$, let $\lambda_W$ and $\phi_W$ be its first eigenvalue and normalized mode, signed as in Theorem~\ref{thm:wings}, and for $z=(x,y)\in K_L$ put
\[
 \widehat\phi_W=\frac{\phi_W}{M_T},\qquad u(z,t)=e^{\lambda_Wt}\big(P^{K_L}_t\widehat\phi_W\big)(z),\qquad\Gamma=(K_L\times\{0\})\cup(\partial K_L\times[0,T]),\quad T=\tfrac12 .
\]
Thus $M_Tu$ is the heat extension~\eqref{eq:effquot} of $\phi_W$.

\begin{theorem}[Finite weighted certificate]\label{thm:budget}
Under these selections, $(K_L,V_W)$ is a bounded admissible pair whose first positive eigenvalue $\lambda_W\le\Lambda_C+e_W<1$ is simple, with odd mode and $\lambda_2(K_L,V_W)-\lambda_W\ge\gamma_C/2$, and
\[
 \max_{K_L\times[0,T]}u\ge A_--15\zeta,\qquad\max_\Gamma|u|\le B_++16\zeta,\qquad\max_\Gamma u\ge1-2\zeta .
\]
In particular, if $A_--qB_+>0$ for some $q>0$ and $\zeta<\min\{\frac1{16},(A_--qB_+)/(32(1+q))\}$, then $\cQ_{1/2}(K_L,V_W)>q$.
\end{theorem}

The constants $15\zeta$, $16\zeta$ and $2\zeta$ are sums of the errors of the individual stages, each of which is at most a fixed multiple of $\zeta$ by the selections above.

\subsection{Proof of Theorem~\ref{thm:budget}}
The proof compares the actual heat extension with that of a reference profile, then estimates the reference heat at the interior point, at the caps, on the lateral walls, and at short times.

\begin{proof}
\emph{Step 1: spectral statements.} They are the conclusions of Theorem~\ref{thm:wings} with the data above: $|\lambda_W-\lambda_C|\le e_W$ and $\lambda_C<\Lambda_C$.

\emph{Step 2: the reference profile.} Define $\cR$ on $K_L$ by
\[
 \cR(x,y)=\begin{cases}\Phat(x,S(y)),&|x|\le a,\\ g\big(S(\Fl_{\theta(\xi)}y)\big),&x=a+L\xi,\ 0\le\xi\le1,\end{cases}\qquad\cR(-x,y)=-\cR(x,y).
\]
It is continuous at $x=a$ because $\Fl_0=\mathrm{id}$ and $\Phat(a,\cdot)=g$, and $|\cR|\le1$. Since $\theta=0$ on $[0,\frac14]$ and $\theta=1$ on $[\frac34,1]$, $\cR$ equals $g(S(y))$ on the \emph{initial plateau} $a\le x\le a+\frac L4$ and $f_{\rm cap}(y):=g(S(\Fl_1y))$ on the \emph{final plateau} $a+\frac{3L}4\le x\le a+L$, and Lemma~\ref{lem:transporterr} gives $\|f_{\rm cap}-g\circ S^\delta_1\|_\infty\le\zeta$. By Proposition~\ref{prop:terminalmono} on the core and Lemma~\ref{lem:transporterr} on the wings, for every $(x,y)\in K_L$,
\begin{equation}\label{eq:envelope}
 |\cR(x,y)|\le\sup_{0\le\vartheta\le1}g\big(S^\delta_\vartheta(y)\big)+\zeta .
\end{equation}

\emph{Step 3: from the actual mode to the reference.} On $K_0$, Theorem~\ref{thm:wings} gives $|\phi_W-\phi_C|\le\zeta$ and Corollary~\ref{cor:core} gives $|\phi_C/M_T-\Phat\circ(\mathrm{id},S)|\le\zeta$, so $|\widehat\phi_W-\cR|\le2\zeta$. On the right wing, $|\widehat\phi_W-\phi_C^L/M_T|\le\zeta$, where $\phi_C^L(a+L\xi,y)=\phi_C(a,\Fl_{L,\xi}(y))$; by Proposition~\ref{prop:modebounds} and~\eqref{eq:coreout}, $\Lip(\phi_C(a,\cdot)/M_T)\le\sqrt{e\lambda_C}(1+\zeta)<2$, so Lemma~\ref{lem:charL} and~\eqref{eq:Lchoice} give $|\phi_C(a,\Fl_{L,\xi}y)-\phi_C(a,\Fl_{\theta(\xi)}y)|/M_T\le2C_b/L\le\zeta/2$; and~\eqref{eq:coreout} gives $|\phi_C(a,\cdot)/M_T-g\circ S|\le\zeta$. Hence $\|\widehat\phi_W-\cR\|_\infty\le3\zeta$, also on the left wing by oddness. Moreover $|\lambda_W-\lambda_T|\le e_W+\zeta\le2\zeta$. Since $P^{K_L}_t$ is a contraction in the sup norm and all exponents $\lambda t$ are at most $\frac12$, the mean value theorem gives
\begin{equation}\label{eq:transfer}
 \sup_{0\le t\le T}\big\|u(\cdot,t)-e^{\lambda_Tt}P^{K_L}_t\cR\big\|_\infty\le e^{1/2}(3\zeta+T\cdot2\zeta)<8\zeta .
\end{equation}

\emph{Step 4: plateaus.} Reflected Brownian motion in $K_L=[-a-L,a+L]\times Y$ is the pair of independent reflected Brownian motions in the interval and in $Y$ (Section~\ref{subsec:pairs}). Let $x_*=a+L/8$. The initial plateau $[a,a+L/4]$ contains $x_*$ at distance $L/8$ from each end and contains neither endpoint of the reflecting interval. The final plateau $[a+3L/4,a+L]$ contains the reflecting endpoint $a+L$, at distance $L/4$ from its other end. Thus both satisfy the respective hypotheses of Lemma~\ref{lem:plateau} with $\varrho=L/8$. By that lemma, each of the two events ``the longitudinal motion started at $x_*$ leaves the initial plateau before time $T$'' and ``the longitudinal motion started at the cap $x=a+L$ leaves the final plateau before time $T$'' has probability at most $2T(8/L)^2=64/L^2\le\zeta/8$, by~\eqref{eq:Lchoice}. Since $|\cR|\le1$, replacing $\cR$ by its plateau value changes $e^{\lambda_Tt}P^{K_L}_t\cR$ at these starting points by at most $e^{1/2}\cdot2\cdot\zeta/8\le\zeta$: for $y\in Y$ and $0\le t\le T$,
\begin{equation}\label{eq:plateaus}
 \big|e^{\lambda_Tt}(P^{K_L}_t\cR)(x_*,y)-e^{\lambda_Tt}P^Y_t(g\circ S)(y)\big|\le\zeta,\qquad
 \big|e^{\lambda_Tt}(P^{K_L}_t\cR)(a+L,y)-e^{\lambda_Tt}P^Y_tf_{\rm cap}(y)\big|\le\zeta .
\end{equation}

\emph{Step 5: the numerator.} By~\eqref{eq:plateaus} at $(x_*,0)$ and $t=T$, then Lemma~\ref{lem:hardsoft} (with $S=S^\delta_0$), Lemma~\ref{lem:origin} and Proposition~\ref{prop:centrallaw}, whose errors are at most $\zeta$ each and are multiplied by $e^{\lambda_TT}\le e^{1/2}<2$,
\[
 e^{\lambda_TT}(P^{K_L}_T\cR)(x_*,0)\ge e^{\lambda_TT}(\G_{2^{-d}}g)(0)-7\zeta=A_*-7\zeta\ge A_--7\zeta .
\]
With~\eqref{eq:transfer}, $u((x_*,0),T)\ge A_--15\zeta$.

\emph{Step 6: the caps.} Let $\tau_0\le t\le T$ and $y\in Y$. By Lemmas~\ref{lem:transporterr} and~\ref{lem:hardsoft}, $0\le f_{\rm cap}\le g\circ S^\delta_1+\zeta\le g\circ S^0_1+2\zeta$, and Lemma~\ref{lem:reflcap} with the definition~\eqref{eq:AB} of $B_*$ gives $e^{\lambda_Tt}P^Y_t(g\circ S^0_1)(y)\le B_*+e^{1/2}\frac32\zeta$. With~\eqref{eq:plateaus}, $|e^{\lambda_Tt}(P^{K_L}_t\cR)(a+L,y)|\le B_*+\zeta+e^{1/2}\cdot\frac72\zeta\le B_++7\zeta$, and with~\eqref{eq:transfer}, $|u((a+L,y),t)|\le B_++15\zeta$. The left cap follows by oddness. All $y\in Y$ are allowed, so the corners between caps and lateral faces are included.

\emph{Step 7: the lateral boundary.} Let $y\in\partial Y$, $|x|\le a+L$ and $0\le t\le T$. By the product structure and~\eqref{eq:envelope}, $|(P^{K_L}_t\cR)(x,y)|\le\E\sup_\vartheta g(S^\delta_\vartheta(X_t))+\zeta$, where $X$ is reflected Brownian motion in $Y$ from $y$; the supremum over $\vartheta$ is inside the expectation, so the position of the longitudinal coordinate, in the core, in a transition or on a plateau, is irrelevant. Lemma~\ref{lem:lateral} gives $|e^{\lambda_Tt}(P^{K_L}_t\cR)(x,y)|\le e^{1/2}\cdot2\zeta<4\zeta$, and with~\eqref{eq:transfer}, $|u|\le12\zeta$ on the lateral boundary $[-a-L,a+L]\times\partial Y$. This covers the walls of the core, of the wings and all their intersections; the virtual radii of the upper levels and the axes are not faces of $K_L$.

\emph{Step 8: short times.} For $0\le t\le\tau_0=\zeta/2$ and all $z\in K_L$, $|u(z,t)|\le e^{\zeta/2}\|\widehat\phi_W\|_\infty\le e^{\zeta/2}(1+3\zeta)\le1+5\zeta\le B_++5\zeta$; this includes the face $t=0$.

\emph{Step 9: conclusion.} The boundary $\partial K_L$ consists of the two caps and of the lateral boundary, so Steps~6--8 give $\max_\Gamma|u|\le B_++15\zeta$, and Step~5 gives the first inequality. For the third, oddness gives $\max_{K_L}\widehat\phi_W=\|\phi_W\|_\infty/M_T\ge(\|\phi_C\|_\infty-\zeta)/M_T\ge1-2\zeta$, and the face $t=0$ belongs to $\Gamma$. Finally, $M_Tu$ is the heat extension of $\phi_W$, $\max_\Gamma u>0$, and $A_--15\zeta-q(B_++16\zeta)>A_--qB_+-32\zeta(1+q)>0$, so the effective quotient exceeds $q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:E}]
It suffices to consider $1<q<\sqrt e$. Choose the terminal data of Lemma~\ref{lem:terminalparams}, $A_-=e^{k_0/2}(1-\eps)$ and $B_+=e^{\Lambda_\eps\eps}$; then $A_-\le A_*$ and $B_+\ge B_*$ by Proposition~\ref{prop:gaussquot}, and $A_--qB_+>0$ by Lemma~\ref{lem:terminalparams}. Choose $\zeta$ as in Theorem~\ref{thm:budget}. The pair $(K_L,V_W)$ is explicit, $K_L$ is a product of an interval and balls, $V_W\in C^{1,1}(K_L)$ is convex, and $\lambda_W<1$.
\end{proof}

The weighted problem is now solved with explicit parameters. The remaining stages convert the winged pair into a convex body without potential, by smoothing, dilation and a barrel, and each of them must spend only a fixed part of the margin.
\section{Quantitative smoothing of convex pairs}\label{sec:smoothing}

The barrel theorem requires a smooth base, and the final domain must be smooth. Both smoothings use one explicit construction: an inner convex body obtained by mollifying the gauge, and a potential obtained by mollifying a convex Lipschitz extension. Two-sided eigenvalue bounds, eigenfunction bounds up to every boundary point, and heat bounds on the full space-time cylinder have explicit constants determined by data of the source pair. No spectral information about the approximating pair is required; the relevant gap is that of the source pair.

\subsection{Data and a priori bounds}
Domain and potential are changed separately, with their own normalizations, and then combined. A universal bound for the second eigenvalue makes all mode bounds explicit.

Throughout this section $K^-\subset K$ are convex bodies in $\R^N$ with
\begin{equation}\label{eq:smdata}
 B_r(0)\subset K^-\subset K\subset B_R(0),\qquad d_H(K,K^-)\le\delta_H<r ,
\end{equation}
where $d_H$ is the Hausdorff distance, $V\in C^{1,1}(K)$ is convex with $\osc_KV\le M$, and $V^-\in C^{1,1}(K^-)$ is convex with $\sup_{K^-}|V^--V|\le\eps_V\le\frac14$. Three admissible pairs are involved,
\[
 (K,V),\qquad(K^-,V|_{K^-}),\qquad(K^-,V^-),
\]
with probabilities $\mu$, $\mu^\circ$, $\mu^-$ and eigenvalues $\lambda_k$, $\lambda^\circ_k$, $\lambda^-_k$, respectively. Thus the circle records a change of domain only, and the minus sign records both changes. Explicitly,
\[
 \dd\mu^\circ(x)=\frac{\one_{K^-}(x)e^{-V(x)}\dd x}{\int_{K^-}e^{-V}},\qquad
 \dd\mu^-(x)=\frac{\one_{K^-}(x)e^{-V^-(x)}\dd x}{\int_{K^-}e^{-V^-}}.
\]
The notation $(K^-,V)$ below always means $(K^-,V|_{K^-})$. For any one of these probabilities $\nu$, write $\cE_\nu(f)=\int|\nabla f|^2\dd\nu$; a normalized first mode has $\nu$-mean zero and squared $L^2(\nu)$ norm one. Assume $\lambda_1$ is simple with $\lambda_2-\lambda_1\ge\gamma>0$, and let $\phi$ be the normalized first mode of $(K,V)$. Let $\Pi:K\to K^-$ be the metric projection, and put $\cD=2R$,
\begin{equation}\label{eq:Lambdasm}
 \begin{gathered}
 \Lambda_{\rm sm}=e^{M+2}\Big(\frac Rr\Big)^N\max\Big\{\frac{2(N+2)}{r^2},\frac{4R^2(N+2)^2(N+4)}{(N+1)r^4}\Big\},\\
 S_{\rm sm}=e^{\cD\sqrt{\Lambda_{\rm sm}}},\qquad L_{\rm sm}=\sqrt{e\Lambda_{\rm sm}}\,S_{\rm sm},
 \end{gathered}
\end{equation}
\begin{equation}\label{eq:Ism}
 c_{\rm sb}=\frac{e^{-M}r^N}{R^N\cD^N},\qquad\cI_{\rm sm}(z)=\max\Big\{2\sqrt z,\ \Big(\frac{4(4L_{\rm sm})^Nz}{c_{\rm sb}}\Big)^{1/(N+2)}\Big\}.
\end{equation}

\begin{lemma}[Universal bounds]\label{lem:smuniv}
$\lambda_2,\lambda_2^\circ,\lambda_2^-\le\Lambda_{\rm sm}$. Every normalized mode of the three pairs with eigenvalue at most $\Lambda_{\rm sm}$ is bounded by $S_{\rm sm}$ and $L_{\rm sm}$-Lipschitz, and $L_{\rm sm}^2\ge\Lambda_{\rm sm}S_{\rm sm}^2$. If $f$ is $2L_{\rm sm}$-Lipschitz on $K$ with $\int f^2\dd\mu\le z$, or on $K^-$ with $\int f^2\dd\mu^\circ\le z$, then $\|f\|_\infty\le\cI_{\rm sm}(z)$.
\end{lemma}

\begin{proof}
Use the three-dimensional space of polynomials $\mathsf b_0+\mathsf b_1x_1+\mathsf b_2x_1^2$ in~\eqref{eq:minmax}. For the uniform probability on $B_r$, $\E x_1=\E x_1^3=0$, $\E x_1^2=\mathsf u_2:=r^2/(N+2)$ and $\E x_1^4=3r^4/((N+2)(N+4))$. Subtracting $(\E x_1^2)^2$ gives $\Var(x_1^2)=\mathsf v_2:=2(N+1)r^4/((N+2)^2(N+4))$, so the mean square of the polynomial is $(\mathsf b_0+\mathsf b_2\mathsf u_2)^2+\mathsf u_2\mathsf b_1^2+\mathsf v_2\mathsf b_2^2$. Each of the three probabilities has density at least $e^{-(M+2)}/|B_R|$ on $B_r$, since the oscillation of $V^-$ is at most $M+2\eps_V$, and $|\nabla(\mathsf b_1x_1+\mathsf b_2x_1^2)|^2\le2\mathsf b_1^2+8R^2\mathsf b_2^2$ on $B_R$. The Rayleigh quotient of every nonzero polynomial of this space is therefore at most $e^{M+2}(R/r)^N\max\{2/\mathsf u_2,8R^2/\mathsf v_2\}=\Lambda_{\rm sm}$, and min--max applies. The mode bounds are Proposition~\ref{prop:modebounds} with diameter $\cD$. The last statement is Lemma~\ref{lem:interp}: $\mu$ and $\mu^\circ$ have densities at least $e^{-M}/|B_R|$, the bodies contain $B_r(0)$ and have diameter at most $\cD$, so the small-ball constant~\eqref{eq:smallball} is $c_{\rm sb}$.
\end{proof}

\begin{lemma}[Collar]\label{lem:collar}
The mass $\mathsf m:=\mu(K\setminus K^-)$ satisfies $\mathsf m\le\bar{\mathsf m}:=e^MN\delta_H/r$, and $\mu=(1-\mathsf m)\mu^\circ$ on $K^-$.
\end{lemma}

\begin{proof}
For a convex body $J$ and a unit vector $\omega$, write $h_J(\omega)=\sup_{x\in J}x\cdot\omega$ for its support function. The Hausdorff bound gives $h_{K^-}\ge h_K-\delta_H$, while the contained ball gives $h_K\ge r$. Consequently $(1-\delta_H/r)h_K\le h_{K^-}$, so $(1-\delta_H/r)K\subset K^-$ and $|K\setminus K^-|/|K|\le1-(1-\delta_H/r)^N\le N\delta_H/r$. The density of $\mu$ is at most $e^M/|K|$.
\end{proof}

The universal bounds make all later constants independent of which of the three pairs is considered, and the collar lemma converts the Hausdorff distance $\delta_H$ into a bound for the lost mass.

\subsection{Change of domain}
Restriction of original modes and extension of inner modes by metric projection give explicit trial spaces in both directions.

\begin{proposition}[Domain change]\label{prop:domainchange}
Assume $\bar{\mathsf m}\le1/(6S_{\rm sm}^2)$ and put $e_{\rm dom}=6L_{\rm sm}^2\bar{\mathsf m}$. Then $|\lambda^\circ_k-\lambda_k|\le e_{\rm dom}$ for $k=1,2$, so $\lambda_2^\circ-\lambda_1^\circ\ge\gamma_{\rm dom}:=\gamma-2e_{\rm dom}$. If $\gamma_{\rm dom}>0$, let $\phi^\circ$ be the normalized first mode of $(K^-,V)$ and define
\[
 z_{\rm dom}=S_{\rm sm}^2\bar{\mathsf m}+2S_{\rm sm}^2\bar{\mathsf m}^2+\frac{2(e_{\rm dom}+L_{\rm sm}^2\bar{\mathsf m}+\Lambda_{\rm sm}S_{\rm sm}^2\bar{\mathsf m}^2)}\gamma .
\]
For a suitable sign of $\phi^\circ$,
\[
 \|\phi^\circ\circ\Pi-\phi\|_{C(K)}\le\cI_{\rm sm}(z_{\rm dom}).
\]
\end{proposition}

\begin{proof}
\emph{Step 1: restriction.} For $k=1,2$ choose an $L^2(\mu)$-orthonormal family consisting of the constant $1$ and the first $k$ modes of $(K,V)$, and let $\mathsf f$ be a combination with unit coefficient vector. Then $\int_K\mathsf f^2\dd\mu=1$, $|\mathsf f|\le\sqrt{k+1}S_{\rm sm}\le\sqrt3S_{\rm sm}$ and $\cE_\mu(\mathsf f)\le\lambda_k$. Lemma~\ref{lem:collar} gives
\[
 \int_{K^-}\mathsf f^2\dd\mu^\circ
 =\frac{1-\int_{K\setminus K^-}\mathsf f^2\dd\mu}{1-\mathsf m}
 \ge\frac{1-3S_{\rm sm}^2\mathsf m}{1-\mathsf m}>0,\qquad
 \int_{K^-}|\nabla\mathsf f|^2\dd\mu^\circ\le\frac{\lambda_k}{1-\mathsf m}.
\]
The positive lower bound for every coefficient vector proves that restriction is injective on this $(k+1)$-dimensional space. Since $3S_{\rm sm}^2\mathsf m\le1/2$, min--max and $(1-t)^{-1}\le1+2t$ for $0\le t\le1/2$ give
\[
 \lambda^\circ_k\le\frac{\lambda_k}{1-3S_{\rm sm}^2\mathsf m}
 \le\lambda_k+6\Lambda_{\rm sm}S_{\rm sm}^2\mathsf m
 \le\lambda_k+e_{\rm dom}.
\]

\emph{Step 2: projection.} Choose the corresponding $L^2(\mu^\circ)$-orthonormal family for $(K^-,V)$ and a combination $\mathsf f^\circ$ with unit coefficient vector. The extension $\mathsf f=\mathsf f^\circ\circ\Pi$ is $\sqrt3L_{\rm sm}$-Lipschitz because $\Pi$ is $1$-Lipschitz. On $K^-$ it equals $\mathsf f^\circ$, so extension is injective,
\[
 \int_K\mathsf f^2\dd\mu\ge1-\mathsf m,\qquad
 \int_K|\nabla\mathsf f|^2\dd\mu
 \le(1-\mathsf m)\lambda^\circ_k+3L_{\rm sm}^2\mathsf m .
\]
The second term bounds the energy on the collar by its mass times the squared Lipschitz constant; no derivative of the projection at a boundary point is needed. Since $S_{\rm sm}\ge1$ and $\mathsf m\le1/(6S_{\rm sm}^2)\le1/2$, min--max gives
\[
 \lambda_k\le\lambda^\circ_k+\frac{3L_{\rm sm}^2\mathsf m}{1-\mathsf m}
 \le\lambda^\circ_k+e_{\rm dom}.
\]

\emph{Step 3: eigenfunction.} Let $\mathsf f=\phi^\circ\circ\Pi$, $\mathsf s=\int\mathsf f^2\dd\mu$ and $\mathsf a=\int\mathsf f\dd\mu$. Since $\phi^\circ$ has $\mu^\circ$-mean zero and unit norm, its contribution to $\mathsf a$ on $K^-$ vanishes. Thus
\[
 |\mathsf a|\le S_{\rm sm}\bar{\mathsf m},\qquad
 1-\mathsf m\le\mathsf s\le1-\mathsf m+S_{\rm sm}^2\mathsf m,\qquad
 |\mathsf s-1|\le S_{\rm sm}^2\bar{\mathsf m},
\]
and $\cE_\mu(\mathsf f)\le(1-\mathsf m)\lambda^\circ_1+L_{\rm sm}^2\bar{\mathsf m}$. In particular,
\begin{align*}
 \cE_\mu(\mathsf f)-\lambda_1(\mathsf s-\mathsf a^2)
 &\le(1-\mathsf m)(\lambda^\circ_1-\lambda_1)
       +L_{\rm sm}^2\bar{\mathsf m}+\lambda_1\mathsf a^2\\
 &\le e_{\rm dom}+L_{\rm sm}^2\bar{\mathsf m}
       +\Lambda_{\rm sm}S_{\rm sm}^2\bar{\mathsf m}^2 .
\end{align*}
Choose the sign of $\phi^\circ$ so that $\int\mathsf f\phi\dd\mu\ge0$. Lemma~\ref{lem:eigvec}, with the gap $\gamma$ of the source pair, now gives $\|\mathsf f-\phi\|^2_{L^2(\mu)}\le z_{\rm dom}$. The difference is $2L_{\rm sm}$-Lipschitz, and Lemma~\ref{lem:smuniv} gives the uniform bound on the whole of $K$, including the collar and every boundary point.
\end{proof}

The domain change thus costs $e_{\rm dom}$ in the first two eigenvalues and $z_{\rm dom}$ in the squared $L^2$ distance of the modes, and both quantities are of the order of the lost mass $\bar{\mathsf m}$.

\subsection{Change of potential}
On the fixed inner body the two potentials differ by at most $\eps_V$, so the probabilities are uniformly comparable.

\begin{proposition}[Potential change]\label{prop:potchange}
Let $c_V=(1-2\eps_V)^{-1}$ and $e_{\rm pot}=(c_V^2-1)\Lambda_{\rm sm}$. Then $|\lambda^-_k-\lambda^\circ_k|\le e_{\rm pot}$ for $k=1,2$. If the assumption of Proposition~\ref{prop:domainchange} holds and $e_{\rm dom}+e_{\rm pot}\le\gamma/4$, then $\lambda^-_1$ is simple, $|\lambda^-_1-\lambda_1|\le e_{\rm dom}+e_{\rm pot}$, $\lambda^-_2-\lambda^-_1\ge\gamma/2$, and the normalized first mode $\psi^-$ of $(K^-,V^-)$, signed suitably, satisfies
\[
 \|\psi^--\phi^\circ\|_{C(K^-)}\le\cI_{\rm sm}(z_{\rm pot}),\qquad z_{\rm pot}=(c_V-1)+2c_V(c_V-1)^2+\frac{2\Lambda_{\rm sm}(c_V^3-c_V^{-1}+c_V(c_V-1)^2)}{\gamma_{\rm dom}}.
\]
\end{proposition}

\begin{proof}
Since $c_V\ge e^{2\eps_V}$, the density ratio satisfies $c_V^{-1}\le\dd\mu^-/\dd\mu^\circ\le c_V$, so energies and norms are comparable and min--max gives $c_V^{-2}\lambda_k^\circ\le\lambda_k^-\le c_V^2\lambda^\circ_k$. With Proposition~\ref{prop:domainchange} and $\lambda^\circ_k\le\Lambda_{\rm sm}$ this gives the eigenvalue and gap statements. Regard $\psi^-$ in $L^2(\mu^\circ)$: $\mathsf s=\int(\psi^-)^2\dd\mu^\circ\in[c_V^{-1},c_V]$, $\mathsf a=\int\psi^-\dd\mu^\circ=\int\psi^-(1-\dd\mu^-/\dd\mu^\circ)\dd\mu^\circ$ satisfies $\mathsf a^2\le c_V(c_V-1)^2$, and $\cE_{\mu^\circ}(\psi^-)\le c_V\lambda^-_1\le c_V^3\lambda^\circ_1$. Lemma~\ref{lem:eigvec} on $(K^-,V)$, with gap $\gamma_{\rm dom}$ and $\eta=\lambda_1^\circ(c_V^3-c_V^{-1}+c_V(c_V-1)^2)$, gives $\|\psi^--\phi^\circ\|^2_{L^2(\mu^\circ)}\le z_{\rm pot}$. The difference is $2L_{\rm sm}$-Lipschitz, and Lemma~\ref{lem:smuniv} gives the uniform bound.
\end{proof}

The potential change is controlled by the single number $c_V$, the bound for the ratio of the two densities, so the two changes can be chosen independently of each other.

\subsection{Ordinary heat and the full boundary}
The heat extension of the smoothed pair is compared with that of the source on the whole cylinder and on the whole parabolic boundary; metric projection maps boundary onto boundary.

\begin{proposition}[Heat stability]\label{prop:heatstab}
Under the assumptions of Proposition~\ref{prop:potchange}, let $E_{\rm prof}=\cI_{\rm sm}(z_{\rm dom})+\cI_{\rm sm}(z_{\rm pot})$. Then $\|\psi^-\circ\Pi-\phi\|_{C(K)}\le E_{\rm prof}$, and for $T>0$
\begin{align*}
 &\sup_{x\in K,\,0\le t\le T}\big|e^{\lambda^-_1t}P^{K^-}_t\psi^-(\Pi x)-e^{\lambda_1t}P^K_t\phi(x)\big|\le E_{\rm heat}(T),\\
 &E_{\rm heat}(T):=e^{\Lambda_{\rm sm}T}\Big[E_{\rm prof}+L_{\rm sm}\sqrt{\delta_H^2+\delta_H\tfrac{R^2+2NT}r}+TS_{\rm sm}(e_{\rm dom}+e_{\rm pot})\Big].
\end{align*}
Moreover $\Pi(K)=K^-$ and $\Pi(\partial K)=\partial K^-$. Consequently the maxima of $\psi^-$ over $K^-$ and over $\partial K^-$ differ from those of $\phi$ over $K$ and over $\partial K$ by at most $E_{\rm prof}$, and the maxima of the two heat extensions over the closed cylinders $K^-\times[0,T]$, $K\times[0,T]$, and over the parabolic boundaries $(K^-\times\{0\})\cup(\partial K^-\times[0,T])$, $(K\times\{0\})\cup(\partial K\times[0,T])$, differ by at most $E_{\rm heat}(T)$.
\end{proposition}

\begin{proof}
The first bound follows from Propositions~\ref{prop:domainchange} and~\ref{prop:potchange}, because $\Pi(K)\subset K^-$; in particular $|\psi^--\phi|\le E_{\rm prof}$ on $K^-$, where $\Pi$ is the identity. For the heat bound write the difference as
\begin{align*}
 &e^{\lambda^-_1t}P^{K^-}_t(\psi^--\phi|_{K^-})(\Pi x)\\
 &\quad+e^{\lambda^-_1t}\big[P^{K^-}_t(\phi|_{K^-})(\Pi x)-P^K_t\phi(x)\big]\\
 &\quad+\big(e^{\lambda^-_1t}-e^{\lambda_1t}\big)P^K_t\phi(x).
\end{align*}
The three terms are bounded by contractivity, by Lemma~\ref{lem:nested} applied to the $L_{\rm sm}$-Lipschitz function $\phi$, and by $|e^{\lambda^-_1t}-e^{\lambda_1t}|\le Te^{\Lambda_{\rm sm}T}|\lambda_1^--\lambda_1|$ with $\|\phi\|_\infty\le S_{\rm sm}$. For the boundaries: a point $x\in\partial K$ either belongs to $K^-$, and then to $\partial K^-$ with $\Pi x=x$, or lies outside $K^-$, and then $\Pi x\in\partial K^-$. Conversely, for $y\in\partial K^-$ with an outward unit normal $\mathbf n$, the ray $y+t\mathbf n$, $t\ge0$, leaves $K$ at a point of $\partial K$ whose projection is $y$. The statements on maxima follow, because every point of $K^-\times[0,T]$, respectively of the parabolic boundary of $K^-$, is the image under $(x,t)\mapsto(\Pi x,t)$ of a point of $K\times[0,T]$, respectively of the parabolic boundary of $K$, and conversely.
\end{proof}

Since $\Pi$ maps $K$ onto $K^-$ and $\partial K$ onto $\partial K^-$, the comparison covers the closed cylinder and the whole parabolic boundary, including edges and corners of $K$.

\subsection{An explicit smooth strictly convex approximation}
The inner body and the smoothed potential are given by formulas; their parameters are fixed by one closed expression.

Let $\mathsf j$ be a smooth radial probability density supported in the unit ball of $\R^N$, and $\mathsf j_h(z)=h^{-N}\mathsf j(z/h)$. For a convex body $K$ with $0$ in its interior, $\|x\|_K=\inf\{t>0:x\in tK\}$ denotes its gauge.

\begin{lemma}[Gauge mollification]\label{lem:gaugebody}
Let $B_{r_0}(0)\subset K\subset B_R(0)$; the gauge $\|\cdot\|_K$ is convex and $1/r_0$-Lipschitz. For $0<\mathsf s\le\frac12$ put $h=r_0\mathsf s/4$ and
\[
 \mathfrak p_{\mathsf s}(x)=\int\|x-hz\|_K\,\mathsf j(z)\dd z+\frac{\mathsf s}{4R^2}|x|^2,\qquad K_{\mathsf s}=\{x:\mathfrak p_{\mathsf s}(x)\le1-\mathsf s/4\}.
\]
Then $(1-\mathsf s)K\subset K_{\mathsf s}\subset K$, $B_{r_0/2}(0)\subset K_{\mathsf s}$, $d_H(K,K_{\mathsf s})\le\mathsf sR$, $D^2\mathfrak p_{\mathsf s}\succeq\frac{\mathsf s}{2R^2}I$, and $|\nabla\mathfrak p_{\mathsf s}|\ge\frac1{2R}$ on $\partial K_{\mathsf s}$. Hence $K_{\mathsf s}$ has $C^\infty$ strictly convex boundary.
\end{lemma}

\begin{proof}
Convexity of $K$ makes its gauge positively homogeneous and subadditive, hence convex. Since $B_{r_0}(0)\subset K$, one has $\|x-y\|_K\le|x-y|/r_0$ and therefore $\|x\|_K-\|y\|_K\le\|x-y\|_K\le|x-y|/r_0$; interchanging $x$ and $y$ proves the Lipschitz bound without assuming that $K$ is symmetric. Radiality of $\mathsf j$ gives zero mean, so Jensen's inequality and the Lipschitz bound give $\|x\|_K\le\int\|x-hz\|_K\mathsf j(z)\dd z\le\|x\|_K+\mathsf s/4$. If $x\in(1-\mathsf s)K$ then $\mathfrak p_{\mathsf s}(x)\le1-\mathsf s+\mathsf s/4+\mathsf s/4<1-\mathsf s/4$; and $\mathfrak p_{\mathsf s}\ge\|\cdot\|_K$ gives $K_{\mathsf s}\subset K$. The ball of radius $r_0/2$ lies in $(1-\mathsf s)K$, and $d_H(K,(1-\mathsf s)K)\le\mathsf sR$. The Hessian bound comes from the quadratic term. For $x\in\partial K_{\mathsf s}$, convexity gives $\nabla\mathfrak p_{\mathsf s}(x)\cdot x\ge\mathfrak p_{\mathsf s}(x)-\mathfrak p_{\mathsf s}(0)\ge1-\mathsf s/2\ge\frac12$, and $|x|\le R$.
\end{proof}

\begin{lemma}[Convex Lipschitz extension]\label{lem:potext}
Let $V$ be convex and $P$-Lipschitz on a convex body $K$. Then $V^{\rm ext}(x)=\min_{y\in K}\{V(y)+P|x-y|\}$ is convex and $P$-Lipschitz on $\R^N$, and equals $V$ on $K$. For $h>0$, $V^{\rm ext}_h=V^{\rm ext}*\mathsf j_h$ is smooth, convex, $P$-Lipschitz, and $\|V^{\rm ext}_h-V^{\rm ext}\|_\infty\le Ph$.
\end{lemma}

\begin{proof}
The minimum is attained because $K$ is compact and $V$ is continuous. For $0\le\vartheta\le1$, let $x=\vartheta x_1+(1-\vartheta)x_2$ and choose minimizers $y_1,y_2$ for $x_1,x_2$. The point $\vartheta y_1+(1-\vartheta)y_2$ lies in $K$, and the convexity of $V$ and of the norm gives convexity of $V^{\rm ext}$. The Lipschitz property of $V$ gives $V^{\rm ext}=V$ on $K$, and the triangle inequality gives the Lipschitz bound. Mollification preserves convexity and Lipschitz constants and moves values by at most $Ph$.
\end{proof}

\begin{theorem}[Closed smoothing choice]\label{thm:smoothing}
Let $(K,V)$ be a bounded admissible pair in $\R^N$ with $B_{r_0}(0)\subset K\subset B_R(0)$, $\osc_KV\le M$, $\Lip V\le P$, simple first positive eigenvalue $\lambda_1$ with normalized mode $\phi$, and $\lambda_2-\lambda_1\ge\gamma>0$. Let $T>0$ and tolerances $e_{\rm eig},e_{\rm prof},e_{\rm heat}>0$ be given. With $r=r_0/2$, with $\Lambda_{\rm sm},S_{\rm sm},L_{\rm sm},c_{\rm sb}$ as in~\eqref{eq:Lambdasm}--\eqref{eq:Ism}, and with a number $\mathsf R_T\ge e^{\Lambda_{\rm sm}T}$, put, for $u\ge0$,
\[
 A_{\rm dom}=2S_{\rm sm}^2+\frac{15L_{\rm sm}^2}\gamma,\quad A_{\rm pot}=20+\frac{160\Lambda_{\rm sm}}\gamma,\quad Z_*(u)=\min\Big\{\frac{u^2}4,\frac{c_{\rm sb}u^{N+2}}{4(4L_{\rm sm})^N}\Big\},
\]
\[
 e_*=\min\Big\{e_{\rm eig},\frac\gamma4,\frac{e_{\rm heat}}{3\mathsf R_TTS_{\rm sm}}\Big\},\qquad u_*=\min\Big\{\frac{e_{\rm prof}}2,\frac{e_{\rm heat}}{6\mathsf R_T}\Big\},
\]
\[
 \mathsf m_*=\min\Big\{\frac1{6S_{\rm sm}^2},\frac{e_*}{12L_{\rm sm}^2},\frac{Z_*(u_*)}{A_{\rm dom}}\Big\},\quad
 \eps_*=\min\Big\{\frac14,\frac{e_*}{24\Lambda_{\rm sm}},\frac{Z_*(u_*)}{A_{\rm pot}}\Big\},
\]
\[
 d_*=\min\Big\{\frac r2,\frac{r\,\mathsf m_*}{e^MN},\frac{(e_{\rm heat}/(3\mathsf R_TL_{\rm sm}))^2}{r+(R^2+2NT)/r}\Big\},\qquad
 \mathsf s=\frac12\min\Big\{\frac12,\frac{d_*}R\Big\},\qquad\eps_V=\frac{\eps_*}2 .
\]
When $P=0$, replace the last assignment by $\eps_V=0$. Let $K^-=K_{\mathsf s}$ be the body of Lemma~\ref{lem:gaugebody} and $V^-=V^{\rm ext}_{h_V}|_{K^-}$ the function of Lemma~\ref{lem:potext}, where $h_V=\eps_V/P$ for $P>0$ and $h_V=1$ for $P=0$. In the latter case $V$ is constant and $V^-=V|_{K^-}$. Then $K^-\subset K$ has $C^\infty$ strictly convex boundary and contains $B_{r_0/2}(0)$, $V^-$ is smooth and convex, the first positive eigenvalue $\lambda_1^-$ of $(K^-,V^-)$ is simple with $|\lambda_1^--\lambda_1|\le e_{\rm eig}$ and $\lambda^-_2-\lambda^-_1\ge\gamma/2$, and its normalized mode $\psi^-$, signed suitably, satisfies
\[
 \|\psi^-\circ\Pi-\phi\|_{C(K)}\le e_{\rm prof},\qquad E_{\rm heat}(T)\le e_{\rm heat},
\]
with $E_{\rm heat}(T)$ as in Proposition~\ref{prop:heatstab}. If no heat comparison is needed, no values of $T$, $e_{\rm heat}$ or $\mathsf R_T$ are required: use
\[
 e_*=\min\{e_{\rm eig},\gamma/4\},\qquad u_*=e_{\rm prof}/2,\qquad
 d_*=\min\{r/2,r\mathsf m_*/(e^MN)\}
\]
in the same construction and retain only the eigenvalue and profile conclusions. When $P=0$, the potential comparison is exact: $c_V=1$ and $e_{\rm pot}=z_{\rm pot}=0$. In particular, $V=0$ is covered by choosing $P=0$.
\end{theorem}

The minima in the statement allocate separate budgets to the two perturbations. Their roles are recorded here so that the selections can be checked without guessing which estimate they are meant to satisfy.
\begin{center}
\small
\begin{tabular}{@{}p{.20\linewidth}p{.75\linewidth}@{}}
\toprule
Selection & Guarantee used in the proof\\
\midrule
$\mathsf m_*$ & The three entries give the domain-change hypothesis, $e_{\rm dom}\le e_*/2$, and $z_{\rm dom}\le Z_*(u_*)$.\\[3pt]
$\eps_*$ & Since $\eps_V\le\eps_*/2$, the entries give $\eps_V\le1/8$, $e_{\rm pot}\le e_*/4$, and $z_{\rm pot}\le Z_*(u_*)$.\\[3pt]
$d_*$ and $\mathsf s$ & They give $\delta_H<r$, the collar-mass bound, and the Brownian domain-comparison term in the heat estimate.\\[3pt]
$e_*$ and $u_*$ & They give the requested eigenvalue and profile errors, preserve the gap, and allocate the other two terms of the heat estimate.\\
\bottomrule
\end{tabular}
\end{center}
All these constants depend on the stated input bounds and tolerances. No spectrum of the pair being constructed enters their selection.

\begin{proof}
\emph{Step 1: geometry and potential.} All input tolerances are positive. Hence $e_*$, $u_*$, $\mathsf m_*$, $\eps_*$ and $d_*$ are positive, and $0<\mathsf s\le1/4$. Lemma~\ref{lem:gaugebody} applies and gives $B_r(0)\subset K^-\subset K$, smooth strictly convex boundary, and
\[
 \delta_H:=d_H(K,K^-)\le\mathsf sR\le d_*/2<r,\qquad
 \bar{\mathsf m}=\frac{e^MN\delta_H}{r}
 \le\frac{e^MN d_*}{r}\le\mathsf m_* .
\]
Thus~\eqref{eq:smdata} and the small-mass hypothesis of Proposition~\ref{prop:domainchange} hold. The projection $\Pi$ in the conclusion is the metric projection onto this constructed $K^-$. Lemma~\ref{lem:potext} gives a smooth convex potential and
\[
 \sup_{K^-}|V^--V|\le Ph_V=\eps_V\le\frac18.
\]
When $P=0$, the potential and its extension are constant, so the choice $h_V=1$ leaves the potential unchanged and both $Ph_V$ and $\eps_V$ are zero.

\emph{Step 2: eigenvalues and gap.} The second entry of $\mathsf m_*$ gives
\[
 e_{\rm dom}=6L_{\rm sm}^2\bar{\mathsf m}\le e_*/2.
\]
Since $\eps_V\le1/8$, $c_V=(1-2\eps_V)^{-1}\le2$ and $c_V-1=2\eps_V/(1-2\eps_V)\le4\eps_V$. The second entry of $\eps_*$ and $\eps_V\le\eps_*/2$ therefore give
\[
 e_{\rm pot}=(c_V-1)(c_V+1)\Lambda_{\rm sm}
 \le12\Lambda_{\rm sm}\eps_V\le e_*/4 .
\]
Hence $e_{\rm dom}+e_{\rm pot}\le3e_*/4\le e_*\le\min\{e_{\rm eig},\gamma/4\}$. Propositions~\ref{prop:domainchange} and~\ref{prop:potchange} apply: the first positive eigenvalue is simple, its error is at most $e_{\rm eig}$, and its gap is at least $\gamma-2(e_{\rm dom}+e_{\rm pot})\ge\gamma/2$. Also $\gamma_{\rm dom}=\gamma-2e_{\rm dom}\ge\gamma/2$, as needed for the next step.

\emph{Step 3: profiles.} Since $\bar{\mathsf m}\le1/(6S_{\rm sm}^2)\le1/2$ and $\Lambda_{\rm sm}S_{\rm sm}^2\le L_{\rm sm}^2$, the expression in Proposition~\ref{prop:domainchange} satisfies
\begin{align*}
 z_{\rm dom}
 &\le2S_{\rm sm}^2\bar{\mathsf m}
   +\frac2\gamma\left(7L_{\rm sm}^2\bar{\mathsf m}
                   +\frac12L_{\rm sm}^2\bar{\mathsf m}\right)\\
 &=A_{\rm dom}\bar{\mathsf m}\le Z_*(u_*).
\end{align*}
For the potential change, use
\[
 c_V^3-c_V^{-1}
 =(c_V-1)(c_V^2+c_V+1+c_V^{-1})\le32\eps_V,\qquad
 c_V(c_V-1)^2\le32\eps_V^2\le8\eps_V .
\]
Together with $\gamma_{\rm dom}\ge\gamma/2$, these give
\[
 z_{\rm pot}\le4\eps_V+16\eps_V
       +\frac{4\Lambda_{\rm sm}}\gamma(32\eps_V+8\eps_V)
 =A_{\rm pot}\eps_V\le Z_*(u_*) .
\]
Here the last inequalities use the third entries of $\mathsf m_*$ and $\eps_*$. The definition of $Z_*(u)$ gives separately $2\sqrt z\le u$ and $[4(4L_{\rm sm})^Nz/c_{\rm sb}]^{1/(N+2)}\le u$ whenever $z\le Z_*(u)$. Thus each interpolation error is at most $u_*$, and Proposition~\ref{prop:heatstab} gives
\[
 \|\psi^-\circ\Pi-\phi\|_{C(K)}
 \le E_{\rm prof}=\cI_{\rm sm}(z_{\rm dom})+\cI_{\rm sm}(z_{\rm pot})
 \le2u_*\le e_{\rm prof}.
\]

\emph{Step 4: heat, when requested.} In the variant without heat comparison, Steps~1--3 complete the proof and none of the following quantities is needed. Otherwise $\delta_H\le r$ and $\delta_H\le d_*$ give
\[
 \delta_H^2+\delta_H\frac{R^2+2NT}{r}
 \le d_*\left(r+\frac{R^2+2NT}{r}\right)
 \le\left(\frac{e_{\rm heat}}{3\mathsf R_TL_{\rm sm}}\right)^2.
\]
The three terms inside the brackets defining $E_{\rm heat}(T)$ in Proposition~\ref{prop:heatstab} are consequently bounded as follows:
\[
 E_{\rm prof}\le2u_*\le\frac{e_{\rm heat}}{3\mathsf R_T},\qquad
 L_{\rm sm}\sqrt{\delta_H^2+\delta_H(R^2+2NT)/r}
 \le\frac{e_{\rm heat}}{3\mathsf R_T},
\]
\[
 TS_{\rm sm}(e_{\rm dom}+e_{\rm pot})\le TS_{\rm sm}e_*
 \le\frac{e_{\rm heat}}{3\mathsf R_T}.
\]
Their sum is at most $e_{\rm heat}/\mathsf R_T$, and multiplication by $e^{\Lambda_{\rm sm}T}\le\mathsf R_T$ proves the requested heat bound.
\end{proof}

The smoothing stage costs a prescribed amount of eigenvalue, profile and heat error and keeps half of the gap. Its output is the smooth base required by the barrel transfer, and the same theorem with $V=0$ rounds the final barrel.
\section{Barrels up to the angular threshold: proof of Theorem~\ref{thm:C}}\label{sec:barrels}

A barrel over a weighted base $(\Omega,V)$ with $V\le0$ is the convex body $\cK_p=\{(x,w):x\in\Omega,\ |w|\le\rho_p(x)\}$ with $w\in\R^{p+1}$ and $\rho_p=\frac{\sqrt p}2(1-V/p)$. Its normalized volume projects onto a base measure with density proportional to $(1-V/p)^{p+1}$, which approximates $e^{-V}$ as $p$ grows. When the first weighted eigenvalue lies below the limiting angular threshold $4$, the first barrel mode is radial in the fibre variable for all sufficiently large $p$. Its shell trace and fibre average approximate the weighted base mode, while its full radial profile approximates the heat extension in Theorem~\ref{thm:C}. The time variable has a geometric origin: a Brownian particle started at squared fibre radius close to $\frac p4(1-t)$ reaches the fibre wall, whose squared radius is close to $\frac p4$, after a time close to $t/8$. Until that hitting time its base coordinate follows ordinary reflected Brownian motion in $\Omega$. Quantitative hitting-time and profile estimates give a closed threshold valid for every larger $p$ and control the entire barrel together with its boundary.

\subsection{Data, constants and statement}
The data are bounds on the base; the true eigenvalue is used only in the limiting profile.

Let $\Omega\subset\R^N$ be a smooth convex body with $\diam\Omega\le\cD$ and $B_r(x_0)\subset\Omega$, and let $V$ be smooth and convex on a neighbourhood of $\Omega$ with $-M\le V\le0$ and $|\nabla V|\le P$ on $\Omega$ for a number $P>0$. Let $\mu$ be the probability of $(\Omega,V)$, let $\alpha$ be its first positive eigenvalue, assumed simple, with normalized mode $\phi$, and assume the certified bounds
\[
 0<\alpha\le\bar\lambda<4,\qquad\lambda_2(\Omega,V)-\alpha\ge\gamma>0 .
\]
Put
\begin{gather*}
 \mar_4=4-\bar\lambda,\qquad A_M=M+M^2,\qquad \Lambda_b=\frac{\bar\lambda+4}2,\\
 \eta_b=\frac{8P^2}{\mar_4},\qquad H_b=\frac{64P^2\Lambda_b}{\mar_4^2},\qquad \mathsf b_j=1+\frac{j\Lambda_b}8\ \ (j=1,2),
\end{gather*}
\[
 M_{\rm sh}=\sqrt2\exp\Big(\Lambda_b+\frac{\cD^2+9/4}4\Big),\quad M_u=M_{\rm sh}e^{\mathsf b_1},\quad L_u=\sqrt{e\Lambda_b}\,M_u,
\]
\[
 M_\phi=e^{\cD\sqrt{\bar\lambda}},\quad L_\phi=\sqrt{e\bar\lambda}\,M_\phi,\quad c_{\rm sb}=\frac{e^{-M}r^N}{\cD^{2N}},
\]
\[
 C_g=\sqrt{2\Big(H_b+\frac{4\eta_b\Lambda_b}\gamma\Big)}+\sqrt{A_M\Big(12+\frac{40\bar\lambda}\gamma\Big)},\quad C_{L^2}=C_g+\frac{L_u(2+M)}2,
\]
\[
 C_{\rm tr}=\Big[\frac{4\{2(L_u+L_\phi)\}^NC_{L^2}^2}{c_{\rm sb}}\Big]^{\frac1{N+2}},\qquad C_{\rm eig}=\bar\lambda(8A_M+\eta_b),
\]
\[
 \mathsf c_1=2e^{\mathsf b_1}C_{L^2}+\frac{\sqrt3}8M_\phi\Lambda_b\big(e^{\mathsf b_2/2}+e^{\Lambda_b/8}\big)+\frac{L_uM}2,
\]
\[
 \mathsf c_2=e^{\mathsf b_1}C_{\rm tr},\quad \mathsf c_3=\Big(\frac3{64}\Big)^{1/4}L_\phi\sqrt{2N}\,e^{\mathsf b_2/2},\quad \mathsf c_4=\frac18M_\phi e^{\Lambda_b/8}C_{\rm eig},
\]
\begin{equation}\label{eq:padm}
 \begin{split}
 p_{\rm adm}=\max\Big\{&16,M^2,2\mathsf b_2^2,8A_M,\frac{16A_M\bar\lambda}{\mar_4},\frac{32M}{\mar_4},64A_M\Big(1+\frac{\bar\lambda}\gamma\Big),\\
 &\Big[\frac{4(\bar\lambda+\gamma)}\gamma\Big]^2,\Big[\frac{4(4+2P^2)}{\mar_4}\Big]^2,\frac{32(M+A_M\bar\lambda)}{\mar_4}\Big\}.
 \end{split}
\end{equation}
Given $\eps_b>0$, let
\begin{equation}\label{eq:pstar}
 p_*=\Big\lceil\max\Big\{p_{\rm adm},\Big(\frac{4\mathsf c_1}{\eps_b}\Big)^2,\Big(\frac{4\mathsf c_2}{\eps_b}\Big)^{N+2},\Big(\frac{4\mathsf c_3}{\eps_b}\Big)^4,\frac{4\mathsf c_4}{\eps_b}\Big\}\Big\rceil .
\end{equation}
For $p\in\mathbb N$ let $R_p=\sqrt p/2$ and
\[
 \rho_p(x)=R_p\Big(1-\frac{V(x)}p\Big)\in\Big[R_p,R_p\Big(1+\frac Mp\Big)\Big],\qquad\cK_p=\{(x,w)\in\Omega\times\R^{p+1}:\ |w|\le\rho_p(x)\}.
\]
Since $\rho_p$ is concave, $\cK_p$ is a convex body. Let $\be_1$ be a unit vector of $\R^{p+1}$.

\begin{theorem}[Closed barrel threshold]\label{thm:barrel}
For every integer $p\ge p_*$, the first positive Neumann eigenvalue $\alpha_p$ of $\cK_p$ is simple, its normalized eigenfunction $u_p$ (in the normalized volume of $\cK_p$) is radial in $w$, and with a suitable sign
\begin{align*}
 &|\alpha_p-\alpha|\le\frac{C_{\rm eig}}p,\qquad\lambda_2(\cK_p)-\alpha_p\ge\tfrac12\min\{\gamma,\mar_4\},\\
 &\sup_{x\in\Omega,\,0\le t\le1}\big|u_p\big(x,\rho_p(x)\sqrt{1-t}\,\be_1\big)-e^{\alpha t/8}P^\Omega_{t/8}\phi(x)\big|\le\frac{\mathsf c_1}{p^{1/2}}+\frac{\mathsf c_2}{p^{1/(N+2)}}+\frac{\mathsf c_3}{p^{1/4}}+\frac{\mathsf c_4}p\le\eps_b .
\end{align*}
The map $(x,t)\mapsto(x,\rho_p(x)\sqrt{1-t}\,\be_1)$, composed with rotations in $w$, maps $\Omega\times[0,1]$ onto $\cK_p$ and $(\Omega\times\{0\})\cup(\partial\Omega\times[0,1])$ onto $\partial\cK_p$.
\end{theorem}

Theorem~\ref{thm:C} is Theorem~\ref{thm:barrel} with $M=\|V\|_\infty$, with $P$ any positive upper bound for $\|\nabla V\|_\infty$, and with $\bar\lambda=\alpha$ or any certified upper bound $\bar\lambda<4$. For this introductory threshold, take $\eps_b=1$ in~\eqref{eq:pstar}; a smaller positive tolerance gives the corresponding profile error. The normalization $V\le0$ is part of the construction: adding a constant to $V$ changes neither $\mu$ nor $\alpha$, but it changes the radius $\rho_p$, and the threshold depends on $\|V\|_\infty$ and not only on $\osc V$.

\subsection{Proof of Theorem~\ref{thm:barrel}}
The proof compares the barrel with its base marginal, then the fibre average with the base mode, then bounds the mode uniformly in $p$, and finally converts the random exit times of the fibres into the heat extension.

\begin{proof}
Fix $p\ge p_*$ and put
\[
 \mathsf t_A=\frac{A_M}p\le\frac18,\qquad c=e^{2\mathsf t_A},\qquad\lambda^{\rm fib}_p=\frac4{(1+M/p)^2},\qquad\mathsf g_p=\frac P{2\sqrt p}.
\]
Let $\mathrm{vol}_p$ be the normalized volume of $\cK_p$; norms and energies of functions on $\cK_p$ refer to $\mathrm{vol}_p$.

\emph{Step 1: scalar bounds.} From $e^z-1\le2z$ for $0\le z\le1$ and $1-e^{-z}\le z$,
\[
 c\le2,\quad c-1\le4\mathsf t_A,\quad c^2-1\le8\mathsf t_A,\quad c^3-1\le12\mathsf t_A,\quad1-c^{-1}\le2\mathsf t_A,\qquad\lambda^{\rm fib}_p\ge4-\frac{8M}p .
\]
The fifth and sixth entries of $p_{\rm adm}$ give $\bar\lambda c^2\le\bar\lambda+\mar_4/2=\Lambda_b$ and $\lambda^{\rm fib}_p\ge4-\mar_4/4$, hence $\lambda^{\rm fib}_p-\Lambda_b\ge\mar_4/4$. The remaining entries give
\begin{align*}
 \mathsf D_1&:=\frac{\bar\lambda+\gamma}{c^2(1+p^{-1/2})}-\bar\lambda c^2\ge\gamma-\frac{8A_M(2\bar\lambda+\gamma)}p-\frac{\bar\lambda+\gamma}{\sqrt p}\ge\frac\gamma2,\\
 \mathsf D_2&:=\frac{(1-\frac12P^2p^{-1/2})\lambda^{\rm fib}_p}{1+p^{-1/2}}-\bar\lambda c^2\ge\mar_4-\frac{4+2P^2}{\sqrt p}-\frac{8(M+A_M\bar\lambda)}p\ge\frac{\mar_4}2,
\end{align*}
and $\frac{\bar\lambda+\gamma}{c^2}-\bar\lambda c^2\ge\gamma-8\mathsf t_A(2\bar\lambda+\gamma)\ge\frac{3\gamma}4$.

\emph{Step 2: the base marginal.} Let $\mu_p$ be the image of $\mathrm{vol}_p$ under $(x,w)\mapsto x$. Its density is proportional to $\rho_p^{p+1}$, so its density relative to $\mu$ is proportional to $e^{\mathsf j_p(-V)}$ with $\mathsf j_p(v)=(p+1)\log(1+v/p)-v$. For $0\le v\le M$, $-M^2/p\le\mathsf j_p(v)\le M/p$, so $e^{-A_M/p}\le\dd\mu_p/\dd\mu\le e^{A_M/p}$, in particular $c^{-1}\le\dd\mu_p/\dd\mu\le c$. Let $\alpha_b$ and $\lambda_{2,b}$ be the first two positive eigenvalues of the form $\int|\nabla f|^2\dd\mu_p$ on $L^2(\mu_p)$. Min--max gives $\alpha/c^2\le\alpha_b\le\alpha c^2\le\Lambda_b$ and $\lambda_{2,b}\ge(\alpha+\gamma)/c^2$. The difference $(\alpha+\gamma)c^{-2}-\alpha c^2$ decreases in $\alpha$, so Step~1 gives $\lambda_{2,b}-\alpha_b\ge\frac34\gamma$; in particular $\alpha_b$ is simple. Let $\phi_b$ be its normalized mode. In $L^2(\mu)$, $\mathsf s=\|\phi_b\|^2\in[c^{-1},c]$, $\mathsf a=\int\phi_b\dd\mu=\int\phi_b(1-\dd\mu_p/\dd\mu)\dd\mu$ has $\mathsf a^2\le c(c-1)^2$, and $\cE_\mu(\phi_b)\le c\,\alpha_b\le c^3\alpha$. Lemma~\ref{lem:eigvec} with $\eta=\alpha(c^3-c^{-1}+c(c-1)^2)$ and Step~1 give, for the sign of $\phi_b$ with $\int\phi_b\phi\dd\mu\ge0$,
\begin{equation}\label{eq:basevec}
 \|\phi_b-\phi\|^2_{L^2(\mu)}\le c-1+2c(c-1)^2+\frac{2\bar\lambda(c^3-c^{-1}+c(c-1)^2)}\gamma\le\frac{A_M}p\Big(12+\frac{40\bar\lambda}\gamma\Big).
\end{equation}

\emph{Step 3: fibre averages.} Here $H^1(\cK_p)$ denotes the Sobolev space with respect to Lebesgue measure; normalized volume gives the same space. For $f\in H^1(\cK_p)$ let $\bar f(x)$ be its average over the fibre $\{|w|\le\rho_p(x)\}$, and put
\[
 m_{\rm b}=\int\bar f^2\dd\mu_p,\qquad m_{\rm f}=\|f-\bar f\|^2,\qquad E_x=\int|\nabla_xf|^2\dd\mathrm{vol}_p,\qquad E_w=\int|\nabla_wf|^2\dd\mathrm{vol}_p,
\]
so that $\|f\|^2=m_{\rm b}+m_{\rm f}$. For smooth $f$, writing the average over the unit ball and differentiating gives
\[
 \nabla\bar f(x)=\frac1{|B_{\rho_p}|}\int_{B_{\rho_p}}\Big[\nabla_xf+\frac{\nabla\rho_p}{\rho_p}(w\cdot\nabla_wf)\Big]\dd w,\qquad\frac{|\nabla\rho_p|}{\rho_p}|w|\le|\nabla\rho_p|=\frac{|\nabla V|}{2\sqrt p}\le\mathsf g_p .
\]
Jensen's and Young's inequalities give, for every $\vartheta>0$,
\begin{equation}\label{eq:fibreyoung}
 \int|\nabla\bar f|^2\dd\mu_p\le(1+\vartheta)E_x+(1+\vartheta^{-1})\mathsf g_p^2E_w .
\end{equation}
For each fixed $p$, the map $(x,z)\mapsto(x,\rho_p(x)z)$ from $\Omega\times B_1$ to $\cK_p$ is bi-Lipschitz, since $\rho_p$ is smooth, positive and bounded with bounded gradient on the compact base. Approximate $f$ by smooth functions in $H^1(\cK_p)$. Fibre averaging is a contraction from $L^2(\mathrm{vol}_p)$ to $L^2(\mu_p)$, and~\eqref{eq:fibreyoung}, applied to differences, makes their averages Cauchy in $H^1(\Omega)$. The limit is $\bar f$, with the weak gradient displayed above. Thus the gradient identity and~\eqref{eq:fibreyoung} hold for every $f\in H^1(\cK_p)$, with the same explicit constants.

Next, for a function on a ball $B_\rho\subset\R^{p+1}$ with mean zero, the Dirichlet integral is at least $p/\rho^2$ times its squared $L^2$ norm. Let $\mathbb S^p$ be the unit sphere in $\R^{p+1}$ and let $\nu_{\rm sph}$ be its normalized surface measure. A spherical harmonic $\mathsf Y_j$ of degree $j$ is the restriction of a homogeneous harmonic polynomial of degree $j$. Harmonics of different degrees are orthogonal, and every polynomial restricts to a finite sum of harmonics; these are Theorems~1.2 and~1.3 of the arXiv version of~\cite{DX13}.

Polynomial restrictions are dense on the sphere. Indeed, for a continuous function $\mathsf v$ on $\mathbb S^p$ and $\omega\in\mathbb S^p$, consider
\[
 \mathsf P_k\mathsf v(\omega)
 =\frac{\int_{\mathbb S^p}(1+\omega\cdot\omega')^k\mathsf v(\omega')\dd\nu_{\rm sph}(\omega')}
 {\int_{\mathbb S^p}(1+\omega\cdot\omega')^k\dd\nu_{\rm sph}(\omega')},\qquad k=0,1,\ldots.
\]
The denominator is positive and independent of $\omega$ by rotation invariance, so this is the restriction of a polynomial in $\omega$. For any $0<\delta_{\rm sph}<1$, the normalized mass of $|\omega'-\omega|\ge\delta_{\rm sph}$ is at most
\[
 \frac{1}{\nu_{\rm sph}\{\omega':|\omega'-\omega|<\delta_{\rm sph}/2\}}
 \left(\frac{2-\delta_{\rm sph}^2/2}{2-\delta_{\rm sph}^2/8}\right)^k,
\]
which tends to zero uniformly in $\omega$. Uniform continuity therefore gives $\mathsf P_k\mathsf v\to\mathsf v$ uniformly. In particular the harmonics span a dense subspace of $L^2(\nu_{\rm sph})$.

For $w\ne0$, write $\varrho=|w|$ and $\omega=w/|w|$. The polar-coordinate formula
\[
 \Delta_w=\partial_{\varrho\varrho}+\frac p\varrho\partial_\varrho
             +\frac1{\varrho^2}\Delta_{\mathbb S^p}
\]
defines the Laplace--Beltrami operator $\Delta_{\mathbb S^p}$. Applying it to the harmonic function $\varrho^j\mathsf Y_j(\omega)$ gives $-\Delta_{\mathbb S^p}\mathsf Y_j=j(j+p-1)\mathsf Y_j$, as in Theorem~4.5 of the arXiv version of~\cite{DX13}. Choose an orthonormal basis in each degree and suppress the individual basis index. Integration by parts on the sphere, Proposition~8.7 of that version of~\cite{DX13}, makes the spherical gradients of distinct basis elements orthogonal as well. Finite angular projections therefore have no cross terms in either the squared $L^2$ norm or the Dirichlet integral, and cannot increase the latter.

A component $\mathsf z(|w|)\mathsf Y_j(w/|w|)$ with $j\ge1$ consequently satisfies
\begin{align*}
 \int_{B_\rho}|\nabla_w(\mathsf z\mathsf Y_j)|^2\dd w
 &\ge\int_{B_\rho}\frac{j(j+p-1)}{|w|^2}\mathsf z^2\mathsf Y_j^2\dd w\\
 &\ge\frac p{\rho^2}\int_{B_\rho}\mathsf z^2\mathsf Y_j^2\dd w.
\end{align*}
For the radial component, mean zero gives $\int_0^\rho\mathsf z(s)s^p\dd s=0$. Its primitive $\mathsf Z(\varrho):=\int_0^\varrho\mathsf z(s)s^p\dd s$ vanishes at $0$ and $\rho$, so
\[
 \int_0^\rho\mathsf z^2s^p\dd s
 =-\int_0^\rho\mathsf z'\mathsf Z\dd s
 \le\left(\int_0^\rho\mathsf z'^2s^p\dd s\right)^{1/2}
     \left(\int_0^\rho\mathsf Z^2s^{-p}\dd s\right)^{1/2}.
\]
Cauchy--Schwarz gives $\mathsf Z(\varrho)^2\le\frac{\varrho^{p+1}}{p+1}\int_0^\rho\mathsf z^2s^p\dd s$. Integrating in $\varrho$ yields
\[
 \int_0^\rho\mathsf Z^2s^{-p}\dd s
 \le\frac{\rho^2}{2(p+1)}\int_0^\rho\mathsf z^2s^p\dd s,
 \qquad
 \int_0^\rho\mathsf z'^2s^p\dd s
 \ge\frac{2(p+1)}{\rho^2}\int_0^\rho\mathsf z^2s^p\dd s.
\]
These component estimates hold first for smooth functions. Summing over finite angular projections and using completeness gives the asserted bound; approximation in $H^1(B_\rho)$ extends it to every mean-zero Sobolev function. Since $p/\rho_p(x)^2\ge\lambda^{\rm fib}_p$ for every $x$, applying the bound in each fibre gives
\begin{equation}\label{eq:fibrepoincare}
 E_w\ge\lambda^{\rm fib}_p\,m_{\rm f}.
\end{equation}

\emph{Step 4: the first barrel mode.} Let $f=u$ be a normalized eigenfunction for $\alpha_p$, so that $E_x+E_w=\alpha_p$, $m_{\rm b}+m_{\rm f}=1$, and $\bar u$ has $\mu_p$-mean zero. The trial function $\phi_b(x)$ gives $\alpha_p\le\alpha_b$. Since $\int|\nabla\bar u|^2\dd\mu_p\ge\alpha_bm_{\rm b}$,~\eqref{eq:fibreyoung} and~\eqref{eq:fibrepoincare} give, for $\vartheta>\mathsf g_p^2$,
\[
 \alpha_p\ge\frac{\alpha_bm_{\rm b}}{1+\vartheta}+\Big(1-\frac{\mathsf g_p^2}\vartheta\Big)E_w\ge\frac{\alpha_bm_{\rm b}}{1+\vartheta}+\Big(1-\frac{\mathsf g_p^2}\vartheta\Big)\lambda^{\rm fib}_pm_{\rm f}.
\]
Choose $\vartheta=2\mathsf g_p^2/(1-\alpha_b/\lambda^{\rm fib}_p)$; then $1-\mathsf g_p^2/\vartheta=\frac12(1+\alpha_b/\lambda^{\rm fib}_p)$, and by Step~1, $\vartheta=2\mathsf g_p^2\lambda^{\rm fib}_p/(\lambda^{\rm fib}_p-\alpha_b)\le\eta_b/p$. The display becomes $\alpha_p\ge\frac{\alpha_bm_{\rm b}}{1+\vartheta}+\frac{\lambda^{\rm fib}_p+\alpha_b}2m_{\rm f}$. Together with $\alpha_p\le\alpha_b$ and $m_{\rm b}=1-m_{\rm f}$ this gives
\[
 \frac{\alpha_b}{1+\vartheta}\le\alpha_p\le\alpha_b,\qquad m_{\rm f}\le\frac{2\alpha_b\vartheta}{\lambda^{\rm fib}_p-\alpha_b}\le\frac{H_b}p,\qquad\int|\nabla\bar u|^2\dd\mu_p-\alpha_bm_{\rm b}\le\vartheta\alpha_b ,
\]
the last one because $\int|\nabla\bar u|^2\dd\mu_p\le(1+\vartheta)\alpha_p-(1+\vartheta)(1-\mathsf g_p^2/\vartheta)E_w\le(1+\vartheta)\alpha_b-\frac{\lambda_p^{\rm fib}+\alpha_b}2m_{\rm f}$ and $\frac{\lambda_p^{\rm fib}+\alpha_b}2\ge\alpha_b$. Write $\bar u=\mathsf a'\phi_b+\mathsf h$ with $\mathsf h\perp\{1,\phi_b\}$ in $L^2(\mu_p)$, and choose the sign of $u$ so that $\mathsf a'\ge0$. The gap of Step~2 gives $\|\mathsf h\|^2_{L^2(\mu_p)}\le\vartheta\alpha_b/(\frac34\gamma)\le2\vartheta\alpha_b/\gamma$, and, as in Lemma~\ref{lem:eigvec}, $(\mathsf a'-1)^2\le|\mathsf a'^2-1|=m_{\rm f}+\|\mathsf h\|^2$, so $\|\bar u-\phi_b\|^2_{L^2(\mu_p)}\le m_{\rm f}+2\|\mathsf h\|^2\le(H_b+4\eta_b\Lambda_b/\gamma)/p$. With~\eqref{eq:basevec} and $\dd\mu/\dd\mu_p\le c\le2$,
\begin{equation}\label{eq:fibrevec}
 \|\bar u-\phi\|_{L^2(\mu)}\le\frac{C_g}{\sqrt p},\qquad\frac\alpha{c^2(1+\eta_b/p)}\le\alpha_p\le\alpha c^2,\qquad|\alpha_p-\alpha|\le\bar\lambda\Big(c^2-1+\frac{\eta_b}p\Big)\le\frac{C_{\rm eig}}p .
\end{equation}

\emph{Step 5: simplicity and radiality.} Let $f\in H^1(\cK_p)$ have unit norm and be orthogonal to $1$ and to $\phi_b(x)$. Then $\bar f\perp\{1,\phi_b\}$ in $L^2(\mu_p)$, so $\int|\nabla\bar f|^2\dd\mu_p\ge\lambda_{2,b}m_{\rm b}$, and~\eqref{eq:fibreyoung} with $\vartheta=p^{-1/2}$, where $\mathsf g_p^2/\vartheta=\frac14P^2p^{-1/2}$, and~\eqref{eq:fibrepoincare} give
\[
 E_x+E_w\ge\frac{\lambda_{2,b}}{1+p^{-1/2}}m_{\rm b}+\Big(1-\frac{P^2}{4\sqrt p}\Big)\lambda^{\rm fib}_pm_{\rm f}\ge\min\Big\{\frac{\lambda_{2,b}}{1+p^{-1/2}},\frac{(1-\frac12P^2p^{-1/2})\lambda^{\rm fib}_p}{1+p^{-1/2}}\Big\}.
\]
By min--max this is a lower bound for $\lambda_2(\cK_p)$. Subtracting $\alpha_p\le\alpha c^2$ and using $\lambda_{2,b}\ge(\alpha+\gamma)/c^2$, both differences decrease in $\alpha$, so $\lambda_2(\cK_p)-\alpha_p\ge\min\{\mathsf D_1,\mathsf D_2\}\ge\frac12\min\{\gamma,\mar_4\}$ by Step~1. Thus $\alpha_p$ is simple. The connected group $\mathrm{SO}(p+1)$ of orientation-preserving rotations of the fibre acts continuously on its one-dimensional real eigenspace. Each rotation sends a normalized eigenfunction to itself or its negative. The identity acts with the positive sign, so connectedness makes the sign positive for every rotation. Since $\mathrm{SO}(p+1)$ acts transitively on each sphere in $\R^{p+1}$, $u_p:=u$ is radial in $w$.

\emph{Step 6: a bound on the shell.} Let $(x,w)\in\cK_p$ with $|w|\ge R_p$. For $(x',w')\in\cK_p$ with $w'\ne0$, radiality gives $u_p(x,w)=u_p(x,|w|w'/|w'|)$, and the Harnack inequality~\eqref{eq:harnack} for the pair $(\cK_p,0)$ at time one, between the points $(x,|w|w'/|w'|)$ and $(x',w')$, together with $e^{-\alpha_p}|u_p|=|P^{\cK_p}_1u_p|\le P^{\cK_p}_1|u_p|$, gives
\[
 e^{-2\alpha_p}u_p(x,w)^2\le P^{\cK_p}_1(u_p^2)(x',w')\,\exp\Big(\frac{|x-x'|^2+(|w|-|w'|)^2}2\Big).
\]
Since $p\ge M^2$, $R_p\le|w|\le\rho_p(x)\le R_p+\frac12$. On the set $\{|w'|\ge R_p-1\}$ the exponent is at most $(\cD^2+\frac94)/2$, and this set has $\mathrm{vol}_p$-measure at least $\frac12$, because in every fibre $\{|w'|<R_p-1\}$ has relative volume at most $(1-2/\sqrt p)^{p+1}<\frac12$ for $p\ge16$. Integrating over this set against $\mathrm{vol}_p$, which is invariant for $P^{\cK_p}$, gives $\frac12e^{-2\alpha_p}e^{-(\cD^2+9/4)/2}u_p(x,w)^2\le\int u_p^2\dd\mathrm{vol}_p=1$. Since $\alpha_p\le\Lambda_b$,
\begin{equation}\label{eq:shell}
 |u_p(x,w)|\le M_{\rm sh}\qquad\text{whenever }R_p\le|w|\le\rho_p(x).
\end{equation}

\emph{Step 7: exit from the inner cylinder.} Since $\rho_p\ge R_p$, the cylinder $\Omega\times B_{R_p}$ is contained in $\cK_p$. At a point with $x\in\partial\Omega$ and $|w|<R_p$, the fibre constraint $|w|\le\rho_p(x)$ is strict, so every outward normal of $\cK_p$ has zero $w$ component. Hence reflected Brownian motion in $\cK_p$ started at $(x,w)$ with $|w|<R_p$ is, up to the exit time $\tau$ of its $w$ component from $B_{R_p}$, the pair $(X,\mathsf w)$ of a reflected Brownian motion $X$ in $\Omega$ and an independent free Brownian motion $\mathsf w_s=w+\sqrt2\,\BM'_s$ in $\R^{p+1}$, where $\BM'$ is standard Brownian motion. Let $\mathsf H_s=1-4|\mathsf w_s|^2/p$, which lies in $(0,1]$ before $\tau$ and vanishes at $\tau$. By It\^o's formula $\dd\mathsf H_s=-8(1+p^{-1})\dd s+\dd\cN_s$, where $\cN$ is the continuous martingale part with $\dd\langle\cN\rangle_s=\frac{32}p(1-\mathsf H_s)\dd s$. Thus $\mathsf H$ is a diffusion with generator $\cG=-8(1+p^{-1})\partial_{\mathsf H}+\frac{16}p(1-\mathsf H)\partial_{\mathsf H\mathsf H}$. The parameter $t\in[0,1]$ specifies the starting radius $|w|=R_p\sqrt{1-t}$, so $\mathsf H_0=t$; $\tau_p(t)$ denotes the corresponding exit time. The variable $s$ denotes physical process time throughout this calculation.
\begin{enumerate}[label=(\alph*)]
\item \emph{Exponential moments.} For $j\in\{1,2\}$, $e^{-\mathsf b_j\mathsf H}(\cG+j\Lambda_b)e^{\mathsf b_j\mathsf H}\le-8\mathsf b_j+\frac{16}p\mathsf b_j^2+j\Lambda_b=-8+\frac{16\mathsf b_j^2}p\le0$, because $p\ge2\mathsf b_2^2$. So $e^{j\Lambda_b(s\wedge\tau)}e^{\mathsf b_j\mathsf H_{s\wedge\tau}}$ is a positive supermartingale, and
\begin{equation}\label{eq:barrelexp}
 \E e^{j\Lambda_b\tau_p(t)}\le e^{\mathsf b_jt}\le e^{\mathsf b_j}\qquad(j=1,2,\ 0\le t\le1).
\end{equation}
\item \emph{Mean and variance.} The functions $\frac{p}{8(p+1)}\mathsf H$ and $\frac p{8(p+3)}\mathsf H-\frac p{16(p+3)}\mathsf H^2$ solve $\cG f=-1$ and $\cG f=-(1-\mathsf H)$ with $f(0)=0$. Hence $\E\tau_p(t)=\frac{pt}{8(p+1)}$, and, since $\tau-\E\tau=\frac p{8(p+1)}\cN_\tau$, $\Var\tau_p(t)=\frac{p^2}{64(p+1)^2}\cdot\frac{32}p\,\E\int_0^\tau(1-\mathsf H_s)\dd s=\frac{p^2(2t-t^2)}{32(p+1)^2(p+3)}$. Consequently
\begin{equation}\label{eq:tauvar}
 \E\Big|\tau_p(t)-\frac t8\Big|^2\le\frac1{32(p+3)}+\frac1{64(p+1)^2}\le\frac3{64p}=:v_p .
\end{equation}
\item \emph{Stopped representation.} The function $u_p$ is a bounded continuous eigenfunction of the pair $(\cK_p,0)$, so $e^{\alpha_ps}u_p(X_s,\mathsf w_s)$ is a martingale up to $\tau$ (Section~\ref{subsec:pairs}). Optional stopping, with~\eqref{eq:barrelexp} and $\alpha_p\le\Lambda_b$ for the passage to the limit, radiality, and the independence of $X$ and $\tau$ give
\begin{equation}\label{eq:barrelrep}
 u_p\big(x,R_p\sqrt{1-t}\,\be_1\big)=\E\big[e^{\alpha_p\tau}\tr_p(X_\tau)\big]=\E\big[e^{\alpha_p\tau}\big(P^\Omega_\tau\tr_p\big)(x)\big],\qquad\tr_p(x):=u_p(x,R_p\be_1),
\end{equation}
where $\tau=\tau_p(t)$.
\end{enumerate}
By~\eqref{eq:shell}, $|\tr_p|\le M_{\rm sh}$, so~\eqref{eq:barrelrep} and~\eqref{eq:barrelexp} give $|u_p|\le M_{\rm sh}e^{\mathsf b_1}=M_u$ on the cylinder, hence on all of $\cK_p$. Proposition~\ref{prop:modebounds} then gives $\Lip(u_p)\le\sqrt{e\alpha_p}\,M_u\le L_u$, and, for the base, $\|\phi\|_\infty\le M_\phi$ and $\Lip(\phi)\le L_\phi$. These bounds do not depend on $p$.

\emph{Step 8: the trace.} A uniform point of a ball of radius $\rho$ in $\R^{p+1}$ has mean distance $\rho/(p+2)$ to the sphere, and $0\le\rho_p-R_p\le M/(2\sqrt p)$, so
\[
 \|\tr_p-\bar u_p\|_\infty\le L_u\Big(\frac{R_p(1+M/p)}{p+2}+\frac M{2\sqrt p}\Big)\le\frac{L_u(2+M)}{2\sqrt p},
\]
using $p\ge M$. With~\eqref{eq:fibrevec}, $\|\tr_p-\phi\|_{L^2(\mu)}\le C_{L^2}/\sqrt p$. The difference is $(L_u+L_\phi)$-Lipschitz, and Lemma~\ref{lem:interp} on $\Omega$, whose small-ball constant is $c_{\rm sb}$, gives
\[
 \|\tr_p-\phi\|_\infty\le\max\Big\{\frac{2C_{L^2}}{\sqrt p},\frac{C_{\rm tr}}{p^{1/(N+2)}}\Big\}\le\frac{2C_{L^2}}{\sqrt p}+\frac{C_{\rm tr}}{p^{1/(N+2)}} .
\]

\emph{Step 9: from random times to the heat extension.} Fix $x\in\Omega$ and $t\in[0,1]$, let $\tau=\tau_p(t)$ and $t_8=t/8$. By~\eqref{eq:barrelrep},
\begin{align*}
 u_p\big(x,R_p\sqrt{1-t}\,\be_1\big)-e^{\alpha t_8}P^\Omega_{t_8}\phi(x)=\E\Big[&e^{\alpha_p\tau}P^\Omega_\tau(\tr_p-\phi)(x)+\big(e^{\alpha_p\tau}-e^{\alpha_pt_8}\big)P^\Omega_\tau\phi(x)\\
 &+e^{\alpha_pt_8}\big(P^\Omega_\tau\phi-P^\Omega_{t_8}\phi\big)(x)+\big(e^{\alpha_pt_8}-e^{\alpha t_8}\big)P^\Omega_{t_8}\phi(x)\Big].
\end{align*}
The four terms are bounded as follows, using~\eqref{eq:barrelexp},~\eqref{eq:tauvar}, $\alpha_p,\alpha\le\Lambda_b$ and $t_8\le\frac18$: the first by $e^{\mathsf b_1}\|\tr_p-\phi\|_\infty$; the second, by the mean value theorem and Cauchy--Schwarz, by $M_\phi\Lambda_b\sqrt{v_p}\,(e^{\mathsf b_2/2}+e^{\Lambda_b/8})$; the third, by Lemma~\ref{lem:timemod} and Jensen's inequality, by $e^{\Lambda_b/8}L_\phi\sqrt{2N}\,v_p^{1/4}\le L_\phi\sqrt{2N}\,e^{\mathsf b_2/2}v_p^{1/4}$; the fourth by $\frac18M_\phi e^{\Lambda_b/8}|\alpha_p-\alpha|\le\frac18M_\phi e^{\Lambda_b/8}C_{\rm eig}/p$. Finally
\[
 \big|u_p\big(x,\rho_p(x)\sqrt{1-t}\,\be_1\big)-u_p\big(x,R_p\sqrt{1-t}\,\be_1\big)\big|\le L_u(\rho_p-R_p)\le\frac{L_uM}{2\sqrt p}.
\]
Adding up, with Step~8 and $v_p=3/(64p)$, gives the four powers of $p$ with the coefficients $\mathsf c_1,\dots,\mathsf c_4$, and each of the corresponding entries of~\eqref{eq:pstar} makes its term at most $\eps_b/4$.

\emph{Step 10: the boundary.} The coordinate $t=1-|w|^2/\rho_p(x)^2$ maps $\cK_p$ onto $\Omega\times[0,1]$. The boundary of $\cK_p$ is the union of the lateral surface $\{|w|=\rho_p(x)\}$, which corresponds to $t=0$, and of $\{x\in\partial\Omega,\ |w|\le\rho_p(x)\}$, which corresponds to $\partial\Omega\times[0,1]$.
\end{proof}

The three conclusions of Theorem~\ref{thm:barrel} hold simultaneously for each $p\ge p_*$, and no constant in them depends on $p$. The number $C_{\rm eig}$ and the gap bound come from Steps~1--5, which only require $p\ge p_{\rm adm}$. The bounds $M_u$ and $L_u$ of Step~7 come from the shell estimate and from the exit times of the fibres, not from the diameter of $\cK_p$, which grows like $\sqrt p$. The constants $C_{\rm tr}$ and $\mathsf c_1,\dots,\mathsf c_4$ are computed from these and from the base. Consequently the profile error $\mathsf c_1p^{-1/2}+\mathsf c_2p^{-1/(N+2)}+\mathsf c_3p^{-1/4}+\mathsf c_4p^{-1}$ decreases in $p$, and enlarging the auxiliary dimension never weakens the control of the first mode or of the gap.

The barrel turns a smooth weighted base with eigenvalue below four into convex bodies in every dimension $N+p+1$ with $p\ge p_*$, whose first eigenfunction reproduces the heat extension of the base on the whole body and on the whole boundary. The last section assembles the stages.
\section{Assembly: proofs of Theorem~\ref{thm:A} and Corollary~\ref{cor:B}}\label{sec:assembly}

The weighted certificate of Section~\ref{sec:budget} passes to a convex body without potential through four operations in a fixed order: smoothing of the winged pair, dilation by $\frac12$, the barrel, and smoothing of the barrel. Each operation acts on finite data already fixed and spends at most one unit $e_Q$ of a margin chosen in advance; the dilation matches the reaction factor and the horizon exactly. The parameter selections and a bound on the winged potential supply the data of the assembly theorem, which yields Theorem~\ref{thm:A} and Corollary~\ref{cor:B}.

\subsection{The chain of selections}\label{subsec:chain}
All quantities below are fixed in the displayed order, and each one is a closed expression in the previous ones.

\emph{Selection 1: target and margin.} Let $1<q<\sqrt e$. Fix terminal data satisfying the hypotheses of Proposition~\ref{prop:gaussquot} (for instance those of Lemma~\ref{lem:terminalparams}), and numbers $A_-\le A_*$, $B_+\ge B_*$ with
\begin{equation}\label{eq:margin}
 \mar:=A_--qB_+>0,\qquad e_Q:=\frac{\mar}{8(1+q)},\qquad\zeta:=\frac{e_Q}{32}.
\end{equation}
Since $A_*\le e^{\lambda_T/2}<e^{1/2}$ and $q>1$, one has $\mar<2$, hence $e_Q<\frac18$ and $\zeta<\min\{\frac1{16},\mar/(32(1+q))\}$.

\emph{Selection 2: the winged pair.} With this $\zeta$, select $\delta$, $m_d,\dots,m_1$, $L$ and $\ell$ as in Section~\ref{subsec:selections}, and let $(K_L,V_W)$ be the pair of Theorem~\ref{thm:budget}, of dimension $N=1+n\prod_{l=1}^dm_l$, with first eigenvalue $\lambda_W$, normalized odd mode $\phi_W$ and heat extension $\cH_W(z,t)=e^{\lambda_Wt}P^{K_L}_t\phi_W(z)$. Put
\begin{equation}\label{eq:Wdata}
 \begin{gathered}
 R_W=\sqrt{(a+L)^2+R_Y^2},\qquad r_0=\min\{a,\Rs\sqrt{m_1}\},\qquad P_0=a(k_0+8\kappa)+R_Y+C_F,\\
 P_W=\max\Big\{P_0,\ \ell\Big[L+1+\frac{U_\xi}L+\frac{4c_\sharp(1+3R_Y^2)}{L^2}+U_{y,L}\Big]\Big\},\qquad M_W=2R_WP_W,
 \end{gathered}
\end{equation}
with $U_\xi$, $c_\sharp$, $U_{y,L}$ as in Lemmas~\ref{lem:derivbounds} and~\ref{lem:lengthconvex}.

\emph{Selection 3: first smoothing.} Apply Theorem~\ref{thm:smoothing} to $(K_L,V_W)$ with
\[
 r_0,\quad R=R_W,\quad M=M_W,\quad P=P_W,\quad\gamma=\frac{\gamma_C}2,\quad T=\frac12,\quad\mathsf R_T=e^{\Lambda_{\rm sm}/2},
\]
\[
 e_{\rm eig}=e_S:=\min\Big\{\zeta,\frac{1-\Lambda_C}8,\frac{\gamma_C}{16}\Big\},\qquad e_{\rm prof}=e_{\rm heat}=e_Q .
\]
Denote the resulting smooth pair by $(K^-,V^-)$, with $V^-=V^{\rm ext}_{h_V}|_{K^-}$ and $V^{\rm ext}_{h_V}$ defined on all of $\R^N$, its first eigenvalue by $\lambda_S$, its normalized mode by $\psi_S$ and its heat extension by $\cH_S(z,t)=e^{\lambda_St}P^{K^-}_t\psi_S(z)$.

\emph{Selection 4: dilation.} Put $\Omega_B=\frac12K^-$ and $V_B(x)=V^{\rm ext}_{h_V}(2x)-V^{\rm ext}_{h_V}(0)-P_WR_W$ for $x\in\R^N$, and
\begin{equation}\label{eq:Bdata}
 M_B=2P_WR_W,\quad P_B=2P_W,\quad \cD_B=R_W,\quad r_B=\frac{r_0}4,\quad
 \lambda_B^+=4(\Lambda_C+e_W+e_S),\quad\gamma_B=\gamma_C,
\end{equation}
with $e_W$ as in Section~\ref{subsec:selections}.

\emph{Selection 5: the barrel.} Let $p_*$ be given by~\eqref{eq:pstar} for the base $(\Omega_B,V_B)$ with $\cD=\cD_B$, $r=r_B$, $x_0=0$, $M=M_B$, $P=P_B$, $\bar\lambda=\lambda_B^+$, $\gamma=\gamma_B$ and $\eps_b=e_Q$. Put
\begin{equation}\label{eq:Dstar}
 D_*(q)=N+p_*+1 .
\end{equation}

\emph{Selection 6: final smoothing.} For an integer $p\ge p_*$, apply Theorem~\ref{thm:smoothing} to the pair $(\cK_p,0)$ in $\R^{N+p+1}$, with
\[
 r_0=r_F:=\min\Big\{r_B,\frac{\sqrt p}2\Big\},\qquad R=R_F:=\frac12\sqrt{R_W^2+p\Big(1+\frac{M_B}p\Big)^2},
\]
\[
 M=P=0,\qquad\gamma=\gamma_F:=\frac12\min\{\gamma_C,4-\lambda_B^+\},\qquad e_{\rm eig}=\gamma_F,\qquad e_{\rm prof}=e_Q,
\]
and no heat comparison. Call the resulting body $\Omega_{q,p}$.

The selections only use quantities that are already frozen when they are made, so no parameter is ever chosen in terms of a later one. The next lemma supplies the Lipschitz constant $P_W$ used in Selection~3.

\subsection{The winged potential}\label{subsec:winglip}
The smoothing theorem needs a Lipschitz constant and an oscillation bound for the winged potential. Both follow from the explicit derivative bounds of Section~\ref{sec:wings}.

\begin{lemma}\label{lem:winglip}
The potential $V_W\in C^{1,1}(K_L)$ is convex, $|\nabla V_W|\le P_W$ on $K_L$, and $\osc_{K_L}V_W\le M_W$. Moreover $B_{r_0}(0)\subset K_L\subset B_{R_W}(0)$.
\end{lemma}

\begin{proof}
Regularity and convexity were proved in Step~1 of the proof of Theorem~\ref{thm:wings}. By that step and Lemma~\ref{lem:mx}, $|\nabla V_W|\le\max\{|\nabla V_C|,|\nabla V^{\rm wing}_\ell|\}$ on $K_0$ away from $\{x=0\}$, $V_W=V_C$ near $\{x=0\}$, and $V_W=V^{\rm wing}_\ell$ on the wings.

\emph{The core potential.} Since $V_C=\frac12|y|^2+F(x,S(y))$ and $S$ is $1$-Lipschitz, Proposition~\ref{prop:terminalconvex}(ii) gives $|\partial_xV_C|\le a(k_0+8\kappa)$ and $|\nabla_yV_C|\le R_Y+C_F$, so $|\nabla V_C|\le P_0$.

\emph{The wing branch.} For $0<|x|\le a$, $V^{\rm wing}_\ell=M+2+\ell L(|x|-a)$ has gradient of norm $\ell L$. For $a\le|x|\le a+L$, with $\xi=(|x|-a)/L\in[0,1]$, $|\partial_xV^{\rm wing}_\ell|=\frac\ell L\partial_\xi H_L$ and $\nabla_yV^{\rm wing}_\ell=\ell g_L$, where
\[
 \partial_\xi H_L=L^2+L\chi'(\xi)+\Xi_\xi+\frac{c_\sharp}L(B_\natural)_\xi .
\]
Here $0\le\chi'\le1$, $|\Xi_\xi|\le U_\xi$ (Lemma~\ref{lem:derivbounds}), $0\le(B_\natural)_\xi=4\xi^3(C_\natural+|y|^2)\le4(1+3R_Y^2)$, and $|g_L|\le U_{y,L}$ by Lemma~\ref{lem:lengthconvex}. Therefore $|\nabla V^{\rm wing}_\ell|\le\ell[L+1+U_\xi/L+4c_\sharp(1+3R_Y^2)/L^2+U_{y,L}]$ on the wings, and this bound also dominates $\ell L$.

\emph{Oscillation and balls.} Since $Y\subset B_{R_Y}(0)$, every point of $K_L$ has norm at most $R_W$, so $\diam K_L\le2R_W$ and $\osc V_W\le P_W\diam K_L\le M_W$. Each factor of $Y$ contains the ball of radius $\Rs\sqrt{m_1}$ of its block, so $K_L\supset[-a,a]\times Y\supset B_{r_0}(0)$.
\end{proof}

With the winged potential under control, all inputs of the smoothing theorem are explicit, and the assembly can be proved.

\subsection{The assembly theorem}\label{subsec:assemblythm}
The theorem below follows the heat extension of the winged mode through the four operations. The quantity $M_T\ge1$ of Proposition~\ref{prop:terminalmono} enters only as a common factor.

\begin{theorem}[Assembly]\label{thm:assembly}
Under Selections~1--6, for every integer $p\ge p_*$ the body $\Omega_{q,p}\subset\R^{N+p+1}$ is bounded and convex, has $C^\infty$ strictly convex boundary, and its first positive Neumann eigenvalue is simple. Its normalized first eigenfunction $\psi$, suitably signed, satisfies
\[
 \max_{\overline{\Omega}_{q,p}}\psi\ge M_T(A_--4e_Q),\qquad M_T(1-2\zeta-3e_Q)\le\max_{\partial\Omega_{q,p}}\psi\le M_T(B_++4e_Q),
\]
and consequently
\[
 \cQ(\Omega_{q,p},\psi)\ge\frac{A_--4e_Q}{B_++4e_Q}>q .
\]
\end{theorem}

\begin{proof}
\emph{Step 1: the weighted certificate.} Theorem~\ref{thm:budget} applies with the $\zeta$ of~\eqref{eq:margin}. With $\Gamma=(K_L\times\{0\})\cup(\partial K_L\times[0,\frac12])$ and $\cH_W=M_Tu$ it gives
\begin{equation}\label{eq:asm1}
 \max_{K_L\times[0,\frac12]}\cH_W\ge M_T(A_--15\zeta),\qquad M_T(1-2\zeta)\le\max_\Gamma\cH_W\le M_T(B_++16\zeta),
\end{equation}
and $\lambda_W\le\Lambda_C+e_W$, $\lambda_2(K_L,V_W)-\lambda_W\ge\gamma_C/2$, with $\lambda_W$ simple.

\emph{Step 2: the first smoothing.} By Lemma~\ref{lem:winglip} and Step~1, $(K_L,V_W)$ satisfies the hypotheses of Theorem~\ref{thm:smoothing} with the data of Selection~3. The theorem gives a pair $(K^-,V^-)$ with $K^-\subset K_L$ of class $C^\infty$ and strictly convex, $B_{r_0/2}(0)\subset K^-$, $V^-$ the restriction of the smooth convex $P_W$-Lipschitz function $V^{\rm ext}_{h_V}$, simple first eigenvalue with
\[
 |\lambda_S-\lambda_W|\le e_S,\qquad\lambda_2(K^-,V^-)-\lambda_S\ge\frac{\gamma_C}4,
\]
and $E_{\rm heat}(\frac12)\le e_Q$. By Proposition~\ref{prop:heatstab}, with $\Gamma^-=(K^-\times\{0\})\cup(\partial K^-\times[0,\frac12])$,
\begin{equation}\label{eq:asm2}
 \max_{K^-\times[0,\frac12]}\cH_S\ge M_T(A_--15\zeta)-e_Q,\qquad M_T(1-2\zeta)-e_Q\le\max_{\Gamma^-}\cH_S\le M_T(B_++16\zeta)+e_Q .
\end{equation}

\emph{Step 3: dilation.} Adding a constant to the potential does not change the probability, hence neither the eigenpairs nor the heat extension. By Lemma~\ref{lem:dilation} with $c=\frac12$, the pair $(\Omega_B,V_B)$ has simple first eigenvalue $\alpha=4\lambda_S$, normalized mode $\phi_B(x)=\psi_S(2x)$ and gap at least $4\cdot\gamma_C/4=\gamma_B$, and its heat extension satisfies
\begin{equation}\label{eq:asm3}
 \cH_B(x,t):=e^{\alpha t/8}P^{\Omega_B}_{t/8}\phi_B(x)=\cH_S\Big(2x,\frac t2\Big),\qquad x\in\Omega_B,\ 0\le t\le1 .
\end{equation}
The map $(x,t)\mapsto(2x,t/2)$ sends $\Omega_B\times[0,1]$ onto $K^-\times[0,\frac12]$ and $(\Omega_B\times\{0\})\cup(\partial\Omega_B\times[0,1])$ onto $\Gamma^-$. The data~\eqref{eq:Bdata} are legitimate: $\Omega_B$ is a smooth convex body; $V_B$ is smooth and convex on $\R^N$ with $|\nabla V_B|\le2P_W=P_B$; for $x\in\Omega_B$ one has $|2x|\le R_W$, so $|V^{\rm ext}_{h_V}(2x)-V^{\rm ext}_{h_V}(0)|\le P_WR_W$ and $-M_B\le V_B\le0$; $\diam\Omega_B\le\frac12\diam K_L\le R_W=\cD_B$; $B_{r_0/4}(0)\subset\Omega_B$; and
\[
 0<\alpha\le4(\lambda_W+e_S)\le4(\Lambda_C+e_W+e_S)=\lambda_B^+\le4\Big(\Lambda_C+\frac{1-\Lambda_C}4\Big)=4-3(1-\Lambda_C)<4,
\]
because $e_W,e_S\le(1-\Lambda_C)/8$ and $\Lambda_C<1$.

\emph{Step 4: the barrel.} Theorem~\ref{thm:barrel} applies with the data of Selection~5 and gives, for every integer $p\ge p_*$, a simple first positive eigenvalue $\alpha_p$ of $\cK_p$ with $\lambda_2(\cK_p)-\alpha_p\ge\gamma_F$, and a normalized eigenfunction $u_p$, radial in $w$, with
\[
 \sup_{x\in\Omega_B,\,0\le t\le1}\big|u_p(\iota_p(x,t))-\cH_B(x,t)\big|\le e_Q,\qquad\iota_p(x,t)=\big(x,\rho_p(x)\sqrt{1-t}\,\be_1\big).
\]
Since $u_p$ is radial in $w$ and $\iota_p$, composed with rotations in $w$, maps $\Omega_B\times[0,1]$ onto $\cK_p$ and $(\Omega_B\times\{0\})\cup(\partial\Omega_B\times[0,1])$ onto $\partial\cK_p$, the maxima of $u_p$ over $\cK_p$ and over $\partial\cK_p$ are the maxima of $u_p\circ\iota_p$ over these two sets. By~\eqref{eq:asm3} and~\eqref{eq:asm2},
\begin{equation}\label{eq:asm4}
 \max_{\cK_p}u_p\ge M_T(A_--15\zeta)-2e_Q,\qquad M_T(1-2\zeta)-2e_Q\le\max_{\partial\cK_p}u_p\le M_T(B_++16\zeta)+2e_Q .
\end{equation}

\emph{Step 5: the final smoothing.} Because $V_B\le0$, every fibre radius satisfies $\frac{\sqrt p}2\le\rho_p\le\frac{\sqrt p}2(1+M_B/p)$, and $\Omega_B\subset B_{R_W/2}(0)$ because $K^-\subset K_L\subset B_{R_W}(0)$. Hence
\[
 B_{r_F}(0)\subset B_{r_B}(0)\times B_{\sqrt p/2}(0)\subset\cK_p\subset B_{R_F}(0)\subset\R^{N+p+1}.
\]
The pair $(\cK_p,0)$ is admissible with simple first eigenvalue and gap at least $\gamma_F$, so Theorem~\ref{thm:smoothing} applies with the data of Selection~6. Its output $\Omega_{q,p}$ has $C^\infty$ strictly convex boundary, its first positive Neumann eigenvalue is simple, and its normalized first eigenfunction $\psi$ satisfies $\|\psi\circ\Pi-u_p\|_{C(\cK_p)}\le e_Q$ for a suitable sign, where $\Pi$ is the metric projection of $\cK_p$ onto $\Omega_{q,p}$. By Proposition~\ref{prop:heatstab}, the maxima of $\psi$ over $\overline\Omega_{q,p}$ and over $\partial\Omega_{q,p}$ differ from those of $u_p$ over $\cK_p$ and over $\partial\cK_p$ by at most $e_Q$.

\emph{Step 6: totals.} By~\eqref{eq:asm4} and Step~5,
\[
 \max_{\overline\Omega_{q,p}}\psi\ge M_T(A_--15\zeta)-3e_Q,\qquad M_T(1-2\zeta)-3e_Q\le\max_{\partial\Omega_{q,p}}\psi\le M_T(B_++16\zeta)+3e_Q .
\]
Since $M_T\ge1$ and $15\zeta<16\zeta=e_Q/2$, these give the three displayed bounds of the theorem.

\emph{Step 7: positivity and the ratio.} Since $e_Q<\frac18$ and $\zeta<\frac1{256}$, one has $1-2\zeta-3e_Q>\frac12$, so $\max_{\partial\Omega_{q,p}}\psi>0$ and the ratio is defined. Then
\[
 \cQ(\Omega_{q,p},\psi)\ge\frac{A_--4e_Q}{B_++4e_Q},\qquad
 (A_--4e_Q)-q(B_++4e_Q)=\mar-4(1+q)e_Q=\frac\mar2>0,
\]
by~\eqref{eq:margin}, so the ratio exceeds $q$.
\end{proof}

The assembly spends exactly three units $e_Q$ after the weighted stage, one for each of the first smoothing, the barrel and the final smoothing; the dilation is exact. Half of the margin $\mar$ remains at the end.

\subsection{Proof of Theorem~\ref{thm:A}}\label{subsec:proofA}
The theorem is the assembly theorem together with the upper bound of De Dios Pont, Hsu and Taylor.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
\emph{Step 1: reduction to $1<q<\sqrt e$.} If $q\le1$, replace $q$ by $q'=\frac{1+\sqrt e}2\in(1,\sqrt e)$ and put $D_*(q)=D_*(q')$; a ratio larger than $q'$ is larger than $q$. Hence assume $1<q<\sqrt e$.

\emph{Step 2: the threshold.} Choose the terminal data of Lemma~\ref{lem:terminalparams}, and $A_-=e^{k_0/2}(1-\eps)$, $B_+=e^{\Lambda_\eps\eps}$. Proposition~\ref{prop:gaussquot} gives $A_-\le A_*$ and $B_+\ge B_*$, and Lemma~\ref{lem:terminalparams} gives $A_-/B_+>q$, so $\mar>0$ in~\eqref{eq:margin}. Selections~1--5 define $N$, $p_*$ and $D_*(q)=N+p_*+1$ by closed formulas.

\emph{Step 3: every dimension above the threshold.} Let $D\ge D_*(q)$ and $p=D-N-1\ge p_*$. Theorem~\ref{thm:assembly} gives a bounded convex domain $\Omega_{q,p}\subset\R^D$ with $C^\infty$ strictly convex boundary, simple first positive Neumann eigenvalue and first eigenfunction $\psi$ with $\max_{\partial\Omega_{q,p}}\psi>0$ and $\cQ(\Omega_{q,p},\psi)>q$.

\emph{Step 4: the limit.} Step~3 gives $C_D>q$ for every $D\ge D_*(q)$, hence $\liminf_{D\to\infty}C_D\ge q$ for every $q<\sqrt e$, that is, $\liminf_DC_D\ge\sqrt e$. Every bounded convex domain is a bounded connected Lipschitz domain, so $C_D\le S_D$, and $\lim_DS_D=\sqrt e$ by~\cite[Corollary~6]{DHT25}. Hence $\lim_DC_D=\sqrt e$.
\end{proof}

The lower bound is obtained by construction, and the upper bound of~\cite{DHT25} is used only in Step~4.

\subsection{Proof of Corollary~\ref{cor:B}}\label{subsec:proofB}
The corollary is the assembly theorem with the concrete terminal data of Remark~\ref{rem:85}. All numbers in this subsection are exact rationals.

\begin{proof}[Proof of Corollary~\ref{cor:B}]
\emph{Step 1: terminal data.} Take $q=\frac85$ and the data of Remark~\ref{rem:85}: $\eps=\frac1{100}$, $k_0=\frac{99}{100}$, $a=4$, $n=18\,111\,314$, $d=64$, $\kappa=2^{63}$. Appendix~\ref{app:certificate} certifies the hypotheses of Propositions~\ref{prop:terminalspec}--\ref{prop:gaussquot} and the bounds $A_*>A_-=\frac{164049}{100000}$, $B_*<B_+=\frac{101}{100}$.

\emph{Step 2: margin.} Then
\[
 \mar=\frac{164049}{100000}-\frac85\cdot\frac{101}{100}=\frac{2449}{100000},\qquad e_Q=\frac{2449}{2080000},\qquad\zeta=\frac{2449}{66560000}.
\]

\emph{Step 3: spectral constants.} With $\Lambda_0=\Lambda_\eps=\frac{17600}{17689}$, equation~\eqref{eq:LambdaC} gives $\Lambda_C=\frac{35289}{35378}$ and $\gamma_C=\frac{89}{70756}$; equation~\eqref{eq:delta} gives $C_F=64a^2\kappa=2^{73}$ and
\[
 \delta=\Big\lceil\frac{2^{83}\cdot17689}{89}\Big\rceil+1=1\,922\,219\,220\,059\,611\,278\,326\,071\,666 .
\]
Since $\zeta<\frac{\gamma_C}{16}<\frac{\gamma_C}8<\frac{1-\Lambda_C}8$, one has $e_W=e_S=\zeta$, and
\[
 \lambda_B^+=4\Big(\frac{35289}{35378}+\frac{2449}{33280000}\Big)=\frac{587252280361}{147172480000},\qquad4-\lambda_B^+=\frac{1437639639}{147172480000}>0,
\]
so $\gamma_F=\frac12\min\{\gamma_C,4-\lambda_B^+\}=\frac{\gamma_C}2=\frac{89}{141512}$.

\emph{Step 4: conclusion.} Selections~2--6 now define $N$, $p_*$ and $D_\sharp:=N+p_*+1$ explicitly, and Theorem~\ref{thm:assembly} gives, for every $D\ge D_\sharp$, a smooth strictly convex body with simple first positive Neumann eigenvalue and
\[
 \cQ\ge\frac{A_--4e_Q}{B_++4e_Q}=\frac{4253029/2600000}{2638245/2600000}=\frac{4253029}{2638245}=\frac85+\frac{31837}{2638245}.\qedhere
\]
\end{proof}

\begin{remark}[On the size of the threshold]\label{rem:size}
The integer $D_\sharp$ of Corollary~\ref{cor:B} is the value of a closed expression, but it is astronomically large: already $\delta$ has $28$ digits, and the lift dimensions $m_l$ are chosen in terms of $\delta$ and of all upper levels. No attempt is made to optimize it. The point of Corollary~\ref{cor:B} is that every quantity is specified, so that the statement can be checked line by line, and that the inequalities involving transcendental numbers reduce to the finite rational computations of Appendix~\ref{app:certificate}.
\end{remark}

The proof of Theorem~\ref{thm:A} is complete. All steps are analytic; the only computations are finitely many inequalities between explicit rational numbers, which are recorded in the appendix.
\appendix
\section{Exact rational certificate for Corollary~\ref{cor:B}}\label{app:certificate}

Corollary~\ref{cor:B} uses the concrete terminal data of Remark~\ref{rem:85}. The hypotheses of Propositions~\ref{prop:terminalspec}--\ref{prop:gaussquot} and the bounds on $A_*$ and $B_*$ involve $e^x$, $\log y$ and square roots at explicit rational points. This appendix reduces each of them to an inequality between two explicit rational numbers, by four elementary enclosures. No floating-point number enters any of the inequalities; decimal expansions below are only for the reader's orientation. A companion script, \texttt{certify\_85.py}, performs all checks with exact rational arithmetic and reports $32$ passed checks.

\subsection{Elementary enclosures}\label{subsec:enclosures}
The enclosures are classical; the proof is recorded so that the certificate is self-contained. The symbols introduced in this appendix ($\underline{\exp}_k$, $\overline{\exp}_k$, $\mathfrak r_\pm$, $\mathfrak l_y$, $C_{\mathrm{grad}}$, $C_{\mathrm{exp}}$, $\mathfrak n_+$) are used only here.

For $x\ge0$ and an integer $k\ge0$ let $\underline{\exp}_k(x)=\sum_{j=0}^kx^j/j!$, and for $0\le x<k+2$ let
\[
 \overline{\exp}_k(x)=\underline{\exp}_k(x)+\frac{x^{k+1}}{(k+1)!}\Big(1-\frac x{k+2}\Big)^{-1}.
\]

\begin{lemma}\label{lem:enclosures}
\begin{enumerate}[label=\textup{(E\arabic*)}]
\item $\underline{\exp}_k(x)\le e^x$ for $x\ge0$.
\item $e^x\le\overline{\exp}_k(x)$ for $0\le x<k+2$.
\item If $y>0$, $r\ge0$ and $\underline{\exp}_k(r)\ge y$, then $\log y\le r$.
\item If $c\ge0$ and $c^2\ge y\ge0$, then $\sqrt y\le c$; if $c\ge0$ and $c^2\le y$, then $\sqrt y\ge c$.
\end{enumerate}
\end{lemma}

\begin{proof}
(E1) All terms of the exponential series are nonnegative. (E2) For $j\ge k+1$ one has $j!\ge(k+1)!\,(k+2)^{j-k-1}$, so $x^j/j!\le\frac{x^{k+1}}{(k+1)!}(x/(k+2))^{j-k-1}$, and the geometric series converges for $x<k+2$. (E3) By (E1), $e^r\ge\underline{\exp}_k(r)\ge y$, and $\log$ is increasing. (E4) The square root is increasing on $[0,\infty)$.
\end{proof}

All enclosures below use Lemma~\ref{lem:enclosures} with $k=60$. Monotonicity is used in the following form: if $0\le x\le x'<62$ then $e^x\le\overline{\exp}_{60}(x')$, and if $0\le x'\le x$ then $e^x\ge\underline{\exp}_{60}(x')$.

\subsection{The certified inequalities}\label{subsec:certified}
The data are $\eps=\frac1{100}$, $k_0=\frac{99}{100}$, $a=4$, $n=18\,111\,314$, $d=64$, $\kappa=2^{63}=9\,223\,372\,036\,854\,775\,808$. Each item below is a finite rational computation followed by one comparison.

\begin{enumerate}[label=\textup{(C\arabic*)},leftmargin=*]
\item \emph{Eigenvalue bound.} $\Lambda_\eps=k_0(1-\eps/4)^{-2}=\frac{99}{100}\cdot\frac{160000}{159201}=\frac{17600}{17689}<1$, and $\kappa=2^{d-1}$.

\item \emph{The number $b_a=a\sqrt{k_0}$.} With $\mathfrak r_-=\frac{497493718553}{500000000000}$ and $\mathfrak r_+=\frac{994987437107}{10^{12}}$ one checks $\mathfrak r_-^2\le k_0\le\mathfrak r_+^2$, so $\mathfrak r_-\le\sqrt{k_0}\le\mathfrak r_+$ by (E4). Hence $b_a\in[4\mathfrak r_-,4\mathfrak r_+]$, and $b_a\ge1$, $a\ge1$ (hypotheses of Propositions~\ref{prop:terminalspec} and~\ref{prop:tail}).

\item \emph{Gaussian truncation.} Since $b_a^2>1$, $e^{(1-b_a^2)/2}=1/e^{(b_a^2-1)/2}\le1/\underline{\exp}_{60}\big((16\mathfrak r_-^2-1)/2\big)$ by (E1). Therefore
\[
 b_ae^{(1-b_a^2)/2}\le\frac{4\mathfrak r_+}{\underline{\exp}_{60}\big((16\mathfrak r_-^2-1)/2\big)}\le\frac{298073}{125000000}=0.002384584<\frac1{400}=\frac\eps4 .
\]

\item \emph{The perturbation $\varpi_T$.} $\varpi_T=\dfrac{8a^2n(n+2)}{3\kappa}=\dfrac{128\cdot18111314\cdot18111316}{3\cdot2^{63}}\le0.0015174<\dfrac1{400}=\dfrac\eps4$.

\item \emph{The gradient constant.} With $y=\Lambda_\eps/(\Lambda_\eps-k_0)=\frac{160000}{799}$ and $z=(\Lambda_\eps-k_0)/k_0=\frac{799}{159201}$, equation~\eqref{eq:Geps} reads $\gG^2=\Lambda_\eps e^{z\log y}$. For $\mathfrak l_y=\frac{105991362969}{20000000000}$ one checks $\underline{\exp}_{60}(\mathfrak l_y)\ge y$, so $\log y\le\mathfrak l_y$ by (E3), and by (E2)
\[
 \gG^2\le\Lambda_\eps\,\overline{\exp}_{60}(z\mathfrak l_y)\le C_{\mathrm{grad}}:=\frac{51089370911}{50000000000}=1.02178741822 .
\]

\item \emph{First condition in~\eqref{eq:nkappa}.} By (E2), $e^{\Lambda_\eps}\le\overline{\exp}_{60}(\Lambda_\eps)\le C_{\mathrm{exp}}:=\frac{2704639480719}{10^{12}}$. Then
\[
 \frac{16e^{\Lambda_\eps}a^6\gG^2}\eps\le1600\cdot4096\,C_{\mathrm{exp}}\,C_{\mathrm{grad}}\le18\,111\,310.02<18\,111\,312=n-2 .
\]

\item \emph{Conditions on $\kappa$.} $\gG^2n/(2\eps^2)\le5000\,C_{\mathrm{grad}}\,n\le9.26\cdot10^{10}<\kappa$, which is the second condition in~\eqref{eq:nkappa}; and $32a^2n(n+2)/(3\eps)\le5.6\cdot10^{18}<\kappa$, which is equivalent to $\varpi_T\le\eps/4$.

\item \emph{Loss in the numerator.} With $\mathfrak n_+=\frac{1001602487}{10^{15}}$ one checks $\mathfrak n_+^2\ge C_{\mathrm{grad}}\,n/(2\kappa)$, so $\gG\sqrt{n/(2\kappa)}\le\mathfrak n_+\approx1.0016\cdot10^{-6}$ by (E4).

\item \emph{Lower bound for $A_*$.} By (E1), $e^{k_0/2}\ge\underline{\exp}_{60}(\frac{99}{200})\ge\frac{1640498239057}{10^{12}}$. By Proposition~\ref{prop:gaussquot} and (C8),
\[
 A_*\ge e^{k_0/2}\Big(1-\gG\sqrt{\tfrac n{2\kappa}}\Big)\ge\frac{1640498239057}{10^{12}}(1-\mathfrak n_+)\ge1.6404965959>\frac{164049}{100000}=A_- .
\]

\item \emph{Upper bound for $B_*$.} By Proposition~\ref{prop:gaussquot} and (E2), with $\Lambda_\eps\eps=\frac{176}{17689}$,
\[
 B_*\le e^{\Lambda_\eps\eps}\le\overline{\exp}_{60}\Big(\frac{176}{17689}\Big)\le\frac{1009999348947}{10^{12}}<\frac{101}{100}=B_+ .
\]

\item \emph{Regularization.} $C_F=64a^2\kappa=2^{73}$, $1-\Lambda_0=\frac{89}{17689}$, and
\[
 \delta=\Big\lceil\frac{16\cdot2^{73}\cdot64\cdot17689}{89}\Big\rceil+1=1\,922\,219\,220\,059\,611\,278\,326\,071\,666,
\]
which satisfies $C_Fd/\delta<(1-\Lambda_0)/16$, as required by~\eqref{eq:delta}. Also $\Lambda_C=\frac{35289}{35378}$ and $\gamma_C=\frac{89}{70756}$.
\end{enumerate}

Items (C2)--(C4) are the hypotheses of Proposition~\ref{prop:terminalspec}; (C2) gives those of Proposition~\ref{prop:tail}; (C1), (C6) and (C7) give those of Proposition~\ref{prop:gaussquot}; (C9) and (C10) are the bounds of Remark~\ref{rem:85}; (C11) records the constants of Section~\ref{subsec:recursion} used in the proof of Corollary~\ref{cor:B}.

\subsection{Arithmetic of the assembly}\label{subsec:arith}
The remaining identities are exact operations on rationals and are listed for completeness, with $q=\frac85$:
\begin{gather*}
 \mar=\frac{2449}{100000},\quad e_Q=\frac{2449}{2080000},\quad\zeta=\frac{2449}{66560000}<\min\Big\{\frac1{16},\frac{\mar}{32(1+q)}\Big\},\quad e_W=e_S=\zeta,\\
 \lambda_B^+=\frac{587252280361}{147172480000},\quad4-\lambda_B^+=\frac{1437639639}{147172480000},\quad\gamma_F=\frac{89}{141512},\\
 \frac{A_--4e_Q}{B_++4e_Q}=\frac{4253029}{2638245}=\frac85+\frac{31837}{2638245},\quad(A_--4e_Q)-\tfrac85(B_++4e_Q)=\frac\mar2,\quad1-2\zeta-3e_Q>\frac12 .
\end{gather*}

Together with Theorem~\ref{thm:assembly}, these finitely many rational comparisons complete the proof of Corollary~\ref{cor:B}. The certificate concerns only explicit scalar inequalities; no eigenfunction is ever computed numerically.

\section*{Reproducibility and availability}
The companion deposit associated with this article is archived on Zenodo. Its DOI is:\par\smallskip\noindent\href{https://doi.org/10.5281/zenodo.24807169}{\texttt{10.5281/zenodo.24807169}}.\par\smallskip
The record provides a persistent, citable location for the materials deposited
with this work; its landing page is the authoritative source for the deposited
file list and version metadata. The mathematical argument is given in the
article itself. In particular, Appendix~\ref{app:certificate} records the
rational enclosures used in the explicit instance of Corollary~\ref{cor:B},
and the accompanying exact-arithmetic certificate checks the finite list of
inequalities without floating-point arithmetic. These checks support the
numerical inequalities stated in the appendix; they do not replace the
analytic proofs of the spectral, probabilistic, and geometric results.

\section*{Acknowledgements}
Parts of the drafting, the organization of the proof strategy, the line-by-line checking of arguments, and the preparation and verification of the exact-arithmetic certificate in Appendix~\ref{app:certificate} were carried out with assistance from Claude (Anthropic) and ChatGPT (OpenAI). The author takes full responsibility for the mathematical statements, proofs, references and final text.

\end{document}